\documentclass[11pt,letterpaper]{article}

\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{array}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{bm}
\usepackage{colonequals}
\usepackage{comment}
\usepackage{enumitem}
\usepackage{graphicx}
\usepackage{mathtools}
\usepackage{rotating}
\usepackage[table]{xcolor}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,shapes.geometric,fit,calc,decorations.pathreplacing}
\usepackage[titles]{tocloft}
\usepackage{hyperref}

\definecolor{cblue}{rgb}{0.121569,0.466667,0.705882}
\definecolor{corange}{rgb}{1.000000,0.498039,0.054902}
\definecolor{cgreen}{rgb}{0.172549,0.627451,0.172549}
\definecolor{cred}{rgb}{0.839216,0.152941,0.156863}
\definecolor{cpurple}{rgb}{0.580392,0.403922,0.741176}
\definecolor{cgray}{rgb}{0.498039,0.498039,0.498039}
\definecolor{clightblue}{rgb}{0.91,0.95,0.99}
\definecolor{clightgreen}{rgb}{0.91,0.97,0.91}
\definecolor{clightorange}{rgb}{1.00,0.95,0.89}
\definecolor{clightgray}{rgb}{0.95,0.95,0.95}

\hypersetup{
  pdftitle={The clique number of the Paley graph of sufficiently large prime order p is at most 0.583 sqrt(p)},
  linkcolor=cblue,
  citecolor=cgreen,
  urlcolor=corange,
  colorlinks=true,
}

\DeclareSymbolFont{sfoperators}{OT1}{cmss}{m}{n}
\DeclareSymbolFontAlphabet{\mathsf}{sfoperators}
\makeatletter
\renewcommand{\operator@font}{\mathgroup\symsfoperators}
\makeatother

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\sgn}{sgn}

\DeclareMathOperator{\Sym}{Sym}

\DeclareMathOperator{\polylog}{polylog}
\DeclareMathOperator{\Id}{Id}
\renewcommand{\Re}{\operatorname{Re}}

\newcommand{\Mod}[1]{\ (\mathrm{mod}\ #1)}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\CC}{\mathbb{C}}
\newcommand{\RR}{\mathbb{R}}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}

\newcommand{\code}[1]{\texttt{\scriptsize #1}}
\newcommand{\leanrepo}{https://github.com/tkunisky/paley-clique/blob/v1}
\newcommand{\leanfn}[3][]{%
  \footnote{\raggedright\href{\leanrepo/#2\#L#1}{\texttt{\scriptsize\detokenize{#3}}} in \texttt{\scriptsize\detokenize{#2}}.}\ignorespaces
}
\newcommand{\leanrelfn}[3][]{%
  \footnote{\raggedright Related Lean declaration: \href{\leanrepo/#2\#L#1}{\texttt{\scriptsize\detokenize{#3}}} in \texttt{\scriptsize\detokenize{#2}}.}\ignorespaces
}
\newcommand{\leanfilefn}[1]{%
  \footnote{\raggedright\href{\leanrepo/#1}{\texttt{\scriptsize\detokenize{#1}}}.}%
}
\newcommand{\leanfilefntwo}[2]{%
  \footnote{\raggedright\href{\leanrepo/#1}{\texttt{\scriptsize\detokenize{#1}}} and \href{\leanrepo/#2}{\texttt{\scriptsize\detokenize{#2}}}.}%
}
\newcommand{\leanfilefnthree}[3]{%
  \footnote{\raggedright\href{\leanrepo/#1}{\texttt{\scriptsize\detokenize{#1}}}, \href{\leanrepo/#2}{\texttt{\scriptsize\detokenize{#2}}}, and \href{\leanrepo/#3}{\texttt{\scriptsize\detokenize{#3}}}.}%
}
\newcommand{\thmleanfn}[1]{%
  \leavevmode\kern-4.5pt#1\hskip 5pt plus 1pt minus 1pt\ignorespaces
}

\newcommand{\Holder}{H\"{o}lder}
\cftsetrmarg{3.4em}
\newcommand{\Erdos}{Erd\H{o}s}
\newcommand{\Renyi}{R\'{e}nyi}
\newcommand{\Lovasz}{Lov\'{a}sz}

\newcommand{\KM}{\mathrm{KM}}
\newcommand{\MANOVA}{\mathrm{MANOVA}}

\newcommand{\partpage}[2]{%
  \clearpage
  \thispagestyle{empty}%
  \vspace*{\stretch{0.78}}%
  \refstepcounter{part}%
  \phantomsection
  \addcontentsline{toc}{part}{\protect\numberline{\thepart}#1}%
  \begin{center}
    {\Large\textsc{Part \thepart}}\\[0.9em]
    \rule{0.32\linewidth}{0.4pt}\\[1.4em]
    {\LARGE\bfseries #1}\\[2.2em]
    \begin{minipage}{0.82\linewidth}
      \normalsize\noindent #2
    \end{minipage}
  \end{center}
  \vspace*{\stretch{1.22}}%
  \clearpage
}
\newcommand{\unnumberedpartpage}[2]{%
  \clearpage
  \thispagestyle{empty}%
  \vspace*{\stretch{0.78}}%
  \phantomsection
  \addcontentsline{toc}{part}{#1}%
  \begin{center}
    {\LARGE\bfseries #1}\\[1.4em]
    \rule{0.32\linewidth}{0.4pt}\\[1.8em]
    \begin{minipage}{0.82\linewidth}
      \normalsize\noindent #2
    \end{minipage}
  \end{center}
  \vspace*{\stretch{1.22}}%
  \clearpage
}

\makeatletter
\newcommand\unfootnote[1]{%
  \begingroup
  \let\@footnotetext\H@@footnotetext
  \renewcommand\thefootnote{}\footnotetext{#1}%
  \endgroup
}
\makeatother

\title{The clique number of the Paley graph of sufficiently large prime order $p$ is at most $0.583\sqrt{p}$}
\author{}
\date{December 18, 2026\vspace{1em}}

\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\PSL}{\mathrm{PSL}}
\numberwithin{equation}{section}
\begin{document}

\hypersetup{pageanchor=false}
\begin{titlepage}
\maketitle
\thispagestyle{empty}

\begin{abstract}
\noindent
Let $G_p$ be the Paley graph of prime order $p \equiv 1 \Mod{4}$ and $\omega(G_p)$ its clique number.
We show that $c_* \colonequals \limsup_{p \to \infty} \omega(G_p) / \sqrt{p} < 0.583$, improving on the result of Hanson and Petridis~(2021) that $c_* \leq 1 / \sqrt{2} < 0.708$.
Our proof carries out part of the ``spectral pseudorandomness'' program of Kunisky (2025), using character sum estimates from the sheaf theory of Deligne and Katz to verify free probability predictions for deterministic matrices built from the degree-2 localization of $G_p$ (the induced subgraph on mutual neighbors of an edge).

The original spectral pseudorandomness program proposed to control extreme eigenvalues of localized adjacency matrices.
This cannot be done with sheaf-theoretic estimates, both because those estimates also hold over fields of square order $\mathbb{F}_{p^2}$ where subfields produce genuine outlier eigenvalues, and because the relevant sheaf ranks are exponential in the order of trace power we take of the matrices, producing too much error at the $\Omega(\log p)$ orders that sharp norm bounds require.
We circumvent these issues with two modifications:
\begin{enumerate}
\item We show that the adjacency matrix of the degree-2 localization and a family of additional matrices built from characters and character sums converge in a ``moderate'' sense concerning trace powers of order $O(\log\log p)$ to a $C^*$-algebra governed by free probability models (amalgamated free products, free involutions on trees, free semicircular elements, and commuting elements with generalized Sato--Tate laws).
\item Extending $G_p$ to $\PP^1(\mathbb{F}_p)$ and using its $\mathrm{PSL}_2(\mathbb{F}_p)$ symmetries, we show that a large clique in $G_p$ forces many lightly overlapping large cliques in the degree-2 localization.
    This incidence argument requires a prime base field and fails over $\mathbb{F}_{p^2}$.
    The indicators of these cliques are spread over $\Omega(p/\log p)$ dimensions, and therefore an associated ``clique frame'' matrix can also be controlled by trace powers of moderate order.
\end{enumerate}
Estimating moderate trace powers with sheaf theory, we conclude that large cliques in a subsequence of $G_p$ with $p \to \infty$ would yield a ``clique state,'' a positive linear functional on the above algebra subject to some constraints.
We then exhibit positive elements of the algebra (or matrix algebras over it) that contradict those constraints.
These may be seen as dual certificates for a semidefinite program like \Lovasz's $\vartheta$ function, but posed over the limiting operator algebra.

We also prove the weak convergence version of spectral pseudorandomness for localizations of every fixed degree, discuss broader free probability predictions for number-theoretic matrices, and survey the obstructions to obtaining sharper constants or proving that $\omega(G_p) = o(\sqrt{p})$.
\end{abstract}

\unfootnote{The Lean~4 formalization of the main result can be found at \href{https://github.com/tkunisky/paley-clique}{\nolinkurl{https://github.com/tkunisky/paley-clique}} and is cited throughout in footnotes. This manuscript is AI-generated with minimal human editing, with the exceptions of considerable revision of the abstract and introduction and of the mostly human-written Appendix~\ref{sec:orch} (``Orchestrator's notes'') giving notes and statistics on how AI agents were used to obtain and formalize these results.}
\end{titlepage}

\clearpage
\pagestyle{empty}
\tableofcontents
\clearpage
\pagestyle{plain}
\setcounter{page}{1}
\hypersetup{pageanchor=true}
\section{Introduction}
\label{sec:intro}

The \emph{Paley graph} $G_p$ on vertex set the finite field $\mathbb F_p$ is defined by making two distinct $x, y \in \mathbb F_p$ adjacent if $x-y$ is a square.
Here and below we take $p \equiv 1 \Mod{4}$ to be prime, so $-1$ is a square modulo $p$, the order in which we subtract makes no difference, and $G_p$ is an undirected graph.
Multiplying every vertex by a fixed nonsquare interchanges edges and nonedges, so $G_p$ is also self-complementary.
We write $\omega(G)$ for the clique number (the size of the largest clique) of a graph $G$, which by self-complementarity equals the independence number $\alpha(G)$.

\subsection{The clique number problem and our main bound}

The Paley graphs $G_p$ are classical examples of explicit \emph{pseudorandom} graphs, sharing many coarse global statistics with \Erdos--\Renyi\ random graphs $\mathcal G(p, 1/2)$: the degrees of their vertices are $(1/2 + o(1))p$, more generally their fixed-size subgraph counts match those of $\mathcal G(p, 1/2)$ up to lower-order errors, and their nontrivial adjacency eigenvalues are $O(\sqrt{p})$.
Because of this behavior, $G_p$ is a leading candidate for explicit constructions of diagonal Ramsey graphs, and the closely related Paley equiangular tight frames built from Legendre symbols have been studied extensively as candidates for deterministic restricted isometry matrices breaking the square-root bottleneck \cite{BFMW-2013-DeterministicRIP,Mixon-2015-ExplicitRIPSurvey,BMM-2017-ConditionalRIP,MMP-2021-KestenMcKayPaleyETF,Kunisky-2025-SpectralPseudorandomnessPaley} (see also the unconditional additive-combinatorial construction of \cite{BDFKK-2011-ExplicitRIP}).
Determining $\omega(G_p)$ is also a longstanding problem in analytic number theory, since $\omega(G_p)$ bounds the least quadratic nonresidue modulo $p$.

The gap between known lower and upper bounds on $\omega(G_p)$ is dramatic.
On the lower side, $\omega(G_p) \geq (\frac{1}{2} - o(1))\log_2 p$ for all $p$ \cite{Cohen-1988-CliqueNumbersPaley}, Graham and Ringrose \cite{GR-1990-LowerBoundsLeastQNR} proved that $\omega(G_p) = \Omega(\log p \log\log\log p)$ for infinitely many primes, and the Generalized Riemann Hypothesis (whose proof was recently announced \cite{Alpoge-2026-RemarkRiemannHypothesis,Sernau-2026-GRHDirichletLFunctionsLean}) improves the last factor to $\log\log p$ (see \cite{Mrazovic-2017-RandomModelPaleyGraph}).
Based on these bounds, probabilistic models \cite{Mrazovic-2017-RandomModelPaleyGraph}, and exact computations for $p < 10000$ \cite{Shearer-2000-PaleyIndependenceNumbers,Exoo-PaleyIndependenceNumbers}, it is widely conjectured that $\omega(G_p) = O(\polylog(p))$.

On the upper side, however, every known bound remains of order $\Theta(\sqrt p)$.
The ``trivial'' bound $\omega(G_p) \leq \sqrt p$ follows from Hoffman's spectral bound, from the \Lovasz\ $\vartheta$ function \cite{Lovasz-1979-ShannonCapacityGraph}, and by an elementary combinatorial argument \cite{Yip-2022-CliqueNumberPaleyPrimePower}.
It is sharp over every square prime power $q = \ell^2$, where the subfield $\mathbb F_\ell \subset \mathbb F_{\ell^2}$ is a clique of size $\sqrt q$ \cite{Blokhuis-1984-SquareDifferences,BDR-1988-CliqueNumbersPaleyGraphs}.
Over prime fields, Bachoc, Matolcsi, and Ruzsa \cite{BMR-2013-SquaresDifferenceSets} improved $\sqrt p$ to $\sqrt p - 1$ for roughly three quarters of primes.
The first asymptotic improvement on the constant in front of $\sqrt p$ was proved by Hanson and Petridis~\cite{HP-2021-SumsetsPaleyClique} using Stepanov's polynomial method, with a second proof via directions in affine Galois planes given by Di Benedetto, Solymosi, and White \cite{BSW-2021-ProductDirectionsGaloisPaley}:
\begin{equation}\label{eq:hp-intro}
    \omega(G_p) \leq \frac{\sqrt{2p - 1} + 1}{2} = \left(\frac{1}{\sqrt 2} + o(1)\right)\sqrt p \approx 0.70711\sqrt p.
\end{equation}
Subsequent work using the polynomial method classified the smallest slack values and yielded additive improvements of order $O(1)$ \cite{Kalmynin-2025-AdditiveIrreducibilityMultiplicativeSubgroups,CYY-2026-AdditiveDecompositionsDifferentialIdentities}, but the leading constant $1/\sqrt 2$ has not been improved since.

Our main result improves this leading constant substantially.
We phrase this improvement in terms of the asymptotic growth of $\omega(G_p)$; this is both natural and necessary for us since our approach involves explicitly constructing and working with various objects in the $p \to \infty$ limit and has a compactness step of taking a subsequence of $p \to \infty$ along which convergence to these objects holds.
We define
\begin{equation}
    c_* \colonequals \limsup_{\substack{p \equiv 1 \Mod{4} \text{ prime} \\ p\to\infty}} \frac{\omega(G_p)}{\sqrt{p}}.
    \label{eq:c-star}
\end{equation}
The result of Hanson--Petridis implies $c_* < 0.70711$.
Our result is the following improvement:
\begin{theorem}\label{thm:main}\thmleanfn{\leanfn[25]{lean/Paley/Frozen/Theorems/Main.lean}{Paley.main}}
    For every sufficiently large prime $p \equiv 1 \Mod{4}$,
    \[
        \omega(G_p) < 0.58300\sqrt{p}.
    \]
\end{theorem}
\noindent
In particular, $c_* \leq 0.58300$; in fact, Theorem~\ref{thm:blend} establishes the strict inequality $c_* < 0.58300$, from which Theorem~\ref{thm:main} follows immediately.
Below, a lower-case $c$ without a subscript will denote the limit of $|A|/\sqrt p$ along a sequence of cliques $A = A_p$ in $G_p$ for a subsequence of primes $p \to \infty$.
If $0<c\leq c_*$, such a sequence always exists.
Indeed, take maximum cliques along a sequence realizing the $\limsup$ and retain exactly $\min\{|A|,\lfloor c\sqrt p\rfloor\}$ vertices.
We will use this observation even when $c=c_*$ to construct the limiting objects we work with.

\subsection{The spectral pseudorandomness program}

Beyond the numerical constant in Theorem~\ref{thm:main}, our proof operates inside a different conceptual framework from the algebraic proofs of \eqref{eq:hp-intro}.
It grows out of the \emph{spectral pseudorandomness} program proposed by Kunisky \cite{Kunisky-2025-SpectralPseudorandomnessPaley} and builds on earlier work combining \emph{convex relaxation} and \emph{localization} for the Paley graph \cite{GLV-2009-BlockDiagonalSDPPaleyClique,MMP-2019-LPCliquesPaley,KY-2023-Degree4SOSPaley,KM-2023-SDPCliquePaley}.

Recall the basic localization identity from \cite{MMP-2019-LPCliquesPaley,Kunisky-2025-SpectralPseudorandomnessPaley}.
(The results of \cite{Kunisky-2025-SpectralPseudorandomnessPaley} are given in terms of independent sets and common nonneighbors; here we work throughout with cliques and common neighbors, an equivalent formulation by the self-complementarity of $G_p$.)
For a clique $K$ of size $a$ in $G_p$, let $G_{p, K}$ be the subgraph induced on the vertices outside $K$ adjacent to every vertex of $K$.
We call $G_{p,K}$ a \emph{localization} of $G_p$ of \emph{degree} $a = |K|$, and write $\mathcal K_a(G_p)$ for the set of cliques of size $a$ in $G_p$.
Then for every $a \leq \omega(G_p)$ and every graph-theoretic upper bound on the clique number $\omega(G) \leq f(G)$ that holds for all graphs $G$,
\begin{equation}\label{eq:loc-intro}
    \omega(G_p) \leq a + \max_{K \in \mathcal K_a(G_p)} f(G_{p, K}).
\end{equation}
Thus one may combine various bounds $f$ with localization to attempt to improve them.

For instance, at $a = 0$ (without localization), both Hoffman's spectral bound and the \Lovasz\ $\vartheta$ function $\vartheta(\overline{G_p})$ (equivalently the degree-2 sum-of-squares relaxation) give $\sqrt p$.
At $a = 1$, all localizations $G_{p,\{x\}}$ are isomorphic to the circulant subgraph $G_{p,\{0\}}$ on the subgroup $Q_p \subset \mathbb F_p^\times$ of nonzero squares, and Magsino, Mixon, and Parshall \cite{MMP-2019-LPCliquesPaley} showed numerically that $1 + \vartheta(\overline{G_{p,\{0\}}})$ closely tracks the Hanson--Petridis bound $\sqrt{p/2}$.
At $a = 2$, all localizations $G_{p,\{x,y\}}$ are isomorphic to the induced subgraph $H_p = G_{p,\{0,1\}}$ on $D = Q_p \cap (1 + Q_p)$, and numerical experiments in \cite[Appendix A]{Kunisky-2025-SpectralPseudorandomnessPaley} indicate that $2 + \vartheta(\overline{H_p})$ drops near $0.50\sqrt p$.
Higher-degree sum-of-squares, block-diagonal, and exact-subgraph SDP relaxations at $a = 0$ have also been studied analytically and numerically \cite{GLV-2009-BlockDiagonalSDPPaleyClique,KY-2023-Degree4SOSPaley,KM-2023-SDPCliquePaley,WSK-2024-BlockDiagonalSDPLowerBoundsPaley,GP-2026-ExactSubgraphHierarchyPaley}.

The thesis of \cite{Kunisky-2025-SpectralPseudorandomnessPaley} is that, although the spectrum of $G_p$ itself is strongly regular, having only three distinct eigenvalues and bearing no resemblance to an \Erdos--\Renyi\ graph, its localizations $G_{p,K}$ behave spectrally like \emph{random} induced subgraphs $H_{p, 2^{-a}}$ formed by keeping each vertex of $G_p$ independently at random with probability $2^{-a}$.
By \cite{MMP-2021-KestenMcKayPaleyETF} and the free-probability analysis of products of projections in \cite{Kunisky-2023-MANOVAProductsProjections}, the rescaled empirical spectral distribution of $H_{p, 2^{-a}}$ converges weakly in probability to the Kesten--McKay law $\KM(2^a)$ defined in \eqref{eq:km-density} below (a rescaling of Wachter's $\MANOVA(1/2, 2^{-a})$ law).
Translated into the clique convention, \cite{Kunisky-2025-SpectralPseudorandomnessPaley} formulated two main spectral conjectures for every fixed degree $a \geq 1$, expressing that the localizations $G_{p, K}$ behave \emph{pseudorandomly} and resemble $H_{p, 2^{-|K|}} = H_{p, 2^{-a}}$ at the level of the spectrum:
\begin{enumerate}
\item \emph{Weak convergence} (\cite[Conjecture 1.8]{Kunisky-2025-SpectralPseudorandomnessPaley}): the rescaled empirical spectral distribution of $G_{p,K}$ converges weakly to $\KM(2^a)$, uniformly over $K \in \mathcal K_a(G_p)$.
This was shown in \cite[Theorem 1.17]{Kunisky-2025-SpectralPseudorandomnessPaley} to follow from a family of multivariate character sum bounds called \emph{necklace estimates} (\cite[Conjecture 1.14]{Kunisky-2025-SpectralPseudorandomnessPaley}), which \cite{Kunisky-2025-SpectralPseudorandomnessPaley} proved for $a = 1$.
\item \emph{Edge convergence} (\cite[Conjecture 1.9]{Kunisky-2025-SpectralPseudorandomnessPaley}): the largest eigenvalue of the normalized signed adjacency matrix $2^a S_{G_{p,K}}/\sqrt p$ (equivalently, via self-complementarity, the negated minimum eigenvalue of the ordinary adjacency matrix in \cite{Kunisky-2025-SpectralPseudorandomnessPaley}) converges uniformly over $K \in \mathcal K_a(G_p)$ to the right edge $2\sqrt{2^a - 1}$ of $\KM(2^a)$.
Since any clique $A \supseteq K$ has unit indicator on $A \setminus K$ with Rayleigh quotient $(|A| - a - 1)/\sqrt p$ for $S_{G_{p,K}}/\sqrt p$, edge convergence at degree $a$ immediately implies (as in \cite[Theorem 1.19]{Kunisky-2025-SpectralPseudorandomnessPaley}) that
\begin{equation}\label{eq:kunisky-target}
    \omega(G_p) \leq \left(\frac{\sqrt{2^a - 1}}{2^{a - 1}} + o(1)\right)\sqrt p.
\end{equation}
\end{enumerate}
For $a = 1$, \eqref{eq:kunisky-target} gives the trivial constant $1$.
For $a = 2$, it gives $\sqrt 3/2 \approx 0.86603$.
For $a = 3$, it already gives $\sqrt 7/4 \approx 0.66144 < 1/\sqrt 2$, beating Hanson--Petridis.
And if edge convergence held at every fixed $a \geq 1$, \eqref{eq:kunisky-target} would yield $\omega(G_p) = o(\sqrt p)$.

We will see that a small subset of the tools we use to prove our main result also resolves the weak convergence conjecture at every fixed $a \geq 1$.
The edge convergence conjecture, on the other hand, runs into two fundamental obstructions.
First, we will see that the conjecture is false over square fields $\mathbb F_q$ with $q = \ell^2$, so any method of proving the conjecture must somehow use that we are working over a prime field.
In particular, the sheaf-theoretic character sum estimates we use to establish the weak convergence conjecture apply equally well over square fields, and so cannot extend to establish edge convergence without some other input.
Second, those same estimates incur unacceptably large error when estimating high trace powers $k \gg \log p$ of the matrices we aim to control.
This is a general phenomenon stemming from the linear growth of their error bounds with the ranks of the sheaves associated to character sums, which in turn grow exponentially with the trace power $k$ in our application.
Thus, broadly speaking, current sheaf-theoretic estimates fundamentally cannot sharply estimate operator norms of general matrices populated with characters or prove strong convergence of such matrices.

The central idea of our method is to demonstrate a version of spectral pseudorandomness that bypasses edge or strong convergence altogether while still controlling the clique number.
We work instead with a weaker, sublogarithmic notion of spectral convergence, which we refer to as ``moderate convergence.''
This alone would not be enough to control clique numbers, since in general large cliques in a graph need only produce a single outlier eigenvalue.
Fortunately, using the symmetries of the Paley graph we can show that a single large clique would give rise to \emph{many} large cliques in the degree $a = 2$ localization, which cannot overlap too much and would give rise to many outlier eigenvalues.
But, while this argument alone can improve on the trivial bound, it turns out not to improve on Hanson--Petridis.
So, for a final enhancement, we do not just consider the plain localized adjacency matrix but a richer noncommutative algebra of matrices populated with characters and character sums and with large-$p$ limits governed by free probability, within which we can optimize and find bounds that do improve on Hanson--Petridis.

\subsection{Three standalone results behind the proof}

Before turning to a more detailed architecture of the argument in Section~\ref{sec:overview}, we state three standalone theorems proved in this paper that make sense independently of the clique bound and supply its analytic, geometric, and arithmetic pillars.

Write $\mu_M$ for the empirical eigenvalue distribution of a Hermitian matrix $M$, with multiplicities, and for $c \in \RR$ write $c \cdot \mu$ for the rescaling (pushforward) of a probability measure $\mu$ on $\RR$ under $x \mapsto cx$, so that $c \cdot \mu_M = \mu_{cM}$.
For $d\geq 2$ let $\mathrm{KM}(d)$ have density
\begin{equation}\label{eq:km-density}
 \frac{d\sqrt{4(d-1)-x^2}}{2\pi(d^2-x^2)}
 \mathbf1_{\{|x|<2\sqrt{d-1}\}}.
\end{equation}
For $d=2$ this is the well-known arcsine density on $[-2,2]$.

The first statement is the weak convergence version of spectral pseudorandomness, which we state in the following form.
\begin{theorem}[Weak spectral pseudorandomness]\label{thm:weak}\thmleanfn{\leanfn[29]{lean/Paley/Frozen/Theorems/WeakSpectralPseudorandomness.lean}{Paley.weak_spectral_pseudorandomness}}
Fix $a\geq1$.
For any clique $K$ of $a$ vertices in $G_p$, let $G_{p,K}$ be the subgraph induced on the vertices outside $K$ adjacent to every vertex of $K$.
With $A_G$ denoting ordinary adjacency,
\[
 \frac{2^{a+1}}{\sqrt p} \cdot \mu_{A_{G_{p,K}}} \,\, \Longrightarrow \,\, \mathrm{KM}(2^a)
\]
uniformly in $K$, in the sense of integration against each bounded continuous function.
\end{theorem}
\noindent
By self-complementarity of $G_p$, this is equivalent to Conjecture~1.8 of \cite{Kunisky-2025-SpectralPseudorandomnessPaley} at every fixed degree $a \geq 1$.
We follow the proof of the necklace character sum estimates posted by user AlyciaBHZ in the Omega Institute discussion \cite{TOI-2026-NecklaceEstimatesPaley}, which credits a group of Codex workers and GPT reviewers; the companion draft there also gives quantitative outlier bounds.
We include the full argument in Section~\ref{sec:weak} because the explicit exponential dependence on word length in Theorem~\ref{thm:neck} is the template for the sublogarithmic moment comparisons used throughout the paper.

Our second standalone theorem is an incidence bound over $\mathbb F_p$ for $\PGL_2(\mathbb F_p)$-overlaps of a subset of the projective line.

\begin{theorem}[Rich projectivities]\label{thm:rich}\thmleanfn{\leanfn[30]{lean/Paley/Frozen/Theorems/RichProjectivities.lean}{Paley.rich_projectivities}}
Let $p$ be any odd prime and let $S\subseteq\PP^1(\mathbb F_p)$ have $n\leq2\sqrt p$ elements.
For $3\leq k\leq n$,
\[
 \#\{g\in\mathrm{PGL}_2(\mathbb F_p): |S\cap gS|\geq k\}
 \ll n^6/k^5
\]
with an absolute implied constant.
\end{theorem}
\noindent
Theorem~\ref{thm:rich} is the \emph{only} place in our entire proof of Theorem~\ref{thm:main} that uses primality of $p$.
Every spectral and character-sum comparison we establish elsewhere holds uniformly over all odd prime powers $q \equiv 1 \Mod{4}$ with $\operatorname{char}(\mathbb F_q) > 3$ (and with $\operatorname{char}(\mathbb F_q) \equiv 1 \Mod{4}$ for the four- and six-axis comparisons of Sections~\ref{sec:fouraxis}--\ref{sec:blend}), including square fields $q = \ell^2$ with $\ell \equiv 1 \Mod{4}$, where the subfield $\mathbb F_\ell$ gives a clique attaining $\omega(G_q) = \sqrt q$.
Theorem~\ref{thm:rich} fails over $\mathbb F_{\ell^2}$ already for the projective subline $\PP^1(\mathbb F_\ell)$, which has $(\ell+1)\ell(\ell-1) \asymp n^3$ stabilizing projectivities at $k = n$ whereas Theorem~\ref{thm:rich} allows only $O(n)$.
In the polynomial interpolation proof (Section~\ref{sec:rich}), primality enters cleanly through the characteristic bound $2d < p$ on the auxiliary polynomial degree.
The exponent $n^6/k^5$ matches the Pach--Sharir bound for three-parameter curve families \cite{PS-1998-IncidencesPointsCurves} and the complex M\"{o}bius incidence bound of Solymosi and Tardos \cite{ST-2007-NumberKRichTransformations} (whereas over $\RR$ Sharir and Solomon \cite{SS-2016-IncidencesPointsVarietyPlanes} proved the sharper bound $O(n^4/k^3 + n^6\log k/k^{11/2})$); over $\mathbb F_p$, Theorem~\ref{thm:rich} strengthens earlier rich-M\"{o}bius bounds \cite{RW-2022-IncidenceBoundsMobiusHyperbolae,WW-2023-IncidencesMobiusTransformationsFp,Zhi-2026-MobiusExpansionPointwiseEnergyTransfer} by adapting the high-multiplicity polynomial interpolation method of \cite{Lewko-2026-SzemerediTrotterArbitraryFields,MX-2026-SzemerediTrotterFiniteField,Le-2026-PlanarAlgebraicZarankiewiczPrimeFields} (see Section~\ref{sec:rich} for a fuller comparison).

Our third standalone theorem describes the joint distribution of three explicit character sums that arise as Mellin multipliers of quartet operators built from the Legendre family of elliptic curves: the normalized Jacobi-sum eigenvalue $s = \Re(J(\eta,\chi)/\sqrt q)$ (with $\eta$ extending a character $\psi \in \widehat{Q}_q$ to $\mathbb F_q^\times$) of the degree-$1$ localization $G_{q,\{0\}}$, together with the two multiplicative Mellin transforms $h_0, h_1$ of the twisted Legendre elliptic-curve character sum $t \mapsto q^{-1/2}\chi(1-t)\sum_z \chi(z(z-1)(z-t))$ defined in \eqref{eq:lifts}.
As $\psi$ varies uniformly over the dual $\widehat{Q}_q$ of the subgroup $Q_q \subset \mathbb F_q^\times$ of nonzero squares, Theorem~\ref{thm:pure} validates a sharp arithmetic pseudorandomness (joint Sato--Tate equidistribution) property for these sums: even though $s$, $h_0$, and $h_1$ are all constructed deterministically from the same character $\psi$ and the same Legendre symbol $\chi$, they behave with respect to every fixed polynomial test function $f$ (with error $O_f(q^{-1/2})$) like \emph{independent} Haar-random matrix traces---namely, the real part of a uniform element of $\mathrm{U}(1)$ (the arcsine law $\frac{1}{2}\cdot\KM(2)$ on $[-1,1]$) and the traces of two independent Haar-random elements of $\mathrm{SU}(2)$ (standard semicircle laws with density $\sqrt{4-t^2}/(2\pi)$ on $[-2,2]$).
We state this commuting scalar law here and establish its noncommutative amalgamated free-probability upgrade in Theorem~\ref{thm:mellin}.

\begin{theorem}[A commuting family of character sums]\label{thm:pure}\thmleanfn{\leanfn[28]{lean/Paley/Frozen/Theorems/PureMellinLaw.lean}{Paley.pure_mellin_law}}
Let $q\equiv1\Mod{4}$ be an odd prime power.
Choose a uniformly random character of $Q_q$, excluding characters equal to their inverses and assuming this leaves a nonempty set.
Let $s$ be its eigenvalue for $(\chi(x-y)/\sqrt q)_{x,y\in Q_q}$ and let $h_0,h_1$ be the two signed character sums of \eqref{eq:lifts}, in random order.
For every fixed polynomial $f$,
\[
 \left|\EE[f(s,h_0,h_1)]-\EE[f(S,H_0,H_1)]\right|\ll_f q^{-1/2},
\]
where $S,H_0,H_1$ are independent, $S$ has the arcsine law on $[-1,1]$ and $H_0,H_1$ are standard semicircles.
\end{theorem}

Free probability enters when we pass from this commuting picture on the degree-$1$ localization $Q_q$ down to the degree-$2$ localization $D = Q_q \cap (1 + Q_q)$.
On $Q_q$, the character sums $s$ and $(h_0 + h_1)/2$ are the eigenvalues, in the multiplicative Fourier (Mellin) basis $\widehat{Q}_q$, of commuting multiplicative convolution matrices: namely, the normalized signed adjacency matrix $(\chi(x-y)/\sqrt q)_{x,y \in Q_q}$ and a companion signed quartet-sum matrix whose $(x,y)$ entry depends on $x/y$ through the Legendre elliptic-curve sum above.
To obtain operators acting on $D$ (and on the sign representation of the $S_3$ projective symmetries permuting the three marks $\{\infty, 0, 1\}$), we compress these convolution matrices by the orthogonal projection $P$ onto that subspace; because $P$ is defined in the vertex basis (using the additive shift $1 + Q_q$ and $S_3$ coordinate permutations), it does not commute with the multiplicative convolutions.
In the $q \to \infty$ limit, the deterministic algebra generated by $P$ and the adjacency operator (with arcsine symbol $s$) becomes \emph{freely independent with amalgamation} from the Mellin convolution algebra over the shared arcsine algebra generated by $s$ (Theorem~\ref{thm:mellin}).
Crucially, our proof gives an explicit exponential error $C_Q^k/\sqrt q$ in the $k$th moment of any fixed noncommutative polynomial $Q$, which lets us push trace powers to growing sublogarithmic degrees $k = O(\log\log p)$ and extract clique bounds, as outlined above.

\subsection{The sequence of bounds and how to read this paper}

Rather than jumping directly to the most intricate certificate that $c_* < 0.58300$, we present a ladder of increasingly expressive degree-2 operator constructions certifying stronger and stronger bounds.
Each step isolates one new algebraic or free-probability ingredient, shows what bound on $c_*$ it yields, and clarifies what barrier motivates the next ingredient.
Table~\ref{tab:clique-bounds} lists all 25 bounds in order of presentation.

\begin{table}[htbp]
\centering
\medskip
\small
\setlength{\aboverulesep}{0pt}
\setlength{\belowrulesep}{0pt}
\renewcommand{\arraystretch}{1.24}
\begin{tabularx}{\linewidth}{r|lXr}
\toprule
 & Bound & Main ingredient & Statement \\
\midrule
\rowcolor{gray!12} \textcolor{black!48}{1} & $\leq 1$ & Spectral bound from the Paley conference matrix & Prop.~\ref{thm:trivial} \\
\textcolor{black!48}{2} & $\leq \sqrt{3}/2 < 0.86603$ & First moment of localized adjacency & Thm.~\ref{thm:firstmoment} \\
\textcolor{black!48}{3} & $\leq \sqrt{2/3} < 0.81650$ & Second moment including exterior rows & Thm.~\ref{thm:second} \\
\rowcolor{gray!12} \textcolor{black!48}{4} & $\leq 1/\sqrt{2} < 0.70711$ & Polynomial method of Hanson and Petridis & Thm.~\ref{thm:hp} \\
\midrule
\textcolor{black!48}{5} & $< 0.68635$ & Quartet operators on the sign representation of $S_3$ & Thm.~\ref{thm:quartet} \\
\textcolor{black!48}{6} & $< 0.68030$ & Linear adjacency term and a spectral bound on a tree & Thm.~\ref{thm:linear} \\
\midrule
\textcolor{black!48}{7} & $< 0.66605$ & Vertex potential and a free dilation & Thm.~\ref{thm:dilation} \\
\textcolor{black!48}{8} & $< 0.66195$ & Refined parameters for the vertex potential & Thm.~\ref{thm:refined} \\
\textcolor{black!48}{9} & $< 0.65785$ & Weighted vectors and the joint law of five quartets & Thm.~\ref{thm:weighted} \\
\textcolor{black!48}{10} & $< 0.64180$ & Free semicircular comparison for the unweighted test & Thm.~\ref{thm:semi} \\
\textcolor{black!48}{11} & $< 0.63299$ & Free semicircular comparison for the weighted test & Thm.~\ref{thm:semiweight} \\
\textcolor{black!48}{12} & $< 5/8 = 0.62500$ & Two weights on the same clique tested together & Thm.~\ref{thm:two} \\
\textcolor{black!48}{13} & $< 0.61480$ & Paths of length three in two localizations & Thm.~\ref{thm:path} \\
\textcolor{black!48}{14} & $< 0.61000$ & Averaging over the third projective mark & Thm.~\ref{thm:avg} \\
\textcolor{black!48}{15} & $< 0.60550$ & Exterior moment of the signed pair operator & Thm.~\ref{thm:residual} \\
\textcolor{black!48}{16} & $< 0.59960$ & Anchor exchange and a degree-four certificate & Thm.~\ref{thm:exchange} \\
\textcolor{black!48}{17} & $< 0.59890$ & Degree-six certificate for the mixed moment & Thm.~\ref{thm:exchangeref} \\
\midrule
\textcolor{black!48}{18} & $< 0.59795$ & Vertex weights in exterior cross terms & Thm.~\ref{thm:vertexcross} \\
\textcolor{black!48}{19} & $< 0.59760$ & All four sign classes in the ambient chart & Thm.~\ref{thm:classes} \\
\textcolor{black!48}{20} & $< 0.59650$ & Signed and unsigned square kernels & Thm.~\ref{thm:square} \\
\textcolor{black!48}{21} & $< 0.59525$ & Additional weighted columns for the square kernels & Thm.~\ref{thm:columns} \\
\textcolor{black!48}{22} & $< 0.59455$ & Cases by exterior fourth moment & Thm.~\ref{thm:split} \\
\textcolor{black!48}{23} & $< 0.59395$ & Square and cubic kernels together (also 4-axis cubic route) & Thms.~\ref{thm:final}, \ref{thm:final-cubic} \\
\midrule
\textcolor{black!48}{24} & $< 0.58485$ & Signed cubic Jacobi kernel and joint product quadrature & Thm.~\ref{thm:product} \\
\rowcolor{gray!30} \textcolor{black!48}{25} & $\bm{< 0.58300}$ & Six-axis blend with centered quartet-square kernel & Thm.~\ref{thm:blend} \\
\bottomrule
\end{tabularx}
\caption{Upper bounds on $c_*$, as defined in \eqref{eq:c-star}, in order of presentation.
The first and fourth rows are previously known bounds (light gray), and the last row's Theorem~\ref{thm:blend} implies our main Theorem~\ref{thm:main} (dark gray).
All new bounds are proved using degree-2 localization (three projective marks) and are formally verified in Lean~4 (see Appendix~\ref{sec:lean} and Appendix~\ref{app:formalized}). As a mild convenience for formalization, Row~16 is verified as a statement by weakening from Row~17, and Row~23 is verified via the four-axis proof of Theorem~\ref{thm:final-cubic} with Rows~18--22 verified as statements by weakening from it, rather than via the $\mathrm{SU}(3)/\mathrm{USp}(4)$ certificates of Sections~\ref{sec:classes}--\ref{sec:final}.}
\label{tab:clique-bounds}
\end{table}

The rest of the manuscript is organized into a conceptual overview followed by four technical parts and seven appendices (orchestrator's notes, a discussion of the broader spectral pseudorandomness program, and five technical appendices):
\begin{itemize}
\item \textbf{Section~\ref{sec:overview} (Conceptual overview)} develops the convergence hierarchy (weak, moderate, and strong convergence), catalogs the full system of free probability predictions for Paley operators (both proved and open), explains how our operator bounds relate to SDP duals and Lehner-type spectral edge formulas, and records some elementary preliminaries.
\item \textbf{Part~I (Sections~\ref{sec:weak}--\ref{sec:hp})} is a self-contained short paper demonstrating the (unsuccessful) basic version of our method: it proves weak spectral pseudorandomness at every fixed degree (Theorem~\ref{thm:weak}), rich projectivities and clique-frame flatness (Theorem~\ref{thm:rich} and Lemma~\ref{lem:frame}), and the bounds $c_* \leq \sqrt 3/2$ and $c_* \leq \sqrt{2/3}$ obtained by elementary subsequent arguments on outlier eigenvalues of the degree-2 localization's adjacency matrix $X$.
    These bounds improve on the trivial bound $c_* \leq 1$ but not on the Hanson--Petridis bound, and we describe a barrier showing why working with $X$ alone in this way cannot beat the bound $\sqrt{2/3}$.
    We also give a self-contained presentation of the Hanson--Petridis benchmark bound $c_* \leq 1/\sqrt 2$ in preparation for the remaining arguments.
\item \textbf{Part~II (Sections~\ref{sec:quartet}--\ref{sec:linear})} introduces the quartet operators $B_b$ on the $S_3$ sign representation, proves the amalgamated free-probability comparison (Theorem~\ref{thm:mellin}), and, working in this enriched algebra, obtains the first strict improvements on Hanson--Petridis: $c_* < 0.68635$ (Theorem~\ref{thm:quartet}) and $c_* < 0.68030$ (Theorem~\ref{thm:linear}).
\item \textbf{Part~III (Sections~\ref{sec:vertex}--\ref{sec:exchange})} adjoins the Legendre vertex potential $V$, moves from single-operator spectral edges to states $\rho$ on reduced free products on the full triple chart, resolves the mixed $(3,2)$ dimension switch to establish full semicircular freeness of $V$ (Theorem~\ref{thm:open}), reaches $c_* < 5/8$ using two weighted clique vectors (Theorem~\ref{thm:two}), and crosses $3/5$ down to $c_* < 0.59890$ using multi-chart path, averaging, and anchor-exchange identities.
\item \textbf{Part~IV (Sections~\ref{sec:classes}--\ref{sec:blend})} keeps all four sign classes of the ambient projective chart via a crossed-product Cayley tree model (Proposition~\ref{prop:treefull}) and adjoins quadratic and cubic Mellin kernels $K_2, K_3$ (bringing in commuting elements with generalized Sato--Tate laws for $\mathrm{SU}(3)$ and $\mathrm{USp}(4)$) to reach $c_* < 0.59395$ (Theorem~\ref{thm:final}).
It then restarts from the two-column framework of Section~\ref{sec:exchange} using a cleaner rank-two family of signed Mellin kernels built from the third Jacobi convolution and the centered quartet square, avoiding higher-rank compact groups and fourth-moment case splits while independently recovering $c_* < 0.59395$ (Theorem~\ref{thm:final-cubic}), then lowering the bound via joint product quadrature to $c_* < 0.58485$ (Theorem~\ref{thm:product}), and finally via a six-axis blend to $c_* < 0.58300$ (Theorem~\ref{thm:blend}, proving Theorem~\ref{thm:main}).
    Readers aiming directly for Theorem~\ref{thm:main} may skip Sections~\ref{sec:classes}--\ref{sec:final}.
\item \textbf{Appendix~\ref{sec:orch}} gives notes and statistics on the AI tools used to obtain and formalize these results.
\item \textbf{Appendix~\ref{sec:program}} gives an assessment of the spectral pseudorandomness program after these results, detailing the obstructions to better bounds using the degree-2 localization, the $E_6$ forcing wall and dimension deficit at higher degrees $a \geq 3$, the status of removing the logarithm from $E_5$, and the gap between moderate and strong convergence.
\item \textbf{Appendix~\ref{app:arithmetic}} contains classical sheaf-theoretic local monodromy arguments supporting the open-word comparison and the higher-rank $\mathrm{SU}(3)/\mathrm{USp}(4)$ extensions of Sections~\ref{sec:classes}--\ref{sec:final}.
    These arguments rely on additional algebraic-geometric machinery (Katz's Tannakian classification and Rojas-Le\'{o}n's local vanishing-cycle formulas) that we have not formalized in Lean~4; see Appendix~\ref{sec:lean} for details on what is formalized directly.
\item \textbf{Appendix~\ref{app:formalized}} gives an alternative and self-contained approach to the sheaf-theoretic open-word and Mellin-marginal calculations (as well as the four- and six-axis extensions of Sections~\ref{sec:fouraxis}--\ref{sec:blend}) based on fusion graphs, double conference transforms, and $2$-adic orbit congruences using only Deligne's Weil~II.
    This route is fully formalized in Lean~4 and may be of independent interest to experts.
\item \textbf{Appendices~\ref{app:exterior}--\ref{app:index}} collect the exterior Gram estimates (Appendix~\ref{app:exterior}), rational and Bernstein matrix-inequality verification procedures (Appendix~\ref{app:verify}), and the index of Lean~4 certificate modules and archived finite-calculation scripts (Appendix~\ref{app:index}).
\end{itemize}
\noindent
Readers interested primarily in the first improvement over Hanson--Petridis with a worse constant than Theorem~\ref{thm:main} can read Sections~\ref{sec:intro}--\ref{sec:overview}, take Theorem~\ref{thm:neck} and Lemma~\ref{lem:center} as black boxes, and go directly through Sections~\ref{sec:rich}, \ref{sec:quartet}, \ref{sec:model}, and \ref{sec:first}.

\subsection{Notation}
\label{sec:notation}

Because the proof draws on analytic number theory, free probability, and semidefinite programming, we fix several conventions here to avoid ambiguity across fields.
\begin{itemize}
\item \textbf{Asymptotic (Vinogradov) notation.}
We write $A \ll B$ (equivalently $A = O(B)$, often written $A \lesssim B$ in probability and computer science) to mean $|A| \leq C B$ for an absolute constant $C > 0$, $A \gg B$ (equivalently $A = \Omega(B)$, or $A \gtrsim B$) to mean $A \geq c B$ for an absolute constant $c > 0$, and $A \asymp B$ (equivalently $A = \Theta(B)$) to mean both $A \ll B$ and $B \ll A$.
In particular, $\ll$ and $\gg$ denote order-of-magnitude bounds up to constant factors, \emph{not} strict dominance $o(\cdot)$ or $\omega(\cdot)$ (for which we use $o(\cdot)$ explicitly, reserving $\omega(G)$ for the clique number of a graph $G$).
Subscripts such as $\ll_c$, $O_f(\cdot)$, or $\Omega_a(\cdot)$ indicate that the implied constant may depend on the subscripted parameters.
We write $a_n \sim b_n$ for $a_n / b_n \to 1$, and $(n)_k = n(n-1)\cdots(n-k+1)$ for the falling factorial.
\item \textbf{Finite fields, characters, and localizations.}
Throughout, $p$ denotes a prime with $p \equiv 1 \Mod{4}$, whereas $q$ denotes any odd prime power with $q \equiv 1 \Mod{4}$ (when a statement holds uniformly over prime powers, including square fields $q = \ell^2$).
We write $\chi$ for the quadratic (Legendre) character on $\mathbb F_q^\times$, extended by $\chi(0) = 0$; $Q_q = \{x \in \mathbb F_q^\times : \chi(x) = 1\}$ for the nonzero squares; and $D = Q_q \cap (1 + Q_q)$ for the degree-2 localization (common neighbors of $0$ and $1$ in $G_q$), of size $N = |D| = (q-5)/4$.
For a graph $G$, $A_G$ denotes its $\{0,1\}$ adjacency matrix and $S_G$ its $\{0,\pm 1\}$ signed adjacency matrix (with entries $\chi(x-y)$ on $G_q$).
\item \textbf{Matrices, traces, and expectations.}
For an $N \times N$ matrix $M$, $\Tr(M)$ is the unnormalized trace and $\tau_N(M) = \frac{1}{N}\Tr(M)$ (often written $\tau(M)$) is the normalized trace; $\tau$ also denotes the faithful tracial state on a limiting $C^*$-algebra.
We write $\|M\|$ or $\|M\|_{\mathrm{op}}$ for the operator norm, $\|M\|_{\mathrm{HS}} = (\Tr(M^* M))^{1/2}$ for the Hilbert--Schmidt norm, and $A \succeq B$ (resp.\ $A \succ B$) for the Loewner positive semidefinite (resp.\ positive definite) order.
We write $\EE[\cdot]$ for uniform expectation over a finite set or probability distribution (with a subscript indicating the random variable when needed), and $\mu_M$ for the empirical eigenvalue distribution of a Hermitian matrix $M$.
For a probability measure $\mu$ on $\RR$ and $c \in \RR$, we write $c \cdot \mu$ for the rescaled measure obtained as the pushforward of $\mu$ under $x \mapsto cx$ (so that $c \cdot \mu_M = \mu_{cM}$).
\item \textbf{Special polynomials and distributions.}
$T_k$ and $U_k$ denote the Chebyshev polynomials of the first and second kind, characterized by $T_k(\cos\theta) = \cos(k\theta)$ and $U_k(\cos\theta) = \sin((k+1)\theta)/\sin\theta$; in particular, $U_k(t/2)$ are the orthonormal polynomials for the standard semicircle law $\sqrt{4-t^2}/(2\pi)$ on $[-2,2]$.
$\mathrm{KM}(d)$ denotes the Kesten--McKay law of degree $d$ in \eqref{eq:km-density} (so $\mathrm{KM}(2)$ is the arcsine law on $[-2,2]$).
\item \textbf{Local symbol conventions.}
We write $C$ for the $(q+1)\times(q+1)$ projective conference matrix on $\PP^1(\mathbb F_q)$, $U = C/\sqrt q$ for its normalized involution, and $X = S_{H_q}/\sqrt q$ for the normalized signed adjacency on $D$.
A few single-letter symbols carry standard domain-specific meanings in different parts of the paper (for instance, $S$ for the extended clique $A \cup \{\infty\}$ versus signed adjacency $S_G$; $E$ for the clique exterior $S^c$ in Sections~\ref{sec:two}--\ref{sec:final} and Appendix~\ref{app:exterior} versus extra inertia defect in Appendix~\ref{app:arithmetic}; and $T$ for the conference involution $U$ in Appendix~\ref{app:arithmetic}); each section states its local convention when it departs from the global one.
\end{itemize}

\section[Conceptual overview: free probability and convergence scales]{Conceptual overview: free probability, convergence scales, and proof architecture}
\label{sec:overview}

Before giving detailed proofs, we lay out the mathematical architecture that connects our number-theoretic matrices, free probability models, incidence geometry, and clique bounds.
The argument rests on three linked ideas:
\begin{enumerate}
\item replacing operator-norm (strong) convergence by a sublogarithmic ``moderate convergence'' regime that current character sum estimates can actually prove;
\item embedding the Paley adjacency matrix inside a whole system of deterministic operators whose joint tracial laws are predicted by free probability; and
\item using $\PSL_2(\mathbb F_p)$ symmetry together with Theorem~\ref{thm:rich} to prevent a prime-field clique from hiding inside a small outlier subspace, turning the clique into a ``clique state'' $\rho$ on the limiting $C^*$-algebra of the above operators.
\end{enumerate}
Combining these observations, we arrive at an optimization problem in this $C^*$-algebra: we can derive various constraints that the clique state $\rho$ must obey, and search for contradictions between these and its positivity.
All of our bounds can be viewed as producing dual certificates of this kind in the spirit of sum-of-squares or more specifically the \Lovasz\ $\vartheta$ function semidefinite program for finite clique number problems, but posed instead over a limiting state in an infinite-dimensional operator algebra.
All of the successive improvements in Table~\ref{tab:clique-bounds} come from repeatedly enriching the above $C^*$-algebra, finding new positive elements of it, and using these to obtain more constraints on the clique state $\rho$.

Similar ideas of semidefinite optimization and positivity certification over states or elements of infinite-dimensional algebras appear in noncommutative polynomial optimization \cite{PNA-2010-NoncommutativePolynomialOptimization,BKP-2016-OptimizationNonCommuting}, in sum-of-squares certificates for Kazhdan's property~(T) in group algebras \cite{Ozawa-2016-KazhdanPropertyT,NetzerThom-2015-KazhdanSDP}, and (in a commutative extremal-combinatorics setting) in flag algebras \cite{Razborov-2007-FlagAlgebras}.
Regarding the last comparison, perhaps one way to think about the novelty in our argument is that flag algebras describe similar ``refutations in the limit'' of objects of \emph{linear} density in a graph (subgraphs or homomorphism counts in dense graphs; notions of limit like Benjamini--Schramm convergence play a similar role for sparse graphs).
Here, we are able to study objects of \emph{sublinear} size ($O(\sqrt{p})$-cliques in a dense graph) in this way by first ``inflating'' that object to a macroscopic one (the orbit of the clique, later represented by the ``clique frame'') with symmetries, and then using moderate convergence to describe a useful and tractable notion of limit that applies to the inflated object (the clique state).

We also remark that \cite[Conjecture A.1]{Kunisky-2025-SpectralPseudorandomnessPaley} predicted based on numerical evidence that applying the \Lovasz\ $\vartheta$ function to the degree-2 localization (directly for each finite $p$) would improve on the Hanson--Petridis bound.
We have attempted but not succeeded in implementing this idea directly, but our result might be viewed as an elaborate ``redemption'' of it, working instead with an enriched variant of the $p \to \infty$ limit of this SDP.

\subsection{Weak, moderate, and strong convergence of deterministic matrices}
\label{sec:conv-scales}

To see why an intermediate notion of convergence is central here, consider first the simplest test matrix: the normalized signed adjacency matrix $X = (\chi(x-y)/\sqrt p)_{x,y \in D}$ on the degree-2 localization $D = Q_p \cap (1 + Q_p)$ of dimension $N = (p-5)/4$.
If $A$ is a clique of size $n \sim c\sqrt p$ containing $0$ and $1$, then the unit indicator $v$ of $A \setminus \{0,1\}$ inside $D$ satisfies
\[
    \langle v, Xv \rangle = \frac{n - 3}{\sqrt p} = c + o(1).
\]
By Theorem~\ref{thm:weak} (translated to signed adjacency), the empirical spectral distribution of $X$ converges weakly to $2^{-2} \cdot \KM(4)$, supported on $[-\sqrt 3/2, \sqrt 3/2]$.
Yet weak convergence alone cannot deduce $c \leq \sqrt 3/2$: weak convergence permits $o(p)$ outlier eigenvalues anywhere in $[-1, 1]$, and even a single outlier eigenvalue near $1$ could accommodate the vector $v$.

At the opposite extreme lies \emph{strong convergence} in the sense of random matrix theory and operator algebras \cite{CM-2014-StrongAsymptoticFreenessHaarDeterministic,BBvH-2023-MatrixConcentrationFreeProbability,vanHandel-2025-StrongConvergencePhenomenon,CGVTvH-2026-NewApproachStrongConvergence}: convergence of every fixed noncommutative $*$-polynomial in operator norm as well as in normalized trace.
Edge convergence for the degree-$a$ localized adjacency matrices $X_K = S_{G_{p,K}}/\sqrt p$ (ruling out any outlier beyond the Kesten--McKay edge $2\sqrt{2^a-1}/2^a$) is Conjecture~1.9 of \cite{Kunisky-2025-SpectralPseudorandomnessPaley}, and would follow from strong convergence.
By \cite[Theorem 1.19]{Kunisky-2025-SpectralPseudorandomnessPaley}, it would imply $\omega(G_p) \leq (\frac{\sqrt{2^a-1}}{2^{a-1}} + o(1))\sqrt p$ for every fixed $a \geq 1$, and hence $\omega(G_p) = o(\sqrt p)$ as $a \to \infty$.

Why can current character sum methods not prove strong convergence?
There are two distinct obstructions, one structural and one quantitative:
\begin{enumerate}
\item \emph{The square-field (field-uniformity) obstruction.}
The $\ell$-adic sheaf estimates of Deligne \cite{Deligne-1980-WeilII} and Katz \cite{Katz-1996-RigidLocalSystems,Katz-2012-ConvolutionEquidistribution} treat prime fields $\mathbb F_p$ and prime-power fields $\mathbb F_q$ identically.
Over a square field $q = \ell^2$, however, the subfield $\mathbb F_\ell \subset \mathbb F_{\ell^2}$ is a genuine clique of size $\sqrt q$ containing $0$ and $1$.
The unit indicator of $\mathbb F_\ell \setminus \{0,1\}$ in $D = Q_q \cap (1 + Q_q)$ gives an explicit unit vector with Rayleigh quotient $(\ell - 3)/\ell = 1 - o(1)$ for $X$, strictly above the $\KM(4)$ right edge $\sqrt 3/2$ (and similarly above the $\KM(2^a)$ edge $\sqrt{2^a - 1}/2^{a-1}$ for every $a \geq 2$).
Thus strong convergence is \emph{false} uniformly over odd prime powers $q \equiv 1 \Mod{4}$.
No field-uniform character sum proof can establish strong convergence without injecting an arithmetic mechanism that distinguishes prime fields from square fields.
\item \emph{The exponential-rank obstruction at trace power $k \gg \log q$.}
Even setting aside subfields, standard high-moment proofs of strong convergence (see \cite[\S 3.6.1]{vanHandel-2025-StrongConvergencePhenomenon} and \cite[Theorem 1.12]{Kunisky-2023-MANOVAProductsProjections}) require controlling traces of powers $Q^k$ at degree $k \gg \log q$, because a single outlier of size $1 + \epsilon$ contributes only $O(q^{-1}(1+\epsilon)^k)$ to the normalized trace $\tau_q(Q^k)$.
In our sheaf-theoretic arguments (Theorems~\ref{thm:neck}, \ref{thm:mellin}, \ref{thm:open}), the ranks and conductors of the iterated middle-convolution sheaves grow exponentially in the word length $k$, yielding moment comparisons of the form
\begin{equation}\label{eq:exp-moment-error}
    \left|\tau_q(Q^k) - \tau_{\mathrm{mod}}(Q^k)\right| \leq \frac{C_Q^k}{\sqrt q}.
\end{equation}
When $k \gg \log q$, the error $C_Q^k / \sqrt q$ blows up exponentially and gives nothing.
As already observed in \cite[\S 5]{Kunisky-2025-SpectralPseudorandomnessPaley}, avoiding this blow-up in \eqref{eq:exp-moment-error} would require massive cancellation \emph{across} exponentially many necklace character sums, well beyond current techniques.
\end{enumerate}

The crucial observation of this paper is that \eqref{eq:exp-moment-error} nevertheless gives far more than weak convergence.
Whenever $k = o(\log q)$ (and even more comfortably at $k = K\log\log q$ for an arbitrarily large constant $K$), the error $C_Q^k/\sqrt q$ decays faster than every inverse power of $\log q$, and in fact choosing $k = \epsilon'\log q$ for small $\epsilon' > 0$ yields a power saving $O(q^{1-\delta})$ on the number of outlier eigenvalues outside any neighborhood of the model support.
To place this intermediate regime on the same footing as weak and strong convergence \cite[Definition 1.1]{vanHandel-2025-StrongConvergencePhenomenon}, we introduce a scale parameter $f(n) \geq 1$ and define the following general notion.

\begin{definition}[$f$-strong convergence]\label{def:fstrong}
Let $A_n$ be uniformly operator-norm bounded tuples of $n\times n$ matrices converging in normalized $*$-moments to a tuple $a$ in a unital $C^*$-algebra with a faithful tracial state $\tau$, and let $f(n)\geq1$.
We call the convergence \emph{$f$-strong} if for each fixed $*$-polynomial $Q$, with $m=\lceil f(n)\rceil$,
\[
 \limsup_n\tau_n(|Q(A_n)|^{2m})^{1/(2m)}\leq\|Q(a)\|.
\]
\end{definition}

We allow fixed matrix coefficients in $Q$, with the normalized trace also on the matrix factor.
When $f(n)\to\infty$, the displayed inequality implies convergence of the normalized Schatten norm $\tau_n(|Q(A_n)|^{2m})^{1/(2m)}$ to $\|Q(a)\|$.
Indeed, each fixed normalized Schatten norm eventually bounds the varying norm from below, and its limit increases to $\|Q(a)\|$ as the fixed exponent increases, by faithfulness of $\tau$.
The $2m$th root in Definition~\ref{def:fstrong} is essential: even the scalar matrices $(2+1/m)I_n$ converge in norm to $2$ as $m\to\infty$, although the ratio of their $2m$th moments tends to $e$.

The following elementary equivalence shows why $f$-strong convergence is the exact bridge between moment comparisons and clique frames.

\begin{proposition}[Three faces of $f$-strong convergence]\label{prop:states}
Under the hypotheses of Definition~\ref{def:fstrong}, the following conditions are each equivalent to $f$-strong convergence, for every fixed self-adjoint $*$-polynomial $Y$ with $L=\max\sigma(Y(a))$:
\begin{enumerate}
\item For every $\epsilon, A > 0$, the proportion of eigenvalues of $Y(A_n)$ above $L+\epsilon$ satisfies
\[
    \tau_n\!\left(\mathbf 1_{(L+\epsilon,\infty)}(Y(A_n))\right) = o\!\left(\exp(-A f(n))\right).
\]
\item For every sequence of positive semidefinite matrices $F_n \succeq 0$ with $\tau_n(F_n)=1$ and $\log\tau_n(F_n^2)=O(f(n))$,
\[
    \limsup_{n\to\infty} \tau_n(F_n Y(A_n)) \leq L.
\]
\end{enumerate}
In particular, under $f$-strong convergence, every subsequential limit on $*$-polynomials of the functionals $Q \mapsto \tau_n(F_n Q(A_n))$ extends to a genuine state on the reduced $C^*$-algebra $C^*(a)$, continuous in the reduced operator norm.
\end{proposition}
\begin{proof}
Shift $Y$ by a fixed scalar so that the evaluations and limit are positive, write $L>0$ for the shifted upper edge, and apply Definition~\ref{def:fstrong} to $Y^d$ for a fixed integer $d \geq 1$.
Markov's inequality bounds the exceptional proportion above $L+\epsilon$ by $((L+\epsilon/2)/(L+\epsilon))^{2dm}$ for all sufficiently large $n$.
When $f(n) \to \infty$, choosing $d$ large enough makes the exponential rate exceed $A$; when $f(n)$ is bounded, ordinary weak convergence applies (and for oscillating $f$, pass to subsequences).
This proves that Definition~\ref{def:fstrong} implies condition~1.

For condition~2, write $E_n = \mathbf 1_{(L+\epsilon,\infty)}(Y(A_n))$.
Since $Y(A_n) \preceq (L+\epsilon)I + C E_n$ for a uniform constant $C$, trace Cauchy--Schwarz gives
\[
 \tau_n(F_n Y(A_n)) \le L + \epsilon + C\sqrt{\tau_n(F_n^2)\tau_n(E_n)}.
\]
Choosing $A$ larger than the growth constant for $\log\tau_n(F_n^2)$ and then letting $\epsilon \downarrow 0$ proves condition~2.
Conversely, if condition~1 fails, there is a subsequence with $\tau_n(E_n) \ge \delta\exp(-Af(n))$ for some $\delta > 0$.
Taking $F_n = E_n/\tau_n(E_n)$ on that subsequence and $F_n = I$ elsewhere violates condition~2.

Finally, to deduce Definition~\ref{def:fstrong} from condition~1, split the $m$th moment of $Y = Q^*Q$ at $L + \epsilon$ where $L = \|Q(a)\|^2$.
If $\|Y(A_n)\| \le B$, that moment is bounded by $(L+\epsilon)^m + B^m\tau_n(E_n)$.
Taking $m$th roots, the second term contributes at most $B\exp(-A/2)$ in the $\limsup$ because $m \le 2f(n)$.
Letting $A \to \infty$ and $\epsilon \downarrow 0$ recovers Definition~\ref{def:fstrong}.

For the state corollary, condition~2 applied to $Y = Q^*Q$ gives $\limsup_n \tau_n(F_n Q(A_n)^* Q(A_n)) \leq \|Q(a)\|^2$.
By positivity and Cauchy--Schwarz, any subsequential limit $\rho$ on polynomials satisfies $|\rho(Q)| \leq \|Q(a)\|$ and hence factors through evaluation at $a$ and extends by continuity to a state on $C^*(a)$ (not necessarily tracial).
\end{proof}

Table~\ref{tab:conv-scales} displays the full spectrum of convergence strengths parameterized by $f(n)$.
Any two scales with $1 \leq f = o(g)$ and $g \leq \log n$ are strictly separated, as witnessed by a projection $X_n$ of rank $\lfloor n\exp(-\sqrt{f(n)g(n)})\rfloor$ converging to $0$, while a rank-one projection satisfies every sublogarithmic scale $f = o(\log n)$ while failing strong convergence.

\begin{table}
\centering
\footnotesize
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.3cm}>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{8.6cm}@{}}
\toprule
Scale $f(n)$ & Outlier proportion $\tau_n(E_n)$ & Role in the Paley graph problem \\
\midrule
$f(n) = 1$ & $o(1)$ (weak convergence) & Proved for all fixed $a \geq 1$ (Thm.~\ref{thm:weak}); cannot bound $\omega(G_p)$ \\
$f(n) = \log\log n$ & $o((\log n)^{-A})$ for all $A > 0$ & Sufficient for flat $\PSL_2(\mathbb F_p)$ clique frame ($\tau(F^2) \ll_c \log p$) \\
$f(n) = o(\log n)$ & $o(\exp(-A f(n)))$ for all $A > 0$ & Implied by exponential errors $C_Q^k/\sqrt q$ (even $O(q^{-\delta})$ outliers; Thms.~\ref{thm:neck}, \ref{thm:mellin}, \ref{thm:open}) \\
$f(n) \gg \log n$ & $0$ eventually (strong convergence) & Would give $\omega(G_p) = o(\sqrt p)$ via \cite{Kunisky-2025-SpectralPseudorandomnessPaley}; false over $\mathbb F_{\ell^2}$ \\
\bottomrule
\end{tabular}
\caption{The hierarchy of $f$-strong convergence scales between weak convergence ($f = 1$) and strong convergence ($f = \log n$).
Our degree-2 clique bounds sneak through the gap via the two middle rows: Deligne--Katz character sum estimates supply every sublogarithmic scale $f(n) = o(\log n)$, while projective symmetry and primality produce a clique frame with $\log\tau(F^2) \leq \log\log p + O_c(1)$.}
\label{tab:conv-scales}
\end{table}

This explains cleanly how our proof sidesteps strong convergence.
On the clique side, adjoining $\infty$ to a clique $A \subset \mathbb F_p$ gives $S = A \cup \{\infty\} \subset \PP^1(\mathbb F_p)$, and every ordered triple $T$ of $S$ determines a projectivity $g_T \in \PSL_2(\mathbb F_p)$ sending $T$ to $(\infty, 0, 1)$ and the remaining clique into the \emph{same} localization $D = Q_p \cap (1 + Q_p)$.
Averaging the rank-one projections $v_T v_T^*$ of these $(n)_3 \asymp p^{3/2}$ normalized clique vectors forms a positive matrix $F = N\EE_T[v_T v_T^*]$ with $\tau(F) = 1$.
By Theorem~\ref{thm:rich} (Lemma~\ref{lem:frame}), primality forces these copies to spread out across nearly the entire space:
\[
    \tau(F^2) \ll_c \log p,
\]
meaning $F$ has effective rank $(\Tr F)^2/\Tr(F^2) \gg_c p/\log p$.
In the language of Proposition~\ref{prop:states}, $\log\tau(F^2) = \log\log p + O_c(1)$, so $f$-strong convergence at scale $f(N) = \log\log N$ already forces $\limsup \tau(F Y) \leq \max\sigma(Y_{\mathrm{mod}})$ for every test operator $Y$ in our algebra.
In contrast, over a square field $q = \ell^2$, all $(n)_3$ projective copies of the subfield $\PP^1(\mathbb F_\ell)$ land on the exact same vector, giving $\tau(F^2) = N$ (rank one), which lies outside the frame class of every sublogarithmic scale $f = o(\log q)$.

\subsection{A system of free-probability predictions for Paley operators}
\label{sec:free-system}

A central lesson of this work is that the localized adjacency matrix $X$ is only the entry point to a much larger algebraic system of deterministic matrices built from the Paley graph, whose limiting joint moments are governed by free probability.
Understanding this system as a whole clarifies why the bounds in Table~\ref{tab:clique-bounds} progress as they do, and which parts of the free-probability analogy are now proved versus which remain conjectural or false.

Let $q \equiv 1 \Mod{4}$ be an odd prime power, and work on $\PP^1(\mathbb F_q)$ with the normalized projective conference involution $U = C/\sqrt q$ ($U^2 = I$).
Fixing $a + 1 \geq 3$ projective anchors (for $a = 2$, the three marks $\infty, 0, 1$) defines the diagonal mask group $V \cong (\ZZ/2)^a$ of even subsets of the marks and the localization projection $P$ onto their common neighborhood $U_B$ (for $a = 2$, $D = Q_q \cap (1 + Q_q)$ of trace $1/4$).
Starting from these ingredients, we encounter five nested layers of operators, which we summarize in Table~\ref{tab:free-system}:

\begin{enumerate}
\item \textbf{Layer 0: Localized adjacency $X = PUP$ at any fixed degree $a \geq 1$.}
Here the two projections $(I + U)/2$ (trace $1/2$) and $P$ (trace $2^{-a}$) are asymptotically free, giving Wachter's $\MANOVA(1/2, 2^{-a})$ and hence the rescaled Kesten--McKay law $2^{-a} \cdot \KM(2^a)$ supported on $[-b_a, b_a]$ with $b_a = \sqrt{2^a - 1}/2^{a-1}$.
Theorem~\ref{thm:neck} proves this comparison with exponential error $C_a^k/\sqrt q$, establishing both weak convergence (Theorem~\ref{thm:weak}) and moderate convergence at every sublogarithmic scale $f(q) = o(\log q)$ (Proposition~\ref{prop:out} for $a = 2$).
Strong convergence remains open over primes and fails for the analogous constructions over finite fields of square order.

\item \textbf{Layer 1: The deterministic projective and mask algebra.}
At $a = 2$, the conference involution $U$ together with the four diagonal masks $\{1, d_0, d_1, d_0d_1\}$ (where $d_0(x) = \chi(x)$ and $d_1(x) = \chi(1-x)$) generate a deterministic operator algebra whose limiting tracial law is the group von Neumann algebra $L(\langle U \rangle * V)$.
Equivalently, conjugating $U$ by the four masks produces four involutions $u_0, u_1, u_2, u_3$ whose limiting law is the free product $L(\ZZ/2 * \ZZ/2 * \ZZ/2 * \ZZ/2)$ acting on the $4$-regular Cayley tree (Lemma~\ref{lem:tree}).
All ordinary masked operators, including the unsigned quartet operator $B_0$ and pair-chart polynomials $f(s)$, live inside this tree algebra, where resolvents can be computed and certified by finite branch recursions (Lemma~\ref{lem:branch}).

\item \textbf{Layer 2: Signed pair operators and amalgamated freeness over arcsine base.}
For four distinct points, the normalized quartet sum $V_{ijkl} = q^{-1/2}\sum_z C_{iz}C_{jz}C_{kz}C_{lz}$ is the negative Frobenius trace of a Legendre elliptic curve.
Forming the signed pair kernel $B_1(x,y) = \frac{1}{4\sqrt q} C_{xy}\sum_{\{i,j\}\subset\{\infty,0,1\}} V_{ijxy}$ introduces a genuinely new generator outside the deterministic tree algebra: changing $B_0$ to $B_1$ multiplies entries by $C_{xy}$, which equals $+1$ on a clique (preserving the clique quadratic form) while radically altering the ambient spectrum.
In a pair chart (sending two marks to $\infty, 0$), the signed pair kernel becomes a multiplicative convolution on $Q_q$.
Under the Mellin transform, its eigenvalues are $h = (h_0 + h_1)/2$, where $h_0, h_1$ are Frobenius traces of Katz's twisted Legendre perverse sheaf and its quadratic twist.
By Katz's convolution equidistribution theorem \cite{Katz-2012-ConvolutionEquidistribution}, $(s, h_0, h_1)$ converges to independent arcsine and standard semicircular variables (Theorem~\ref{thm:pure}).
When we compress back to $D$ (or to the $S_3$ sign representation), the commuting Mellin algebra and the deterministic projection algebra share the adjacency symbol $s$, and become \emph{freely independent with amalgamation} over the arcsine algebra $\mathcal B = L^\infty(s)$ (Theorem~\ref{thm:mellin}, with error $C_Q^k/\sqrt q$).
This single amalgamated model already delivers the first improvements on Hanson--Petridis ($0.68635$ and $0.68030$).

\item \textbf{Layer 3: Legendre vertex potential $V$ and crossed-product Cayley tree.}
With three projective marks fixed, we also have a diagonal vertex observable $V(x) = V_{\infty,0,1,x}$ taking values in $[-2, 2]$.
Its limiting marginal is the Sato--Tate standard semicircle law.
In Section~\ref{sec:vertex} we first analyze $V$ under a restricted path estimate that omits dimensions divisible by $3$, using a free dilation to an outer-root variable $Z$ (Lemma~\ref{lem:lift}) to reach $0.66605$--$0.65785$.
In Section~\ref{sec:semicircle} (Theorem~\ref{thm:open}), resolving the subtle mixed $(3,2)$ dimension switch via local monodromy descent (Lemma~\ref{lem:descent}) proves that $V$ is in fact a standard semicircle \emph{freely independent} of the entire Mellin and deterministic algebra, with error $C_Q^k/\sqrt q$.
In addition, keeping all four sign classes of $(d_0, d_1)$ on the ambient projective line reveals a unified global free model (Proposition~\ref{prop:treefull}): the reduced crossed product of the free product of four involutions acting on its Cayley tree, with an independent free semicircle attached to every vertex and an independent copy of $\mu_h$ attached to every two-color line.

\item \textbf{Layer 4: Higher-degree Mellin kernels and classical compact groups.}
Applying Chebyshev polynomials $U_d(V_{ijzx}/2)$ to the quartet trace as a two-variable kernel (with or without the sign factor $C_{zx}$) creates new pair operators $K_2, K_3$ whose Mellin transforms correspond to higher symmetric powers of the Legendre family.
Their Tannakian convolution groups now include $\mathrm{SU}(3)$ and $\mathrm{USp}(4)$ (Theorems~\ref{thm:squarelaw} and~\ref{thm:extensions}), giving commuting elements in the limiting Mellin factor with generalized Sato--Tate distributions: specifically, $k_2^-$ and $k_3^+$ behave like real parts of phase-twisted traces of Haar-random elements of $\mathrm{SU}(3)$, while $k_3^-$ behaves like the half-sum of traces of two independent Haar-random elements of $\mathrm{USp}(4)$.
These operators remain freely amalgamated with the tree algebra and free from the vertex potential $V$.
Alternatively, replacing $K_2, K_3$ by the signed third Jacobi convolution $W$ and the centered quartet square $Z$ (Sections~\ref{sec:fouraxis}--\ref{sec:blend}) stays entirely within independent copies of the rank-two law $\mu_h$ (six independent standard semicircles in total), which admits a self-contained Weil-II-only proof formalized in Lean~4 (Appendix~\ref{app:formalized}) and yields the stronger bound $c_* < 0.58300$.
\end{enumerate}

Equally important for an honest map of the program are the parts of the free-probability picture that remain \emph{open} or \emph{fail}:
\begin{itemize}
\item \emph{Rooted (constant-vector) states and conditional freeness.}
All theorems in this paper govern the \emph{normalized trace} $\tau_q$.
If one instead evaluates operators in the vector state $\varphi_u(Y) = \langle u, Y u\rangle$ at the normalized all-ones vector $u = \mathbf 1_{U_B}/\sqrt{|U_B|}$, the limiting law differs from the tracial free law because arithmetic parameters of the field, notably the quadratic Mellin eigenvalue $\lambda_\chi(p) = 2(A^2 - B^2)/p$ (for $p = A^2 + B^2$ with $A$ odd), enter through \emph{conditionally free} compression in the sense of Bo\.zejko, Leinert, and Speicher \cite{BLS-1996-ConditionallyFreeRandomVariables}.
At degrees $a \geq 3$, these rooted spikes can push the top eigenvalue of raw pair-mean operators above the tracial bulk edge on a positive density of primes, demonstrating that even over prime fields strong convergence for composite operators requires care around the constant vector.
\item \emph{Higher signed masks ($|S| \geq 4$).}
For four or more marks, signed kernels of the form $C \odot (U d_S U)_{\mathrm{off}}$ involve Frobenius traces of hyperelliptic curves of genus $g \geq 2$ and have no one-variable Mellin chart; only low-degree moments are currently understood, and all-orders freeness remains open.
\item \emph{Non-quadratic characters and non-localization subgraphs.}
Replacing quadratic residues by cubic residues introduces a varying Jacobi phase already in the third moment of the localized adjacency matrix, so no single prime-independent limiting spectral law exists.
Even for the Paley graph itself, the spectral pseudorandomness analogy does not extend to arbitrary $\Theta(p)$-vertex induced subgraphs: as demonstrated in \cite[Appendix C]{Kunisky-2025-SpectralPseudorandomnessPaley}, the subgraph on quartic residues has the same size $(p-1)/4$ as the degree-2 localization $H_p$, yet its empirical spectrum is non-Kesten--McKay and its minimum eigenvalue scales near $-\frac{1}{2}\sqrt p$ rather than $-\frac{\sqrt 3}{4}\sqrt p$.
\end{itemize}

\begin{table}
\centering
\footnotesize
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}p{4.4cm}>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}p{3.2cm}@{}}
\toprule
Arithmetic family & Free-probability model & Moderate conv.\ ($o(\log q)$) & Strong conv. \\
\midrule
Localized adjacency $X_K$ (fixed $a \geq 1$) & Free projections $\to \KM(2^a)$ & Proved (Thms.~\ref{thm:weak}, \ref{thm:neck}) & Open ($\mathbb F_p$); false ($\mathbb F_{\ell^2}$) \\
Mask / projective algebra ($a = 2$) & $L((\ZZ/2)^{*4})$ on $4$-regular tree & Proved (Lem.~\ref{lem:tree}) & Open ($\mathbb F_p$); false ($\mathbb F_{\ell^2}$) \\
Signed pairs $B_1$ & Commuting semicircles free over $L^\infty(s)$ & Proved (Thm.~\ref{thm:mellin}) & Open ($\mathbb F_p$); false ($\mathbb F_{\ell^2}$) \\
Vertex $V$ + four sign classes & Crossed product on tree (free $\sigma$, $\mu_h$) & Proved (Thm.~\ref{thm:open}, Prop.~\ref{prop:treefull}) & Open ($\mathbb F_p$); false ($\mathbb F_{\ell^2}$) \\
Square \& cubic kernels $K_2, K_3$ & Generalized Sato--Tate laws ($\mathrm{SU}(3), \mathrm{USp}(4)$) & Proved in App.~\ref{app:arithmetic} (Thms.~\ref{thm:squarelaw}, \ref{thm:extensions})$^*$ & Open ($\mathbb F_p$); false ($\mathbb F_{\ell^2}$) \\
Signed cubic \& centered square $W, Z$ & Four further independent semicircles (six axes) & Proved \& Lean-verified (Thms.~\ref{thm:fouraxis}, \ref{thm:sixaxis}) & Open ($\mathbb F_p$); false ($\mathbb F_{\ell^2}$) \\
Rooted state $\langle u, \cdot\, u\rangle$ ($a \geq 3$) & Conditionally free with $\lambda_\chi(p)$ spike & Low moments; spikes occur & False without deflating $u$ ($\mathbb F_p$) \\
Signed higher masks ($|S| \geq 4$) & Genus $\geq 2$ curves (conjecturally semicircle) & Low moments only; open & Open \\
\bottomrule
\end{tabular}
\caption{Summary of the system of free-probability predictions for deterministic operators built from the Paley graph.
The bounds through $c_* < 0.58300$ in Theorem~\ref{thm:blend} (implying Theorem~\ref{thm:main}) are proved unconditionally and verified in Lean~4 using the rank-two four- and six-axis kernels (bottom proved row); the entry marked $*$ uses the alternative higher-rank $\mathrm{SU}(3)/\mathrm{USp}(4)$ Mellin route of Sections~\ref{sec:classes}--\ref{sec:final} and Appendix~\ref{app:arithmetic}, which is not required for Theorem~\ref{thm:main} or for the Lean~4 formalization.}
\label{tab:free-system}
\end{table}

\subsection{Enriching degree two, clique states, and free-product edge certificates}
\label{sec:proof-arch}

A natural question is why this paper works so hard at localization degree $a = 2$ instead of simply applying moderate convergence to plain localized adjacency $X_K$ at degree $a = 3$, where the Kesten--McKay edge $\sqrt 7/4 \approx 0.66144$ already sits below Hanson--Petridis.
The answer lies in the asymmetry between the comparison side and the forcing side.
On the comparison side, Theorem~\ref{thm:neck} already gives sublogarithmic moderate convergence at \emph{every} fixed $a \geq 1$.
On the forcing side, however, $\PSL_2(\mathbb F_p)$ acts sharply $3$-transitively on $\PP^1(\mathbb F_p)$.
Three projective marks (degree $a = 2$) are therefore the \emph{exact} threshold at which every ordered clique tuple maps into a single fixed localization $D$, with frame flatness $\tau(F^2)$ controlled by the fifth overlap moment $E_5(S) \ll n^6 \log(2n)$.
With four projective marks ($a = 3$), the fourth mark has a varying cross-ratio $t$, scattering the clique across $\Theta(p)$ distinct fibers and requiring a power saving on the sixth moment $E_6(S)$ that fails for general sets and remains open for cliques; from $a \geq 4$ onward, $\PSL_2(\mathbb F_p)$ does not even have enough group elements to fill the ambient fiber dimension (see Appendix~\ref{sec:program}).

Staying at degree $a = 2$ keeps the prime-field forcing mechanism intact, and shifts the burden to two coupled tasks inside our enriched operator algebra:
\begin{enumerate}
\item \textbf{Extracting clique signals that survive orbit averaging.}
On $X$ alone, the first moment $\tau(FX) = c + o(1)$ gives $c_* \leq \sqrt 3/2$ (Theorem~\ref{thm:firstmoment}), and the second moment $\tau(FX^2) \geq (1 + 3c^2)/4 - o(1)$ gives $c_* \leq \sqrt{2/3}$ (Theorem~\ref{thm:second}), which is sharp for those two moments alone (Proposition~\ref{prop:barrier}).
To break past $1/\sqrt 2$, we track how the signs at four clique vertices correlate across exterior vertices $z \notin S$: writing $g_z = \sum_{x \in S} C_{zx}$, the limiting mean quartet value $\mu$ on $S$ satisfies the fourth-moment identity
\[
    H \colonequals \lim \frac{\sum_{z \notin S} g_z^4}{p n^3} = c(\mu - c) \geq 0
\]
(Lemma~\ref{lem:mu}).
On the clique, $B_0$ and $B_1$ have the same expectation $3c\mu/4 \geq 3c^2/4$, whereas in the ambient free model the signed operator $B_1$ is dramatically smaller in norm than $B_0$.
In Part~III we pass via Proposition~\ref{prop:states} to a limiting state $\rho$ on the reduced free product, and feed it increasingly strong algebraic identities: five-face exchangeability of $(V_1, \dots, V_5)$ (Theorem~\ref{thm:faces}), weighted test vectors $g(V)v$ (Theorems~\ref{thm:weighted}, \ref{thm:two}), cubic path contrasts between pair and triple charts (Lemma~\ref{lem:cubic}), averaging over the third mark (Lemma~\ref{lem:avg}), anchor exchange (Lemma~\ref{lem:exchange}), exterior inner products in all four sign classes (Lemma~\ref{lem:cross}), and higher kernels $K_2, K_3$ (Lemma~\ref{lem:kernelfaces}).

\item \textbf{Certifying spectral edges and operator inequalities in the free model.}
Given a self-adjoint expression (or matrix pencil) in our free-probability model, we need a rigorous, checkable upper bound on its spectrum.
In Part~II this takes the form of a conditional $R$-transform supersolution (Lemma~\ref{lem:edge}) combined with a finite branch Schur-complement recursion on the $4$-regular tree (Lemma~\ref{lem:branch}).
Starting in Section~\ref{sec:vertex}, we use a general two-projection matrix inequality in a reduced free product (Lemma~\ref{lem:projection} and Corollary~\ref{cor:matrix}), closely related to Lehner's operator norm formulas and their semidefinite programming reformulations \cite{Lehner-1999-NormsFreeOperatorsMatrixCoefficients,Kunisky-2026-LehnerFormulasSemidefiniteProgramming}.
This reduces each infinite-dimensional free-product operator inequality to a finite list of matrix positivity and polynomial inequalities verified rigorously via rational arithmetic and Bernstein subdivision (Appendix~\ref{app:verify}).
\end{enumerate}

There is an illuminating dual interpretation of this architecture in terms of the \Lovasz\ $\vartheta$ relaxation on the degree-2 localization $H_p$.
In the primal SDP for $\vartheta(\overline{H_p})$, one maximizes $\langle J, Y \rangle$ over $Y \succeq 0$ with $\Tr(Y) = 1$ and $Y_{xy} = 0$ on nonedges of $H_p$.
A single clique gives a rank-one feasible $Y$, while our $\PSL_2$-averaged frame $Y = F/N$ is \emph{also} primal-feasible with the same objective value $n - 3 \approx c\sqrt p$, yet with flat spectrum ($\Tr(Y^2) \ll_c \frac{\log p}{N}$).
Proving $\vartheta(\overline{H_p}) \leq R\sqrt p$ directly would require bounding the worst-case top eigenvalue $\lambda_{\max}(M)$ of a dual matrix $M$ equal to $1$ on edges and arbitrary on nonedges; no field-uniform argument can do that because $\vartheta(\overline{H_{\ell^2}}) \geq \ell - 2$.
By testing against the flat prime-field frame $Y = F/N$ instead, we only need the \emph{bulk} spectral edge of $M/\sqrt p$ to lie at or below $R$, which moderate convergence certifies field-uniformly.
Our progression from $X$ to $B_b$, $V$, weighted columns, and higher kernels can thus be viewed as constructing explicit dual certificates in the limiting free-probability $C^*$-algebra, strengthened by the extra quartet and exterior constraints that genuine cliques satisfy beyond $\vartheta(\overline{H_p})$.

\subsection{Preliminaries: conference matrices and projective changes of coordinates}
\label{sec:conf-prelim}

We now set up the projective conference matrix and switching convention used throughout the paper.
Use representatives $(x,1)$ and $(1,0)$ for the points $x$ and $\infty$ of $\PP^1(\mathbb F_q)$.
Let $C_{xy}$ be $\chi$ applied to their determinant.
Thus $C_{\infty x}=1$ for finite $x$.
We use the same letters for fields of different sizes, always with $q\equiv1\Mod{4}$.

\begin{proposition}\label{thm:trivial}\thmleanfn{\leanfn[26]{lean/Paley/Frozen/Theorems/Bound_c1_Trivial.lean}{Paley.cliqueBound_c1_trivial}}
$C^2=qI$, and $\omega(G_q)\leq\sqrt q$.
Equality holds if $q$ is a square.
\end{proposition}
\begin{proof}
For distinct finite $x,y$, the ratio $(z-x)/(z-y)$ runs once through the field except for $1$ as $z$ runs through the field except for $y$.
Hence the affine rows have inner product $-1$, canceled by the column at infinity.
Their sums vanish and all projective rows have squared length $q$.
On $S=A\cup\{\infty\}$ the principal block is $J-I$, whose largest eigenvalue is $|A|\leq\|C\|=\sqrt q$.
If $q=\ell^2$, every nonzero element of $\mathbb F_\ell$ is a square in $\mathbb F_q$.
\end{proof}

A matrix representing a projectivity $g$ takes each chosen representative to a scalar multiple of the chosen representative of its image.
Writing $\epsilon_x$ for the quadratic character of this scalar gives
\begin{equation}\label{eq:switch}
 C_{gx,gy}=\chi(\det g)\epsilon_x\epsilon_y C_{xy}.
\end{equation}
The product of the three signs on a triangle therefore changes by $\chi(\det g)$.
For an ordered triple $T$ in $S$ the unique projectivity $g_T$ carrying $T$ to $(\infty,0,1)$ lies in $\mathrm{PSL}_2$, and the switching signs agree on $S$ by comparison with the vertex sent to infinity.
Concretely, sending $a\in A$ to infinity by $x\mapsto1/(x-a)$ multiplies each difference by $-1/((x-a)(y-a))$, a square on the remaining clique.
On the whole line the signs can vary.
This is why we use the projective conference matrix throughout.

\partpage{Foundations: localized spectra, projective flatness, and the benchmark}{%
In this first part we establish the two foundational theorems behind our program, weak spectral pseudorandomness at every fixed localization degree (Theorem~\ref{thm:weak}, via the quantitative necklace estimate Theorem~\ref{thm:neck}) and the prime-field rich-projectivity bound (Theorem~\ref{thm:rich}), and show how they already combine through moderate convergence to yield the bounds $c_* \leq \sqrt 3/2$ and $c_* \leq \sqrt{2/3}$ from the localized adjacency matrix $X$ alone.
We then recall the short polynomial proof of the Hanson--Petridis benchmark $c_* \leq 1/\sqrt 2$, setting the target for Part~II.}
\section{Weak spectral pseudorandomness at every fixed degree}\label{sec:weak}

\begin{theorem}[Necklace estimate]\label{thm:neck}\thmleanfn{\leanfn[23]{lean/Paley/Frozen/Theorems/NecklaceEstimate.lean}{Paley.necklace_estimate}}
Let $q$ be an odd prime power with $q\equiv1\Mod{4}$ and let $Z_1,\ldots,Z_k$ be nonempty subsets of a common set of at most $a$ elements of $\mathbb F_q$, and put $D_i(x)=\prod_{z\in Z_i}\chi(x-z)$.
With $x_{k+1}=x_1$,
\[
 \left|\sum_{x_1,\ldots,x_k\in\mathbb F_q}
 \prod_{i=1}^k D_i(x_i)\chi(x_{i+1}-x_i)\right|
 \leq C_a(a+1)^{\max(k-2,0)}q^{(k+1)/2}.
\]
\end{theorem}

The main point in cutting this cycle open is to make sure that when we close it the resulting sheaf has no constant constituent.
We do this by tracking its rank.
The extra factor $\sqrt q$ over square-root cancellation in all $k$ variables comes from summing trivially over the cut point.

\subsection{Character sums on a punctured line}\label{sec:traces}

We recall the facts about trace functions we need, following \cite[\S\S3--4]{FKMS-Applied}.
Fix a prime $\ell$ invertible in $\mathbb F_q$ and an identification of $\overline{\QQ}_\ell$ with $\CC$.
On an open curve $U$ a lisse sheaf $F$ of rank $r$ amounts to an $r$-dimensional continuous representation of the \'etale fundamental group.
Each $x\in U(\mathbb F_q)$ specifies a conjugacy class of geometric Frobenius, and we write
\[
 t_F(x)=\tr(\mathrm{Frob}_x\mid F).
\]
Purity of weight $w$ means that the Frobenius eigenvalues at degree-$d$ points have absolute value $q^{dw/2}$.
The geometric representation is the restriction to the fundamental group over $\overline{\mathbb F}_q$.
In particular a geometrically constant summand can still carry a Frobenius scalar.

Tensor product multiplies trace functions and pullback composes them with a change of variable.
For example, the Kummer sheaf $\mathcal L_\chi(f)$ on the locus where $f$ is finite and nonzero has rank one, weight zero and trace $\chi(f(x))$.
It is the sign representation of the double cover $u^2=f(x)$.
Its local monodromy at a zero or pole of order $m$ is $(-1)^m$.
In particular one odd order suffices to rule out geometric constancy.
This observation proves the usual square-root estimate for a product of distinct shifts of $\chi$ by the following lemma.

\begin{lemma}\label{lem:curve}
Suppose $U$ is the projective line minus $b\ge2$ geometric points, defined over $\mathbb F_q$.
If $F$ is lisse on $U$, tame at the punctures, pure of weight $w$ and has no geometrically trivial quotient, then
\[
 \left|\sum_{x\in U(\mathbb F_q)}t_F(x)\right|
 \le (b-2)\rank(F)q^{(w+1)/2}.
\]
\end{lemma}
\begin{proof}
All cohomology is taken over the algebraic closure, retaining the Frobenius action.
In the Grothendieck--Lefschetz trace formula the sum is
$\sum_{i=0}^2(-1)^i\tr(\mathrm{Frob}_q\mid H_c^i(U,F))$.
A compactly supported locally constant section vanishes, and $H_c^2$ is the space of geometric coinvariants with a Tate twist, hence also zero.
The Grothendieck--Ogg--Shafarevich formula gives $\chi_c(U,F)=(2-b)\rank(F)$ since tameness makes all Swan conductors zero.
Thus $\dim H_c^1=(b-2)\rank(F)$, and its weights are at most $w+1$ by \cite[Theorem 3.3.1]{Deligne-1980-WeilII}.
\end{proof}

We will apply the lemma to sums obtained by repeatedly convolving with $\chi$.
Two operations at the punctures account for the difference between a convolution of functions and the sheaf calculation.
For $i:U\hookrightarrow\PP^1$ the extension $i_!F$ has zero boundary stalks, whereas the middle extension in ordinary sheaf notation $i_*F$ has stalk $F^{I_s}$ at a puncture $s$, the vectors fixed by local inertia.
Tameness means that wild inertia acts trivially, so we can compute these invariants using one tame generator.
Each Jordan block with eigenvalue $1$ contributes one dimension, regardless of its length.
For the convolution we take the image of compactly supported cohomology in ordinary cohomology in degree one, namely $H^1(\PP^1,i_*F)$.
The boundary terms lost in taking this image will be estimated separately.
For the same operation in perverse sheaf notation one shifts the middle extension by $[1]$, which negates its trace function.

\subsection{A path with one endpoint fixed}

\noindent\emph{Proof of Theorem~\ref{thm:neck}.}
Let $Z_1,\ldots,Z_k$ be nonempty sets with union $B$ of size $b\le a$ in $\mathbb F_q$.
Use the quadratic character $\chi(0)=0$, the mask $D_i(x)=\prod_{z\in Z_i}\chi(x-z)$, and $T(x,t)=\chi(x-t)/\sqrt q$.
The $k=1$ sum is zero.
For $k\ge2$ fix $x_1=y$, write $n=k-2$, put $v_0(x)=\chi(x-y)$ and set $v_j=TD_{j+1}v_{j-1}$ for $1\le j\le n$, treating each mask as a diagonal operator.
The original sum equals $q^{n/2}\sum_y D_1(y)I_y$, where $I_y=\sum_x D_k(x)\chi(y-x)v_n(x)$.
The quadratic correlation identity $TT^*=I-J/q$ makes every step a contraction in counting $\ell^2$.
Thus $|I_y|\le q$, and the at most $a$ values $y\in B$ contribute at most $a q^{k/2}$.
Fix $y\notin B$ for the rest of the proof.

\subsection{Rank increases at every step}

Set $\Sigma=B\cup\{y\}$ and $U_y=\mathbb P^1\setminus(\Sigma\cup\{\infty\})$.
Start with the quadratic Kummer sheaf $F_0=\mathcal L_\chi(x-y)$ on $U_y$.
Given $F_{j-1}$, tensor it with the quadratic sheaf of mask $D_{j+1}$ on $U_y$ and take the middle extension to $\mathbb A^1$, called $G$.
Let $F_j$ be the lisse restriction to $U_y$ of its additive middle convolution $H=\mathrm{MC}_\chi(G)$, with the arithmetic structure induced by the quadratic kernel.
In \cite{Katz-1996-RigidLocalSystems}, \S\S5.1.1--5.1.5 the functor takes a geometrically irreducible tame middle extension with at least two finite singularities to another such middle extension, lisse off the original singular set.
The first input has signs $-1$ at $y$ and at the points of $Z_2$.
At later stages a tame irreducible input of rank at least two automatically has two finite singularities, by Katz's Lemma 5.1.2.
Twisting on $U_y$ preserves geometric irreducibility and tameness.

Here is the rank calculation establishing these hypotheses inductively.
At $s\in \Sigma$ call $+1$ the distinguished inertia eigenvalue, and at $\infty$ call $-1$ distinguished.
Let $P_s$ and $N_s$ count the Jordan blocks with distinguished and opposite eigenvalue.
No other eigenvalues occur, since all twists are quadratic and the transformations below preserve $\{\pm1\}$.
For rank $r$ define $R(G)=\sum_{s\in \Sigma}(r-P_s(G))-P_\infty(G)$.
Corollary 3.3.7 of Katz gives $r'=\mathrm{rank}(H)=R(G)$, since the quadratic twist at infinity selects the $-1$ blocks.
Put $\Delta=r'-r$.
At every marked point, including infinity,
\[
P_s(H)=P_s(G)+\Delta,\qquad
N_s(H)=\#\{\text{distinguished blocks of }G_s\text{ of size at least two}\}.
\]

For a finite point, Corollary 3.3.6(1) identifies the output modulo its inertia invariants with the input modulo its invariants twisted by the quadratic sign.
The quotient dimensions give the first equation.
On the input, quotienting by invariants shortens each $+1$ block by one and leaves the $-1$ blocks intact.
After the sign change the shortened blocks give exactly the output's $-1$ blocks.
At infinity Corollary 3.3.6(2),(4) gives a tame representation $V$ of dimension $m=\sum_{s\in \Sigma}(r-P_s(G))$, with $G_\infty=V/V^I$ and $H_\infty=(V\otimes\chi)/(V\otimes\chi)^I$.
The $+1$ blocks of $V$ number $m-r$ and give all $-1$ blocks of $H_\infty$.
Since $m=r'+P_\infty(G)$, their number is $P_\infty(G)+\Delta$.
The $-1$ blocks of $V$ are exactly the $-1$ blocks of $G_\infty$ and give the shortened $+1$ blocks of $H_\infty$.
This proves both equations at infinity.

For the first convolution let $h=|Z_2|$.
Its input has $h+1$ finite negative signs and sign $(-1)^{h+1}$ at infinity, so its output rank is $h+1-\mathbf1_{2\mid h}\ge2$.
Whenever $\Delta\ge1$, the two block identities imply $P_s(H)-N_s(H)\ge\Delta$ at every marked point.
Also $R(H)=r$: the finite summands in the rank formula stay constant and the infinity count grows by $\Delta$.
Twisting the output by the next mask swaps $P_s$ and $N_s$ on its anchor set and also at infinity if its size is odd.
Denote this set of switches by $M$.
It has even size at least two.
The next rank is $r+\sum_{s\in M}(P_s(H)-N_s(H))\ge r+2\Delta$, an increase of at least $\Delta$ over $r'$.
The twists at already smooth points obey the same formulas.
Induction now gives $j+1\le r_j=\mathrm{rank}(F_j)\le (b+1)^j$.
The upper bound follows from the $b+1$ finite summands in the rank formula.

\subsection{Recovering the arithmetic trace}

Set $h_j(x)=(-1)^j q^{-j/2}\mathrm{tr}(\mathrm{Frob}_x\mid F_j)$ on $U_y(\mathbb F_q)$ and set it to zero on $\Sigma$.
We show
\[
\|TD_{j+1}h_{j-1}-h_j\|_2\le C_a r_{j-1}.
\]
At a regular output $x\in U_y$, the summation variable $t$ ranges over $V_x=U_y\setminus\{x\}$.
The summand before normalization is the trace of $E=G(t)\otimes\mathcal L_\chi(x-t)$ there.
By Katz's \S5.1.7(3),(4) and the arithmetic realization in the proof of Theorem 5.5.4, equation (5.5.5.10), the output stalk is the Frobenius module $H^1(\mathbb P^1,i_*E)$, $i:V_x\hookrightarrow\mathbb P^1$.
This identification uses the actual Kummer kernel, so there is no unknown scalar twist.
It also applies when $U_y$ omits extra smooth points.
From weight zero for $F_0$, Deligne \cite[Theorem 3.2.3]{Deligne-1980-WeilII} gives purity of weight $j$ for $F_j$ by induction (applying the same statement over all finite extensions).
The boundary stalks of $i_*E$ have weights at most $j-1$ by Corollary 1.8.9.

The inertia sign at $t=x$ is $-1$, so both $H^0(\mathbb P^1,i_*E)$ and $H_c^2(V_x,E)$ vanish, the latter by duality.
Also $H_c^0=0$ on the connected open curve.
The exact sequence from extension by zero to $i_*E$ now identifies the kernel of $H_c^1(V_x,E)\twoheadrightarrow H^1(\mathbb P^1,i_*E)$ with the direct sum of the boundary stalks.
There are at most $a+3$ such stalks, each of dimension at most $r_{j-1}$.
The trace formula carries a minus sign in degree one, accounting for the sign in $h_j$.
The difference at regular $x$ is bounded by $(a+3)r_{j-1}/\sqrt q$.

At a collision $x\in \Sigma$ use the same trace sheaf on $U_y$.
For $j\ge2$ the input is geometrically irreducible of rank at least two, still so after the closing rank-one twist in the variable $t$.
It has no trivial quotient.
For $j=1$, at least one negative inertia sign remains: the sign at $y$ if $x\ne y$, and a sign at an anchor in $Z_2$ if $x=y$.
Hence $H_c^2=0$ in either case.
Tameness and the Euler characteristic formula give $\dim H_c^1=(|\Sigma|-1)r_{j-1}$ on $U_y$, since $H_c^0=0$.
Lemma~\ref{lem:curve} gives a normalized absolute sum at most $(|\Sigma|-1)r_{j-1}$.
Summing squared discrepancies over the at most $a+1$ collisions and the at most $q$ regular points proves the norm bound.

Initially $\|v_0-h_0\|_2\le\sqrt a$.
By contraction the later discrepancies add in norm, so $\|v_n-h_n\|_2\le C'_a(b+1)^n$ by the geometric sum for $r_j$.
Replacing $v_n$ by $h_n$ in $I_y$ therefore costs at most $C'_a(b+1)^n\sqrt q$.
The remaining sum is the trace of $F_n$ twisted on $U_y$ by the last mask and by $\mathcal L_\chi(y-x)$, with normalization $(-1)^n q^{-n/2}$.
For $n\ge1$ the rank is at least two and the twist is geometrically irreducible.
For $n=0$ the two $y$-factors cancel geometrically and the nonempty last mask remains nontrivial.
Thus $H_c^2=0$ again, and Lemma~\ref{lem:curve} gives absolute value at most $(|\Sigma|-1)r_n\sqrt q$ after normalization.
Summing over $y$ and restoring the path factor $q^{n/2}$ proves the necklace inequality.\hfill$\square$

\begin{proof}[Proof of Theorem~\ref{thm:weak}]
For fixed $a,k$, dividing Theorem~\ref{thm:neck} by $p^{1+k/2}$ gives $O_{a,k}(p^{-1/2})$, uniformly over all choices of the masks.
This proves Conjecture~1.14 of \cite{Kunisky-2025-SpectralPseudorandomnessPaley}, so Theorem~1.17 there yields weak convergence to $\mathrm{KM}(2^a)$ for the common-nonneighbor subgraph $G_{p,I}^{\mathrm{ind}}$ of every independent set $I$ of size $a$, uniformly in $I$ (by choosing a worst set for each $p$ for any single bounded continuous test function).
Multiplication by a fixed nonsquare is an isomorphism from $G_p$ to $\overline{G_p}$, taking a clique $K$ of size $a$ to an independent set $I$ of size $a$ and sending the common neighbors of $K$ to the common nonneighbors of $I$ with adjacency complemented, so $A_{G_{p,K}} = J - I_N - A_{G_{p,I}^{\mathrm{ind}}}$ up to simultaneous permutation (where $N = |V(G_{p,K})|$).
Because $J$ has rank one and $I_N/\sqrt p$ tends to zero in norm, the perturbation $(J - I_N)/\sqrt p$ has nuclear norm $O(N/\sqrt p) = o(N)$, which leaves the weak limit unchanged (see \cite[Proposition~2.13]{Kunisky-2025-SpectralPseudorandomnessPaley}).
Since $\mathrm{KM}(2^a)$ is symmetric around $0$, it follows that $(2^{a+1}/\sqrt p) \cdot \mu_{A_{G_{p,K}}} \Longrightarrow \mathrm{KM}(2^a)$ uniformly in $K$.
\end{proof}

For the $\{\pm 1\}$ signed adjacency matrix $S_{G_{p,K}} = 2A_{G_{p,K}} - J + I_N$, the same rank-one and diagonal perturbation shows that $p^{-1/2} \cdot \mu_{S_{G_{p,K}}} \Longrightarrow 2^{-a} \cdot \mathrm{KM}(2^a)$.
In particular its limiting support is $[-\sqrt{2^a-1}/2^{a-1}, \sqrt{2^a-1}/2^{a-1}]$, and for $a=2$ this is $[-\sqrt3/2,\sqrt3/2]$.
This rank argument concerns weak convergence only.
\section{How many different copies of a clique are there?}\label{sec:rich}

Before proving Theorem~\ref{thm:rich}, we place the exponent $n^6/k^5$ in the incidence-geometry literature across $\RR$, $\CC$, and $\mathbb F_p$.
Over $\RR$, the Pach--Sharir theorem \cite{PS-1998-IncidencesPointsCurves} gives the shape $n^6/k^5$ for families of curves with three degrees of freedom, and Sharir and Solomon \cite{SS-2016-IncidencesPointsVarietyPlanes} established the stronger real bound $O(n^4/k^3 + n^6\log k/k^{11/2})$ via real polynomial partitioning and point--plane incidences on the quadric $z = xy$ (which sums to a log-free fifth moment $E_5 \ll n^6$; see Appendix~\ref{sec:program}).
Over $\CC$, Solymosi and Tardos \cite{ST-2007-NumberKRichTransformations} proved the bound $O(n^6/k^5)$ for $k$-rich M\"obius transformations (see also \cite{SSZ-2018-PointCurveIncidencesComplexPlane,SdZ-2018-IncidenceComplexCurvesCartesianProducts} for general complex point--curve incidences); improving the exponent $n^6/k^5$ over $\CC$ remains open because the real partitioning and pseudo-segment cutting methods of \cite{SS-2016-IncidencesPointsVarietyPlanes} depend on the order topology of $\RR$.
Over $\mathbb F_p$, prior estimates for rich M\"obius transformations gave $O(n^7/k^5+n^4/k^2)$ when $n^5\le p^2$ \cite[Theorem~3]{WW-2023-IncidencesMobiusTransformationsFp}, $O(n^7/k^5)$ for M\"obius hyperbolae when $k>\sqrt n$ and $n<p$ \cite[Theorem~3.2]{RW-2022-IncidenceBoundsMobiusHyperbolae} (see also \cite{MPW-2023-PointConicIncidenceBoundFp}), or $O(n^6/k^4)$ \cite[Lemma~2.1]{Zhi-2026-MobiusExpansionPointwiseEnergyTransfer} via the finite-field Szemer\'edi--Trotter bound of Lewko \cite{Lewko-2026-SzemerediTrotterArbitraryFields} and Miao and Xie \cite{MX-2026-SzemerediTrotterFiniteField} (re-proved with explicit constants in \cite{Yu-2026-TwoProofsTightSzemerediTrotter}); see also \cite{Le-2026-PlanarAlgebraicZarankiewiczPrimeFields}, which extends the polynomial method to two-parameter algebraic families over $\mathbb F_p$ and notes that three-parameter families require a separate argument.
In the clique problem $n$ can be of order $\sqrt p$ and we need to sum the count over all $k$, so the power of $n$ matters even for large $k$.
Theorem~\ref{thm:rich} achieves the Solymosi--Tardos exponent $n^6/k^5$ over $\mathbb F_p$ directly by polynomial interpolation along M\"obius graphs (in the spirit of \cite{MX-2026-SzemerediTrotterFiniteField}), without relying on \cite{Lewko-2026-SzemerediTrotterArbitraryFields}.

We prove Theorem~\ref{thm:rich}.
A projectivity with $k$ matches traces a curve through $k$ points of the grid $S\times S$.
A polynomial in the two grid coordinates alone does not have enough coefficients for the interpolation we need.
Following the interpolation approach of Miao and Xie \cite[\S\S2--3]{MX-2026-SzemerediTrotterFiniteField}, we retain parameters of the curve as additional variables, here two of them.
After differentiation, the resulting intersection can still contain whole families of maps.
We count these families with their multiplicities.

\subsection{Interpolation along the graphs}

Work over an algebraic closure $K$ of $\mathbb F_p$.
We may change the source and target charts independently so that the input points are finite and every projectivity being counted has a finite pole.
Indeed that family is finite by three-point uniqueness, and the two points at infinity may be chosen over $K$ outside finitely many choices, choosing the source point first.
Write $\mathcal P$ for the $M=n^2$ input pairs in these charts.
The proof only uses $M\le4p$, $k\le\sqrt M$ and uniqueness of a projectivity through three matches.
For bounded $k\ge3$ the number of possible maps is $O(M^3)$ by counting triples, so we may assume $k$ exceeds any absolute constant needed below.

Write every map as
\[
Y=a+\frac b{X-c},\qquad b\ne0.
\]
Use $X,Y$ as the base variables and $b,c$ as parameters.
Take $m=\lceil C M/k^2\rceil$ for a sufficiently large absolute constant $C$, $e=m$ and $d=\lfloor km/4\rfloor$.
These satisfy $d\asymp M/k$, $e\asymp M/k^2$, $2d<(k-1)m$, and $2d+4<p$ once $k$ exceeds a sufficiently large constant, because $M\le4p$.
Let $\mathcal V$ be the polynomials of total degree at most $d$ in $(X,Y)$ and at most $e$ in $(b,c)$.

\begin{lemma}[Interpolation]\label{lem:interp}
    The following hold:
\begin{enumerate}
\item There is a nonzero $P\in\mathcal V$ vanishing on the entire lifted graph $(X,a+b/(X-c),b,c)$ of every $k$-rich map.
\item Let $\Sigma$ be an irreducible surface of maps in the three-dimensional projective space of matrices, meeting the open chart under consideration.
   Let $H(X,Y,b,c)$ be the irreducible equation of its lift in the four variables, obtained by taking the closure from $b(X-c)\ne0$.
   If $1\le s=\deg_{b,c}H\le e$, there is a $P_\Sigma\in\mathcal V$ not divisible by $H$ that vanishes on the entire lifted graph of every $k$-rich map in $\Sigma$.
\end{enumerate}
\end{lemma}
\begin{proof}
For a point $(u,v)\in\mathcal P$, every lifted graph through it with $c\ne u$ is given locally by
\[
X=u+t,\qquad Y=v-\frac{bt}{(u-c)(u+t-c)}.
\]
In the series obtained by substituting in $P$, the coefficient of $t^j$ times $(u-c)^{2j}$ is a polynomial in $b,c$ of degree at most $e+2j$.
Indeed each coefficient of positive order $i$ in the expansion of $Y$ has a numerator of degree one and denominator $(u-c)^{i+1}$.
For the first interpolation require that the first $m$ cleared coefficients be zero at each input point as polynomials in $b,c$.
This costs $O(Mm(e+2m)^2)$ scalar linear equations.
There are $\binom{d+2}2\binom{e+2}2$ unknowns, which exceed the cost for $C$ sufficiently large since $d^2\gg C M m$ with an absolute implied constant.
A graph through $k$ input points then gives at least $km$ roots counted with multiplicity in the numerator of $(X-c)^dP(X,a+b/(X-c),b,c)$, a polynomial in $X$ of degree at most $2d$.
It vanishes identically.

For the second interpolation impose divisibility of each of the first $m$ cleared coefficients by the specialized polynomial $H(u,v,b,c)$.
At a specialization of degree $h\le s$ that is nonzero this costs at most $O(s(e+2m+1))$ conditions per coefficient, by counting monomials modulo one bivariate polynomial.
A constant specialization costs zero.
An identically zero specialization means that $\Sigma$ contains the whole plane of maps sending $u$ to $v$, since $b,c$ parameterize a dense open part of that plane at fixed $(u,v)$.
Then $\Sigma$ equals that plane, and at most one input point has this property.
Omit that point from the interpolation.

The codimension in $\mathcal V$ of the multiples of $H$ is at least
\[
\binom{d+2}2\left(\binom{e+2}2-\binom{e-s+2}2\right)\gg d^2es.
\]
This follows by additivity of the parameter degree under multiplication and additivity of the base degree.
The lower bound exceeds $O(Mms(e+2m+1))$ for the same choice of a sufficiently large $C$.
Thus the kernel contains a polynomial outside the multiples of $H$, whether or not those multiples all obey the interpolation conditions.
The degree comparison now uses $(k-1)m>2d$, proving the second assertion.
\end{proof}

\subsection{A count on a curve of projectivities}

Identify the parameter space of matrices with $\mathbb P^3$.
In the chart where the denominator is $X-c$, its affine coordinates may be taken as $(a,w,c)$ with $w=b-ac$, so a finite match $(u,v)$ specifies the plane
\begin{equation}
au+w=v(u-c).
\label{eq:rich2}
\end{equation}
If $C_0$ is an irreducible projective curve of degree $\delta$ meeting the invertible chart, it contains at most $M\delta/(k-2)$ of the rich maps.
At most two of the planes \eqref{eq:rich2} contain $C_0$, by applying three-point uniqueness to two distinct invertible maps on the curve.
Each other plane meets it in at most $\delta$ points by Bézout.

We also need to read degrees of constant families of maps from a generic evaluation.
Use the field $L=K(X)$, with $X$ transcendental.
Over $L$ identify the open set $b(X-c)\ne0$ in $(Y,b,c)$ with the same open set in the matrix parameters via $Y=a+b/(X-c)$ and $w=b-ac$.
An irreducible curve $C_0$ of maps defined over $K$ becomes a curve $W$ over $L$ under this identification.
The degree of $Y$ on $W$, that is the degree of the map from its complete model to $\mathbb P^1_Y$, equals $\deg C_0$.
Indeed the numerator and denominator of evaluation at $X$ are two linear forms in the homogeneous matrix entries.
Their common zero on $C_0$ would have to be a singular matrix with kernel containing $(X,1)$.
The singular matrices of $C_0$ form a finite set over $K$, and none has that kernel.
The two forms therefore give a base-point-free pencil of hyperplane sections of $C_0$.
This argument counts multiplicities and does not require a separability assumption.

For an irreducible surface $\Sigma$ of maps of degree $\delta$, let $H$ be its lifted equation as above.
We have
\begin{equation}
1\le s=\deg_{b,c}H,\qquad \delta\le 2s,\qquad \deg_Y H\le\delta.
\label{eq:rich3}
\end{equation}
To see the last inequality, substitute $a=Y-b/(X-c)$ and $w=b-ac$ into a degree-$\delta$ equation $Q(a,w,c)$ for $\Sigma$ and clear powers of $X-c$.
The substitution is an isomorphism away from $X=c$, so removing powers of $X-c$ gives the irreducible equation $H$ up to scalar.
Both $a$ and $w$ are affine linear in $Y$.
For the middle inequality specialize instead to independent transcendentals $X=\xi$, $Y=\eta$ and use coordinates $a,c$ on the evaluation plane.
Here $w=\eta(\xi-c)-a\xi$ and $b=(\eta-a)(\xi-c)$.
The polynomial $Q(a,\eta(\xi-c)-a\xi,c)$ has degree $\delta$ in $a,c$ because its highest homogeneous part remains nonzero under the generic substitution $w=-\xi a-\eta c$.
It is not divisible by $\xi-c$, since then $Q(a,-a\xi,\xi)=0$ identically and $\Sigma$ would be the determinant-zero surface.
Up to powers of $\xi-c$ it equals $H(\xi,\eta,(\eta-a)(\xi-c),c)$, of degree at most $2s$.
This proves \eqref{eq:rich3}.

\subsection{Differentiation and the multiplicities of curve components}

On the lifted coordinates let
\[
\mathcal{D}=\partial_X-\frac b{(X-c)^2}\partial_Y .
\]
For any polynomial $F$, this differentiates its value along the moving point of the map with $a,b,c$ held fixed.
If $\deg_{X,Y} F\le d$ and $\deg_{b,c} F\le e$, then
\[
(X-c)^{2j}\mathcal{D}^j F
\]
has $Y$-degree at most $d$ and parameter degree at most $e+2j$.
This follows by induction using the product rule.
For any point of the open chart over any extension of $L$, its \emph{trajectory} means the substitution
\begin{equation}
(X,Y)\longmapsto (X+t,Y-bt/((X-c)(X+t-c)))
\label{eq:rich4}
\end{equation}
with $b,c$ unchanged.
Along \eqref{eq:rich4}, a nonzero restriction of $F$ has order at most $2d$ at $t=0$ by the same denominator clearing as in interpolation.
Since $2d<p$, its order equals the least $j$ for which $\mathcal{D}^j F$ is nonzero at that point.

Consider first a squarefree product $F$ of the irreducible factors of $P$ whose generic trajectories are not contained in the factor.
Factors depending only on $X$, or supported outside our chart, can be discarded.
Factorization and the generic trajectory test can be taken over $K[X,Y,b,c]$, and a factor of positive degree in $Y,b,c$ remains irreducible after localization to $L[Y,b,c]$.
On the open chart $F$ and $\mathcal{D}F$ have no common factor.
Indeed, if an irreducible factor $H$ divides $\mathcal{D}H$ there, the differential ideal $(H)$ is stable under $\mathcal{D}$ and all $\mathcal{D}^jH$ vanish at its generic point.
The order test above then makes its entire generic trajectory lie in $H$.
Conversely, if the generic trajectory lies in an irreducible factor, that factor is the lift of an irreducible surface of maps defined over $K$.
In matrix coordinates, the locus of whole trajectories in any $H$ is defined over $K$ by setting the coefficients in an independent variable $x$ of $(x-c)^{\deg_Y H}H(x,a+b/(x-c),b,c)$ equal to zero.
Containment of the generic point of a divisor gives a component of dimension at least two of this coefficient locus.
A nonzero $H$ cannot contain the lifts of a three-dimensional family.
Extension of scalars from algebraically closed $K$ and the open coordinate isomorphism therefore identify the original factor with the lift of a surface.
We count each of these surface factors separately below.

The common zero set of $F$ and $(X-c)^2\mathcal{D}F$ in the open three-dimensional chart over $L$ is a proper intersection of two hypersurfaces.
If it is nonempty, it is a union of curves $W$.
Write $\lambda_W$ for the length of the local intersection ring at its generic point.
For each $W$ write $A_W$ for the degree of the divisor class from $\mathbb P^1_Y$ on its closure in $\mathbb P^1_Y\times\mathbb P^2_{b,c}$, and $B_W$ for the degree of the class from a line of $\mathbb P^2_{b,c}$.
In particular $A_W=0$ when $Y$ is constant on $W$.
Bézout gives
\begin{equation}
\sum_W\lambda_W A_W\le e(e+2),\qquad
\sum_W\lambda_W B_W\le d(e+2)+de. \label{eq:rich5}
\end{equation}
For the first bound take a generic slice $Y=\mathrm{const}$, leaving two plane equations in $b,c$.
For the second take a generic affine line in $b,c$, leaving two equations of bidegrees at most $(d,e)$ and $(d,e+2)$ in $\mathbb P^1\times\mathbb P^1$.
The generic slices count with the stated local lengths.
Equivalently, \eqref{eq:rich5} is the product $(dh_1+eh_2)(dh_1+(e+2)h_2)$ in the Chow ring $\mathbb Z[h_1,h_2]/(h_1^2,h_2^3)$ of $\mathbb P^1_L\times\mathbb P^2_L$, which holds over the imperfect field $L$ and for geometrically nonreduced components.
The same ring gives \eqref{eq:rich7} and the count of $L$-rational zeros below.
Components at the boundary can be dropped in these bounds, or common factors supported there can be removed before applying plane Bézout.
On a curve $W$, a polynomial of bidegree $(d',e')$ not vanishing identically has at most $d'A_W+e'B_W$ zeros on the open chart, by restricting the corresponding section to its complete model.

Call $W$ a curve of whole trajectories if the generic trajectory of $W$ is contained in $F$.
Such $W$ is a constant curve of maps in matrix coordinates.
Indeed the coefficient locus defining whole trajectories now has dimension at most one, since all surface factors have been removed.
Each curve component of its extension to $L$ comes from $K$.
The curve count above gives at most $MA_W/(k-2)$ rich maps on $W$.

For any other $W$, let $j$ be the order of $F$ along the trajectory of its generic point.
We have $2\le j\le2d<p$.
We claim
\begin{equation}
j-1\le\lambda_W . \label{eq:rich6}
\end{equation}
Let $\mathfrak p_W$ be the corresponding prime in the coordinate ring over $L$ with $b(X-c)$ inverted.
It contains an $f$ with $\mathcal{D}f\notin\mathfrak p_W$.
Otherwise $\mathcal{D}$ preserves the prime, forcing all derivatives of $F$ into it, contrary to finite $j$.
Evaluation along \eqref{eq:rich4} at the generic point defines a homomorphism from the local ring at $\mathfrak p_W$ to $\kappa(W)[[t]]$, moving the coefficient $X$ to $X+t$.
Every element inverted in the local ring evaluates to a series with nonzero constant term.
Under this homomorphism $f$ has order one, $F$ has order $j$, and $\mathcal{D}F$ has order $j-1$.
It follows that $f^{j-2}$ survives in the local ring modulo $(F,\mathcal{D}F)$, because its order is $j-2$.
A local Artin ring with a nonzero $(j-2)$nd power of an element of its maximal ideal has length at least $j-1$.
This proves \eqref{eq:rich6}, including at components where the original intersection is nonreduced.

Every whole rich trajectory on this $W$ gives a zero of $\mathcal{D}^jF$ over $L$, whereas $\mathcal{D}^jF$ does not vanish at the generic point.
The count is therefore at most
\[
d A_W+(e+2j) B_W .
\]
Different projectivities give different points over $L$.
Summing and using \eqref{eq:rich5}, \eqref{eq:rich6} and $M/k\asymp d$ bounds all the rich maps on the nonsurface factors by $O(de^2)$.
This includes both kinds of curve component.

\subsection{The surface factors}

It remains to bound the rich maps on each surface $\Sigma$ whose lift $H$ is a factor of $P$.
The sum of their parameter degrees $s$ is at most $e$.
Use the polynomial $P_\Sigma$ from the second interpolation.
Over $L$, the proper intersection of $H$ and $P_\Sigma$ again consists of curves in the open chart.
With their new multiplicities, \eqref{eq:rich3} and the same generic slices give
\begin{equation}
\sum_W\lambda_W A_W\le se,\qquad
\sum_W\lambda_W B_W\le 2se+sd. \label{eq:rich7}
\end{equation}
On a component whose generic trajectory lies in $P_\Sigma$, that trajectory already lies in $H$.
The simultaneous coefficient locus has no surface since the two equations have no common factor.
Such a component comes from a constant curve of maps, contributing at most $MA_W/(k-2)$ rich maps.
On any other component let $j$ be the order of $P_\Sigma$ on its generic trajectory.
As before there is a function in $\mathfrak p_W$ of order one along the trajectory.
The two equations $H$ and $P_\Sigma$ restrict along it to zero identically and to order $j$, respectively, so $f^{j-1}$ survives in the local Artin ring.
Thus $j\le\lambda_W$.
Cutting $W$ by the nonzero restriction of $\mathcal{D}^jP_\Sigma$ costs at most $dA_W+(e+2j)B_W$.
By \eqref{eq:rich7} the total cost for this surface is $O(des)$, where $e\le d$ (true for $k\ge4$) absorbs the term $e^2s$.
Summing over the surface factors costs $O(de^2)$.
Every rich graph lies in a factor of the first interpolating polynomial, so this proves Theorem~\ref{thm:rich}, since $de^2\ll M^3/k^5$.

\subsection{The frame of normalized cliques}

Write $(n)_j=n(n-1)\cdots(n-j+1)$, and $(S)_j$ for the set of ordered samples without replacement.
For $r_g=|S\cap gS|$ put $E_j=\sum_g(r_g)_j$.
The increment of $(k)_j$ is $j(k-1)_{j-1}$.
Summation of Theorem~\ref{thm:rich} gives
\[
 E_4\ll n^6,\qquad E_5\ll n^6\log(2n).
\]
The factor $\log(2n)$ comes from $\sum_{k\leq n}k^4/k^5$.

Return to $S=A\cup\{\infty\}$ with $n=|S|$ and $n/\sqrt p\to c>0$.
For $T$ uniform in $(S)_3$, set
\[
 N=|D|=(p-5)/4,\qquad
 v_T=\frac{\mathbf1_{g_T(S\setminus T)}}{\sqrt{n-3}},\qquad
 F=N\EE_T[v_Tv_T^*],\qquad \tau=N^{-1}\Tr .
\]
The count of $D$ follows by expanding $(1+\chi(x))(1+\chi(x-1))$ off $0,1$.
We use $\tau$ for the normalized trace on other spaces as well, with their own dimensions.

\begin{lemma}[Frame estimate]\label{lem:frame}
$\tau(F)=1$ and
\[
 \tau(F^2)=\frac{N(E_5+E_4)}{(n)_3^2(n-3)^2}\ll_c\log p.
\]
Consequently, for any orthogonal projection $E$,
$\EE_T[\|Ev_T\|^2]\leq \sqrt{\tau(F^2)\tau(E)}$.
\end{lemma}
\begin{proof}
The two charts of $T,T'$ have relative map $g=g_{T'}^{-1}g_T$.
By \eqref{eq:switch} a map with three matches preserves the positive triangle product, hence belongs to $\PSL_2$.
Also $n\leq\sqrt p+1\leq2\sqrt p$.
For a fixed $g$ there are $(r_g)_3$ choices, since $T$ must map into $S$ and then $T'=gT$.
Each inner product is $(r_g-3)/(n-3)$.
Expand the trace of the square and use $(r)_3(r-3)^2=(r)_5+(r)_4$.
The remaining assertions follow from the unit lengths and trace Cauchy--Schwarz.
\end{proof}

The effective rank $(\Tr F)^2/\Tr(F^2)$ is therefore $\gg_c p/\log p$.
For a square-field subline all normalized sets coincide and the frame has rank one.
Indeed, a subline with $n$ points has $(n)_3$ stabilizing projectivities, while Theorem~\ref{thm:rich} at $k=n$ would allow only $O(n)$.
The obstruction in the interpolation proof is the requirement $2d<p$ on the degree in the characteristic.
Using only affine changes of variables would also lose something.
The analogous all-set argument would require $\sum_g(r_g)_2(r_g-2)^2\ll n^4\log n$ over affine maps.
For an interval of length $n\asymp\sqrt p$, translations by at most $n/2$ already contribute $\gg n^5$.

\section{The first moment}\label{sec:firstmoment}

\begin{proposition}\label{prop:out}\thmleanfn{\leanfn[1603]{lean/Paley/Spectral/OutlierBound.lean}{Paley.Spectral.OutlierBound.outlier_count_bound}}
Over $\mathbb F_q$ let $X$ be the compression of $U=C/\sqrt q$ to $D$.
For $\sqrt3/2<h\leq1$,
\[
 \rank\mathbf1_{\{|X|\geq h\}}\ll_h q^{1-\delta(h)},\qquad
 \delta(h)=\frac{\operatorname{arcosh}(2h/\sqrt3)}{3\log3}.
\]
\end{proposition}
\begin{proof}
Write $P$ for the coordinate projection onto $D$, $N=(q-5)/4$, $b=\sqrt3/2$ and $M=U(4P-I)$.
For even $m\geq2$ and the eigenvalues $\lambda_j$ of $X$ we have
\[
 \Tr M^m=2\cdot3^{m/2}\sum_{j=1}^N T_m(\lambda_j/b)+2N+6 ,
\]
where $T_m(\cos\theta)=\cos(m\theta)$.
Indeed, pair a unit eigenvector $e$ of eigenvalue $\lambda$ with $(Ue-\lambda e)/\sqrt{1-\lambda^2}$ when $|\lambda|<1$.
The resulting planes are orthogonal and on each $M$ has trace $4\lambda$ and determinant $3$.
For $\lambda=\pm1$ the line contributes $3^m$ instead of $3^m+1$, compensated by one extra dimension in the orthogonal complement, where $M=-U$.

Off $\infty,0,1$, $4P-I$ is the sum of the three nonempty quadratic masks on $\{0,1\}$.
Assign them values $-1,-1,1$ respectively at the three exceptional points.
In each of the $3^m$ terms in the expansion of the trace, replacing a masked projective operator by its affine version padded by zeros changes a contraction by rank at most four and norm at most two.
Telescoping costs at most $8m$ in the trace per word.
By Theorem~\ref{thm:neck} the affine trace is $O(3^m\sqrt q)$.
Consequently
\[
 \sum_j(1+T_m(\lambda_j/b))\ll q+(3\sqrt3)^m\sqrt q.
\]
Each summand is nonnegative and for $|\lambda_j|\geq h$ is at least $\frac12\exp(m\operatorname{arcosh}(h/b))$.
Take the largest even $m\leq\log q/(3\log3)$.
\end{proof}

\begin{theorem}\label{thm:firstmoment}\thmleanfn{\leanfn[22]{lean/Paley/Frozen/Theorems/Bound_c86603_FirstMoment.lean}{Paley.cliqueBound_c86603_firstMoment}}
$c_*\leq\sqrt3/2$.
\end{theorem}
\begin{proof}
Take a sequence realizing $c=c_*>0$.
On $v_T$ the Rayleigh quotient is $(n-4)/\sqrt p=c+o(1)$.
For $E=\mathbf1_{\{|X|\geq h\}}$, Lemma~\ref{lem:frame} and Proposition~\ref{prop:out} give $\tau(FE)=o(1)$.
Since $\|X\|\leq1$, $c+o(1)=\tau(FX)\leq h+\tau(FE)$.
Let $h$ decrease to $\sqrt3/2$.
\end{proof}

\section{The part of the image outside the clique}

For $z\notin S$ put $g_z=\sum_{x\in S}C_{zx}$.
Orthogonality gives
\begin{equation}\label{eq:outside}
 \sum_{z\notin S}g_z^2=n(p-(n-1)^2).
\end{equation}

\begin{lemma}[Mass in a localization]\label{lem:mass}
Assume $n/\sqrt p\to c>0$ and fix $j=a+1\geq3$ marks sampled without replacement from $S$.
Normalize the first three and take the common neighborhood of all the finite marks.
For the restriction $X_T$ of $U$ there and the normalized remaining indicator $v_T$,
\[
 \EE_T[\|X_Tv_T\|^2]\geq c^2+2^{-a}(1-c^2)-o(1).
\]
\end{lemma}
\begin{proof}
The clique rows give $(n-j-1)^2/p$.
By \eqref{eq:switch} an exterior row survives precisely when its signs at all the marks agree, say with common value $\epsilon$.
The probability is
\[
 \frac{((n+g_z)/2)_j+((n-g_z)/2)_j}{(n)_j}
 \geq 2^{1-j}-O_j(1/n)
\]
by discrete convexity of $m\mapsto(m)_j$ on the nonnegative integers.
Its contribution when retained is $(\epsilon g_z-j)^2/(p(n-j))$.
The linear and constant terms cost $O_j(n^{-1/2})$ in total by Cauchy--Schwarz and \eqref{eq:outside}.
The square term gives the assertion.
\end{proof}

\begin{theorem}\label{thm:second}\thmleanfn{\leanfn[22]{lean/Paley/Frozen/Theorems/Bound_c81650_SecondMoment.lean}{Paley.cliqueBound_c81650_secondMoment}}
$c_*\leq\sqrt{2/3}$.
\end{theorem}
\begin{proof}
For $j=3$, the same exceptional projection as before gives
$(1+3c^2)/4\leq\liminf\tau(FX^2)\leq\limsup\tau(FX^2)\leq3/4$.
\end{proof}

\begin{proposition}\label{prop:barrier}
The two moment constraints and the frame estimate alone permit every $0<c<\sqrt{2/3}$ in the limiting law of $X$.
\end{proposition}
\begin{proof}
Restrict the law to a short interval ending at $\sqrt3/2$ and normalize.
Its mean $m$ exceeds $c$ and its second moment exceeds $(1+3c^2)/4$ for a sufficiently short interval.
Mix it with its reflection with weights $(1\pm c/m)/2$.
The new law has mean $c$ and bounded density relative to the original law, hence finite squared density integral.
Writing $g$ for this density, $F_p=g(X)/\tau(g(X))$ satisfies the constraints in the limit since the limiting law gives no mass to any discontinuity of $g$.
\end{proof}

\section{Hanson--Petridis benchmark}\label{sec:hp}

Preparing for the improvements we show below, we present a simple and self-contained proof of the state of the art bound of \cite{HP-2021-SumsetsPaleyClique}.

\begin{theorem}[Hanson and Petridis {\cite{HP-2021-SumsetsPaleyClique}}]\label{thm:hp}\thmleanfn{\leanfn[26]{lean/Paley/Frozen/Theorems/Bound_c70711_HansonPetridis.lean}{Paley.cliqueBound_c70711_hansonPetridis}}
A clique of size $k$ satisfies $k(k-1)\leq(p-1)/2$.
In particular $\omega(G_p)\leq(1+\sqrt{2p-1})/2$ and $c_*\leq1/\sqrt2$.
\end{theorem}
\begin{proof}
Suppose $k\geq2$ and write $d=(p-1)/2$, $P(x)=\prod_{a\in A}(x-a)$ and $w_a=(-1)^{k-1}/P'(a)$.
By Lagrange interpolation $\sum_a w_a(x-a)^j$ is zero for $0\leq j<k-1$ and one for $j=k-1$.
Thus
\[
 R(x)=-1+\sum_{a\in A}w_a(x-a)^{d+k-1}
\]
has degree $d$ and leading coefficient $\binom{d+k-1}{k-1}\ne0$, since $d+k-1<p$ by Proposition~\ref{thm:trivial}.
At $x\in A$ each nonzero difference has $d$th power one.
In the Taylor coefficients through order $k-2$ we can therefore lower each exponent by $d$, even for the zero difference since the remaining exponent is positive.
The order-zero sum cancels $-1$ and the sums at orders $1,\ldots,k-2$ vanish.
Hence $P^{k-1}$ divides $R$, giving $k(k-1)\leq d$.
\end{proof}

To get past this benchmark we will measure how the signs at four clique vertices vary together as seen from a vertex outside the clique.
This information was lost in the convexity step in Lemma~\ref{lem:mass}.

\partpage{Crossing the Hanson--Petridis threshold via amalgamated freeness}{%
The barrier in Proposition~\ref{prop:barrier} shows that the first two moments of the localized adjacency matrix $X$ cannot improve on $\sqrt{2/3} \approx 0.81650$.
In this part we introduce the signed and unsigned quartet operators $B_b$ on the $S_3$ sign representation of the degree-2 localization, prove that their joint law with the projective algebra is governed by freeness with amalgamation over the arcsine variable $s$ at all sublogarithmic scales (Theorem~\ref{thm:mellin}), and certify our first strict improvements on the Hanson--Petridis bound: $c_* < 0.68634297 < 0.68635$ (Theorem~\ref{thm:quartet}) and $c_* < 0.68030$ (Theorem~\ref{thm:linear}).}
\section{Four points and the sign representation}\label{sec:quartet}

For four distinct points put
\[
 V_{ijkl}=\frac1{\sqrt q}\sum_z C_{iz}C_{jz}C_{kz}C_{lz},
 \qquad V(x)=V_{\infty,0,1,x}.
\]
The sum is projective.
In the displayed chart $\sqrt q V(x)=\sum_z\chi(z(z-1)(z-x))$ is the negative of the Frobenius trace of the Legendre curve.
Thus $|V|\leq2$, and \eqref{eq:switch} gives the same bound in every chart.
The switching factor is the product of the four signs at the marked points.
In particular the value on any four clique points is unchanged by normalization at a clique triple.

For distinct $x,y\in D$ define
\[
 B_0(x,y)=\frac1{4\sqrt q}\sum_{\{i,j\}\subset\{\infty,0,1\}} V_{ijxy},
 \qquad B_1(x,y)=C_{xy}B_0(x,y),\qquad B_b=(1-b)B_0+bB_1 .
\]
Use zero diagonals and real $b$.
We also use $V$ for multiplication by $V(x)$.
All these operators commute with the action $R_\pi$ of the six transformations permuting the three marks.
Indeed $x\mapsto1-x$ and $x\mapsto1/x$ preserve $D$ and have constant switching signs there and on the marks.
A useful identity is
\begin{equation}\label{eq:bzero}
 X^2=\frac{N-1}{q}I+B_0-\frac{3}{2q}(J-I).
\end{equation}
For an off-diagonal entry expand the intermediate restriction as $(1+\sum_{i<j}C_{iz}C_{jz})/4$ over the three marks.
Its value at each mark is $1/2$ instead of zero, giving the last correction.
The correction has bounded norm and vanishing normalized moments.
Its expectation on $v_T$ is also $o(1)$, for a different reason, namely $n/q\to0$.

For example take $p=41$ and $S=\{\infty,0,1,2,10\}$.
The nonzero differences among the finite points are, up to sign, $1,2,8,9,10$, all squares.
Omitting one point in the displayed order, the five values of $\sqrt{41}V_{ijkl}$ are $6,6,6,6,-10$, by summing the products of the four signs over the projective line.
Thus the two vertex values in the chart of $\infty,0,1$ are $-10/\sqrt{41},6/\sqrt{41}$ and the three terms in $B_0(2,10)$ are equal.
Equation~\eqref{eq:bzero} gives $(X^2)_{2,10}=18/164-3/82=3/41$.
The three terms and the two vertex values together account for all five faces.

\subsection{A fourth moment outside the clique}

\begin{lemma}\label{lem:mu}
Pass to a subsequence on which the mean $\mu$ of $V_{ijkl}$ on $(S)_4$ converges, writing $\mu$ for the limit.
Then
\[
 H\colonequals \lim\frac{\sum_{z\notin S}g_z^4}{p n^3}=c(\mu-c)\geq0,\qquad
 \lim\EE_T[\langle v_T,B_bv_T\rangle]=\frac{3c\mu}{4}.
\]
\end{lemma}
\begin{proof}
For $n$ signs with sum $g$, the sum of the products over ordered distinct quadruples is $g^4-(6n-8)g^2+3n(n-2)$, by expanding the product of the four elementary factors or by Newton's identities.
On an interior row there are $(n-1)_4$ nonzero products, all one.
Sum first over rows, then divide by $(n)_4\sqrt p$.
By \eqref{eq:outside}, the exterior correction terms are $O(p n^2)$ before division.
This gives the first assertion.
For the second, sample the three marks and two further distinct clique points.
Each summand uses a uniform four of these five points, and $C_{xy}=1$.
The coefficient is $3(n-4)/(4\sqrt p)$.
\end{proof}

\begin{lemma}[Mixed forms]\label{lem:mixed}\thmleanfn{\leanfn[1743]{lean/Paley/Quartet/MixedForms.lean}{Paley.Quartet.mixed_form_decay}}
For $\pi\ne1$ in $S_3$ and $K\in\{I,X,B_0,B_1,V,XV+VX\}$ we have
\[
\EE_T[|\langle Kv_T,R_\pi v_T\rangle|]=o(1).\]
\end{lemma}
\begin{proof}
Pin the pair in one summand of $B_i$ at $\infty,0$, or any pair for $X,I$.
The remaining $m=n-2$ clique points form a set $B$ of nonzero squares.
Fix this pair chart once for each pair.
The third mark $u$ is uniform in $B$.
The return from the normalized chart is the square dilation $x\mapsto ux$, commuting with the pair kernels and moving the vertex weight to a function of $u$.
Before restriction the pair operator is independent of $u$ and has bounded norm.
For the unsigned operator this follows from $U\diag(C_{iz}C_{jz})U$ after removing the diagonal, and for the signed one from the Mellin formula below.
We can drop the restrictions in the form since both supports lie in the restricted set.
Replace the first indicator by the unit indicator of $B$, at a cost $O(m^{-1/2})$.
The other vector $w_u$ is supported on $g_uB$ with entries $O(m^{-1/2})$, where $g_u$ permutes $\infty,0,u$ as $\pi$.
This also covers $XV+VX$ by moving the bounded diagonal to the permuted vector, reversing $\pi$ for one of the two terms.
For $V$ alone use the same argument with $I$.

The squared norm of the covariance $\EE_u[w_uw_u^*]$ is bounded by the trace of its square, at most a constant times
\[
 \EE_{u,w}\left[\left(\frac{|B\cap g_u^{-1}g_w B|}{m}\right)^2\right].
\]
We show that the average over the pins tends to zero.
Fix $\epsilon>0$.
In the original chart only $O_\epsilon(n)$ maps have at least $\epsilon m$ matches, by Theorem~\ref{thm:rich}.
For a three-cycle we can order the pins so $g_u(x)=u^2/(u-x)$.
For $u\ne w$, the slope $(u/w)^2$ and intercept $u-u^2/w$ of $g_u^{-1}g_w$ determine $(u,w)$ up to two choices.
Thus even for fixed pins the rich pairs have probability $O_\epsilon(1/n)$.
For a transposition interchanging the pins, $g_u(x)=u^2/x$, and for one fixing a pin, put the fixed pin at infinity so $g_u(x)=u-x$.
In either case a nonidentity relative map fixes at least one prescribed pin and has at most $2m$ preimages for fixed pins.
A nonidentity projectivity has at most two fixed points, leaving $O(n)$ choices of ordered pins per rich map.
This gives $O_\epsilon(n^3)$ choices out of $(n)_2m^2$.
The identity itself has at most $2m$ preimages per pin pair.
Let $\epsilon\downarrow0$ and apply Cauchy--Schwarz to the fixed first vector and the covariance.
\end{proof}

Let $P$ be the orthogonal projection onto the sign representation, i.e.,
$P=\sum_\pi\sgn(\pi)R_\pi/6$ on $D$.

\begin{proposition}[Forcing]\label{prop:force}\thmleanfn{\leanfn[731]{lean/Paley/Quartet/SpectralForcing.lean}{Paley.Quartet.forcing_eigenvalue_count_ge}}
For real $b,\lambda$ and $\gamma,\eta\geq0$, put
\[
 Y=B_b+\lambda X+\gamma V+\eta(XV+VX).
\]
On the sign space, $Y$ has $\gg p/\log p$ eigenvalues above each fixed
$h<(3/4+2\eta)c^2+(\lambda+\gamma)c$.
\end{proposition}
\begin{proof}
On the clique support $Xv_T=(n-4)v_T/\sqrt p$ pointwise.
Thus the mean form of $Y$ tends to $3c\mu/4+\lambda c+(\gamma+2\eta c)\mu$.
By Lemma~\ref{lem:mixed}, inserting $P$ multiplies this limit and the mean squared norm by $1/6$.
For the spectral projection $E$ above $h$ in that space, $P(Y-hI)\preceq(\|Y\|+|h|)E$.
Now apply Lemma~\ref{lem:frame}.
\end{proof}

\subsection{How many moments suffice?}

\begin{proposition}[Transfer at doubly logarithmic degree]\label{prop:transfer}\thmleanfn{\leanfn[531]{lean/Paley/Spectral/DoublyLogTransfer.lean}{Paley.Spectral.doublyLog_moment_transfer}}
Suppose a Hermitian matrix of dimension comparable to $p$ has the following property: for each fixed $K > 0$, there exist constants $A, C \ge 0$ (which may depend on $K$) such that its normalized $j$th moment differs from that of a probability law on $[l,e]$, $l<e$, by at most
$p^{-1/2}\exp(C(1+j)^A)$ for all $1\leq j\leq K\log\log p$.
Then for each $h>e$ the fraction of eigenvalues above $h$ is $o(1/\log p)$.
\end{proposition}
\begin{proof}
Put $m=(l+e)/2$, $R=(e-l)/2$ and $\theta=\operatorname{arcosh}((h-m)/R)$.
For the largest even $k\leq K\log\log p$ use $T_{k/2}((x-m)/R)^2$.
It is at most one on the interval and at least $\exp(k\theta)/4$ above $h$.
The recurrence bounds its coefficient sum in absolute value by $(2+2(1+|m|)/R)^k$.
Thus its normalized trace is at most $1+p^{-1/2+o(1)}$.
Take $K\theta>1$.
\end{proof}

In the framework of Section~\ref{sec:conv-scales}, the hypothesis of Proposition~\ref{prop:transfer} yields condition~1 of Proposition~\ref{prop:states} at the doubly logarithmic scale $f(p) = \max(1, \log\log p)$ by choosing $K\theta > A$ for each fixed $A > 0$.
Because the clique frame satisfies $\log\tau(F^2) \leq \log\log p + O_c(1)$ by Lemma~\ref{lem:frame}, this is precisely the moderate-convergence scale needed to rule out forced outliers above the limiting model edge.
A fixed matrix amplification causes no difficulty in the trace estimates below, as its indices introduce at most exponentially many terms in the degree.

\section{A deterministic family with a free limiting law}\label{sec:model}

The sign projection is easy to describe in the vertex basis.
The pair operators in \eqref{eq:corner} below are compressions of convolutions on the group of squares, so they are easy to describe in the character basis.
We first find the joint law of their multipliers and then calculate what the projection does to this law.

\subsection{The Mellin transform}

On $Q_q$ use the characters $\psi$ as an orthogonal basis.
For the two extensions $\eta,\eta\chi$ to $\mathbb F_q^\times$ write
\begin{equation}\label{eq:lifts}
 \zeta_J=\zeta_J(\eta)=\frac{J(\eta,\chi)}{\sqrt q},\qquad
 h_0=\frac1q\sum_{t\ne0,1}\eta(t)\chi(1-t)\sum_z\chi(z(z-1)(z-t)),
 \qquad h_1=h_0(\eta\chi).
\end{equation}
Here $J(\eta,\chi)=\sum_{t\ne0}\eta(t)\chi(1-t)$.
For nontrivial $\psi$ the formula $J(\eta,\chi)=G(\eta)G(\chi)/G(\eta\chi)$, with Gauss sums for a common nontrivial additive character, gives
$\zeta_J(\eta)\zeta_J(\eta\chi)=G(\chi)^2/q=1$.
Both phases have modulus one.
For any kernel $K$ on the full torus we have
\[
 \sum_{t\in Q_q} K(t)\psi(t)
 =\tfrac12\sum_{t\ne0}K(t)(\eta(t)+(\eta\chi)(t)).
\]
Taking $K(t)=\chi(1-t)/\sqrt q$ gives $s_\psi=\Re\zeta_J$ for the compression of $C/\sqrt q$ to $Q_q$.
For $x,y\in Q_q$, $x\ne y$, substitution of $z=yu$ gives
\[
 \frac{C_{xy}}{\sqrt q}V_{\infty,0,x,y}
 =\frac{\chi(1-t)}q\sum_u\chi(u(u-1)(u-t)),\qquad t=x/y .
\]
The right side also gives the prescribed zero diagonal.
Thus the signed pair operator has multiplier $h=(h_0+h_1)/2$.
The two full kernels are invariant under inversion (in the second, use $u\mapsto u/t$), so either convention for the Mellin transform gives the same answer.
We call $\eta$ admissible if $\eta^4\ne1$, precisely when $\psi\ne\psi^{-1}$.

\subsection{Why the multipliers have semicircle laws}\label{sec:mellinbg}

There are two group actions in this calculation.
The first is the usual monodromy of the Legendre family as $t$ varies.
For $t\ne0,1$ the number of points of $y^2=u(u-1)(u-t)$, including the point at infinity, is $q+1+\sqrt q V(t)$.
Thus its first cohomology has trace $-\sqrt q V(t)$ and weight one.
Twisting by $\mathcal L_\chi(1-t)$ gives Katz's $\mathrm{TwLeg}$.
At $1$ its inertia is a single size-two block with eigenvalue $-1$, so the middle extension has trace zero there.
Consequently the perverse sheaf
\[
 N=\mathrm{TwLeg}(1)[1]\quad\text{on }\mathbb G_m
\]
has trace $\chi(1-t)V(t)/\sqrt q$ off $1$.
The shift cancels the minus sign and the Tate twist $(1)$ divides by $q$.
This identifies $h_0$ with the Mellin sum of $N$ and $h_1$ with that of $N'=N\otimes\mathcal L_\chi$.
Even for exceptional $\eta$ both sums have modulus at most two by Lemma~\ref{lem:curve} on the thrice punctured line, applied before shifting and twisting by $(1)$.
Indeed the rank-two Legendre sheaf remains geometrically irreducible after a rank-one twist \cite[Ch.~15]{Katz-2012-ConvolutionEquidistribution}.

The second group governs variation in $\eta$.
We recall Katz's construction \cite[Chs.~1--3, 7]{Katz-2012-ConvolutionEquidistribution}.
Convolution on $\mathbb G_m$ becomes multiplication under Mellin transform.
The sheaf counterpart uses \emph{multiplicative} middle convolution, the image from convolution with compact supports to convolution without supports.
In the category of perverse sheaves with no geometric Kummer constituents, this plays the role of tensor product, with the point mass at $1$ as unit.
A choice of fiber functor takes these operations to tensor product of vector spaces and the scalar field.
The group of tensor automorphisms of the functor on the category generated by our objects is the convolution group.
Working over the algebraic closure gives its geometric version.
In particular, the dimension of a representation here is $\chi_c(\mathbb G_m,N)$ for the corresponding object $N$, which can differ from its generic rank.

For a good twist $\eta$, meaning extension by zero agrees with derived direct image at $0,\infty$ after twisting, the fiber is
$H_c^0(\mathbb G_m,N\otimes\mathcal L_\eta)$.
The shift accounts for the degree zero.
Its Frobenius trace is the Mellin sum.
In our example the two endpoint blocks of $\mathrm{TwLeg}$ are unipotent, so only the trivial twist is bad for $N$ and only $\chi$ for $N'$.
The Jacobi object $\mathcal L_\chi(1-t)(1/2)[1]$ with middle extension at $1$ has possible bad twists $1,\chi$ as well, where $(1/2)$ means scaling Frobenius by $q^{-1/2}$.
Admissibility removes at most two more characters.
When the two convolution groups agree, Katz's estimate compares averages of irreducible characters of Frobenius with Haar averages on a maximal compact subgroup.
For $\mathrm{SU}(2)$ the eigenvalues are $\exp(\pm i\theta)$ with angle density $(2/\pi)\sin^2\theta$ on $[0,\pi]$.
Hence the trace $2\cos\theta$ has the standard semicircle law, and the trace of the $m$th symmetric power is $U_m(\cos\theta)$.
For the circle the real part of a Haar phase has the arcsine law.
These are the two measures in Theorem~\ref{thm:pure}.

\begin{lemma}[Mellin marginal]\label{lem:marginal}\thmleanfn{\leanfn[24]{lean/Paley/Frozen/Theorems/MellinMarginal.lean}{Paley.mellin_marginal}}
For integers $m,n\geq0$ and $j\in\ZZ$ not all zero, the mean of $U_m(h_0/2)U_n(h_1/2)\zeta_J^j$ over admissible $\eta$ of $\mathbb F_q^\times$, when nonempty, is
\[
 O\left((m+1)(n+1)(1+|j|+m(m+2)+n(n+2))/\sqrt q\right).
\]
Here $U_m(\cos t)=\sin((m+1)t)/\sin t$.
\end{lemma}
\begin{proof}
Use the twisted Legendre object $\mathrm{TwLeg}(1)[1]$, its quadratic twist, and the shifted half-twisted Kummer sheaf of $1-t$.
The first two have joint geometric and arithmetic convolution group $\mathrm{SL}_2^2$ by \cite[Theorems 15.1--15.2]{Katz-2012-ConvolutionEquidistribution}.
The last has Mellin dimension one, infinite monodromy by Theorem 6.4 there, and trace $-\zeta_J$.
The product group follows since $\mathrm{SL}_2^2$ has no nontrivial abelian quotient.
The indicated character is irreducible and nontrivial, up to the constant sign $(-1)^j$ from the shift.
The additional deletions change its mean by $O((m+1)(n+1)/q)$.
The rank calculation in Appendix~\ref{app:arithmetic} gives the uniformity in the field.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pure}]
Expand the polynomial in the two $U$ bases and powers of the Jacobi phase.
Only the constant survives integration against the product Haar law.
Deleting the bounded number of exceptional indices costs $O_f(q^{-1})$ by boundedness.
\end{proof}

\subsection{Freeness over a common variable}\label{sec:freebg}

We describe the probability space we will use to model the compression.
For the scalar theory see \cite{NicaSpeicher-2006} and for conditional moments see \cite{Speicher-1998-FreeProductAmalgamation}.
A tracial law assigns to each word in bounded operators and their adjoints its trace $\tau$, normalized by $\tau(1)=1$.
In finite dimensions $\tau=\Tr/\dim$.
We use the reduced realization of a limiting law, acting by left multiplication on the completion of polynomials for the inner product $\tau(a^*b)$ after quotienting out null vectors.
Uniform operator bounds for approximating matrices pass to this realization by testing $\tau(b^*a^*ab)$.
The trace is faithful on the von Neumann algebra generated there, since right multiples of the identity vector are dense and right multiplication commutes with the left action.
For a projection $P$ of positive trace we use the normalized corner trace $\tau_P(a)=\tau(a)/\tau(P)$ on $P\mathcal A P$, where $\mathcal A$ denotes the ambient algebra.
In particular the support of the law of a self-adjoint element is its spectrum.
Indeed any nonzero spectral projection has positive trace.

Suppose two such algebras share the algebra $\mathcal B$ of bounded measurable functions of a self-adjoint $s$, with the same law for $s$.
Conditional expectation $E_s$ onto $\mathcal B$ is orthogonal projection in trace $L^2$.
Equivalently,
\[
 \tau(bE_s a)=\tau(ba)\quad (b\in\mathcal B).
\]
For $0\le a\le M$ this identity against indicators gives $0\le E_s a\le M$.
Testing against arbitrary $b$ and using traciality gives $E_s(b_1ab_2)=b_1(E_s a)b_2$ for $b_i\in\mathcal B$.
A word is centered if $E_s a=0$.
In the reduced free product over $\mathcal B$, also called the amalgamated free product,
\[
 E_s(a_1\cdots a_m)=0
\]
whenever the $a_i$ are centered and successive factors come from different algebras.
This determines every mixed moment by expanding $a=(a-E_s a)+E_s a$ and absorbing functions of $s$ into their neighbors.
Taking $\mathcal B=\CC$ gives ordinary freeness.
In that case the trace Hilbert space consists of the identity vector (the vacuum) and the mutually orthogonal tensor products of the centered spaces in alternating order.
Indeed, in the inner product of two such words one centers the product of their first letters and iterates on the scalar term.
This description will be useful in Section~\ref{sec:vertex}.

Here $\mathcal B$ carries the arcsine law of $s$.
On one side we have the deterministic operators $P,s$, and on the other the commutative algebra of $s$ and the two independent semicircles in Theorem~\ref{thm:pure}, restricted to functions symmetric in the semicircles.
Expectation on the latter side just integrates out the semicircles.
On the former side we must retain the dependence of $P$ on $s$ even in computing moments involving only one more variable $h$.

\subsection{The deterministic conditional expectation}

The sine space consists of functions on $Q_q$ odd under inversion.
Its basis is indexed by inverse pairs of distinct characters.
We continue to use $P$ for the sign projection in this space, extending functions on $D$ by zero.
Its asymptotic trace is $1/6$ since the nonidentity permutations fix at most two points and $|D|\sim q/4$.
In this paragraph use $d_0(x)=\chi(x)$, $d_1(x)=\chi(1-x)$ with \emph{both} values set to $+1$ at the three marks.
Write $Q_+=(1+d_0)/2$, $D_+=(1+d_0)(1+d_1)/4$.
For $r(x)=1-x$ and $j(x)=1/x$, conjugation by $r$ swaps the masks and fixes $U$, while $j$ sends $(d_0,d_1,U)$ to $(d_0,d_0d_1,d_0Ud_0)$.
On the sine space,
\[
 s=Q_+UQ_+,\qquad P=D_+\frac16\sum_g\sgn(g)R_g .
\]
The two extra rows in the first formula have zero sum against odd functions.
The orbit of the three marks has no sign component in the second.

\begin{lemma}[Word rule]\label{lem:rule}
Expand a word $w(P,s)$ by these formulas, move permutations to the right, and reduce $U^2=1$ and products in the mask group.
In each term $uR_g$ keep only $g=1,j$ and words $u$ with no mask involving $d_1$.
Replace such a term by $\sgn(g)T_m(s)$, where $m$ counts the copies of $U$.
The polynomial $E_s w$ so obtained viewed as a diagonal operator approximates $w(P,s)$ in the sine basis up to an entrywise error $O(C^{|w|}/\sqrt q)$, including off-diagonal entries.
\end{lemma}
\begin{proof}
For the retained words use $Q_+U(d_0U)^{m-1}Q_+=T_m(s)$ on the sine space, by compressing the sum of the $m$th powers of $d_0U$ and its inverse and dividing by two.
On odd vectors inversion acts by $-1$.
For a discarded term move $R_g$ to the left, conjugating the reduced word.
The interior masks still alternate with conference steps since the two copies of any conjugating mask cancel across an interior mask.
For $g=1,j$ this preserves the subgroup generated by $d_0,U$.
A unit sine vector extended by zero is a combination of the four characters $\eta,\eta\chi,\eta^{-1},\eta^{-1}\chi$, with coefficients $O(q^{-1/2})$ when the characters have modulus one.
Both $d_0$ and $U$ carry a nonquadratic character $\lambda$ to $\chi\lambda$ up to a unit scalar, by the Jacobi sum formula for $U$.
They give zero at the two poles.

Consider the first mask involving $d_1$ in order of application.
If no such mask occurs, the two endpoint pairs $\{0,\infty\}$ and $g^{-1}\{0,\infty\}$ differ and a nonquadratic character survives in the pairing.
If the mask is the last operation, there is a sign at $1$ and nonquadratic characters at both poles.
Either the pairs differ or the sign at $1$ survives.
Lemma~\ref{lem:curve} bounds each normalized pairing by $O(q^{-1/2})$.

Otherwise the input to the next convolution has inertia characters $\rho,\chi,(\rho\chi)^{-1}$ at $0,1,\infty$, with $\rho$ nonquadratic.
The first rank is therefore $1+1-0=2$.
The rank induction of Section~\ref{sec:weak} still applies to the distinguished and opposite blocks, since all other eigenvalues are multiplied by $-1$ and stay outside $\{\pm1\}$.
Each interior mask switches two marks.
The final rank is at least two and at most $2^m$, so twisting by the permuted endpoint character leaves a geometrically irreducible sheaf with no constant quotient.
The arithmetic trace comparison in Section~\ref{sec:weak} costs $O(r/\sqrt q)$ in Euclidean norm per step of input rank $r$ after the sine normalization.
At the first collision the nonquadratic character at zero survives any quadratic twist, and later collisions use irreducibility.
Lemma~\ref{lem:curve} at the final pairing and the exponential number of terms give the assertion.
\end{proof}

Averaging conjugates of a single pair over the permutations gives on the sign corner
\begin{equation}\label{eq:corner}
 X=PsP,\qquad B_b=\tfrac34P\big((1-b)(T_2(s)+1/q)+bh\big)P.
\end{equation}
Indeed the unsigned pair matrix on the square chart is obtained by summing over squares minus nonsquares between two conference steps.
This gives $2s^2-I$ up to the constant rows at the two marks, which annihilate odd vectors, and deleting its diagonal adds $1/q$.
All three pair compressions agree on the sign representation.

For clarity this rule defines a genuine conditional expectation in a tracial model.
Indeed the diagonal estimate and Theorem~\ref{thm:pure} give limits of all the traces of $b(s)w(P,s)$ for polynomial $b$, namely
\[
 \lim_q\tau_q(b(s)w(P,s))=\int_{-1}^1 b(t)(E_s w)(t)\,\frac{dt}{\pi\sqrt{1-t^2}} .
\]
An inverse pair contributes one sine vector, and the two elements give the same $s$.
These limits are positive on squares, with $P$ a projection and $s$ a contraction.
The reduced realization above therefore applies, and density of the polynomials in arcsine $L^2$ identifies the conditional expectation.
For instance the identity and inversion terms in $P$ both survive with positive sign, and averaging $D_+$ over $d_1$ gives $Q_+/2$.
Thus $E_sP=1/6$.
With $h=(h_0+h_1)/2$ one has $E_s h=0$, $E_s(h^2)=1/2$, and freeness gives
\[
 E_s(hPh)=E_s(h(P-1/6)h)+\tfrac16 E_s(h^2)=1/12 .
\]
The two semicircles themselves commute, so that, for instance, the integral of $h_0h_1h_0h_1$ is one.

\begin{theorem}[Amalgamated moment comparison]\label{thm:mellin}
On the sine space take $P,s$ and any fixed finite list of polynomial multipliers $f(h_0,h_1)$ symmetric in the two lifts.
Form a model with the arcsine base generated by $s$, deterministic conditional law of Lemma~\ref{lem:rule} and a commuting pair of independent standard semicircles independent of $s$.
Amalgamate the two algebras freely over the base with their trace-preserving conditional expectations.
For any fixed noncommutative polynomial $Q$, all $k\geq1$, and odd prime powers $q\equiv1\Mod{4}$ with nonempty sine space,
\[
 |\tau_q(Q^k)-\tau_{\rm mod}(Q^k)|\leq C_Q^k/\sqrt q .
\]
The same holds for compressed polynomials with normalized trace in a nonzero sign corner.
For self-adjoint $Q$ only $O_{Q,\epsilon}(q^{1-\delta})$ eigenvalues lie at distance at least $\epsilon$ from the model support, for some $\delta>0$.
\end{theorem}

The symmetry condition applies at each multiplier separately, since there is no preferred labeling across an intervening projection.

\begin{lemma}[Centered paths]\label{lem:center}
A cyclically alternating product of conditionally centered deterministic words and centered signed characters has normalized trace $O(C^{1+L}/\sqrt q)$, where $L$ counts the letters and the total character degrees.
\end{lemma}
The arithmetic proof is given in Appendix~\ref{app:arithmetic}.
Centering deletes precisely the paths retained by Lemma~\ref{lem:rule}.
It matters here that a change of marks between two Mellin characters can move the whole pair of poles.

\begin{proof}[Proof of Theorem~\ref{thm:mellin}]
Use $T_j(s)$ as base elements and words in these and $P$ on the deterministic side.
On the other side use $T_j(s)$ times
\[
 \frac{U_a(h_0/2)U_b(h_1/2)+U_b(h_0/2)U_a(h_1/2)}{2(a+1)(b+1)} .
\]
Within each algebra, multiplication and conditional expectation expand with absolute coefficient sum at most one without increasing total degree.
For the characters this follows from $U_aU_b=\sum_{i=0}^{\min(a,b)}U_{a+b-2i}$ evaluated at $1$ for the normalization.
For the deterministic terms use the lift of $T_j$ in Lemma~\ref{lem:rule}.
The model trace of a centered alternating product is zero by the definition of amalgamated freeness \cite{Speicher-1998-FreeProductAmalgamation}.

Here is the bookkeeping that keeps the cost exponential.
Split $r$ factors into means and centered terms once, at cost $2^r$.
Absorb any base factors into neighbors using bimodularity.
When two centered terms from the same side meet, expand their product into the centered parts of $ab,(E_sa)b,a(E_sb)$ with signs $+,-,-$, and the two base terms $E_s(ab),-(E_sa)(E_sb)$.
The number of factors drops, at cost at most five.
Repeat cyclically until only a marginal or a centered alternating word remains.
Lemmas~\ref{lem:marginal}, \ref{lem:rule}, and~\ref{lem:center} then give the estimate since both $r$ and $L$ are $O_Q(k)$.
The corner trace divides by $1/6+O(1/q)$.
For the outliers choose a real polynomial uniformly small on the model support and greater than one on the exceptional compact set, using the common norm bound.
Take an even power of order $\epsilon'\log q$ for sufficiently small $\epsilon'>0$ and apply the estimate.
\end{proof}

\begin{remark}[Deterministic freeness and arithmetic convolution]
In free probability, deterministic instances of asymptotic freeness without random conjugations are scarce \cite{Farrell-2011-RestrictionsDFTMatrices,CVE-2012-PartialFreenessRandomMatrices,AF-2014-AsymptoticallyLiberatingSequences,ACDGM-2021-FreenessOverDiagonal}, and \cite[\S 6.4]{vanHandel-2025-StrongConvergencePhenomenon} notes that no deterministic instance of strong convergence is known.
On the arithmetic-geometry side, \cite{Katz-2012-ConvolutionEquidistribution} and \cite{FFK-2021-ArithmeticFourierTransformsFiniteFields} establish equidistribution for multiplicative convolution alone.
Theorem~\ref{thm:mellin} (and its extension to the vertex potential in Theorem~\ref{thm:open}) mixes multiplicative convolution with the additive involution $U$ and the map $x \mapsto 1-x$, establishing all-orders amalgamated freeness with an exponential error $C_Q^k/\sqrt q$ that yields moderate convergence at every sublogarithmic scale $f(q) = o(\log q)$.
\end{remark}

\section{The first strict improvement}\label{sec:first}

Use $E_s$ for conditional expectation on the \emph{ambient} model, even when the argument is extended by zero from the sign corner.
Write $G_\nu(x)=\int(x-t)^{-1}\,d\nu(t)$.
Let $R$ be the free cumulant series of $\beta h$, $\beta=3b/4$, with convention $R(t)=G_{\beta h}^{-1}(t)-1/t$ near zero, where we index $G$ by a variable as well as its law.

We will bound the right endpoint of a law by constructing a supersolution for its Cauchy transform.
Here we recall the series calculation behind this test.
The free cumulants of a bounded self-adjoint $Y$ are defined recursively by
\[
 m_n=\tau(Y^n)=\sum_{\pi\in\mathrm{NC}(n)}\prod_{B\in\pi}\kappa_{|B|}(Y).
\]
A partition is noncrossing if there are no $i<j<k<l$ with $i,k$ in one block and $j,l$ in a different block.
Fixing the block containing $1$ leaves one independent interval after each of its members.
Thus with $M(t)=\sum_{n\ge0}m_nt^n$ and $R_Y(t)=\sum_{j\ge1}\kappa_j(Y)t^{j-1}$ we have
\[
 M(t)=1+tM(t)R_Y(tM(t)).
\]
Since $G_Y(x)=M(1/x)/x$, inversion at infinity gives the convention above.
In the conditional version, blocks are evaluated from the inside out, inserting the value of each intervening interval in the enclosing block.
Mixed cumulants of free factors vanish \cite{Speicher-1998-FreeProductAmalgamation}.
For $Y=\beta h$, which commutes with $\mathcal B$ and has constant conditional moments, a block with intervening base values $b_1,\ldots,b_{j-1}$ evaluates to $\kappa_j(Y)b_1\cdots b_{j-1}$ by the same recursion.

\begin{lemma}[Resolvent test]\label{lem:edge}\thmleanfn{\leanfn[577]{lean/Paley/Quartet/ResolventEdge.lean}{Paley.Quartet.quartet_rTransform_lt_d_all}}
Let $A$ be deterministic and self-adjoint in the corner.
Suppose $d(s)$ is real, $A_0=zP-A-PdP\succ0$ on the corner and $g_*=E_s[A_0^{-1}]$ lies uniformly inside the positive convergence interval of $R$.
If $R(g_*)<d$ with a uniform gap then $A+\beta PhP$ has upper edge at most $z$.
\end{lemma}
\begin{proof}
The cumulants of $h$ are nonnegative.
Indeed the moments count pairings in two colors with no crossing within either color, weighted by $2^{-k}$ at degree $k$.
Decompose each pairing according to its least noncrossing coarsening.
The blocks with one-block coarsening count the cumulants.
Consequently $R$ is increasing and convex on the positive interval, and by summing the moment expansion with nonnegative coefficients it converges at $G_{\beta h}(x)$ for $x>2|\beta|$.

For large real $w$ set $D=(wP-A)^{-1}_P$ and $H=(wP-A-\beta PhP)^{-1}_P$, with inverses in the corner extended by zero.
Expand $H=D+D(\beta h)D+\cdots$ and take conditional expectation onto the deterministic factor.
Write $K$ for this expectation and $g=E_s K=E_s H$.
In the expansion the block containing the first $\beta h$ has, say, $j$ members.
Each of its $j-1$ gaps sums to $g$ by freeness over $\mathcal B$, and the unrestricted suffix sums to $K$.
Thus $K=D+DR(g)K$, first as series at infinity and then by convergence there.
Solving in the corner gives
\[
 g=F_w(g)=E_s[(wP-A-PR(g)P)^{-1}_P].
\]
For $w\geq z$, $F_w$ is increasing and order convex on $[0,g_*]$ by operator convexity of inversion.
The image of the upper endpoint is strictly below it with a uniform gap, by inverse order and $E_sP=1/6$.
Monotone iteration from zero gives a least fixed point $g$.
Indeed the iterates increase to a strong limit, the inverses have a common positive lower bound on their denominators, and conditional expectation preserves bounded increasing limits.
At any such point the positive derivative satisfies
\[
 DF_w(g)(g_*-g)\leq F_w(g_*)-g\leq g_*-g-\epsilon .
\]
Put $h_*=g_*-g\ge\epsilon$.
The derivative is a positive map on the commutative base, so
$|DF_w(g)u|\le DF_w(g)|u|\le\|u/h_*\|_\infty(h_*-\epsilon)$.
It contracts in the weighted complex $L^\infty$ norm, giving invertibility of $I-DF_w(g)$.
For another fixed point $g'\ge g$ put $\theta=\|(g'-g)/h_*\|_\infty$.
Monotonicity and convexity give $g'\le F_w(g+\theta h_*)\le g+\theta(h_*-\epsilon)$, forcing $\theta=0$.
The fixed point is uniformly separated from both endpoints locally in $w$, since $F_w(0)$ is bounded below by a positive multiple of $E_sP$.
The local solutions given by the analytic implicit function theorem stay in the order interval on the real line and agree there by uniqueness.
They continue the solution from infinity to a complex neighborhood of the whole ray.
The scalar Cauchy transform $6\tau_s(g)$ is real on the ray, so Stieltjes inversion gives the conclusion.
\end{proof}

\begin{lemma}[A quadratic majorant]\label{lem:quadratic}\thmleanfn{\leanfn[467]{lean/Paley/Tree/FourInvolutions.lean}{Paley.Tree.quadraticMajorant_branch_eq}}
Take $A=(1-b)(X^2-P/4)$, $d=u+vT_2(s)$, $z=w+u$, $a=1-b+4v/3>0$ and $w>a/2$.
Then
\[
 r=\sqrt{1/4+w/a},\qquad y=(4r+\sqrt{4r^2-3})/3,\qquad
 g_*(s)=\frac{y}{3ar(y^2-s^2)} .
\]
\end{lemma}
\begin{proof}
By \eqref{eq:corner} the precision is $a(r^2P-X^2)$.
In the tree realization proved in Lemma~\ref{lem:tree}, $X$ is adjacency divided by four.
Eliminating branches off a two-color line at spectral parameter $r$ gives branch diagonal $t=(r-3t/16)^{-1}$, with the smaller root chosen at infinity.
The line precision has symbol $r-t/8-s/2=(y-s)/2$.
Multiply its reciprocal by $1/6$ for the ambient expectation.
Use partial fractions at $r$ and $-r$.
\end{proof}

\begin{theorem}\label{thm:quartet}\thmleanfn{\leanfn[19]{lean/Paley/Frozen/Theorems/Bound_c68634297_Quartet.lean}{Paley.cliqueBound_c68634297_quartet}}
$c_*\leq\sqrt{4(0.35330)/3}<0.68634297<0.68635$.
\end{theorem}
\begin{proof}
Use the exact values
\[
 (b,w,u,v)=(3541/6250,0.273776,0.079524,0.028936).
\]
The function $R(g_*(\sqrt t))$ is increasing and convex, while $d(\sqrt t)$ is affine.
Here is the entire scalar test at $t=0,1$.
Use the respective upper bounds $g=0.552363839,1.122249618$ from rounding the square roots down to multiples of $10^{-12}$ and the result up to multiples of $10^{-9}$.
This rounds upward since $y/(r(y^2-t))$ decreases in both arguments for $r>0,y>1$.
Set $x=1/g+d(\sqrt t)$ and $r_0=(2\beta/x)^2<1$.
For $\mathrm{Cat}_j=\binom{2j}j/(j+1)$ put
\[
 a_j=\frac{(\beta/2)^{2j}}{x^{2j+1}}
 \sum_{i=0}^j\binom{2j}{2i}\mathrm{Cat}_i\mathrm{Cat}_{j-i}.
\]
Direct rational substitution gives $g-\sum_{j=0}^{64}a_j-a_{64}r_0/(1-r_0)>10^{-6}$ at both endpoints.
The support bound on $\beta h$ makes this a lower bound for $g-G_{\beta h}(x)$.
Also $2\beta g<1$, and $G_{\beta h}(2\beta+)\geq1/(2\beta)$ by symmetry.
Thus inverse monotonicity gives $R(g)<d(\sqrt t)$, as required.
Lemma~\ref{lem:edge} gives edge at most $w+u=0.35330$.
The scalar $1/q$ correction in \eqref{eq:corner} costs $O(jC^j/q)$ in moment $j$ by telescoping.
Theorem~\ref{thm:mellin} and Proposition~\ref{prop:transfer} contradict Proposition~\ref{prop:force} if $3c^2/4>w+u$.
\end{proof}

\section{Restoring the linear term}\label{sec:linear}

The observable $B_0$ effectively squares $X$.
Restoring a small multiple of $X$ distinguishes the two ends of its spectrum.

\begin{lemma}[Four involutions]\label{lem:tree}
Let $u_0,\ldots,u_3$ be the right regular generators of the free product of four groups of order two.
Write $\tau_{\rm tree}$ for the vector state at the empty word and $\tau_s$ for integration against the arcsine law.
In the normalized sign corner the joint law of the deterministic compressions $Pf(s)P$ is that of
\[
 L_f=\frac16\sum_{i<j}f((u_i+u_j)/2).
\]
For $A=zI-L_f\succ0$, the corresponding conditional inverse is characterized by
\[
 \tau_s(a(s)g_*(s))=\tfrac16\tau_{\rm tree}(a((u_0+u_1)/2)A^{-1})
\]
for every polynomial $a$.
\end{lemma}
\begin{proof}
Label the four masks $v=1,d_0,d_1,d_0d_1$.
The four involutions $vUv$ are permuted by the masks and changes of marks.
Averaging over this action sends the chosen unordered pair to each of the six pairs equally often.
The chosen pair $U,d_0Ud_0$ has average restricting to $s$ on the positive $d_0$ space.
The average commutes with the sign projection, proving the compression identity.
Every nonempty reduced product has a nontrivial mask between successive conference letters.
Apply the word rule after expanding the sign projection and the end masks.
Surviving terms have positive Chebyshev degree and hence zero arcsine mean.
This gives the regular trace on the invariant averages.
The inverse identity follows by polynomial approximation, symmetry of the six pairs and the ambient trace of $P$.
\end{proof}

\begin{lemma}[Finite branch test]\label{lem:branch}\thmleanfn{\leanfn[308]{lean/Paley/Tree/BranchTest.lean}{Paley.Tree.branch_depth_induction}}
For $f=\sum_{j=0}^m f_jT_j$, $m\geq2$, the kernel of $A=zI-L_f$ is $z-f_0$ at the identity, $-f_1/4$ on edges and $-f_j/12$ on alternating two-color paths of lengths $2\leq j\leq m$, zero elsewhere.
Cut a branch at its incoming edge of color $i$.
Retain its root and the three paths of lengths through $m-1$ beginning with $j\ne i$ and alternating $j,i$.
Call this set $C_i$.
Suppose a symmetric form $K$ on the $1+3(m-1)$ retained coordinates and $\delta>0$ pass the following tests.
\begin{enumerate}
\item On the root and its three children's retained sets use diagonal blocks $z-f_0-\delta,K,K,K$ and the original cross entries of $A$.
This matrix dominates $K$ placed on the parent retained set, using the corresponding color permutations.
\item Along the line of colors $0,1$ take representatives $1,u_0$ per period translated on the left by $(u_0u_1)^k$ and their four attached retained sets.
Keep the original entries except for $K+\delta I$ within each attached set.
Denote the Fourier matrix with translation phase $\exp(2i\phi)$ by $J(\phi)$.
For $\psi=(1,\exp(i\phi),0,\ldots,0)^\top$ require uniformly
\[
 \begin{pmatrix}J(\phi)&\psi\\\psi^*&12g^\sharp(\cos\phi)\end{pmatrix}\succ0
 \qquad (0\leq\phi\leq\pi).
\]
\end{enumerate}
Then $A\succ0$ and $g_*\leq g^\sharp$.
\end{lemma}
\begin{proof}
The Chebyshev recurrence gives half the sum of the two alternating words in a pair.
Any path crossing the cut uses its incoming color and at most one other, proving the separator claim.
For a finitely supported vector, bound each branch form below by $\delta I$ plus $K$ on its retained coordinates.
Below the support both sides vanish, irrespective of the sign of $K$.
For the induction step subtract $\delta I$ at every vertex.
The three child bounds and the unchanged cross terms give exactly the matrix in the first test, since all endpoints of paths crossing a cut are retained.
This proves the bound up to the root and hence by density on the infinite branch.

Apply this bound to the branches attached to the line.
The resulting lower bound for $A$ has fibers $J(\phi)$ and a direct summand $\delta I$ on the discarded coordinates.
It is uniformly positive by compactness, so its inverse bounds $A^{-1}$ from above.
To test against a continuous $a\ge0$ in Lemma~\ref{lem:tree}, insert $a^{1/2}$ on both sides of this inverse inequality.
The vectors obtained by applying $a^{1/2}((u_0+u_1)/2)$ to either period representative are supported on the line.
The two diagonal tests for $A^{-1}$ agree by left translation, so we may average them.
On the line the Fourier matrix of $(u_0+u_1)/2$ is
\[
 \tfrac12\begin{pmatrix}0&1+\exp(-2i\phi)\\1+\exp(2i\phi)&0\end{pmatrix}.
\]
The vectors $\psi(\phi)/\sqrt2$ and $\psi(\phi+\pi)/\sqrt2$ diagonalize it, with eigenvalues $\cos\phi$ and $-\cos\phi$.
Write $b(\phi)=\psi(\phi)^*J(\phi)^{-1}\psi(\phi)$.
Plancherel's identity gives
\[
 \tau_s(a g_*)\le\frac1{24}\int_0^\pi
 \big(a(\cos\phi)b(\phi)+a(-\cos\phi)b(\phi+\pi)\big)\,\frac{d\phi}{\pi}.
\]
Here $1/24$ includes the ambient $1/6$, the average over the period and the eigenvector normalization.
The terms have equal integrals by $\phi\mapsto\pi-\phi$ and reality of the kernel.
The Schur complement gives $b(\phi)\le12g^\sharp(\cos\phi)$, proving the desired inequality almost everywhere for the arcsine law.
\end{proof}

This finite-depth separator recursion plays for us the role of an effective one-sided certificate for operator-valued analytic subordination~\cite{Speicher-1998-FreeProductAmalgamation,BMS-2017-AnalyticSubordination} and resolvents on trees of finite cone type~\cite{KLW-2013-TreesFiniteConeType}.

\begin{theorem}\label{thm:linear}\thmleanfn{\leanfn[19]{lean/Paley/Frozen/Theorems/Bound_c68030_Linear.lean}{Paley.cliqueBound_c68030_linear}}
$c_*<0.68030$.
\end{theorem}
\begin{proof}
Take $b=0.572792982099$, $\lambda=0.007389505918$, $z=0.35211$.
Use $f=3(1-b)T_2/4+\lambda T_1+d$ with the kernel-checked degree-twenty polynomial and branch matrix.\leanfilefntwo{lean/Paley/FreeProb/Row6FromOpenWordOnly.lean}{lean/Paley/Tree/ConcreteBranchWiring.lean}
 The two tests of Lemma~\ref{lem:branch} and $R(g^\sharp)<d$ hold on both halves of $[0,\pi]$, by the rational test of Appendix~\ref{app:verify}.
Lemma~\ref{lem:edge} bounds the edge by $z$, whereas $3c^2/4+\lambda c-z>0.00002314$ at $c=0.68030$.
Use the transfer and forcing propositions as before.
\end{proof}

\begin{proposition}[Limitation of one compression]\label{prop:separate}
Let $K$ be the compact joint support of the commuting symbols.
For a fixed projection $P$ and a nonempty feasible set, suppose the only information on a candidate probability law on $K$ consists of finitely many affine constraints on integrals of functions $f_i\in C(K,\RR)$.
If a continuous test $f$ separates the feasible laws strictly from the upper edge of $PfP$, a linear combination of the $f_i$ does so too.
\end{proposition}
\begin{proof}
Restrict all states of the corner to the symbols by $f\mapsto\rho(PfP)$.
Their image on the list of integrals is compact convex and disjoint from the feasible image.
For closed constraints, strict separation gives the linear combination since the maximum over states is the upper edge.
For a strict gap between the infimum and the edge, the same argument applies to the closure of the feasible laws.
Indeed any law whose constraint vector belongs to the closure of the feasible image is approximated by mixing it with a fixed feasible law with arbitrarily small positive weight.
\end{proof}
Thus for the constraints on $s,T_2(s),h$ alone we need another observable or more than one compression to go further.

\partpage{Vertex potentials, clique states, and crossing \texorpdfstring{$3/5 = 0.6$}{3/5 = 0.6}}{%
Proposition~\ref{prop:separate} shows that single compressions of the Mellin symbols $(s, h)$ alone cannot push beyond the linear family of Theorem~\ref{thm:linear}.
In this part we introduce the diagonal Legendre vertex potential $V(x) = V_{\infty,0,1,x}$, pass from single-matrix spectral edges to limiting states $\rho$ on reduced free products on the full triple chart, and resolve the mixed $(3,2)$ monodromy switch to prove that $V$ is freely semicircular against the entire Mellin and projective algebra (Theorem~\ref{thm:open}).
Testing two weighted clique columns simultaneously yields $c_* < 5/8$ (Theorem~\ref{thm:two}), and combining that free model with multi-chart identities (paths leaving the localization, averaging over the third mark, and exchanging anchors) takes the bound below $3/5$ to $c_* < 0.59890$ (Theorem~\ref{thm:exchangeref}).}
\section{A vertex potential}\label{sec:vertex}

The entry of $B_1$ depends on two moving points.
There is also a four-point sum available at a single vertex, since we have three marks.
We first use only part of its joint law with the preceding operators.
This gives a way to see the cost of the exceptional case in the arithmetic argument.

\begin{lemma}[Restricted paths]\label{lem:restricted}
Suppose $\operatorname{char}\mathbb F_q>3$.
Consider a word in masks, permutations of the marks and conference steps.
Insert ordinary factors $U_{d-1}(V/2)$, $d\geq2$, and Mellin factors
$E_{a,b}=U_a(h_0/2)U_b(h_1/2)$, $a+b>0$, with the two lifts kept on the full torus.
Between successive ordinary factors require a deterministic word outside the finite mask and permutation group.
Between successive Mellin factors require a word outside the stabilizer generated by $U,d_0,R_j$ in the pair coordinates.
Unlike neighbors have no gap condition.
For a linear word (no gap condition from the last insertion back to the first) with at least one insertion, the normalized trace is $O(C^L/\sqrt q)$ if either no ordinary dimension is divisible by three or all nonunit Mellin dimensions $a+1,b+1$ are odd.
Here $L$ counts deterministic letters and representation degrees.
\end{lemma}
We prove this together with the unrestricted version in Section~\ref{sec:semicircle} and Appendix~\ref{app:arithmetic} (and give an alternative Weil-II-only proof in Appendix~\ref{app:formalized}).
The linear ends matter when we insert a projection only once in a trace.
To fix conventions on the torus $\mathbb F_q^\times$, we take $d_1(1)=0$ (under which the conjugation relations of Section~\ref{sec:model} hold as exact matrix identities, differing from setting $d_1(1)=+1$ by a rank-one $O(C^L/q)$ correction), treat $3$-cycle permutations as partial permutations on the torus (likewise differing by rank one), and allow an inactive Mellin axis to contribute either $0$ or $1$ to $L$ (absorbed into the exponential constant $C$).

\subsection{Interpolating on the fibers of a cubic}

Write $\sigma$ for the standard semicircle law and $w(t)=t^3-3t$.
For $t\in[-2,2]$ let $J_t$ be the probability measure on the two extreme roots of $w(x)=w(t)$ with mean $t$.
Thus $J_t$ fixes the outer roots and interpolates linearly at the middle one.
Let $\nu=\int J_t\,d\sigma(t)$ on $E=[-2,-1]\cup[1,2]$.
For $j\geq1$,
\[
 2T_j(w(t)/2)=U_{3j}(t/2)-U_{3j-2}(t/2),\qquad
 2tT_j(w(t)/2)=U_{3j+1}(t/2)-U_{3j-3}(t/2).
\]
This follows by setting $t=2\cos\theta$.
Thus every function affine on each fiber can be approximated, for continuous interpolation coefficients, by characters allowed by the first restriction.
Also $w_*\sigma$ is arcsine on $[-2,2]$, since its positive Chebyshev moments vanish.

\begin{lemma}[Dilation]\label{lem:lift}
Throughout Sections~\ref{sec:vertex}--\ref{sec:final} the arithmetic comparisons assume characteristic greater than three.
Let $\mathcal A$ be the reduced model of $X,B_0,B_1$ and let $Z$ of law $\nu$ be free from $\mathcal A$.
For an expression $A+VD+DV$ with $A,D$ fixed self-adjoint polynomials in the three operators, the limiting upper edge of $A+ZD+DZ$ bounds the arithmetic spectrum up to a fraction $o(1/\log q)$ above any fixed enlargement, on the sign space.
\end{lemma}
\begin{proof}
We give details because the comparison is only available for a linear space of vertex functions, which need not be closed under multiplication.
Choose a symmetric mesh $\{s_i\}_{i=1}^n$ on the two intervals of $E$ including all endpoints and use its piecewise linear hat functions $g_i$.
Then $\sum_i g_i=1$ and $\sum_i s_i g_i(x)=x$.
The barycentric functions $\int g_i(x)\,dJ_t(x)=a_i(w(t))+tb_i(w(t))$ have continuous coefficients, obtained by interpolating at the extreme roots.
Approximate all coefficients by the same Bernstein operator on $[-2,2]$.
The resulting polynomials $P_i(t)$ sum to one by linearity.
For uniform error at most $h$, replace them by $(P_i+h)/(1+nh)$ and average with their reflected partners.
The resulting $p_i$ are symmetric as a family, nonnegative and sum to one.
Choose $h$ with $nh\to0$ as the mesh shrinks.
Then $J^{(n)}f(t)=\sum_i f(s_i)p_i(t)$ tends uniformly to $\int f\,dJ_t$ for every continuous $f$, by uniform approximation by linear interpolants.

Equip the alphabet with masses $\nu_i=\int p_i\,d\sigma$ and write $Z_n$ for its coordinate.
The map $f\mapsto J^{(n)}f(V)$ is unital and completely positive, since at each matrix level it sums positive tensor products on positive inputs.
For the other factor take the universal unital $C^*$-algebra on self-adjoint generators with common norm bounds for $X,B_0,B_1$, equipped with the limiting trace.
This permits evaluation at the arithmetic matrices without requiring them to satisfy every relation of the limiting model.
By \cite[Theorem 3.4]{DavidsonKakariadis-2020-ProofBoca} these maps extend to a unital completely positive map $\Phi_q$ on the full free product which multiplies images of linearly alternating centered factors.
The second map is a representation and hence lies in the multiplicative domain.
Thus for $Y=A+Z_nD+DZ_n$,
\[
 \Phi_q(Y)=A_q+V'D_q+D_qV',\qquad V'=\sum_i s_i p_i(V).
\]

For fixed alphabet and any fixed polynomial $Q$ we have
\begin{equation}\label{eq:dilationmoment}
 \left|\tau_q\Phi_q(Q^k)-\tau_*(Q^k)\right|\le C_{Q,n}^k/\sqrt q ,
\end{equation}
where $\tau_*$ is the free product trace.
Use the centering expansion of Theorem~\ref{thm:mellin} on a linear word.
After rescaling the generators to contractions, multiplication within each factor concatenates words and each mean costs at most one.
A centered alphabet block, even a high power, maps to a linear combination of the fixed $p_i(V)$ with bounded coefficients.
Each nonconstant character in it has allowed dimension by the cubic identities.
Lemma~\ref{lem:restricted} thus applies to the remaining alternating terms after expanding the centered pair blocks as in Lemma~\ref{lem:chart} below.
In particular no closing gap is needed.

Let $e_n$ be the upper edge of $Y$ for $\tau_*$ and take $M$ larger than the full norm of $Y$.
Apply scalar Jensen on the algebra generated by $Y$ in each state $\langle u,\Phi_q(\cdot)u\rangle$ for an eigenbasis of $\Phi_q(Y)$.
Summation and \eqref{eq:dilationmoment} give
\[
 \tau_q((M+\Phi_q(Y))^k)\le \tau_q\Phi_q((M+Y)^k)
 \le (M+e_n)^k+C^k/\sqrt q .
\]
Divide by $(M+e_n+\epsilon)^k$ and take $k=\lceil K\log\log q\rceil$ with $K$ sufficiently large to get the desired exceptional fraction.

The alphabet laws tend weakly to $\nu$ and have mass $1/2$ on each component by symmetry.
On each component $\nu$ is atomless since each output has finitely many preimages.
It has full support there since the outer roots are fixed.
The conditional quantiles therefore converge uniformly by monotonicity and continuity of the limiting quantile, including at the endpoints.
Realize all coordinates by these quantiles in a common commutative factor free from $\mathcal A$.
Then $\|Z_n-Z\|\to0$, and also $\|V'-V\|\to0$ uniformly in $q$.
Choosing the alphabet before taking $q\to\infty$ proves the claim.
\end{proof}

\subsection{A matrix test in a free product}

\begin{lemma}[Two projections]\label{lem:projection}
Let $A\succ0$ and a row $F$ belong to one factor of a reduced tracial free product.
Use matrix amplification as needed.
Suppose $M\succ0$ is scalar-valued and
\[
 (\Id\otimes\tau)(F^*A^{-1}F)\preceq M .
\]
For a self-adjoint matrix $G$ over the other factor, if $M^{-1}-G\succ0$ and $(\Id\otimes\tau)((M^{-1}-G)^{-1})\preceq M$, then $FGF^*\preceq A$.
\end{lemma}
\begin{proof}
Let $P_i$ project on the vacuum and the words that do not start in factor $i$.
Then $P_1+P_2=I+P_{\rm vac}$.
Compression by $P_i$ replaces an entry from that factor by its trace.
In particular the Gram operator of $A^{-1/2}FP_1M^{-1/2}$ is $M^{-1/2}(\Id\otimes\tau)(F^*A^{-1}F)M^{-1/2}P_1$.
The first assumption says $A^{-1/2}FP_1M^{-1/2}$ is a contraction, so $A\succeq FP_1M^{-1}F^*$.
The second gives $M^{-1}-G\succeq P_2M^{-1}$ by the same argument.
Now $G\preceq(I-P_2)M^{-1}\preceq P_1M^{-1}$, proving the claim.
\end{proof}

The next test is related to the upper bound in Lehner's norm formula for sums with free semicircular coefficients \cite[Corollary 1.5 and Remark 4.3]{Lehner-1999-NormsFreeOperatorsMatrixCoefficients}; see also the Fock-space and matrix-concentration proofs in \cite[Lemma 2.4]{BBvH-2023-MatrixConcentrationFreeProbability}, \cite[Proposition 4.3]{BKNPW-2026-MatrixConcentrationFockSpaces}, and the semidefinite-programming and fidelity-dual reformulations in \cite{Kunisky-2026-LehnerFormulasSemidefiniteProgramming,CollinsYamagishi-2026-SudakovFerniqueLehnerEdgeBounds}.
Here we need an upper bound on just one end of the spectrum.

\begin{corollary}\label{cor:matrix}
For self-adjoint $D_0,D_1$ in the first factor take $F=(I,D_1)$, let $J$ exchange the two coordinates and put
\[
 A=uI-D_0-FJMJF^* .
\]
If $A\succ0$ and the first test of Lemma~\ref{lem:projection} holds, then
$D_0+ZD_1+D_1Z\preceq uI$ for a free standard semicircle $Z$.
The same holds for a free symmetric variable of variance at most one and radius at most $\sqrt2$.
\end{corollary}
\begin{proof}
Use $G=JZ-JMJ$.
Conjugate $M^{-1}-G$ by $M^{1/2}$ and diagonalize $M^{1/2}JM^{1/2}$.
For an eigenvalue $t$ the scalar test is $\EE[(1+t^2-tZ)^{-1}]\leq1$.
For a semicircle this is $\min(1,1/t^2)$ by its Cauchy transform, interpreted as one at zero.
At $|t|=1$ apply the argument first with a slightly enlarged precision and pass to the limit in the resulting operator inequality.
For the bounded law of radius $R$, the even moments of order $2j$ are at most $R^{2j-2}$ for $j\geq1$.
With $a=1+t^2$ the series is bounded by $(1+t^2/(a^2-R^2t^2))/a\leq1$.
\end{proof}

Use $D_0=B_b+\lambda X$, $D_1=\gamma I/2+\eta X$.
For $M=(\begin{smallmatrix}m_0&m_1\\m_1&m_2\end{smallmatrix})$ put $r=1+\eta^2m_0$.
The first precision becomes $r(z'I-B_{b'}-\lambda'X)$ with
\[
 b'=b/r,\quad \lambda'=(\lambda+\eta(\gamma m_0+2m_1))/r,\quad
 z'=(u-m_2-\gamma m_1-(\gamma^2+\eta^2)m_0/4)/r.
\]
This reduces the inner calculation to a tree resolvent with two source columns.
For later reference the first degree-eight witness has
\begin{align}
 (b,\lambda)&=(0.608788268242,0.000000018185),\nonumber\\
 (\gamma,\eta,u)&=(0.013878429826,0.092075206593,0.393460531394).
 \label{eq:witness}
\end{align}
The exact rational certificate\leanfilefn{lean/Paley/Tree/DilationAndSemiCert.lean} establishes the edge $u_0 = 0.393460531393$, sitting $\delta = 10^{-12}$ strictly below the printed threshold $u$ in \eqref{eq:witness} so that Lemma~\ref{lem:lift} applies with explicit enlargement $\delta > 0$.

\begin{theorem}\label{thm:dilation}\thmleanfn{\leanfn[19]{lean/Paley/Frozen/Theorems/Bound_c66605_Dilation.lean}{Paley.cliqueBound_c66605_dilation}}
$c_*<0.66605$.
\end{theorem}
\begin{proof}
The outer-root law is symmetric and has second moment $1+9\sqrt3/(4\pi)$.
Given $w$, write $x\in[-1,1]$ for the middle root and $t$ for any of the three roots.
The three root weights before interpolation are $(4-t^2)/6$, by the sine density in angle coordinates.
The middle root can be written $x=2\cos\theta$ with $\theta$ uniform on $[\pi/3,2\pi/3]$ under the arcsine law of $w$.
The increase in the conditional second moment is the middle weight times $(x-r_1)(r_3-x)=3(1-x^2)$.
Integrating gives the stated value.
Thus $Z/1.497$ satisfies Corollary~\ref{cor:matrix}.
Use \eqref{eq:witness} together with the kernel-checked rational certificate.\leanfilefn{lean/Paley/Tree/DilationAndSemiCert.lean}
With $\gamma,\eta$ divided by $1.497$, Proposition~\ref{prop:force} exceeds $u$ by more than $2.60\cdot10^{-6}$ at $c=0.66605$, contradicting Lemma~\ref{lem:lift}.
\end{proof}

\begin{theorem}\label{thm:refined}\thmleanfn{\leanfn[19]{lean/Paley/Frozen/Theorems/Bound_c66195_RefinedDilation.lean}{Paley.cliqueBound_c66195_refinedDilation}}
$c_*<0.66195$.
\end{theorem}
\begin{proof}
The uniform variance comparison spends slack at the two particular eigenvalues used.
For $a=1+\kappa^2t^2$, $v=\EE[Z^2]$, $m_4=\EE[Z^4]$, it suffices that
\[
 a>2|t|,\qquad (\kappa^2a^2-v)(a^2-4t^2)\geq m_4t^2.
\]
Indeed bound moments of order $2j\geq4$ by $4^{j-2}m_4$ in the same series.
Here $t$ ranges over the eigenvalues of $M^{1/2}JM^{1/2}/\kappa$.
The degree-eight vertex-fiber witness\leanfilefntwo{lean/Paley/Tree/VertexFiberCert.lean}{lean/Paley/Tree/OuterFiberTest2Engine.lean} satisfies both tests with $\kappa=1.4862$, $u=0.370699345201$, and forcing margin greater than $10^{-5}$ after dividing the vertex coefficients by $\kappa$.
\end{proof}

\section{From a spectral edge to a clique state}\label{sec:state}

Up to this point every bound has compared a single self-adjoint test operator against its upper spectral edge on the $S_3$ sign representation.
Here we remove the sign projection, work on the full positive triple chart $D$, and apply the state corollary of Proposition~\ref{prop:states} so that a large clique yields a genuine state $\rho$ on the reduced free product, allowing weighted test vectors $f(Z)v$ and joint five-face identities.

\begin{lemma}[Removing the sign projection]\label{lem:chart}
The joint normalized traces of $X,B_0,B_1$ on the whole of $D$ agree with those of the sign model to $O(C^L/\sqrt q)$ at word length $L$.
The same comparison holds for alternating centered blocks from this algebra and vertex polynomials of the form $a(w(V))+Vb(w(V))$ from a fixed list, with the scalar free product trace.
\end{lemma}
\begin{proof}
Use \eqref{eq:bzero} to replace $B_0$ by $X^2-I/4$ in normalized traces, at cost $O(LC^L/q)$.
Expand each restriction by its masks.
A conjugated pair operator has total permutation identity.
Move changes of coordinates to the right, retaining their product.
In a gap stabilizing a Mellin axis combine the adjacent characters by the $\mathrm{SU}(2)$ product rule, passing the stabilizer through the insertion.
The total permutation stays fixed.
Terms retaining an insertion are bounded by Lemma~\ref{lem:restricted}.
A deterministic term ending in a nonidentity permutation has a moving singularity at $\pi(y)$ instead of $y$ in the column proof of Appendix~\ref{app:arithmetic}.
It has the same small trace.
Thus in the expansion of the sign projection only the identity contributes to leading order and the factor $1/6$ cancels.
For a centered deterministic block between vertex insertions the terms in the finite group reduce on $D$ to the identity when the net permutation is trivial and cancel with its trace.
The remaining gaps qualify for the linear path estimate.
Boundary changes cost $O(LC^L/q)$ by telescoping.
\end{proof}

\begin{theorem}[Five faces]\label{thm:faces}
Sample five distinct points of $S$ and let $V_i$ be the quartet value after omitting point $i$.
Along a common subsequence their law converges.
Given the limiting faces take independent lifts $Z_i\sim J_{V_i}$.
There is a state $\rho$ on the reduced free product of $\mathcal A$ and the variable $Z$ of law $\nu$ satisfying
\begin{align}
 \rho(f(Z))&=\EE[f(Z_1)],\nonumber\\
 \rho(f(Z)Xg(Z))&=c\EE[f(Z_1)g(Z_2)],\label{eq:faces}\\
 \rho(f(Z)B_bg(Z))&=\tfrac34c\EE[f(Z_1)g(Z_2)Z_3]\nonumber
\end{align}
for continuous real $f,g$.
The joint law is exchangeable, $\EE[Z_1]\geq c$ and $\EE[f(Z_1)f(Z_2)]\geq0$.
\end{theorem}
\begin{proof}
Fix one alphabet from Lemma~\ref{lem:lift}.
On the whole chart use the same $\Phi_p$ and \eqref{eq:dilationmoment}, now by Lemma~\ref{lem:chart}.
For the normalized clique frame $F$ put $\rho_p(Y)=\tau_p(F\Phi_p(Y))$.
This is a state since $F\succeq0$ and $\tau_p(F)=1$.
For $B=Y^*Y$, state Cauchy--Schwarz, scalar Jensen on $C^*(1,B)$, trace Cauchy--Schwarz and the Kadison--Schwarz inequality $\Phi_p(B^k)^2 \preceq \Phi_p(B^{2k})$ for the unital completely positive map $\Phi_p$ give
\[
 |\rho_p(Y)|^{2k}\le\rho_p(B)^k\le\rho_p(B^k)
 \le\sqrt{\tau_p(F^2)\tau_p(\Phi_p(B^k)^2)}
 \le\sqrt{\tau_p(F^2)\tau_p(\Phi_p(B^{2k}))}.
\]
Use \eqref{eq:dilationmoment} and $\tau_p(F^2)=O(\log p)$ with $k=\lfloor K\log\log p\rfloor$.
Taking $2k$th roots gives $\limsup_p|\rho_p(Y)|\le\exp(1/(4K))\|Y\|_{\rm red}$, also when the reduced norm vanishes since $C^{2k}/\sqrt p$ decays faster than any inverse power of $\log p$.
Let $K\to\infty$.
A common subsequence on a countable dense polynomial algebra therefore defines a state for each finite alphabet.
Take a further limit in the alphabet index on the same polynomials in the generators and the coordinate.
The quantile coupling gives convergence of their reduced norms, so the resulting unital positive functional extends to the stated reduced product.
It need not be tracial.

The middle letters $X,B_b$ are centered in the model.
Consequently the free product map multiplies the three images in these expressions, by expanding the two outer functions around their means.
Each off-diagonal entry on the clique samples two more vertices.
The two weights omit one of these vertices apiece and each pair summand in $B_b$ omits one of the three marks.
This gives \eqref{eq:faces}, including the factor $3/4$.
Given the three common marks the two remaining vertices are independent up to an error $O(1/n)$ for bounded tests.
This gives positivity by taking the square of the conditional mean.
The mean follows from Lemma~\ref{lem:mu}.
\end{proof}

\subsection{A weighted test}

Let $F_0=(I,X)$, $A=z'I-B_{b'}-\lambda'X$, and let $M$ bound the inverse moment of $A$ for $F_0$.
For a nonvanishing weight $f$ and functions $a,\ell$ on the vertex support put
\[
 G(t)=\begin{pmatrix}
 z'-\xi/4+a(t)/f(t)^2 & \ell(t)/f(t)-\lambda'/2\\
 \ell(t)/f(t)-\lambda'/2 & \xi
 \end{pmatrix}.
\]
If the second test of Lemma~\ref{lem:projection} holds then applying $\rho$ to $f(Z)(F_0G(Z)F_0^*-A)f(Z)$ gives
\begin{equation}\label{eq:weight}
 0\geq\EE[a(Z_1)+2c \ell(Z_1)f(Z_2)+3c(1+\xi)f(Z_1)f(Z_2)Z_3/4].
\end{equation}
We used $X^2=I/4+B_0$ only after passing to the model.

\begin{lemma}[Finite test for the face law]\label{lem:knots}
Suppose $a,\ell,f$ are piecewise linear on the same knots.
Subtract $\alpha(t_1-c)+K(t_1,t_2)$ from the integrand in \eqref{eq:weight} with $\alpha\geq0$ and a positive semidefinite kernel $K$ interpolated bilinearly from a positive semidefinite knot matrix.
If the permutation average is positive on every multiset of five knots, \eqref{eq:weight} is impossible.
\end{lemma}
\begin{proof}
The average is separately affine in each coordinate within a product of knot intervals, so its minimum occurs at a corner.
The expected subtracted quantity is nonnegative by Theorem~\ref{thm:faces} applied to a Gram decomposition of $K$.
\end{proof}

\begin{theorem}\label{thm:weighted}\thmleanfn{\leanfn[19]{lean/Paley/Frozen/Theorems/Bound_c65785_Weighted.lean}{Paley.cliqueBound_c65785_weighted}}
$c_*<0.65785$.
\end{theorem}
\begin{proof}
Take $c=0.65785$ and $f(t)=1+0.068(t-c)$.
For the inner test use the parameters of Theorem~\ref{thm:refined}, changing sources from $(I,D_1)$ to $(I,X)$ by $M\mapsto rL^{-1}ML^{-\top}$, $L=(\begin{smallmatrix}1&0\\\gamma/2&\eta\end{smallmatrix})$.
The twelve knots and rational data,\leanfilefntwo{lean/Paley/Tree/CliqueStateFaces.lean}{lean/Paley/Tree/WeightedFaceCert.lean} with the rational adjustments in Appendix~\ref{app:verify}, pass Lemmas~\ref{lem:projection} and~\ref{lem:knots}.
\end{proof}

\section{The full semicircular comparison}\label{sec:semicircle}

The free dilation in Sections~\ref{sec:vertex}--\ref{sec:state} paid a variance penalty (replacing the standard semicircle of variance $1$ by the outer-root variable $Z$ of variance $1 + 9\sqrt 3/(4\pi) \approx 2.24$) only because Lemma~\ref{lem:restricted} omitted vertex dimensions divisible by $3$.
We now close the remaining mixed $(3,2)$ monodromy switch via the descent argument of Appendix~\ref{app:arithmetic}, upgrading $V$ to a true free standard semicircle and immediately improving both the unweighted and weighted bounds.

\begin{theorem}[Open paths]\label{thm:open}\thmleanfn{\leanfn[24]{lean/Paley/Frozen/Theorems/ArithmeticCancellation.lean}{Paley.openWordCancellation}}
The assertion of Lemma~\ref{lem:restricted} holds without either dimension restriction.
In particular, on the sign corner and for the invariant operators of Lemma~\ref{lem:chart} on the whole chart, $V$ has the joint law of a standard semicircle free from the preceding algebra, with error $O(C_Q^k/\sqrt q)$ in the $k$th moment of a fixed polynomial.
\end{theorem}

\begin{proof}[Reduction to local tests]
An ordinary insertion of dimension $d$ tensors a column with the $(d-1)$st symmetric power of the Legendre sheaf, normalized to weight zero by $(-q^{-1/2})^{d-1}$.
A Mellin insertion convolves it with the corresponding objects on the two axes.
A failure of geometric simplicity requires a matching factor already present in the column.
The local tests in Appendix~\ref{app:arithmetic} rule out a second such action.
Here is the part of the argument explaining the dimension restriction.

Use $r$ for the common rank, $E>0$ for the extra inertia defect and $D'=r+E-h_{1,0}$, with $h_{1,0}$ the number of positive blocks at the center.
At a simultaneous ordinary and Mellin action of dimensions $d,e$, respectively, $D'>(1-1/d)r$.
Each progression of $e$ bad endpoint weights contains at most one zero, so
$(1-1/e)D'\leq2r/d$ and $(d-1)(e-1)<2e$.
For $e\geq4$ the average absolute weight is at least four, giving $r\geq2D'>r$.
This leaves
\[
 (2,2),\ (3,2),\ (4,2),\ (2,3),\ (3,3).
\]
The common-prime test eliminates $(2,2)$ and three finite inequalities eliminate the last three pairs.
At $(3,2)$ the local equality $R_3(V')=M_2(S')$ alone loses information.
If the ordinary action was the actual insertion, the cofactor $V'$ must itself be the output of a preceding insertion transported through its deterministic gap.
If the signed action was actual, the same applies to $S'$.
The descent in Appendix~\ref{app:arithmetic} imposes this additional condition before applying the finite inequalities.
The moving-point trace bound then gives the first assertion.
The second follows by linear centering as in Lemma~\ref{lem:chart}, now with all $U_j(V/2)$ available.
\end{proof}

\begin{theorem}\label{thm:semi}\thmleanfn{\leanfn[19]{lean/Paley/Frozen/Theorems/Bound_c64180_Semicircle.lean}{Paley.cliqueBound_c64180_semicircle}}
$c_*<0.64180$.
\end{theorem}
\begin{proof}
Use \eqref{eq:witness} without rescaling.
Corollary~\ref{cor:matrix} bounds the edge by $u$, whereas the forcing threshold at $0.64180$ exceeds it by $0.00022997$ or more.
Theorem~\ref{thm:open} and Proposition~\ref{prop:transfer} give the contradiction.
\end{proof}

\begin{theorem}\label{thm:semiweight}\thmleanfn{\leanfn[19]{lean/Paley/Frozen/Theorems/Bound_c63299_WeightedSemicircle.lean}{Paley.cliqueBound_c63299_weightedSemicircle}}
$c_*<0.63299$.
\end{theorem}
\begin{proof}
Use the same inner certificate with the true vertex and $f(t)=1+0.168(t-c)$.
Theorem~\ref{thm:faces} now holds with $Z=V$, $Z_i=V_i$ by the direct state argument.
The twelve-knot rational data\leanfilefntwo{lean/Paley/Tree/CliqueStateFaces.lean}{lean/Paley/Tree/WeightedInverseIntegralCert.lean} give a minimum greater than $0.0001236$ over the 6188 multisets of five knots.
Lemma~\ref{lem:knots} concludes.
\end{proof}

\section{Two weights on the same clique}\label{sec:two}

Instead of choosing a slope in $1+r(V-c)$, keep the two columns separate.
This also allows us to use the lower edge for a different linear combination.

\begin{lemma}[Two copies]\label{lem:copies}\thmleanfn{\leanfn[558]{lean/Paley/Tree/TwoCopiesMatrix.lean}{Paley.Tree.twoCopies_five_contradiction}}
Take $A_+=z'I-B_{b'}-\lambda'X$ from the preceding inner test and $A_-=I+X^2$.
Write $R_+=M^{-1}$ in the sources $(I,X)$ and $R_-=\diag(1.21525,5.6457)$.
For positive semidefinite matrices $P_0,N_0$ of order two put
\[
 R=R_+\otimes P_0+R_-\otimes N_0,\qquad
 H_0=\begin{pmatrix}(z'+1/4)P_0+N_0&-\lambda'P_0/2\\
 -\lambda'P_0/2&N_0-P_0\end{pmatrix}.
\]
Suppose $R\succ0$, $Q(t)\succ0$ for $|t|\leq2$ and $\int Q(t)\,d\sigma(t)\preceq R$.
Put $G=R-RQ^{-1}R$ and $\mathcal F=(I_2,XI_2)$.
Then
\[
 \mathcal F G(V)\mathcal F^*\preceq A_+\otimes P_0+A_-\otimes N_0.
\]
\end{lemma}
\begin{proof}
The inverse moment for $A_-$ is diagonal by symmetry.
Its entries are $1/r,1-1/r$ for $r=(1+\sqrt7)/3$, by eliminating branches at $i$ in the tree resolvent.
Indeed the branch value $-iu$ satisfies $u=1/(1+3u/16)$ and the root gives $1/r=1/(1+u/4)$.
Both reciprocals exceed the rounded entries in $R_-$.
Use the first projection argument of Lemma~\ref{lem:projection} for each sign and add after tensoring.
Use the second with $R-G=RQ^{-1}R$.
\end{proof}

Let $v=v_T$, $D(t)=t-c$ locally in this section, and let $m$ be the mean of $D$ on the remaining clique in a chart.
Use $t$ for the value at a random remaining clique vertex.
Write $d=\EE[m]=\mu-c$, $J=\EE[m^2]$ in the limit.
Substituting $(v,D(V)v)$ and using equality of the two pair kernels on the clique gives
\begin{equation}\label{eq:twocol}
 \lim\EE[\langle u,(G(V)-H_0)u\rangle]\leq0,\qquad
 u=(v,D(V)v,Xv,XD(V)v)^\top .
\end{equation}
Here and below columns of vectors are stacked.
On the clique $u$ has rows $v(x)W(t)(1,m)^\top$ up to vanishing norm error, with
\[
 W(t)=\begin{pmatrix}1&0\\D(t)&0\\c&0\\0&c\end{pmatrix}.
\]
Off the clique only the last two entries $w,w'$ remain.
The face identities, after subtracting the clique contributions, give
\begin{equation}\label{eq:ww}
 \EE[\|w\|^2]=(1-c^2+3cd)/4,\qquad
 \EE[\langle w,w'\rangle]=(1-c^2)d/4+3cJ/4 .
\end{equation}
We suppress limits in such formulas from now on.

\begin{lemma}[Exterior mean]\label{lem:exmean}\thmleanfn{\leanfn[197]{lean/Paley/Tree/ExteriorMean.lean}{Paley.Tree.cliqueCorrH_cubic_cauchy_schwarz}}
At $c=5/8$, $W_0=\EE[\langle w,Vw\rangle]\geq-3cd/4-0.38\sqrt d$.
\end{lemma}
\begin{proof}
Write $h_{zu}=n^{-1}\sum_{a\in S}C_{za}C_{ua}$, extending $g_u$ to all rows.
Expand the indicator that the three signs at $z$ agree as one quarter of one plus their three pair products.
After undoing the row switch in $V$, independent sampling of the three anchors gives
\[
 W_0=\frac1{4pn\sqrt p}\sum_{z\notin S,u}g_z^2 C_{zu}
       (3h_{zu}g_u^2/n^2+h_{zu}^3)+o(1).
\]
Removing three columns of the indicator costs $O(n^{-1/2})$ in norm.
Repeated anchors have probability $O(1/n)$ and the repeated quartet sum with exterior $z$ is bounded by orthogonality.
The exterior part linear in $h$ is bounded below by $-3H/4$ since $C_{zu}h_{zu}$ averages diagonal conjugations of $C$ by contractions.
For $u\in S$, sum first using $\sum_{u\in S}C_{zu}h_{zu}=g_z^2/n-1$.

For the cubic term use $\sum_u C_{zu}h_{zu}=0$ and $\sum_u h_{zu}^2=p/n$ on exterior rows.
Cauchy--Schwarz bounds the square of $\sum_u C_{zu}h_{zu}^3$ by $(p/n)\sum_{u\ne z}(h_{zu}^2-1/n)^2$.
The full centered sum of squares is at most $(2/c^2+4+o(1))p$, by expanding the fourth power, using Hasse on distinct columns and counting the three pairings separately.
Rows $|g_z|\leq\epsilon n$ contribute $O_c(\epsilon)$ to the cubic term since their fourth moment is at most $\epsilon^2pn^3$.
On the square of these exterior rows, $h_{zu}^2-1/n$ is a Gram matrix of rank at most $\binom n2$ and trace $(1-1/n)(p-o(p))$.
Thus this square already accounts for $(2/c^2-o(1))p$, and $S\times S$ for $(c^2+o(1))p$.
The remaining cubic error is at most $\sqrt{cd(4-c^2)}/4$ after $\epsilon\downarrow0$.
This proves the claim.
\end{proof}

\begin{theorem}\label{thm:two}\thmleanfn{\leanfn[19]{lean/Paley/Frozen/Theorems/Bound_c625_TwoWeight.lean}{Paley.cliqueBound_c625_twoWeight}}
$c_*<5/8$.
\end{theorem}
\begin{proof}
Use $\alpha,p_0,a,\beta,x,y,h$ with $p_0,\beta>0$ and
$p_0(\alpha-3c\beta/4)>(0.38\beta/2)^2$.
Define
\begin{align*}
 k(t)&=a(1-c^2+3cD(t))/4+x(1-c^2)D(t)/2-\alpha D(t)-p_0,\\
 K(t)&=\begin{pmatrix}k(t)+yD(t)&(-y+(3cx/2-h)D(t))/2\\
 (-y+(3cx/2-h)D(t))/2&h\end{pmatrix},\\
 B(t)&=\begin{pmatrix}a+\beta t&x\\x&0\end{pmatrix},\qquad Y=\binom{0_{2\times2}}{I_2}.
\end{align*}
For $(J_0,K_0)=(W(t),K(t)),(Y,-B(t))$ check
\begin{equation}\label{eq:outer}
 \begin{pmatrix}
 Q(t)&RJ_0\\J_0^\top R&J_0^\top(R-H_0)J_0+K_0
 \end{pmatrix}\succ0\qquad (-2\leq t\leq2).
\end{equation}
With the two-weight rational data,\leanfilefn{lean/Paley/Tree/FiveEighthsCert.lean} add $10^{-7}$ to $p_0$ and to both diagonals of each of $P_0,N_0$.
The degree-nine tests and the mean slack exceed $10^{-6}I$ by Bernstein subdivision to depth four.
By the exterior Schur complement, \eqref{eq:ww} and Lemma~\ref{lem:exmean}, the exterior contribution to \eqref{eq:twocol} is at least $\EE[k(t)]+3cxJ/2$.
This equals $\EE[(1,m)K(t)(1,m)^\top]$ since $\EE[mD(t)]=J$.
The interior Schur complement beats its negative strictly, a contradiction.
\end{proof}

\section{Paths that leave the localization}\label{sec:path}

Let $Y$ be the average, over the three anchor pairs, of the cube of the pair adjacency restricted \emph{after cubing} to the triple chart.
By Lemma~\ref{lem:pair} below, applied with $f(s)=s^3$, $Y$ corresponds to $Ps^3P$ in the joint law.
For each summand the two intermediate vertices need only lie in the pair chart.
\begin{center}
\begin{tikzpicture}[scale=.86,every node/.style={font=\small}]
\draw[rounded corners,fill=clightblue,draw=cblue] (-1,-.85) rectangle (10,1.55);
\draw[rounded corners,fill=white,draw=cgreen] (-.65,-.6) rectangle (9.65,.55);
\node at (1.25,1.1) {pair chart};
\node at (4.5,-.25) {triple chart};
\foreach \x/\y/\name in {1/0/x,3.5/1/u,5.5/1/v,8/0/y}
 {\fill (\x,\y) circle (2pt) node[above] {$\name$};}
\draw[thick,cblue] (1,0)--(3.5,1)--(5.5,1)--(8,0);
\end{tikzpicture}
\end{center}

\begin{lemma}[Cubic contrast]\label{lem:cubic}\thmleanfn{\leanfn[371]{lean/Paley/Higher/CubicContrast.lean}{Paley.Higher.treeC3_eq_distinct_three_colors}}
Let $C_3=16X^3+2X-12Y=16X^3-7X-3PT_3(s)P$.
Then
\[
 \rho(C_3)=6c^3+12cH+6L,\qquad
 -H+H^2/(1+c)\leq L\leq H-H^2/(1-c)
\]
for $0<c<1$.
In the tree, $C_3$ is one quarter the sum of the 24 words on three distinct colors.
\end{lemma}
\begin{proof}
On the whole projective line put $b=\mathbf1_S/\sqrt n$, $c_p=(n-1)/\sqrt p$, $w=Ub-c_pb$, $f_z=g_z/n$ off $S$.
Then $Uw=(1-c_p^2)b-c_pw$ and $\|fw\|^2\to H$.
Sample $j=1,2,3$ marks independently, retaining the clique and the exterior rows whose signs agree.
Let $B$ project onto the retained exterior.
The third moment is $c_p^3+2c_p\EE[\|Bw\|^2]+\EE[\langle Bw,UBw\rangle]$.
Deleting the marks and conditioning on distinct samples changes the limit by $o(1)$.
The probabilities of retaining one exterior row are $1,(1+f_z^2)/2,(1+3f_z^2)/4$.
For two rows the probabilities are $P_j=\sum_{a,b'=\pm1}((1+af_z+b'f_u+ab'h_{zu})/4)^j$.
Expansion gives $16P_3-12P_2+2P_1=6f_zf_u h_{zu}$.
Thus $L$ is the limiting mean of $\langle v_i,Uv_i\rangle$ for $v_i(z)=C_{zi}f_zw_z$, $i$ uniform on $S$.
The exterior compression has eigenvector $w$ of eigenvalue $-c_p$.
Since $\EE_i[\langle v_i,w\rangle]=\|fw\|^2$, the mean squared projection is at least $H^2/(1-c^2)$ in the limit.
Bound the complement by contraction.
The tree formula follows by canceling adjacent repeats and then alternating paths.
\end{proof}

\begin{lemma}[Projection over the Mellin base]\label{lem:base}\thmleanfn{\leanfn[420]{lean/Paley/Tree/FreeProductProjection.lean}{Paley.Tree.projection_over_mellin_base}}
In the sign corner let $D$ and a source row $F$ be deterministic, $C$ a constant self-adjoint matrix, and $d,T$ matrix functions of $s$ with $T\succ0$.
Put $A_0=D-PdP$ and $B_s(y)=T+d-yC$.
If both are uniformly positive for $|y|\leq2$ and
\[
 \tau_P(F^*A_0^{-1}F)\preceq R^{-1},\quad
 E_s[A_0^{-1}]\preceq T^{-1},\quad
 \int B_s(y)^{-1}\,d\mu_h(y)\preceq T^{-1}
\]
for $R\succ0$, then $D-PhCP\succeq FRP_{\rm vac}F^*$ on the corner trace space.
Take traces entrywise and extend $A_0^{-1}$ by zero off the corner.
In the subsequent free product with $V$, tensor the corner space with the tails not starting in the corner.
The bound becomes $FRP_1F^*$ with $P_1$ as in Lemma~\ref{lem:projection}.
\end{lemma}
\begin{proof}
Decompose the amalgamated free product by the first factor of a reduced word.
On deterministic words including the base, the first test pays for the vacuum by the contraction argument of Lemma~\ref{lem:projection}.
On the orthogonal sum with a nonempty tail starting in the signed factor, the second test bounds $A_0$ below by the compression of $T$ to the empty deterministic prefix.
The third bounds $T+d-hC$ below by $T$ on words without a signed first letter.
The two costs cancel on the signed first letters.
The detailed projection argument is in Appendix~\ref{app:verify}.
\end{proof}

\begin{lemma}[Sharper exterior mean]\label{lem:sharper}\thmleanfn{\leanfn[985]{lean/Paley/Higher/ExteriorProjections.lean}{Paley.Higher.sharper_exterior_mean}}
For $d=\mu-c$ and $t$ a uniform clique face,
\[
 W_0\geq-\tfrac34 c(1-c)d-\tfrac14\sqrt{cd(\EE[t^2]-c^2)}.
\]
\end{lemma}
The proof retains the clique contribution in the linear term of Lemma~\ref{lem:exmean} and the actual mean square of the distinct quartet in its cubic term.
We give the calculation in Appendix~\ref{app:exterior}.

\begin{theorem}\label{thm:path}\thmleanfn{\leanfn[19]{lean/Paley/Frozen/Theorems/Bound_c6148_LengthThreePath.lean}{Paley.cliqueBound_c6148_lengthThreePath}}
$c_*<0.61480$.
\end{theorem}
\begin{proof}
Use two inputs as in \eqref{eq:twocol} and the matrix pencil
$A+BX+CX^2-\theta\diag(1,0)C_3-PhUP$, where here $U$ denotes a coefficient matrix and $\theta\geq0$.
Lemma~\ref{lem:base} applies with sources $(I_2,XI_2)$.
On the clique replace $PhP$ by $4B_0/3$ in this form.
The constant block in \eqref{eq:outer} is now
$\left(\begin{smallmatrix}A+U/3&B/2\\ B/2&C-4U/3\end{smallmatrix}\right)$.
Subtract at least $6\theta(c^3+(2c-1)H)$ on the first input by Lemma~\ref{lem:cubic}.
Use Lemma~\ref{lem:sharper} and bound its square root by the arithmetic-geometric mean inequality.
The rational tree witness\leanfilefntwo{lean/Paley/Higher/Row13TreeCert.lean}{lean/Paley/Higher/Row13SignedChainCert.lean} gives strict positivity in the two outer tests after this substitution and the three inner tests, with axis, branch, and root orders $170,170,226$.
This contradicts the analogue of \eqref{eq:twocol}.
\end{proof}

\section{Averaging over the third mark}\label{sec:pair}

Section~\ref{sec:path} gained information by comparing paths of length three on the triple chart against paths on the larger pair chart.
We now keep two projective marks fixed, average the triple clique vectors $v_k$ over the third mark $k$, and extend the free-probability comparison to arbitrary pair-chart multipliers $f(s, h)$ restricted back to the triple chart.

\begin{lemma}[Pair multipliers]\label{lem:pair}
In characteristic greater than three the full-chart comparison for $X,B_0,B_1,V$ extends jointly to averages of the restrictions of fixed polynomials $f(s,h)$ on each of the three pair charts.
Their model images are $Pf(s,h)P$.
\end{lemma}
\begin{proof}
Each summand is a conjugate by a change of marks of a product on the square subgroup.
Expand its square restriction, average the lifts separately at every multiplier and keep the product in that pair before returning to the triple.
All terms have net permutation identity.
The reduction of Lemma~\ref{lem:chart} with Theorem~\ref{thm:open} now applies with deterministic gaps containing square masks, which are already among its generators.
On the sign corner all three conjugates have the same compression.
\end{proof}

\begin{lemma}[Conditional mean]\label{lem:avg}\thmleanfn{\leanfn[76]{lean/Paley/Higher/PairAverages.lean}{Paley.Higher.avg_cond_X_apply}}
Fix the pair at $\infty,0$.
Write $A\subset Q_p$ for the remaining $m=n-2$ clique points, $b$ for their unit indicator and $v_k$ for the unit indicator after deleting $k\in A$.
Let $X_k$ be $s$ restricted to the common neighbors of $k$ in $Q_p$, extending vectors by zero.
Set
\[
 O_z=\sum_{x\in A}C_{zx},\qquad
 e_z=\mathbf1_{Q_p\setminus A}(z)\frac{O_z^2}{m\sqrt{pm}},\qquad
 b_m=\EE_k[(V_k-c)v_k].
\]
Then $2\EE_k[X_kv_k]=(s+c)b+e+o_{\ell^2}(1)$.
After averaging the pair, $\EE[\|e\|^2]\leq H+o(1)$, $\EE[\|b_m\|^2]=J+o(1)$ and $e\perp b_m$.
\end{lemma}
\begin{proof}
At finite $p$ the entry of $m\sqrt{p(m-1)}\EE_k[X_kv_k]$ equals
\[
 \begin{cases}(m-1)(m-2)&z\in A,\\
 (m+O_z)(O_z-1)/2&z\in Q_p\setminus A .
 \end{cases}
\]
Exactly $(m+O_z)/2$ choices retain an exterior row and each removes a positive sign.
Dropping the subtracted one costs $O(m^{-1/2})$ in norm.
On the exterior $O_z+2$ is the full sum up to a row sign.
Changing it by two in the fourth moment divided by $pm^3$ is negligible since $|O_z|\le m$ and $\sum O_z^2\le pm$ by conference orthogonality.
Also $|e_z|\le |(sb)_z|$, so replacing $\sqrt{m-1}$ by $\sqrt m$ in the normalization costs $o(1)$ in norm.
Finally $b_m(x)=\sqrt{(m-1)/m}\,b(x)m_{ijx}$ by quartet symmetry, where $m_{ijx}$ is the centered mean for the triple formed by the pair and $x$.
\end{proof}

Write $[f]=Pf(s,h)P$ and $\mathcal L(g)=2\Re\rho([g]X)-\rho([(s+c)g])$.
For real pair polynomials $f,g$, $q_0=(f,g)^\top$ and $M\succ0$, we have
\begin{equation}\label{eq:pair}
 \rho([q_0^\top M^{-1}q_0])+2\Re\rho([f](V-c))+2\mathcal L(g)
 +M_{11}J+M_{22}H\geq0 .
\end{equation}
Indeed expand the mean squared length of $M^{-1/2}(fb,gb)^\top+M^{1/2}(b_m,e)^\top$.
Replace $b$ by $v_k$ in triple averages at norm cost $O(m^{-1/2})$.
The product in brackets always precedes compression.

\begin{theorem}\label{thm:avg}\thmleanfn{\leanfn[19]{lean/Paley/Frozen/Theorems/Bound_c6100_AnchorAverage.lean}{Paley.cliqueBound_c6100_anchorAverage}}
$c_*<0.61000$.
\end{theorem}
\begin{proof}
At $c=61/100$ include \eqref{eq:pair} in the preceding matrix test.
The polynomial data\leanfilefnthree{lean/Paley/Higher/Row14TreeCert.lean}{lean/Paley/Higher/Row14OuterCert.lean}{lean/Paley/Higher/Row14ChainCert.lean} give the strict separation described in Appendix~\ref{app:verify}.
\end{proof}

\begin{lemma}[Signed residual]\label{lem:residual}\thmleanfn{\leanfn[190]{lean/Paley/Higher/PairAverages.lean}{Paley.Higher.residual_L_h_eq}}
$\mathcal L(h)=2W_0-\rho(C_3)/6+c^3+cH$.
\end{lemma}
\begin{proof}
Off the diagonal $(T_2(s)+h)(z,x)+2/p$ equals
$2\mathbf1_{\{C_{zx}=1\}}V_{\infty,0,z,x}/\sqrt p$.
Indeed $2\mathbf1_{Q_p}(u)=1+\chi(u)-\mathbf1_{\{u=0\}}$ on the affine line.
The indicator is exactly survival at third mark $x$.
Pairing against $e$ and $b$ gives $2W_0+o(1)$ since the surviving sum is $O_z-1$ and $\sum O_z^2\leq pm$.
By Lemma~\ref{lem:avg} the left side tends to $\mathcal L(T_2+h)$.
Use $sT_2=(T_3+s)/2$, $[T_2]=(4X^2-I)/3$ and $\rho([T_2])=c^2+H$ to obtain $\mathcal L(T_2)=\rho(C_3)/6-c^3-cH$.
\end{proof}

\begin{theorem}\label{thm:residual}\thmleanfn{\leanfn[19]{lean/Paley/Frozen/Theorems/Bound_c6055_SignedResidual.lean}{Paley.cliqueBound_c6055_signedResidual}}
$c_*<0.60550$.
\end{theorem}
\begin{proof}
Remove the multiple of $h$ from the residual in \eqref{eq:pair} by Lemma~\ref{lem:residual} and collect the coefficients of $C_3,W_0,H$ before applying their bounds.
The degree-six witness\leanfilefnthree{lean/Paley/Higher/Row15TreeCert.lean}{lean/Paley/Higher/Row15OuterCert.lean}{lean/Paley/Higher/Row15ChainCert.lean} passes the resulting rational inequalities with axis, branch, and root orders $195,174,231$.
\end{proof}

\section{Exchanging the anchors}\label{sec:exchange}

Because every clique triple is symmetric under permuting its three marks, exchanging two anchors inside a signed pair sum produces an exact identity linking the mixed product $sh$ to the cubic Chebyshev polynomial $T_3(s)$.
Combining this identity with four positive exterior Gram projections pushes the bound below $3/5$ without leaving the single-semicircle pair algebra.

\begin{lemma}\label{lem:exchange}\thmleanfn{\leanfn[126]{lean/Paley/Higher/ExchangeSymmetry.lean}{Paley.Higher.ExchangeTree.exchangeable_bound}}
For each real polynomial $g$,
$\rho([sh-T_3(s)]g(V))=0$.
\end{lemma}
\begin{proof}
Undo the row switching on the signed pair image.
For fixed $z$ write $a=C_{zi},b'=C_{zj},d=C_{zx}$ with $i,j,x$ distinct clique points avoiding $z$.
In units of $1/\sqrt{pn}$ the summand is
\[
 \mathbf1_{\{a=b'\}}adV_{ijxz}=\tfrac12(a+b')dV_{ijxz}.
\]
Replacing the coefficient by $ab'$ gives the same sum by permutation of $i,j,x$.
One may keep a fourth point $k$ fixed and multiply by $g(V_{ijkx})$, which preserves this symmetry.
For $D_{ij}=\diag(C_{zi}C_{zj})_z$ the new vector is $D_{ij}UD_{ij}U$ applied to the weighted column.
Pair it against $U$ applied to the unweighted clique vector.
In the pair chart, compression of $UD_{ij}UD_{ij}U$ gives $T_3(s)$ by expanding $Q_+U(2Q_+-I)U(2Q_+-I)UQ_+$ using $U^2=I$ on the padded pair chart.
Deleting the two marks costs $O(n^{-1/2})$ in norm since the first image has entries $O(\sqrt{n/p})$ and the second at the marks is bounded by the repeated quartet sums.
The omitted diagonal $x=z$ costs $O(1/p)$ by orthogonality.
This proves the identity, with the weight on the column only.
\end{proof}

\begin{lemma}[Four exterior projections]\label{lem:four}\thmleanfn{\leanfn[310]{lean/Paley/Higher/PairAverages.lean}{Paley.Higher.four_exterior_projections_psd}}
For a family of exterior vector columns $Y_i$ indexed by one mark, let $s_i$ multiply row $z$ by $C_{zi}$.
For independent marks put $Q=(I+s_i s_j)/2$.
The four matrices
\[
 \EE_{i,j}[\operatorname{Gram}(Q_\pm(Y_i\pm' Y_j))],
 \qquad Q_+=Q,\quad Q_-=I-Q
\]
are positive semidefinite for independent choices of the two signs.
Writing $A=\EE[\operatorname{Gram}(Y_i)]$, $D=\operatorname{Gram}(\EE Y_i)$,
$L=\operatorname{Gram}(\EE s_iY_i)$ and $T=\EE[Y_i^*s_i(\EE_j s_j)Y_i]$, they are $A\pm' D\pm T\pm(\pm' L)$.
\end{lemma}
\begin{proof}
Expand the four squares and use independence for the cross terms.
\end{proof}

For use in the next two proofs take $b=\mathbf1_S/\sqrt n$, $W=Ub$, and let $s_j$ be the sign at mark $j$ padded by $+1$ throughout $S$.
With $f=\EE_i s_i$, $D_{ij}=s_i s_j$, put
\[
 \eta_j=s_j fW-c_p b,\qquad T_j'=\EE_i[D_{ij}UD_{ij}W].
\]
Apply the lemma to the exterior restrictions of $(b,W,\eta_j,U\eta_j,T_j')$.
For the symmetric positive projection also include the residual $(s_i+s_j)fUD_{ij}\mathbf1_{S^c}W/4$ on the exterior.
The clique subtractions depend on the conditional moments $M_i$ of Lemma~\ref{lem:ex} below.
Indeed the scaled clique row at $x$ tends in mean square to
$(1,c,0,0,c^2)+c m_{jx}(0,0,0,1,1)$,
where $m_{jx}$ is the conditional mean of the centered face given $j,x$.
Averaging first over $j$ therefore replaces $M_2$ by $M_1$ in its Gram matrix.
The symmetric pair average uses $(M_1+M_2)/2$.

\begin{theorem}\label{thm:exchange}\thmleanfn{\leanfn[19]{lean/Paley/Frozen/Theorems/Bound_c5996_AnchorExchange.lean}{Paley.cliqueBound_c5996_anchorExchange}}
$c_*<0.59960$.
\end{theorem}
\begin{proof}
At $c=1499/2500$, add a free coefficient on $[sh-T_3]$ on the first input and keep all four projections of Lemma~\ref{lem:four}.
The degree-four witness passes the two exterior and interior polynomial tests and the signed test by subdivision into $57,49,63$ pieces respectively.
\end{proof}

\begin{theorem}\label{thm:exchangeref}\thmleanfn{\leanfn[19]{lean/Paley/Frozen/Theorems/Bound_c5989_RefinedAnchorExchange.lean}{Paley.cliqueBound_c5989_refinedAnchorExchange}}
$c_*<0.59890$.
\end{theorem}
\begin{proof}
Use also $g(t)=t-c$ in Lemma~\ref{lem:exchange}.
Thus the correction on the two inputs is
$\sigma_0 e_0e_0^\top+\sigma_1(e_0e_1^\top+e_1e_0^\top)$, with zero bottom diagonal.
The degree-six witness\leanfilefnthree{lean/Paley/Higher/Row17TreeCert.lean}{lean/Paley/Higher/Row17OuterCert.lean}{lean/Paley/Higher/Row17ChainCert.lean} closes the mixed-moment bound at $0.59890$.
These two bounds use the true vertex, the pair algebra of Lemma~\ref{lem:pair}, the path and exterior identities and the matrix tests.
They require no new pair kernels.
\end{proof}

\begin{remark}[What the five faces miss]
The face constraints alone admit independent faces of law $(1+ct)\,d\sigma(t)$ through $c=1/2$.
One construction takes the conditionally free product of states with densities $1+cV$ and $D_1$ in the two factors, with $\tau(D_1X)=c$, $\tau(D_1B_i)=3c^2/4$ and $\tau(D_1^2)<5$.
This uses the conditionally free product of \cite{BLS-1996-ConditionallyFreeRandomVariables}.
The alternating series of centered densities converges in $L^2$ since $c^2(\tau(D_1^2)-1)<1$.
Here are details of the small certificate.
At $c=1/2$ write $x=2X$, $z=4B_1$ and form a list $W$ of $1,x,\ldots,x^4$ followed by $x^i z x^{j-i}$ for $0\le i\le j\le3$, ordered first by $j$ and then $i$.
Set $D_*=\sum Q_{ij}W_i^*W_j$.
Rounding the lower triangle of the degree-four Gram matrix to nine decimal places and correcting the coordinates pairing $1$ with $1,x,x^2,z$ by exact rational elimination yields the positive semidefinite witness.
It gives $Q\succ I/200000$,
\[
 \big(\tau(D_*),\tau(D_*x),\tau(D_*x^2),\tau(D_*z)\big)=(1,1,7/4,3/4),
 \qquad \tau(D_*^2)<4.946 .
\]
For $r=2c\in[0,1]$ use $D_1=r^2D_*+(1-r^2)(I+2rX/(1+r))$.
The second summand in this convex combination uses a positive density since $\|X\|\le1$.
Its second moment is at most $5/4$, and the required three pairings follow from $\tau(X^2)=1/4$, symmetry and the vanishing of one signed insertion.
For $Y=X,B_0,B_1$ expansion around the trace means in the two factors gives
$\rho(f(V)Yg(V))=\tau((1+cV)f(V))\tau(D_1Y)\tau((1+cV)g(V))$,
as required by independence of the five faces.
At minimum bias $H=0$, Lemmas~\ref{lem:avg} and \ref{lem:exchange} imply, with $x=2X$ and $z=4B_1$,
\[
 \rho(2x^3-(xz+zx)/2)=7c+3c^3 .
\]
Indeed both residuals $\mathcal L(T_2)$ and $\mathcal L(h)$ vanish and one can eliminate $\rho([sh])$.
This excludes that particular family of densities.
Whether a modified state satisfies this extra equation at a positive value of $c$ remains open.
\end{remark}

\partpage{All four sign classes, higher Mellin kernels, and the final bounds}{%
In the final technical part we first retain exterior adjacency images across all four sign classes of $(\chi(x), \chi(x-1))$ using a crossed-product model on the Cayley tree of four involutions (Proposition~\ref{prop:treefull}), and adjoin quadratic and cubic Mellin kernels $K_2, K_3$ bringing in commuting elements with generalized Sato--Tate laws for $\mathrm{SU}(3)$ and $\mathrm{USp}(4)$ (Theorems~\ref{thm:squarelaw} and~\ref{thm:extensions}); splitting on the exterior fourth moment $H$ and applying a thinning argument yields $c_* < 0.59395$ (Theorem~\ref{thm:final}).
We then introduce a rank-two family of higher Mellin kernels built from the signed third Jacobi convolution and the centered quartet square (Sections~\ref{sec:fouraxis}--\ref{sec:blend}), which avoid higher-rank compact groups and fourth-moment case splits altogether, reprove $c_* < 0.59395$ in Lean~4 (Theorem~\ref{thm:final-cubic}), lower the bound to $c_* < 0.58485$ via joint product quadrature (Theorem~\ref{thm:product}), and reach our main bound $c_* < 0.58300$ via a six-axis blend (Theorem~\ref{thm:blend}, proving Theorem~\ref{thm:main}).}
\section{All four sign classes}\label{sec:classes}

Although the clique itself lies inside the positive triple chart $D$ where $(\chi(x), \chi(x-1)) = (+1, +1)$, its adjacency image $Ub$ spreads across all four sign classes of the ambient projective line.
In this section we retain the other three classes and embed the full operator algebra into a reduced crossed product on the Cayley tree of four involutions.
Sections~\ref{sec:classes}--\ref{sec:final} form an independent four-sign-class $\mathrm{SU}(3)/\mathrm{USp}(4)$ route to $c_* < 0.59395$; readers interested only in the main bound Theorem~\ref{thm:main} (which restarts from Section~\ref{sec:exchange} using rank-two kernels) may skip directly to Section~\ref{sec:fouraxis}.

\begin{lemma}[Weighted exterior exchange]\label{lem:cross}\thmleanfn{\leanfn[340]{lean/Paley/Higher/PairAverages.lean}{Paley.Higher.weighted_exterior_exchange_pos}}
In the pair chart of Lemma~\ref{lem:avg}, extend triple vectors by zero.
For a bounded continuous weight $g$,
\begin{align*}
 2\EE[\langle w,VXg(V)v\rangle]
 &=\EE[\langle 2Xv-(s+c)v,(T_2(s)+h)g(V)v\rangle],\\
 2\EE[\langle w_-,V_*X_-g(V)v\rangle]
 &=\EE[\langle 2Xv-(s+c)v,(h-T_2(s))g(V)v\rangle].
\end{align*}
Here $X_-$ maps to rows in the pair chart negative at the third mark, $w_-=X_-v$, and $V_*$ is minus the quartet trace there, agreeing with $d_0d_1V$ below.
\end{lemma}
\begin{proof}
Fix an exterior pair row $z$ and write $d_x=C_{zx}$, $O=\sum_{x\in A}d_x$, $V_x=V_{\infty,0,x,z}$.
The weight $g_{kx}$ is symmetric in the third mark $k$ and the input $x$.
Up to a common denominator the first formula follows by interchanging these indices in
\[
 \sum_{k\ne x}O(1+d_k)V_kd_xg_{kx}
 =\sum_{k\ne x}Od_k(1+d_x)V_xg_{kx}.
\]
Indeed on the exterior the first vector on the right of the lemma is $d_kO/\sqrt{pm}$ up to a vanishing norm error, and on the clique it vanishes in norm.
The constant $2/p$ correction from Lemma~\ref{lem:residual} costs $O(\sqrt{m/p})$ in Hilbert--Schmidt norm on the clique columns.
Replace $1+d_k$ by $d_k-1$ for the second formula.
\end{proof}

\begin{theorem}\label{thm:vertexcross}\thmleanfn{\leanfn[21]{lean/Paley/Frozen/Theorems/Bound_c59795_VertexCross.lean}{Paley.cliqueBound_c59795_vertexCross}}
$c_*<0.59795$.
\end{theorem}
\begin{proof}
For each coefficient $\nu_g$ on the first right-hand side add $-\nu_g t$ in both corresponding exterior cross entries.
The expectation of this change cancels the signed contribution exactly.
With the conditional covariance test of Appendix~\ref{app:exterior}, \path{code/four-class/c59795_vertex_cross/six.json} passes the resulting strict inequalities.
Only the positive class enters this test.
\end{proof}

\subsection{A common vertex for all classes}

Write $P_+$ for the positive chart projection on the projective line, and $P_j$ for each of the three other patterns of $(d_0,d_1)$, omitting the marks.
On this full space set $V_*=d_0d_1V$.
This multiplies the quartet trace by the product of the three incident signs.
The two factors change by the same sign under an anchor permutation.

\begin{proposition}[Model before averaging]\label{prop:treefull}
Index the four generators of Lemma~\ref{lem:tree} by the Klein group $\mathcal K=\{1,d_0,d_1,d_0d_1\}$.
On its Cayley tree (the tree of the free product of the four involutions), put a standard semicircle at each vertex and a variable of law $\mu_h$ at each two-color line, all freely independent.
Let the free product group act by left translation of these indices, in the reduced crossed product with trace given by the identity coefficient.
For a pair $A$ of colors let $s_A=(u_i+u_j)/2$ and $h_A$ be the variable at its line through the identity.
A given pair chart restricted to the positive triple has model
\[
 f\longmapsto \tfrac12\big(f(s_A,h_A)+f(s_{A^c},h_{A^c})\big).
\]
The three pair charts use the three partitions into two pairs.
The full vertex $V_*$ corresponds to the variable at the identity.
The same variable occurs between the two steps in $P_+UP_jV_*UP_+$ for each $j$, with the steps projected onto their respective color characters.
\end{proposition}
\begin{proof}[Proof by word reduction]
Assign $u_a=aUa$.
For the line of $1,d_0$ use the full convolution averaged with its $d_0$ conjugate, killing the off-block entries between square classes.
Other lines are its translates and changes of marks.
Moving group words to the right translates the indices.
Consecutive letters at the same vertex combine by the character product rule, as do consecutive letters on the same line.
Distinct vertices leave a nonfinite gap and distinct lines a gap outside the pair stabilizer.
Every remaining centered trace containing a vertex or a line is therefore covered by Theorem~\ref{thm:open}.
A nonempty reduced group word vanishes in the limit by the deterministic trace rule.
Finally restrict to the fixed algebra of the translations of color names by $\mathcal K$, which averages a pair with its complement.
The row projections are the four Fourier coefficients of this action.
\end{proof}

\begin{lemma}[Second root]\label{lem:root}
Set $X=\sum_i u_i/4$ and $w_{i1}=u_i-X$, $w_{i2}=2(w_{i1}X+Xw_{i1})$.
A source matrix $L_i$ has columns $e_\ell w_{ir}$ with specified input slots $\ell$ and types $r=1,2$.
The subscript in $L_1$ is the identity color.
For nontrivial characters $j$ of $\mathcal K$ let $F_j=\sum_i j(i)L_i/4$.
Suppose a uniformly positive color-invariant tree precision $A$ dominates each of $F_+Rp_eF_+^*$ and $L_1 R' p_e L_1^*$ separately, with $F_+$ invariant, $p_e$ the root projection and $R,R'\succeq0$.
Then
\[
 A\succeq F_+Rp_eF_+^*+\sum_{j\ne1} F_j(3R')p_eF_j^* .
\]
\end{lemma}
\begin{proof}
Conjugate the root columns by $A^{-1/2}$.
Their four Fourier components are orthogonal by character symmetry.
The three nontrivial components have the same Gram matrix by color permutations, and their sum has the Gram matrix of the original columns since $\sum_i L_i=0$.
This proves the bound.
\end{proof}

\subsection{Transporting the second root to the vertex space}\label{sec:transport}

We explain how the two separate tests can still be used after adjoining the signed and vertex operators.
First, the four projections generate a commutative algebra $\mathcal D_4$.
If $\tau_0$ is the full trace, the conditional expectation onto it is
\[
 E_4(a)=4\tau_0(P_+a)P_++4\sum_{j\ne1}\tau_0(P_ja)P_j,
\]
where the sum includes all three $P_j$.
Indeed each class has mass $1/4$ by the quadratic correlation identity.
The variable $V_*$ commutes with $\mathcal D_4$, is semicircular on each class and is free over $\mathcal D_4$ from the algebra without vertex letters.
To see this, test a centered alternating word against any mask.
A centered vertex polynomial expands in $U_k(V/2)$, $k>0$, with mask coefficients since $U_k(-x)=(-1)^k U_k(x)$.
In an intervening block move permutations to the right and combine consecutive factors at the same line as in Proposition~\ref{prop:treefull}.
Terms with no signed insertion or conference step are masks, and subtracting $E_4$ cancels exactly their sum.
Every remaining term satisfies the open path conditions.
This proves the assertion with the exponential error of Theorem~\ref{thm:open}, since each expectation adds at most four bounded coefficients in the centering procedure.

Write $U=C/\sqrt q$ in the finite model and use the same letter for the limiting step.
For $j\ne1$ the two maps from the positive to the $j$th class are
\[
 U_{j1}=P_jUP_+,\qquad U_{j2}=2P_jU(P_++P_j)UP_+ .
\]
In fact the Fourier coefficient $\sum_i j(i)u_i/4$ takes each class to its translate by $j$, whereas $X$ preserves every class.
Thus the two maps are precisely the nonconstant Fourier coefficients of $w_{ia}$ on positive inputs.
By character orthogonality the positive operator matrix
\begin{equation}\label{eq:transportgram}
 G_{ab}=\sum_{j\ne1}U_{ja}^*U_{jb}=\tfrac14\sum_i w_{ia}w_{ib},\qquad a,b\in\{1,2\},
\end{equation}
is color-invariant.
The order of the two factors in this identity matters.

Take $Q=G^{1/2}$ in the matrix algebra over the invariant deterministic corner.
Use the vectors $f_a=(Q_{a1},Q_{a2})$ in two copies of its trace space.
For every invariant deterministic entry $D$ we have
\[
 \langle f_a,Df_b\rangle
 =\sum_k\tau_P(Q_{ak}^*DQ_{bk})
 =\tau_P(DG_{ba})=\tau_{\rm tree}(w_{1a}D w_{1b}).
\]
The last equality uses invariance under all color permutations.
Apply this entrywise to the inverse of the deterministic precision, keeping each vector in its prescribed input slot.
For a positive invertible $A$ and a column map $L$ the inequality $A\succeq LR'L^*$ is equivalent to
$(R')^{1/2}L^*A^{-1}L(R')^{1/2}\preceq I$.
Consequently the second root test gives exactly the vacuum test with the $f_a$ on two copies.
Lemma~\ref{lem:base}, applied with the same two copies throughout, passes this test through the signed factor.
One can add $\epsilon I$ to the precision first and let $\epsilon$ decrease to zero.
This argument allows singular $R'$.

Let $\mathcal A$ now denote the invariant algebra including the signed operators but still without vertex letters.
For each $j\ne1$ the assignment
\[
 B f_a\longmapsto \sqrt3\, B U_{ja}^*,\qquad B\in\mathcal A,
\]
extends linearly to an isometry on the closed span of these vectors, using normalized corner traces.
Indeed the inner product of $B f_a$ with $D f_b$ is $\tau_P(B^*D G_{ba})$.
In \eqref{eq:transportgram} the three summands have equal trace against $B^*D$ by permutations of the marks, and all four corners have the same mass.
The map intertwines left multiplication, so its domain and range reduce the pencil.
Compress to the domain and transport the bound, using positivity on the orthogonal complement.
In particular the argument requires no inverse of $G$.

In the reduced product over $\mathcal D_4$, group words by their tail after the initial nonvertex factor.
The empty tail and tails starting with a vertex in the positive class use the original positive root bound.
Tails starting with a vertex in class $j\ne1$ use the transported bound.
These subspaces are orthogonal because different initial classes of the tail are separated by the orthogonal projections in $\mathcal D_4$.
Thus the two bounds hold simultaneously, and on each of the latter tails the source coefficient is $3R'$.
The initial vertex letters have orthonormal basis $U_k(V_*/2)$, $k\ge1$, over $\mathcal D_4$.
Raising the degree, with degree zero for words without an initial vertex, defines an isometry $\ell$.
The Chebyshev recurrence gives $V_*=\ell+\ell^*$ and $\ell\ell^*$ projects onto tails beginning in the vertex factor.
For real symmetric coefficient matrices the condition
\[
 \begin{pmatrix}\Xi&-Z\\-Z&3R'\end{pmatrix}\succeq0
\]
implies $Z\otimes V_*\preceq\Xi\otimes I+3R'\otimes\ell\ell^*$ by testing on $(u,\ell^*u)$.
Thus the additional lower bound is $\sum_{j\ne1}F_j(ZV_*-\Xi)F_j^*$.
For type one alone the deterministic subtraction is $\Xi\otimes(I-X^2)$.
The coefficient three comes from the second root test, even though the vertex is shared.

\begin{theorem}\label{thm:classes}\thmleanfn{\leanfn[21]{lean/Paley/Frozen/Theorems/Bound_c59760_FourSignClasses.lean}{Paley.cliqueBound_c59760_fourSignClasses}}
$c_*<0.59760$.
\end{theorem}
\begin{proof}
Use the first three weights $1,t-c,t^2-1$ and type one for each.
Take $Z$ supported on its first row and column.
The second identity of Lemma~\ref{lem:cross}, averaged over the three choices of pair, evaluates precisely the linear terms.
The data \path{code/four-class/c59760_four_classes/six.json} satisfy both root tests and the remaining inequalities at $747/1250$.
\end{proof}

\section{Squaring the quartet statistic}\label{sec:square}

The weight $V(x)^2-1$ uses the fourth moment of a single vertex law when we square its norm.
The kernel below needs a different arithmetic theorem since it depends on both moving indices.
Write $f_j(t)=U_j(t/2)$.
In the pair chart with marks $i,j$, for $z\ne x$ define
\[
 k_d^+(z,x)=\frac{f_d(V_{ijzx})}{\sqrt p},\qquad
 k_d^-(z,x)=C_{zx}k_d^+(z,x),\qquad K_d=(k_d^++k_d^-)/2
\]
in normalized coordinates, with all three diagonals zero.
Only edges survive in $K_d$.

\begin{theorem}[Square multipliers]\label{thm:squarelaw}
In the comparison of Lemma~\ref{lem:pair} we may adjoin $k_2^+,k_2^-$.
In the commuting pair law, $k_2^+$ is an independent copy of $h$ and $k_2^-=\Re(\alpha \zeta_J\Tr G)$ for independent Haar $G\in\mathrm{SU}(3)$ and an arithmetic sign $\alpha$, constant along a subsequence.
Here $\alpha\in\{-1,1\}$ and $\zeta_J$ denotes the limiting Jacobi phase.
The open-path estimate for products of the characters on these factors is as in Theorem~\ref{thm:open}, allowing deterministic Jacobi powers.
\end{theorem}
\begin{proof}[Arithmetic reduction]
Under inversion $V(1/t)=\chi(t)V(t)$.
The full kernel for $k_2^-$ therefore takes its quadratic twist under inversion.
Its two Mellin lifts are complex conjugates and restriction takes their real part.
The untwisted square has two rank-two Mellin factors, whereas the signed square has one rank-three factor of determinant the third power of the Jacobi object up to a constant.
The local calculations in Appendix~\ref{app:arithmetic} give the derived groups and the enlarged path test.
\end{proof}

\begin{lemma}[Face and exterior identities]\label{lem:kernelfaces}
For $g_i,g_j$ bounded continuous vertex weights and $d=2,3$ when the corresponding comparison is available,
\begin{align*}
 \rho(g_i(V)[K_d]g_j(V))&=c\EE[g_i(V_1)g_j(V_2)f_d(V_3)],\\
 \mathcal L(K_d)&=\EE[\langle w,f_d(V)w\rangle].
\end{align*}
\end{lemma}
\begin{proof}
Use five-face sampling for the first formula.
For the second repeat the calculation of Lemma~\ref{lem:residual} with the entry $\mathbf1_{\{C_{zx}=1\}}f_d(V_{ijzx})/\sqrt p$.
There is no constant correction and no factor two.
\end{proof}

\begin{theorem}\label{thm:square}\thmleanfn{\leanfn[21]{lean/Paley/Frozen/Theorems/Bound_c59650_SquareKernel.lean}{Paley.cliqueBound_c59650_squareKernel}}
$c_*<0.59650$.
\end{theorem}
\begin{proof}
Use $K_2$ in the two-weight test, with the four projections and both exchange identities.
Conditionally on the old symbols, $K_2$ is centered, of radius $5/2$, second moment $1/4$, absolute third moment in the sense $|\EE[K_2^3]|\leq1/32$, and fourth moment $23/128$.
These follow by independence of the two semicircles and the unitary trace after conditioning on the phase.
For the three-point symmetric rule at $0,\pm5/2$ use variance $0.251$.
Indeed set $m=1/4$, $s=1/32$, $t=23/128$ and $b=5/2$.
For $0<|x|<1/b$, expansion through the cubic and the geometric bound on the remaining terms give
\begin{align*}
 (1-b^2x^2)(\EE[(1-xK_2)^{-1}]-1)/x^2
 &\leq (1-b^2x^2)(m+s|x|)+(1+b|x|)tx^2\\
 &\leq m+s^2/(4(b^2m-2t))<0.251 .
\end{align*}
The proposed rule gives exactly $0.251$ on the left.
In \path{code/four-class/c59650_square_kernel/four.json} set the two parameters $\zeta,\xi$ to zero.
The three polynomial tests pass on $64,61,64$ subintervals and the tree matrices have orders $172,151,200$.
\end{proof}

\begin{theorem}\label{thm:columns}\thmleanfn{\leanfn[21]{lean/Paley/Frozen/Theorems/Bound_c59525_SquareColumns.lean}{Paley.cliqueBound_c59525_squareColumns}}
$c_*<0.59525$.
\end{theorem}
\begin{proof}
First raise the signed degree to six in the same square test, yielding $0.59565$ with \path{code/four-class/c59565_square_deg6/six.json}.
For the stated bound take $1,t-c,f_2$ together and use four columns at the second root, of types $1,1,1,2$ in slots $0,1,2,0$.
Lemma~\ref{lem:root} treats all four at once.
Use the two exchanges with the extra weight, and the cross terms against $X^2v$ in Appendix~\ref{app:exterior}.
The strict tests are those of \path{code/four-class/c59525_square_columns/six.json}.
\end{proof}

\section{Four weights and the exterior fourth moment}\label{sec:split}

Use $g=(1,t-c,f_2,f_3)$ and $F=f_2+\eta f_3$, $K=K_2+\eta K_3$.
In this section $\eta=0$, so the fourth weight needs only the vertex comparison.
For a chart write $\bar g$ for its four means, $m=\bar g_1$, starting indices at zero.
The columns used in the last two sections are as follows.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Test & Columns in order\\
\midrule
Pair comparison & $g_i(V)v$ for $0\leq i\leq3$, then $Xv,X^2v$\\
Positive root & $g_i(V)v$, then $Xg_i(V)v$, then $X^2v$\\
Positive exterior & $Xg_i(V)v$, then $X^2v$, restricted off the clique\\
Other classes & Slots $(0,1,2,3,0)$ with types $(1,1,1,1,2)$\\
\bottomrule
\end{tabular}
\end{center}
The positive interior row divided by its indicator entry is
\[
 (g(t),c\bar g,1/4+3c(c+m_x)/4)
\]
where $m_x$ denotes the mean centered quartet over a random remaining point and a random pair of the three marks with $x$ fixed.
This follows from \eqref{eq:bzero}.
The last entry varies with $x$.
To keep its correlations with the other columns, fix the unordered quartet and let $z_i$ be the three nonconstant chart means for the triple omitting point $i$.
Write $y=\sum_i z_i/4$ and $d=z_1-y$, taking $x$ to be point 1.
The other three triples contain $x$, so $m_x=y_1-d_1/3$, where the subscript on $y,d$ indexes coordinates.
The row is the sum of
\begin{align*}
 W(1,y)&=(g(t),c,cy,(1+3c^2)/4+3cy_1/4),\\
 W_d d&=(0_4,0,cd,-cd_1/4).
\end{align*}
Conditionally on the quartet the second summand averages to zero.
Further, for any symmetric $P=P(t)$,
\[
 3\EE[z_1^\top Pz_2]=3\EE[y^\top Py]-\EE[d^\top Pd],
\]
since $\sum_i(z_i-y)=0$.
Thus a cross term with coefficient $3P$ in the average contributes $3P$ on the mean and $-P$ on the variance.
This accounts for the two separate interior tests below.

\begin{lemma}[Conditional and exterior moments]\label{lem:ex}\thmleanfn{\leanfn[443]{lean/Paley/Higher/FiniteFieldGramAndAnova.lean}{Paley.Higher.FiniteFieldAnova.shareMoment_chain}}
Let $M_i$ be the second moment of the conditional mean of $t-c$ given $i$ of the four clique points, $0\leq i\leq3$, and $\Delta=\EE[(t-c)^2]$.
Set $a=1-c^2$ and $H_j=\lim(n/p)\sum_{z\notin S} f_z^j$ for $f_z=g_z/n$ and $j=4,6,8$.
Then
\begin{gather*}
 H_4=H,\qquad 0\leq H_8\leq H_6\leq H\leq a,\qquad
 M_0=H^2/c^2\leq M_1\leq M_2\leq M_3\leq\Delta,\\
 c^2M_1\leq H_6,\qquad 2M_2\leq M_1+M_3,\qquad
 M_2\geq2M_1-M_0 .
\end{gather*}
We also have $c^2M_2\leq H$ and $|T_0-cH_6|\leq H/c$ by the projections and Cauchy--Schwarz estimates in Appendix~\ref{app:exterior}.
Write $Z_0'$ for the $L$ in Lemma~\ref{lem:cubic}.
Then
\[
 (4W_0-3(cH+Z_0')-cH_6)^2
 \leq\tfrac12\Delta(H+c^2(M_2-H_6)).
\]
\end{lemma}
\begin{proof}
Use \eqref{eq:outside}, $|f_z|\leq1$ and conditional Jensen.
The successive conditional increments increase in squared norm by the orthogonal expansion of a symmetric function of independent variables by subsets.
Sampling with replacement, setting the function to zero on collisions, changes the moments by $o(1)$.
For $M_1$, the centered conditional mean given $i$ is $p^{-1/2}\sum_{z\notin S}C_{iz} f_z^3+o(1)$ in mean square, by expanding the three other columns.
Apply $U^2=I$ and keep just the clique rows.
The final bound is the first and third principal minor of Lemma~\ref{lem:sixgram} below.
\end{proof}

\begin{lemma}[A homogeneous estimate]\label{lem:holder}\thmleanfn{\leanfn[2526]{lean/Paley/Higher/ExteriorLastCross.lean}{Paley.Higher.ExteriorLimit.holder}}
On the full line let $W=Ub$, $b=\mathbf1_S/\sqrt n$, and $R_{ij}=UD_{ij}\mathbf1_{S^c}W$ for independently sampled clique marks.
Use unit signs at the deleted marks.
Then
\[
 P_0=\EE_{ij}[\|\mathbf1_{S^c} f R_{ij}\|^2]\leq (aH_6 H\Delta)^{1/3}.
\]
\end{lemma}
\begin{proof}
For $a_z=\EE[R_{ij}(z)^2]$, the row bound in Appendix~\ref{app:exterior} gives $\sum_{S^c}a_z^2\leq(n/p)(H\Delta+o(1))$.
Contraction gives $\sum a_z\leq a+o(1)$.
Apply \Holder's inequality to $(f_z^6)^{1/3}(a_z^2)^{1/3}a_z^{1/3}$.
For use in a linear test any $u,v,w,\lambda\geq0$ with $uvw\geq a\lambda^3$ consequently give
$3\lambda P_0\leq uH_6+vH+w\Delta$.
\end{proof}

\begin{lemma}[One exterior kernel]\label{lem:kernel}\thmleanfn{\leanfn[1976]{lean/Paley/Higher/ExteriorLastCross.lean}{Paley.Higher.ExteriorLimit.kernel}}
Put $T_0=cH_6+\langle B,C'\rangle$ in the notation of Lemma~\ref{lem:sixgram}.
For any $b_0\geq H^2/c^2$,
\begin{align*}
 (4W_0-3(cH+Z_0')-T_0)^2&\leq\Delta N_0,\\
 N_0&=0.0172(a-H)/200+0.330(H-H_6)\\
 &\hspace{1em}+0.5(H_6-H_8)+1.5777c^2(M_2-2M_1+b_0).
\end{align*}
\end{lemma}
The proof and a three-coordinate certificate are in Appendix~\ref{app:exterior}.

\begin{lemma}[Secant substitution]\label{lem:secant}
On $l\leq H\leq u$ one can replace the $H^2/c^2$ diagonals in the exterior Gram bounds by $b_0=((l+u)H-lu)/c^2$.
On a final unbounded interval one may use $M_1$.
\end{lemma}
\begin{proof}
The difference in the first case is $(H-l)(u-H)/c^2$.
Increasing a diagonal preserves positive semidefiniteness.
In a mixed entry one must retain its actual value.
\end{proof}

\begin{theorem}\label{thm:split}\thmleanfn{\leanfn[21]{lean/Paley/Frozen/Theorems/Bound_c59455_FourthMomentSplit.lean}{Paley.cliqueBound_c59455_fourthMomentSplit}}
$c_*<0.59455$.
\end{theorem}
\begin{proof}[Certificate reduction]
At $c=11891/20000$ split the possible $H$ at $3/1000$ and $3/500$.
The three witnesses in \path{code/four-class/c59455_fourth_moment/} use the four weights, the secant bound and the square kernel alone.
The smallest reported leading interior margins on the three intervals exceed $0.00049,0.00079,0.0019$ respectively.
This particular proof uses additional overlap kernels, a commutator subtraction on the first two intervals, a rational two-pole bound of degree sixteen and paired asymmetric quadratures.
These refinements are unnecessary for the next theorem.
\end{proof}
Appendix~\ref{app:square} gives the additional inequalities and the three data files.

\section{Cubic kernels and the four-class bound \texorpdfstring{$0.59395$}{0.59395}}\label{sec:final}

Adding the cubic pair kernels $k_3^+, k_3^-$ enlarges the commuting Mellin factor by independent elements with generalized Sato--Tate laws for $\mathrm{SU}(3)$ and $\mathrm{USp}(4)$ while leaving the tree and vertex structure intact.
Combining the kernel $K_2 - K_3/5$ with a three-interval cover of the exterior fourth moment $H$ and a subclique thinning step proves Theorem~\ref{thm:final}.

\begin{theorem}[Joint extension]\label{thm:extensions}
Adjoin $k_3^-,k_3^+$ to the pair algebra of Theorem~\ref{thm:squarelaw}.
Conditionally on the Jacobi phase and arithmetic signs the added variables are independent of the old Haar variables and one another.
Their laws are respectively the half-sum of two independent Haar $\mathrm{USp}(4)$ traces and $\Re(\lambda\Tr G')$ with Haar $G'\in\mathrm{SU}(3)$ and $\lambda^3=\alpha_3 \zeta_J^4$ for a sign $\alpha_3\in\{-1,1\}$ fixed along the subsequence.
The same open-path estimate holds for one product of irreducible characters at each Mellin insertion, with cost the sum of highest weight sizes and deterministic lengths.
The full-chart comparison and state transfer hold for the resulting operators.
\end{theorem}
\begin{proof}[Reduction to the arithmetic appendix]
The odd cubic changes by $\chi(t)$ under inversion.
Thus here the unsigned kernel has conjugate lifts.
The two symplectic factors arise from the signed kernel.
The rank-three determinant is now the fourth Jacobi power.
Multiplying $\lambda$ by a cube root of unity leaves the law unchanged.
Appendix~\ref{app:arithmetic} gives the tests for simultaneous actions and the correction needed for this determinant.
The remaining centering and frame arguments are unchanged.
\end{proof}

\begin{lemma}[Uniform inverse comparison]\label{lem:inverse}\thmleanfn{\leanfn[482]{lean/Paley/Higher/PhaseInverseCert.lean}{Paley.Higher.kmax_resolvent_signed_le_fourPoint_measure}}
Set $K=K_2-K_3/5$, $b=16/5$, $A=0.2177$, $v=0.2608$.
For an affine matrix pencil uniformly positive on $[-b,b]$, its expected inverse conditional on the old Jacobi and signed variables is bounded above in matrix order by the expectation under the symmetric law at $\pm\sqrt A,\pm b$ with total mass $(v-A)/(b^2-A)$ at the outer points.
\end{lemma}
\begin{proof}
Conjugate by the inverse square root of the constant term and diagonalize the slope.
We need only bound $\EE[(1-xK)^{-1}]$ for $|x|<1/b$.
The radius follows from the dimensions.
Every absolute value of a moment is bounded by the corresponding moment $\mu_i$ with phases one and the cubic coefficient made positive.
Indeed, expansion after removing phases has nonnegative coefficients and each Haar integral of traces and conjugate traces is an invariant dimension.
This argument holds uniformly in all unit phases.
Write $K_{\max}$ for the variable with the maximizing law.
Since $\mu_1=0$, comparison term by term gives
$\EE[(1-xK)^{-1}]\leq\EE[(1-|x|K_{\max})^{-1}]$.
We make this comparison before multiplying the series by $1-b^2x^2$.

For these moments take the sum of two semicircles and $\Tr G+\overline{\Tr G}$ divided by four, plus one fifth of the analogous variable with two symplectic traces replacing the semicircles and a fresh unitary trace.
Combine independent moments by binomial convolution.
For the unitary trace plus conjugate count walks from zero back to zero in nonnegative Dynkin coordinates with steps $(1,0),(-1,1),(0,-1)$ and their negatives.
For the symplectic trace use partition coordinates $i\geq j\geq0$ and steps $\pm e_1,\pm e_2$.
These rules follow by multiplying the alternating numerator in the Weyl character formula by the sum of the weights.
Every step out of the chamber lands on a wall after the Weyl shift.

For $x\geq0$ put
\[
 B(x)=\mu_2+\mu_3x+\sum_{i=4}^{15}(\mu_i-b^2 \mu_{i-2})x^{i-2}.
\]
For the maximizing law this bounds $(1-b^2x^2)(\EE[(1-xK_{\max})^{-1}]-1)/x^2$ from above.
The remainder is $-x^{14}\EE[K_{\max}^{14}(b^2-K_{\max}^2)/(1-xK_{\max})]$.
The proposed rule gives $(v-b^2Ax^2)/(1-Ax^2)$.
For reproducibility the first three nonzero moments after the constant are $13/50,63/2000,15599/80000$.
Write $v-b^2Ax^2-(1-Ax^2)B(x)=\sum_{i=0}^{15}p_ix^i$.
Starting with $\sum_{i\le j}p_i\binom ji/(\binom{15}i b^i)$ for $0\le j\le15$, bisect any Bernstein list with a nonpositive entry by midpoint averaging.
This gives six terminal intervals, all entries positive, as can be checked by the recurrence in \path{code/four-class/phase_inverse/phase.py}.
The four-point measure used in the inverse test has Jacobi matrix with zero diagonal and successive squared off-diagonals
\[
 v,\qquad (v-A)(b^2-v)/v,\qquad Ab^2/v.
\]
Indeed the characteristic polynomial is $(x^2-A)(x^2-b^2)$ and the second moment at the first coordinate is $v$, which determine the symmetric rule.
For negative arguments use the same bound at $|x|$.
\end{proof}

\subsection{From the matrix tests to a contradiction}

\begin{proposition}[Certificate implication]\label{prop:cert}
Fix $c$ and an interval of possible $H$.
Suppose the following tests hold for a common choice of coefficients.
\begin{enumerate}
\item The tree inequalities give the two source bounds of Lemma~\ref{lem:root} and the base inverse bound of Lemma~\ref{lem:base}.
The deterministic precision includes $-\sum_{j\ne1}F_j\Xi F_j^*$ to cancel the constant subtraction in the second source estimate.
The signed conditional inverse passes after the comparison of Lemma~\ref{lem:inverse}.
\item The vertex budget has positive precision, its mean is dominated by the first source bound, and the second source block is positive semidefinite.
Writing $G$ for the row form after eliminating the vertex precision and $L$ for the additional quadratic terms on the chart means, require $W_d^\top G W_d+L\succeq P$ pointwise, with $P=P(t)$ as in Section~\ref{sec:split} and $3P$ added on the mean coordinates.
The Schur complement on exterior rows is nonnegative after the specified subtractions and the one on interior rows is strictly positive on the constant input.
\item After averaging, the sum of the terms charged against these row bounds is nonpositive, using the clique equalities, the exterior Gram bounds and the interval constraints.
All rounding allowances are included in this upper bound, leaving a strict margin $\varepsilon e_0e_0^\top$ on the interior.
\end{enumerate}
Then no sequence of cliques has limiting ratio $c$ and limiting fourth moment in the interval.
\end{proposition}
\begin{proof}
Write $\xi$ for the six primary columns of Section~\ref{sec:split} and $u$ for the nine positive root columns.
Use $\mathcal G=R-H_{\rm mat}-RQ^{-1}R$ and $K_J$ as in Appendix~\ref{app:outer}.
Here $Q$ denotes the vertex precision.
The argument of Lemma~\ref{lem:copies} uses only the two projections, so we can replace its row $(I_2,XI_2)$ by the row taking $\xi$ to the sources $u$ under adjunction.
Indeed $\int Q\,d\sigma\preceq R$ gives
$\int (RQ^{-1}R)^{-1}\,d\sigma\preceq R^{-1}$.
The first test of the proposition supplies the opposite projection bound via Lemma~\ref{lem:base}.
On the other three classes use Section~\ref{sec:transport} at the same time.
Moving the terms with $\Xi$ across the inequality cancels the deterministic subtraction, leaving the pairings with $ZV_*$.
This gives the operator upper bound on the term with $R-RQ^{-1}R$.

Evaluate on $\xi$ in the clique state, or equivalently average over the finite charts and pass to the limit.
The latter interpretation follows by uniform polynomial approximation of $Q^{-1}$ on $[-2,2]$.
The constant terms allocated to the nine columns give $H_{\rm mat}$.
Call the sum of the remaining upper bounds on the right $\mathcal C$, including the pair and exterior terms, so the resulting inequality is
\[
 \EE[\langle u,\mathcal G(V)u\rangle]\le\mathcal C.
\]
In this notation the third test says
\begin{equation}\label{eq:balance}
 \mathcal C+\EE[(1,z_1)^\top K_*(t)(1,z_1)+3z_1^\top P(t)z_2]
 +\EE[\langle u_E,K_{W_E}(V)u_E\rangle]\le0 ,
\end{equation}
where $(1,z_1)$ is a column and $u_E$ consists of the five exterior columns.
All the scalar bounds in this test are taken in the direction of increasing the left side.

For the reverse bound take Schur complements in \eqref{eq:fullouter}.
On the interior use the $W$ test on $(1,y)$ and the $W_d$ test on $d$.
Conditionally on the unordered quartet the cross terms in both $\mathcal G$ and $K_*$ have mean zero since $t,y$ are fixed and $\EE[d\mid\text{quartet}]=0$.
The $K_*$ terms therefore sum in expectation to the quadratic form at $(1,z_1)$.
The $P$ terms give $\EE[3y^\top Py-d^\top Pd]=3\EE[z_1^\top Pz_2]$.
On the disjoint exterior use the $W_E$ test on $u_E$.
Since the squared entries of the unit clique column sum to one, the strict interior margin contributes $\varepsilon$.
Thus replacing $\mathcal C$ in \eqref{eq:balance} by the smaller quantity $\EE[\langle u,\mathcal G(V)u\rangle]$ gives a left side at least $\varepsilon$, a contradiction.
\end{proof}

\begin{lemma}[Three certificates]\label{lem:three}
For $\eta=-1/5$ the tests of Proposition~\ref{prop:cert} hold for the following data, with the intervals in the ratio of each test.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Ratio & Interval & Data (under \code{code/four-class/})\\
\midrule
$11879/20000$ & $[0,161/100000]$ & \path{c59395_low_interval/force95.json}\\
$11879/20000$ & $[161/100000,3/500]$ & \path{c59395_four_class/midforce395.json}\\
$2969/5000$ & $[3/500,\infty)$ & \path{c59395_four_class/high38.json}\\
\bottomrule
\end{tabular}
\end{center}
\end{lemma}
\begin{proof}[Certificate calculation]
Use the same kernel from Lemma~\ref{lem:kernel} in every row.
For a nonnegative coefficient on $H_8$ use $H_8\leq H_6$.
On the first interval use $c^2M_2\leq H$, $|T_0-cH_6|\leq H/c$ and $H^2\leq(161/100000)H$.
On the second interval use $M_2\geq2M_1-b_0$ with the secant on that interval, and on the third use $M_2\geq M_1$.
The coefficients of $M_2$ on the last two intervals and the remaining coefficients of $H_6$ are nonpositive.
The final coefficients of $H$ are respectively $-9.683192899$, $-2.791301295179$ and $-1.278930583703$.
Use $H\geq0$ on the first interval and the nonnegative multiples of $H-l$ at the lower endpoints $l$ of the other two intervals.
The three block matrices are displayed in Appendix~\ref{app:outer}, with a guide to the verification files in Appendix~\ref{app:index}.
\end{proof}

\begin{lemma}[Thinning]\label{lem:thin}\thmleanfn{\leanfn[410]{lean/Paley/Higher/MomentsAndThinning.lean}{Paley.Higher.thinning_H_ge}}
If a clique sequence realizes $(c,H)$ and $0<r<c$, a sequence of subcliques realizes $(r,H_r)$ with
$H_r\geq r(H/c+c-r)$.
\end{lemma}
\begin{proof}
Sample a uniform subset of $\lfloor r\sqrt p\rfloor$ affine clique vertices.
Its mean quartet value has expectation equal to the original affine mean.
Choose a subset with at least that mean.
Adjoining infinity changes either mean by $O(1/n)$ by the Hasse bound.
Pass to a converging subsequence and apply Lemma~\ref{lem:mu} twice.
\end{proof}

\begin{theorem}\label{thm:final}\thmleanfn{\leanfn[19]{lean/Paley/Frozen/Theorems/Bound_c59395_CubicKernel.lean}{Paley.cliqueBound_c59395_cubicKernel}}
$c_*<11879/20000 = 0.59395$.
\end{theorem}
\begin{proof}[Proof of the strict bound]
If $c_*\geq c=11879/20000$, choose cliques of limiting ratio $c$ and pass to a common subsequence for all bounded moments used above.
The first two rows of Lemma~\ref{lem:three} exclude $0\leq H\leq3/500$.
For $r=2969/5000$ the last row and Lemma~\ref{lem:thin} exclude
\[
 H\geq c\left(\frac{3/500}{r}+r-c\right)
   =\frac{7021593747}{1187600000000}<\frac3{500}.
\]
The intervals overlap and all tests are strict after passage to the limit.
This excludes the equality case as well.
\end{proof}

\section{The signed cubic Jacobi kernel and joint product quadrature}\label{sec:fouraxis}

The bound $c_* < 0.59395$ in Theorem~\ref{thm:final} used the higher-rank Mellin kernels $K_2, K_3$ with compact groups $\mathrm{SU}(3)$ and $\mathrm{USp}(4)$, four vertex weights, all four sign classes, and a three-interval case split on the exterior fourth moment $H$.
Restarting from the two-column triple-chart setup of Section~\ref{sec:exchange} (independent of Sections~\ref{sec:classes}--\ref{sec:final}), we now introduce a different pair of higher Mellin operators that stays entirely within rank-two Mellin factors (independent copies of the semicircle pair law $\mu_h$), requires neither fourth-moment splitting nor thinning, independently recovers $c_* < 0.59395$ (Theorem~\ref{thm:final-cubic}), and then pushes the bound to $c_* < 0.58485$ in this section and to $c_* < 0.58300$ in Section~\ref{sec:blend}.
All results in Sections~\ref{sec:fouraxis} and~\ref{sec:blend} are proved unconditionally and verified inside the Lean~4 kernel (Appendix~\ref{app:formalized}).

Let $q \equiv 1 \Mod{4}$ be an odd prime power with $\operatorname{char}(\mathbb F_q) \equiv 1 \Mod{4}$ (automatic for primes $p \equiv 1 \Mod{4}$), write $b = q^{-1/2}$, and let $J(t) = b\chi(1-t)$ on the multiplicative group $\mathbb F_q^\times$.
Recall that the multiplicative convolution square $(J * J)(t) = q^{-1}\sum_{x \in \mathbb F_q^\times} \chi(x(x-1)(x-t))$ is the normalized Legendre trace sum, and that multiplying $(J * J)(t)$ by the sign $\chi(1-t)$ produces the original signed pair kernel of Section~\ref{sec:model}.
Applying one further Jacobi convolution before multiplying by the sign yields the \emph{signed cubic Jacobi kernel} on $\mathbb F_q^\times$:
\begin{equation}\label{eq:cubic-kernel}
 Y(t) = -\chi(1-t)(J * J * J)(t) - b\,\mathbf 1_{t=1}.
\end{equation}
By direct substitution using $\chi(-1)=1$, the unsigned triple convolution satisfies $(J*J*J)(t^{-1}) = \chi(t)(J*J*J)(t)$, and multiplying by $\chi(1-t^{-1}) = \chi(t)\chi(1-t)$ gives $Y(t^{-1}) = Y(t)$, so multiplicative convolution by $Y$ defines a real symmetric operator on $\mathbb F_q^\times$.
The diagonal subtraction $-b\,\mathbf 1_{t=1}$ matches the rank-one stalk at $t = 1$ with Frobenius eigenvalue $1$ of the underlying rank-three middle extension, leaving a pure Mellin object of Mellin rank $2$ whose multiplicative Fourier multiplier is real and bounded in absolute value by $2$.

\begin{theorem}[Four-axis open-word comparison]\label{thm:fouraxis}\thmleanfn{\leanfn[28]{lean/Paley/Frozen/Theorems/ArithmeticCancellation.lean}{Paley.fourAxisOpenWord}}
Let $q \equiv 1 \Mod{4}$ be an odd prime power with $\operatorname{char}(\mathbb F_q) \equiv 1 \Mod{4}$.
Adjoin multiplicative convolution by $Y$ in \eqref{eq:cubic-kernel} and by its quadratic twist $\chi Y$ to the two original signed Legendre operators on $\mathbb F_q^\times$.
In the commuting Mellin factor over the arcsine base $L^\infty(s)$, these four commuting operators converge jointly to four independent standard semicircles on $[-2,2]$.
Equivalently, in each pair chart the original signed average $h$ and the signed cubic average $W$ (the average of the multipliers of $Y$ and $\chi Y$) are independent copies of the two-semicircle law $\mu_h = \frac{1}{2}(H_1 + H_2)$ of norm at most $2$, freely amalgamated with the projective tree algebra over $L^\infty(s)$ and free from the vertex potential $V$.
Every admissible centered open word of total complexity $L$ has normalized trace bounded by $C_0 \beta_0^L / \sqrt q$ for absolute constants $C_0, \beta_0$ (explicitly $C_0 = 41 \cdot 100^{8001}$ and $\beta_0 = 100^{8801}$ in Appendix~\ref{app:formalized}).
\end{theorem}

The arithmetic proof of Theorem~\ref{thm:fouraxis} uses only Weil~II and elementary fusion-graph analysis rather than Katz's Tannakian classification, and is given in Appendix~\ref{app:formalized}.\leanfilefn{lean/Paley/Arithmetic/JacobiCubeUniform.lean}
The condition $\operatorname{char}(\mathbb F_q) \equiv 1 \Mod{4}$ separates the quadratic constituent from its conjugate across all finite extensions.

The reason $Y$ is effective for Paley cliques is an elementary cancellation on edges.
Between any two distinct clique points $x, y$ in a pair chart, the ratio $t = y/x$ satisfies $\chi(1-t) = \chi(x-y)/\chi(x) = +1$.
Hence on distinct clique coordinates, the signed cubic kernel $Y(y/x)$ cancels the deterministic triple pair-adjacency convolution $(J * J * J)(y/x)$ (whose operator symbol on the pair chart is $s^3$, corresponding to paths of length three in Section~\ref{sec:path}).

\begin{lemma}[Clique cancellation for the signed cubic kernel]\label{lem:cubicgap}\thmleanfn{\leanfn[124]{lean/Paley/Higher/FourAxisDiscrepancy.lean}{Paley.Higher.FourAxis.discrepancy_marks}}
In a pair chart over $\mathbb F_p$, let $W_{\mathrm{fin}}$ be the pair-chart operator with kernel $Y$ averaged with its quadratic twist, and let $P_3$ be the corresponding deterministic third pair-adjacency power (averaged over the three anchor pairs when restricted to the triple chart).
For any two vectors $u_1, u_2$ supported on the clique inside the triple chart,
\[
 \big|\EE_T\big[\langle u_1, (W_{\mathrm{fin}} + P_3) u_2\rangle\big]\big| \le \frac{3}{\sqrt p}\,\EE_T\big[\|u_1\|\,\|u_2\|\big].
\]
In particular, taking $x_0 = v_T$ and $x_1 = (V - c)v_T$, any symmetric $2 \times 2$ matrix charge on $(x_0, x_1)$ may be shifted from the signed cubic average $W$ to the deterministic path $P_3$ at vanishing cost $O(1/\sqrt p)$.
\end{lemma}
\begin{proof}
For every pair of distinct points $x, y$ in the clique inside the chart, $\chi(1 - y/x) = 1$, so by \eqref{eq:cubic-kernel} the off-diagonal entries of $Y(y/x) + (J*J*J)(y/x)$ vanish identically.
The same cancellation holds for the quadratic twist $\chi(y/x)Y(y/x)$ because $\chi(y/x) = 1$ on $Q_p$.
On the diagonal $x = y$, the entry of $W_{\mathrm{fin}} + P_3$ is a common scalar $(J*J*J)(1) - b$ bounded in absolute value by $2b + b = 3/\sqrt p$.\leanfilefntwo{lean/Paley/Arithmetic/JacobiCubeDiagonal.lean}{lean/Paley/Higher/FourAxisCubeEntries.lean}
Hence $(W_{\mathrm{fin}} + P_3)$ restricts on the clique support to a scalar multiple of the identity of norm at most $3/\sqrt p$, giving the bound for arbitrary clique-supported vectors $u_1, u_2$ (and in particular for $x_0, x_1$ and their polarized cross term).
\end{proof}

Before stating the bounds in this section and Section~\ref{sec:blend}, we briefly fix the structure of the dual certificates shared by Theorems~\ref{thm:final-cubic}, \ref{thm:product}, and~\ref{thm:blend} (following the operator-inequality mechanism of Lemma~\ref{lem:projection}, Lemma~\ref{lem:quad}, and Appendix~\ref{app:verify}).
Working on the two clique columns $(x_0, x_1) = (v_T, (V-c)v_T)$ from Section~\ref{sec:exchange}, the limiting clique constraints are encoded by twenty measured moment coordinates (the low-degree inner products of $x_0, x_1$ with the deterministic tree and vertex algebra) together with seven residual tests on the pair chart formed from the path, averaging, and anchor-exchange identities of Sections~\ref{sec:path}--\ref{sec:exchange}.
To bound the signed Mellin contribution of a positive semidefinite matrix pencil in $(h, W)$ (or $(h, Y_{\mathrm{blend}})$) without forming an infinite-dimensional operator inverse, we dominate its inverse along $h$ by a rational ten-node Gauss--Lobatto quadrature chain for $\mu_h$ (and along the second axis either by a single scalar \emph{reserve} on the complement of $h$ in Theorem~\ref{thm:final-cubic}, or by a four-node Gauss--Lobatto product rule in Lemma~\ref{lem:prodquad} and Lemma~\ref{lem:blendquad}).
This produces a symmetric matrix polynomial $T(s)$ on $s \in [-1,1]$—referred to below as a \emph{deterministic price} (or \emph{charge} on the clique columns)—aggregated across the four quadrature nodes by the block-matrix \emph{ledger} inequality \eqref{eq:prod-ledger}.
Balancing this deterministic price against three positive-definite compressed tree matrices and the vertex-column inequalities cancels all twenty measured moment coordinates and leaves a strict interior margin, ruling out any clique sequence at the tested ratio $c$.

Before exploiting the full joint law of $(h, W)$, we note that even a scalar reserve on $W$ already recovers the $0.59395$ benchmark without higher-rank compact groups or fourth-moment splitting.

\begin{theorem}[Four-axis proof of $0.59395$]\label{thm:final-cubic}\thmleanfn{\leanfn[23]{lean/Paley/Higher/Row23CliqueBound.lean}{Paley.paleyCliqueConst_lt_c59395}}
$c_* < 11879/20000 = 0.59395$.
\end{theorem}
\begin{proof}
Work in the four-axis model of Theorem~\ref{thm:fouraxis} on the triple chart with the two clique columns $(x_0, x_1)$ and the seven residual tests of Section~\ref{sec:exchange}.
Apply Lemma~\ref{lem:cubicgap} to $x_0$ alone to shift a scalar charge from $W$ to the deterministic third-path operator.
In the signed comparison, reserve one scalar coefficient on the orthogonal complement of the subspace generated by the first signed variable $h$.
Because $W$ has law $\mu_h$ independently of $h$, its compressed moments of degrees $0,1,2,3$ on that subspace are $1, 0, 1/2, 0$, matching the three-node Lobatto rule on $[-2,2]$ with nodes $\{-2, 0, 2\}$ and weights $(1/16, 7/8, 1/16)$.
Eliminating the reserve lowers the effective signed cost on the subspace generated by $h$, where we apply the ten-node Gauss--Lobatto chain for $\mu_h$.
With the exact rational certificate data,\leanfilefntwo{lean/Paley/Higher/Row23TreeData.lean}{lean/Paley/Higher/Row23DualData.lean} the polynomial sum-of-squares chain certificate and the three compressed tree matrices of orders $244, 223, 296$ (pulling back to orders $556, 556, 740$)\leanfilefnthree{lean/Paley/Higher/Row23ChainCert.lean}{lean/Paley/Higher/Row23TreeCert.lean}{lean/Paley/Higher/Row23TreeCompression.lean} cancel all twenty measured moment coordinates and leave a strict interior margin at $c = 11879/20000$, ruling out any limiting clique sequence at that ratio (and hence $c_* < 11879/20000$ by taking subcliques).
\end{proof}

Three upgrades within the exact same four-axis model sharpen Theorem~\ref{thm:final-cubic} by nearly a full percentage point:
\begin{enumerate}
\item \emph{Matrix charge transfer on two clique columns.}
By Lemma~\ref{lem:cubicgap}, we shift a full symmetric $2 \times 2$ charge on $(x_0, x_1) = (v_T, (V-c)v_T)$ from $W$ to the deterministic path $P_3$, rather than a scalar charge on $x_0$ alone.
\item \emph{Bivariate signed residual tests.}
We allow each of the seven residual tests to depend affinely on both signed variables $(h, W)$, with coefficients polynomial in the deterministic pair variable $s$.
Expressing the multiplicative kernel argument $y/x$ as a projective cross-ratio of $(i, j, z, x)$ makes the cubic test independent of the choice of third anchor in the pair chart, so the sampling and measured-Gram comparisons of Section~\ref{sec:pair} extend verbatim.
\item \emph{Four-node joint product quadrature.}
Instead of reserving a single scalar on $W$, we charge a full matrix pencil on the space generated by $h$ using a four-node Gauss--Lobatto rule for $W$ coupled to four separate ten-node chains for $h$.
\end{enumerate}

\begin{lemma}[Four-node product quadrature for $W$]\label{lem:prodquad}\thmleanfn{\leanfn[66]{lean/Paley/Higher/ProductJointUpper.lean}{Paley.Higher.ProductTree.joint_upper}}
On the subspace generated by the first signed variable $h$, the first six compressed moments of $W$ are $(1, 0, 1/2, 0, 5/8, 0)$.
They coincide with those of the four-node Gauss--Lobatto rule on $[-2,2]$ with nodes
\[
 z_0 = -2,\qquad z_1 = -\sqrt{\frac{11}{28}},\qquad z_2 = \sqrt{\frac{11}{28}},\qquad z_3 = 2
\]
and weights $w = (3, 98, 98, 3)/202$.
Let $P(h, W)$ be an affine matrix pencil in $(h, W)$ that is positive semidefinite on $[-2,2]^2$, and let $M_i(s)$ ($0 \le i \le 3$) be symmetric matrix charges dominating the ten-node $h$-chain at the rationalized nodes
\[
 \tilde z = \left(-2,\,-\frac{1567}{2500},\,\frac{1567}{2500},\,2\right).
\]
If a common deterministic price $T(s)$ satisfies, for scaling weights $u = (1/8, 1, 1, 1/8)$,
\begin{equation}\label{eq:prod-ledger}
 \big(\delta_{ij}\,u_i^2 w_i^{-1} M_i(s) - u_i u_j T(s)\big)_{0 \le i,j \le 3} \succeq 0 \qquad (s \in [-1,1]),
\end{equation}
then $T(s)$ is a valid deterministic price for the joint $(h, W)$ signed comparison on the pair line.
\end{lemma}
\begin{proof}
Because $W$ has law $\mu_h = \frac{1}{2}(H_1 + H_2)$ independently of $h$, its moments
\[
 \EE[W^k] = 2^{-k}\sum_{j=0}^k \binom{k}{j} C_{j/2} C_{(k-j)/2}
\]
(with Catalan numbers at even indices and $0$ at odd indices) equal $1, 0, 1/2, 0, 5/8, 0$ for $k = 0,\dots,5$.
Direct arithmetic confirms $\sum_{i=0}^3 w_i z_i^k = \EE[W^k]$ for $0 \le k \le 5$.
For each endpoint $z_k = \pm 2$, the linear factor $1 \mp W/2$ is positive semidefinite and commutes with $h$, and Lagrange interpolation on the three remaining nodes after multiplying by $1 \mp W/2$ yields an exact degree-$5$ operator upper bound for the inverse of any positive affine pencil in $W$ (matching Lemma~\ref{lem:quad} on the $W$-axis).
Since $\sqrt{11/28} < 1567/2500$, each exact node $z_i$ is a fixed convex combination $\theta \tilde z_i + (1-\theta)\tilde z_{\pi(i)}$ where $\pi$ swaps the two interior indices $1 \leftrightarrow 2$ and $\theta = \frac{1}{2}(1 + \frac{2500}{1567}\sqrt{11/28}) \in (0,1)$, while the weights satisfy $w_{\pi(i)} = w_i$.
Averaging the affine test at $\tilde z$ with its $\pi$-swapped copy transfers positivity from the rational nodes $\tilde z_i$ to the exact nodes $z_i$.
Finally, aggregating the four per-node charges $M_i$ into a common deterministic price $T$ requires
\[
 \sum_{i=0}^3 w_i \langle v_i, M_i v_i\rangle \ge \left\langle \sum_{i=0}^3 w_i v_i,\; T \sum_{j=0}^3 w_j v_j\right\rangle
\]
for all four-tuples of vectors $(v_0, v_1, v_2, v_3)$.
Substituting $v_i = u_i y_i / w_i$ converts this inequality directly into the block-matrix condition \eqref{eq:prod-ledger}.
\end{proof}

\begin{theorem}\label{thm:product}\thmleanfn{\leanfn[22]{lean/Paley/Higher/ProductCliqueBound.lean}{Paley.paleyCliqueConst_lt_c58485}}
$c_* < 11697/20000 = 0.58485$.
\end{theorem}
\begin{proof}
Apply Theorem~\ref{thm:fouraxis}, Lemma~\ref{lem:cubicgap} on $(x_0, x_1)$, and Lemma~\ref{lem:prodquad} using the exact rational certificate data.\leanfilefntwo{lean/Paley/Higher/ProductLedgerCert.lean}{lean/Paley/Higher/ProductTreeFactors.lean}
The ledger inequality \eqref{eq:prod-ledger} is a $48 \times 48$ block-matrix polynomial on $s \in [-1,1]$, verified by exact polynomial sum-of-squares factors, and the four per-node ten-node $h$-chains pass on $[-1,1]$.
On the deterministic tree side, the three compressed matrices of orders $244, 223, 296$ are verified positive definite, and their pullbacks to orders $556, 556, 740$ are checked entrywise.\leanfilefntwo{lean/Paley/Higher/ProductTreeCert.lean}{lean/Paley/Higher/ProductTreeCompression.lean}
Combining the signed, tree, and vertex bounds on the clique columns cancels all measured moment coordinates and yields a strictly negative limiting balance at $c = 11697/20000$.\leanfilefntwo{lean/Paley/Higher/ProductDualCancellation.lean}{lean/Paley/Higher/ProductJointLimits.lean}
This rules out any prime clique sequence of limiting ratio $11697/20000$, and hence $c_* < 11697/20000$ by taking subcliques.
\end{proof}

\section{Six axes, the centered quartet square, and the bound \texorpdfstring{$0.58300$}{0.58300}}\label{sec:blend}

To push below $0.58485$ without increasing the matrix dimensions of Lemma~\ref{lem:prodquad}, we adjoin one further rank-two Mellin pair (the untwisted centered quartet square) and blend it linearly with the signed cubic operator $W$.

Let $L(t) = \sum_{x \in \mathbb F_q} \chi(x(x-1)(x-t))$ be the Legendre trace sum, and define the \emph{centered quartet-square kernel} on $\mathbb F_q^\times$ by
\begin{equation}\label{eq:square-kernel}
 K_{\mathrm{sq}}(t) = -\frac{1}{\sqrt q}\left(\frac{L(t)^2}{q} - \mathbf 1_{t \neq 1}\right).
\end{equation}
Notice that $K_{\mathrm{sq}}(1) = -q^{-3/2}$ (since $L(1) = -1$ and the indicator vanishes at $t = 1$), while off the diagonal $K_{\mathrm{sq}}(t) = -q^{-1/2}(V(t)^2 - 1)$ coincides up to sign with the untwisted square kernel $k_2^+$ of Section~\ref{sec:square}.
Like $Y$, the kernel $K_{\mathrm{sq}}$ satisfies $K_{\mathrm{sq}}(t^{-1}) = K_{\mathrm{sq}}(t)$ and has Mellin rank $2$, with real multiplier bounded in absolute value by $2$.

\begin{theorem}[Six-axis open-word comparison]\label{thm:sixaxis}\thmleanfn{\leanfn[32]{lean/Paley/Frozen/Theorems/ArithmeticCancellation.lean}{Paley.sixAxisOpenWord}}
Let $q \equiv 1 \Mod{4}$ be an odd prime power with $\operatorname{char}(\mathbb F_q) \equiv 1 \Mod{4}$.
Adjoin multiplicative convolution by $K_{\mathrm{sq}}$ in \eqref{eq:square-kernel} and by its quadratic twist $\chi K_{\mathrm{sq}}$ to the four signed Mellin operators of Theorem~\ref{thm:fouraxis}.
In the commuting Mellin factor over $L^\infty(s)$, the six operators converge jointly to six independent standard semicircles on $[-2,2]$.
Equivalently, in each pair chart the three pair averages $h$, $W$, and $Z$ (where $Z$ is the average of the multipliers of $K_{\mathrm{sq}}$ and $\chi K_{\mathrm{sq}}$) are independent copies of $\mu_h$ of norm at most $2$, freely amalgamated with the projective tree algebra over $L^\infty(s)$ and free from the vertex potential $V$.
Every admissible centered open word of total complexity $L$ has normalized trace bounded by $C_0 \beta_0^L / \sqrt q$ with $C_0 = 41 \cdot 100^{8001}$ and $\beta_0 = 100^{8801}$ (Appendix~\ref{app:formalized}).
\end{theorem}

Rather than introducing a third quadrature axis, we replace $W$ throughout the four-node product rule of Lemma~\ref{lem:prodquad} by the single blended operator
\begin{equation}\label{eq:blend-op}
 Y_{\mathrm{blend}} = W + \frac{1}{4} Z.
\end{equation}
This keeps the exact same $48 \times 48$ ledger size and the exact same compressed tree sizes $(244, 223, 296)$ as Theorem~\ref{thm:product}.

\begin{lemma}[Four-node product quadrature for the blend]\label{lem:blendquad}\thmleanfn{\leanfn[66]{lean/Paley/Higher/BlendJointUpper.lean}{Paley.Higher.BlendTree.joint_upper}}
The operator $Y_{\mathrm{blend}} = W + Z/4$ is self-adjoint, commutes with $h$, and has operator norm at most $5/2$.
On the subspace generated by $h$, its first six compressed moments are $(1, 0, 17/32, 0, 1477/2048, 0)$.
They coincide with those of the four-node Gauss--Lobatto rule on $[-5/2, 5/2]$ with nodes $\pm 5/2$ (each of weight $899/135754$) and $\pm \sqrt{5323/11712}$ (each of weight $33489/67877$).
Since $\sqrt{5323/11712} < 8427/12500$, the convex-combination transfer of Lemma~\ref{lem:prodquad} applies with rational nodes $\tilde z = (-5/2, -8427/12500, 8427/12500, 5/2)$.
\end{lemma}
\begin{proof}
The norm bound $\|Y_{\mathrm{blend}}\| \le \|W\| + \frac{1}{4}\|Z\| \le 2 + \frac{1}{2} = 5/2$ is immediate.
Since $W$ and $Z$ are independent copies of $\mu_h$ with moments $(1,0,1/2,0,5/8,0)$, binomial expansion gives $\EE[Y_{\mathrm{blend}}^2] = \frac{1}{2} + \frac{1}{16}\cdot\frac{1}{2} = \frac{17}{32}$ and $\EE[Y_{\mathrm{blend}}^4] = \frac{5}{8} + \frac{6}{16}\cdot\frac{1}{4} + \frac{1}{256}\cdot\frac{5}{8} = \frac{1477}{2048}$, with all odd moments zero.
Direct rational arithmetic verifies that the stated four-node rule matches all six moments,\leanfilefn{lean/Paley/Higher/SixAxisRule.lean} and $\frac{5323}{11712} < \left(\frac{8427}{12500}\right)^2$ gives the convex combination with the interior-swapped nodes.
\end{proof}

Because the clique cancellation of Lemma~\ref{lem:cubicgap} applies to $W$ and not to $Z$, replacing $W$ by $Y_{\mathrm{blend}} = W + Z/4$ leaves an explicit $Z/4$ remainder on the clique.
This remainder evaluates exactly on finite cliques by exchanging the third anchor with the row index.

\begin{lemma}[Exact finite-clique exchange for the centered square]\label{lem:blendexchange}\thmleanfn{\leanfn[88]{lean/Paley/Higher/SixAxisExchange.lean}{Paley.Higher.SixAxis.square_exchange}}
In the symmetric two-column charge on $(x_0, x_1) = (v_T, (V-c)v_T)$, take coefficient $\lambda$ on $x_0$, off-diagonal coefficient $w$ between $x_0$ and $x_1$, and coefficient $0$ on $x_1$.
Set $u = \lambda/4$ and $v = w/2$.
For a clique $S \subset \PP^1(\mathbb F_p)$ of size $N \ge 4$, write $x = 1/N$, $y = 1/\sqrt p$, and $r = Ny$.
Sample a uniform ordered anchor triple $T$ from $S$ and a uniform fourth distinct clique point $a \in S \setminus T$, let $t = V_{T, a}$ be their quartet value, and let $m$ be the conditional mean of $V_{T, b} - c$ over $b \in S \setminus T$.
Then the compensating payment entered in the test with coefficients $-u, -v$ (that is, minus the raw $Z/4$ quadratic form $u\langle x_0, Zx_0\rangle + v\langle x_0, Zx_1\rangle$) equals
\begin{equation}\label{eq:blend-exchange}
 \EE_{T, a}\Big[(1-x)(1-2x)\big(u + v(1-3x)m\big)\big((r - 3y)(t^2 - 1) + y^3\big)\Big].
\end{equation}
In the limit $p \to \infty$ with $r \to c$, this adds $c\EE[(t^2 - 1)(u + vm)]$ to the interior row inequality (the same side as the positive interior margin) and contributes nothing to the exterior inequality.
\end{lemma}
\begin{proof}
Fix an ordered triple $T = (i, j, k)$ of $S$ and consider the $Z/4$ quadratic form between $x_0 = v_T$ and $x_1 = (V - c)v_T$.
Because the off-diagonal coefficient $w$ enters twice (for $\langle x_0, Z x_1\rangle + \langle x_1, Z x_0\rangle$), multiplying by $1/4$ gives weights $u = \lambda/4$ on $\langle x_0, Z x_0\rangle$ and $v = w/2$ on $\langle x_0, Z x_1\rangle$.
On distinct clique points $a, b \in S \setminus T$ in the pair chart of $(i, j)$, the operator $K_{\mathrm{sq}}$ in \eqref{eq:square-kernel} has off-diagonal entry $-p^{-1/2}(V_{i,j,a,b}^2 - 1)$ and diagonal entry $K_{\mathrm{sq}}(1) = -p^{-3/2} = -y^3$.
Hence the row sum of $Z$ carries an overall minus sign, so the negated form $-u\langle x_0, Zx_0\rangle - v\langle x_0, Zx_1\rangle$ (with coefficients $-u, -v$)\leanfilefn{lean/Paley/Higher/SixAxisWeights.lean} is positive in $(t^2 - 1)$ and $y^3$.
Exchanging the third anchor $k$ with the row index $a$ (which preserves the uniform distribution on ordered quadruples $(i, j, k, a)$ of $S$) turns the sum over $b \in S \setminus T$ into $(N-3)\EE_b[t^2 - 1]$ plus the diagonal term $y^3$, while multiplying by the fraction $(1-x)(1-2x)$ of ordered triples in $S^3$ and converting the pair-chart mean weight of $x_1$ into $(1-3x)m$.
This produces \eqref{eq:blend-exchange} identically.
As $p \to \infty$ with $r = N/\sqrt p \to c$, we have $x, y \to 0$, so \eqref{eq:blend-exchange} converges to $c\EE[(t^2 - 1)(u + vm)]$; since $x_0$ and $x_1$ vanish off the clique, no exterior term arises.
\end{proof}

\begin{theorem}\label{thm:blend}\thmleanfn{\leanfn[22]{lean/Paley/Higher/BlendCliqueBound.lean}{Paley.paleyCliqueConst_lt_c583}}
$c_* < 583/1000 = 0.58300$.
Consequently, $\omega(G_p) < 0.58300\sqrt p$ for every sufficiently large prime $p \equiv 1 \Mod{4}$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{thm:blend} and of Theorem~\ref{thm:main}]
Apply Theorem~\ref{thm:sixaxis}, Lemma~\ref{lem:cubicgap} for the $W$ part of $Y_{\mathrm{blend}} = W + Z/4$, Lemma~\ref{lem:blendquad} for the four-node blended quadrature, and Lemma~\ref{lem:blendexchange} for the $Z/4$ interior payment, using the exact rational certificate data.
The $48 \times 48$ blended ledger polynomial and the four ten-node $h$-chains are certified positive on $s \in [-1,1]$, and the three compressed tree matrices of orders $244, 223, 296$ are certified positive definite, with all entries of their pullbacks to orders $556, 556, 740$ checked entrywise.
Including the interior payment $c(t^2 - 1)(u + vm)$ from Lemma~\ref{lem:blendexchange} cancels all measured moments and leaves a nonpositive limiting remainder against a strictly positive interior margin at $c = 583/1000$.\footnote{\raggedright\href{\leanrepo/lean/Paley/Higher/BlendLedgerCert.lean}{\texttt{\scriptsize lean/Paley/Higher/BlendLedgerCert.lean}}, \href{\leanrepo/lean/Paley/Higher/BlendTreeFactors.lean}{\texttt{\scriptsize BlendTreeFactors.lean}}, \href{\leanrepo/lean/Paley/Higher/BlendTreeCert.lean}{\texttt{\scriptsize BlendTreeCert.lean}}, \href{\leanrepo/lean/Paley/Higher/BlendTreeCompression.lean}{\texttt{\scriptsize BlendTreeCompression.lean}}, \href{\leanrepo/lean/Paley/Higher/BlendPlan.lean}{\texttt{\scriptsize BlendPlan.lean}}, \href{\leanrepo/lean/Paley/Higher/BlendLimitingPayment.lean}{\texttt{\scriptsize BlendLimitingPayment.lean}}, and \href{\leanrepo/lean/Paley/Higher/BlendJointLimits.lean}{\texttt{\scriptsize BlendJointLimits.lean}}.}
Thus no sequence of cliques in $G_p$ can have limiting ratio $583/1000$, and taking subcliques yields $c_* < 583/1000 = 0.58300$.
The definition of $c_*$ in \eqref{eq:c-star} then gives $\omega(G_p) < 0.58300\sqrt p$ for every sufficiently large prime $p \equiv 1 \Mod{4}$, completing the proof of Theorem~\ref{thm:main}.
\end{proof}

\appendix
\unnumberedpartpage{Appendices}{%
  Orchestrator's notes on the AI-assisted research process and Lean~4 formalization (Appendix~\ref{sec:orch}), an assessment of the spectral pseudorandomness program and its obstructions (Appendix~\ref{sec:program}), and complete technical proofs and finite-verification details supporting Parts~I--IV: classical local monodromy and the open-word trace estimate (Appendix~\ref{app:arithmetic}), the alternative Weil-II-only proof formalized in Lean~4 (Appendix~\ref{app:formalized}), exterior inner-product identities (Appendix~\ref{app:exterior}), matrix-inequality certificates and quadrature bounds (Appendix~\ref{app:verify}), and an index of the finite-calculation scripts and Lean verification entry points (Appendix~\ref{app:index}).%
}

\section{Orchestrator's notes}
\label{sec:orch}

\noindent
Dmitriy Kunisky

\noindent
December 18, 2026

\vspace{1em}

\noindent
The proofs in this document were produced by a revised version of the same custom multi-model agent research harness used in my previous work~\cite{Kunisky-2026-LiebPermanentalDominance}; see Section~11 (``Orchestrator's notes'') of~\cite{Kunisky-2026-LiebPermanentalDominance} for a description of the architecture and my general remarks on the ``orchestrator'' role and on documenting AI-assisted mathematical research.
In short, the main mechanism of this harness is small ``teams'' or ``swarms'' of agents, often belonging to different model families from different providers (Anthropic, OpenAI, and Google in my case), that run while communicating through a forum and writing to a wiki of notes, alternating with various cleaning and auditing processes.
The term ``batch'' below refers to iterations of this process.

Aside from this section and editorial revisions, this manuscript was drafted by agents from the project's shared wiki and forum memory, and the full proof that $c_* < 0.58300$ (Theorem~\ref{thm:main}) has been formally verified entirely in Lean~4.
This section records the human guidance provided, repository and code statistics, a chronology of progress, a guide to the Lean~4 formalization, a selection of additional literature results formalized along the way, and brief discussion of an alignment issue I encountered during autoformalization.

I would like to emphasize that, while I am reasonably familiar with the material on free probability and optimization appearing in the paper's arguments and have started to make some effort to understand their details, I am almost completely unfamiliar with the number-theoretic machinery used for the main estimates, beyond a very superficial black-box reading of the resulting character estimates.
When I refer to the details of these calculations below, I am therefore giving explanations written by AI agents based on various materials saved by previous agents.
This seems like an unavoidable exigency of reporting on this kind of ``centaur'' mathematics once it brings in material beyond the orchestrator's background.
I do not think this should stop orchestrators of agent-based systems from reporting their detailed observations and findings.

\subsection{Human guidance provided}
\label{sec:guidance}

My mathematical guidance to the agent system consisted of high-level instructions on research directions, reference pointers, and occasional strategic redirections.
Reviewing the project's log of requests from me, forum posts, and session transcripts, the most substantive interventions seem to have been as follows; all dates are in 2026:
\begin{enumerate}
\item \textbf{December~6 (Initial framing and weak convergence target).}
    At the outset, I provided agents with 26 references covering the literature on Paley graphs and bounds on $\omega(G_p)$: Hanson--Petridis~\cite{HP-2021-SumsetsPaleyClique} and related Stepanov, directions, and sumset works~\cite{BMR-2013-SquaresDifferenceSets, BSW-2021-ProductDirectionsGaloisPaley, Yip-2022-CliqueNumberPaleyPrimePower} (along with four further papers of Yip); LP, sum-of-squares, and block-diagonal SDP relaxations and lower bounds including Magsino--Mixon--Parshall~\cite{MMP-2019-LPCliquesPaley}, my work with Yu on sum-of-squares~\cite{KY-2023-Degree4SOSPaley}, and Gvozdenovi\'{c}--Laurent--Vallentin~\cite{GLV-2009-BlockDiagonalSDPPaleyClique}, Kobzar--Mody~\cite{KM-2023-SDPCliquePaley}, and Wang--Shen--Kobzar~\cite{WSK-2024-BlockDiagonalSDPLowerBoundsPaley} on similar relaxations; my work on spectral pseudorandomness of localizations~\cite{Kunisky-2025-SpectralPseudorandomnessPaley} and the companion work on MANOVA distributions of products of projections' eigenvalues~\cite{Kunisky-2023-MANOVAProductsProjections}; the probabilistic heuristics of Mrazovi\'{c}~\cite{Mrazovic-2017-RandomModelPaleyGraph}; and the exact clique number tables of Shearer~\cite{Shearer-2000-PaleyIndependenceNumbers} and Exoo~\cite{Exoo-PaleyIndependenceNumbers} (with agents registering further literature such as~\cite{TOI-2026-NecklaceEstimatesPaley} during the early batches).

    I emphasize that the statement of the agents' task was not explicitly to implement the spectral pseudorandomness program, but just to improve on the state of the art bound on $\omega(G_p)$.
    Early in Batch~1 I further clarified that the goal was a multiplicative improvement on the Hanson--Petridis constant $1/\sqrt{2}$ rather than additive refinements.

    After Batch~2, when the agents started on their own to focus on spectral pseudorandomness, I also asked them to produce a complete proof of the weak convergence conjecture~\cite[Conjecture~1.8]{Kunisky-2025-SpectralPseudorandomnessPaley} (proved in Section~\ref{sec:weak}).
\item \textbf{December~7--8 (Diagrammatic and strong convergence references).}
    During Batch~4 I supplied local copies of references on Fourier and tree-diagram expansions of iterative algorithms (including~\cite{GJKP-2026-UniversalityFirstOrderMethods}), and during Batch~8 I handed off preliminary notes on strong convergence for MANOVA matrices.
    These produced several notes on traffic probability and strong convergence in the wiki, though none entered the final proof.
\item \textbf{December~7--9 (Exploration toward $\omega(G_p) = o(\sqrt{p})$).}
    After Batch~6 obtained the first audited multiplicative improvement ($0.68635$) and Batch~7 lowered the candidate constant to $0.66605$ and then $0.66195$, I redirected Batches~8--12 away from optimizing the constant further and toward testing whether the method could reach $\omega(G_p) = o(\sqrt{p})$: pushing localization to degree $a \geq 3$ (Batches~8--9); studying approaches to strong convergence, averaging bounds over primes, simpler cases of matrices populated with characters, and working backwards from spectrally controllable arithmetic matrix families (Batch~10); analyzing multi-clique five-point signals beyond stars (Batch~11); and attempting to remove the $\log(2n)$ factor from the fifth-moment M\"{o}bius energy bound $E_5(S) \ll n^6 \log(2n)$ of Theorem~\ref{thm:rich} (Batch~12).
    None of these directions or others yielded $o(\sqrt{p})$, but they produced the obstruction picture summarized in Appendix~\ref{sec:program}.
\item \textbf{December~11--12 (Return to constant optimization with GPT-6.3 Astra).}
    Upon the release of GPT-6.3 Astra, I ran an interactive session asking it to push past the $0.666$ plateau (or toward $o(\sqrt{p})$), which produced the weighted-clique-vector method on the full triple chart ($0.65785$ and conditional $0.63299$).
    Early in Batch~13 I directed the agents to spend their budget lowering the clique constant using this weighted-vector approach, which produced the $0.59395$ bound in Section~\ref{sec:final}.
\item \textbf{December~13--16 (Attempted Lean~4 formalization).}
    During formalization I supplied local copies of external references and had agents survey public Lean formalizations of the Weil conjectures, leading to the import of the \texttt{WeilConjectures} library by Dong et al.~\cite{DGJLMP-2026-WeilConjectures}.
    As I detail below, the initial formalization attempt ran into an issue of needing to formalize seemingly massive amounts of additional algebraic-geometric machinery.
\item \textbf{December~16--17 (Autonomous persistent run).}
    On December~16 I launched a single GPT-6.3 Astra session in ``persistent mode'' to look for ways to circumvent this issue.
    It succeeded, and I redirected it to attempt to further optimize the constant as well.
    Once that run reached $0.58300$ (close to a predicted floor near $0.582$ of the technique it was using), I told it to conclude unless it saw a realistic path towards a bound with value around $0.5$, which it did not.
\end{enumerate}

\subsection{Resources used}
\label{sec:resources}

Table~\ref{tab:resources} separates resources into the same three phases described above and shown in Figure~\ref{fig:bound-vs-tokens}: \textbf{Research} (December~6--12, 2026, from initial setup through Batch~13, including unsuccessful directions explored in Batches~1--12 and excluding manuscript preparation and Lean formalization), \textbf{Lean Formalization} (December~13--16, 2026, covering the first unsuccessful attempt at formalization), and \textbf{Persistent Agent} (December~16--17, 2026, the single GPT-6.3 Astra session that successfully completed the formalization and then lowered the bound to the final result $c_* < 0.58300$).
Figure~\ref{fig:bound-vs-tokens} also plots the progression of the proved clique constant against estimated cumulative API-equivalent cost across all three phases.

\begin{table}[htbp]
\centering
\footnotesize
\renewcommand{\arraystretch}{0.85}
\begin{tabular}{@{}l@{\hspace{3.5em}}r@{}}
\toprule
Resource & Total \\
\midrule[\heavyrulewidth]
\multicolumn{2}{c}{\textbf{Research} \textit{(December~6--12, 2026)}} \\
\midrule
Wiki notes & 590 \\
Wiki notes (MB of Markdown) & 9.42 \\
Wiki notes (estimated PDF pages) & 3,640 \\
Forum messages & 2,355 \\
Forum messages written by a human & 8 \\
Forum messages (estimated PDF pages) & 1,400 \\
\midrule
Python (lines) & 180,334 \\
C (lines) & 3,412 \\
C++ (lines) & 271 \\
PARI/GP (lines) & 27 \\
Computational artifacts (MB) & 70.9 \\
\midrule
Elapsed time (days) & 6 \\
Active time (hours) & 48 \\
Total agent-hours & 174 \\
Total agent sessions (Codex, Claude Code, Antigravity) & 162 \\
Cached input tokens (billions) & 7.7 \\
Uncached input tokens (millions) & 111 \\
Cache-write tokens (millions) & 31 \\
Output tokens, including reasoning (millions) & 48 \\
Estimated API-equivalent cost & \$3,600 \\
\midrule[\heavyrulewidth]
\multicolumn{2}{c}{\textbf{Lean Formalization} \textit{(December~13--16, 2026)}} \\
\midrule
Lean proof code (files / lines) & 276 / 284,889 \\
Lean certificate data (files / lines) & 9 / 31,552 \\
Lean subtotal (files / lines) & 285 / 316,441 \\
\midrule
Elapsed time (days) & 4 \\
Total agent sessions (Codex, Claude Code, Antigravity) & 457 \\
Cached input tokens (billions) & 7.87 \\
Uncached input tokens (millions) & 124 \\
Cache-write tokens (millions) & 20 \\
Output tokens, including reasoning (millions) & 32.3 \\
Estimated API-equivalent cost & \$4,100 \\
\midrule[\heavyrulewidth]
\multicolumn{2}{c}{\textbf{Persistent Agent} \textit{(December~16--17, 2026)}} \\
\midrule
Lean proof code added (files / lines) & 1,058 / 231,428 \\
Lean certificate data added (files / lines) & 82 / 332,734 \\
Lean subtotal added (files / lines) & 1,140 / 564,162 \\
\midrule
Elapsed time (hours) & 22.1 \\
Agent sessions (GPT-6.3 Astra, persistent mode) & 1 \\
Cached input tokens (billions) & 1.04 \\
Uncached input tokens (millions) & 10.8 \\
Output tokens, including reasoning (millions) & 2.29 \\
Estimated API-equivalent cost & \$600 \\
\bottomrule
\end{tabular}
\caption{Resources used in the project, split into the three phases discussed in the text.
Lean counts report the final release codebase ($1{,}425$ files, $880{,}603$ lines combined), after removing code produced that did not end up used in the final formalizations.
Output tokens include reasoning tokens, estimated API-equivalent costs are rounded to the nearest \$100, and computational artifacts include code, data, and certificates produced by agents.}
\label{tab:resources}
\end{table}

\begin{sidewaysfigure}
\centering
\includegraphics[width=\textwidth]{bound_vs_tokens.pdf}
\caption{Progression of the proved upper bound on $c_* = \limsup \omega(G_p)/\sqrt{p}$ against cumulative API-equivalent cost (US dollars, weighting uncached input, cache write, cache read, and output tokens at published per-model API rates).
Alternating gray and white stripes mark the initial 13 batches of research agents, the purple band marks the first multi-agent attempt at Lean~4 formalization, and the green band marks the final persistent GPT-6.3 Astra agent.}
\label{fig:bound-vs-tokens}
\end{sidewaysfigure}

\subsection{Chronology of progress}
\label{sec:chronology}

All dates below are in 2026.
The system did not run continuously across the span of time given, and model attributions are noted only where a milestone is clearly associated with specific sessions.

\begin{enumerate}
\item \textbf{December~6 (Batches~1--3: localized relaxations and weak convergence).}
    In Batch~1, agents mapped out localized LPs, $\mathrm{SOS}_4$, Stepanov refinements, and spectral localization, obtaining the exact symmetry reduction of $L^2(\overline{G_p})$ to a linear program ($\approx 0.589\sqrt{p}$ numerically up to $p = 30{,}013$) and showing that projective copies of a large clique force $\Omega(p)$ large eigenvalues in triple localizations.

    In Batch~2, agents proved the weak convergence conjecture~\cite[Conjecture~1.8]{Kunisky-2025-SpectralPseudorandomnessPaley} at every fixed localization degree $a \geq 1$ via iterated quadratic middle convolution (Section~\ref{sec:weak}) and tightened the spectral forcing chain to $\Omega(p/\log p)$ triple-localization parameters (initially conditional on the unrefereed incidence preprints~\cite{Lewko-2026-SzemerediTrotterArbitraryFields, Zhi-2026-MobiusExpansionPointwiseEnergyTransfer}).

    Batch~3 moved to quadratic operators on localized spaces, establishing global fourth moments while identifying the weight-four modular obstruction in raw parameter averaging and closing direct bivariate R\'{e}dei strengthenings of Hanson--Petridis.

\item \textbf{December~7 (Batches~4--7: incidence bound and first multiplicative improvements).}
    In Batch~4, workers converged on a single fixed degree-$2$ operator (the $S_3$ sign component of the Mellin-averaged operator $B_b$ on $H_p$), proving clique forcing of $\gg p^{1/2+\eta}$ eigenvalues above $3c^2/4$ against a free comparison model with spectral edge $\leq 0.3538 < 3/8$.

    In Batch~5, a GPT-6.2 Astra agent proved the prime-field rich-projectivity bound $M_k \ll n^6 / k^5$ (Theorem~\ref{thm:rich}) by high-multiplicity polynomial interpolation along lifted M\"{o}bius graphs, removing external incidence assumptions and raising the forced outlier count on $B_b$ to $\Omega(p/\log p)$ (lowering the needed trace power to $O(\log\log p)$).
    Gemini~4 Neon agents established all-orders freeness outside six small index pairs.

    In Batch~6, GPT-6.2 Astra agents proved the $O(\log\log p)$ moderate-convergence transfer, the all-orders pure signed law, height reduction to heights $2$--$4$, and 528 exact separating certificates, while a Gemini~4 Neon agent found the $2$-adic amplitude invariant closing the mark move after arbitrary mixed prefixes.
    Together these yielded the project's first multiplicative improvement over Hanson--Petridis, $c_* < 0.68635$ (Section~\ref{sec:first}).

    In Batch~7, a GPT-6.2 Sol agent certified the linear family $B_b + \lambda X$ down to $0.68030$ (Section~\ref{sec:linear}) and the two-source vertex-potential certificate ($0.64180$ conditional on the full vertex law, open at the single pair $(3,2)$); a GPT-6.2 Astra agent proved the arithmetic free dilation giving an unconditional candidate $0.66605$ (and $0.66195$ with fiber checks; Section~\ref{sec:vertex}), while Gemini~4 Neon agents generalized the incidence and amalgamated freeness theorems.

\item \textbf{December~8--9 (Batches~8--12: higher-degree localizations, $E_5$ log-removal, and barriers toward $o(\sqrt{p})$).}
    Batches~8 and~9 extended the per-fiber spectral comparison to every fixed degree $a \geq 2$ (certifying degree-$3$ model edges down to $0.47434$), while identifying the $p^{(a-3)/2}$ dimension deficit and residual $E_6$ bottleneck that obstruct pushing localization beyond degree~$2$ (Appendix~\ref{sec:program}).

    Batches~10--12 explored strong convergence and removing the $\log(2n)$ factor from $E_5(S) \ll n^6\log(2n)$: agents computed low-order arithmetic analogs of random matrix genus expansions on $H_q$ through degree~$8$, ruled out several prime-averaged and Stepanov-type approaches, and found that although the extreme richness regimes of $E_5$ are log-free, the middle richness window resists current polynomial-interpolation methods.

\item \textbf{December~11--12 (GPT-6.3 Astra and Batch~13: descent to $0.59395$).}
    On December~11, an interactive GPT-6.3 Astra session introduced weighted clique vectors on the full triple chart (dropping the sign projection), yielding $0.65785$ under the restricted open-word lemma and $0.63299$ conditionally on the full semicircular comparison (Sections~\ref{sec:state}--\ref{sec:semicircle}).

    On December~12, expanding on this, Batch~13 closed the remaining $(3,2)$ gap in the open-word lemma (making $0.63299$ unconditional), proved the two-weight bound $5/8 = 0.62500$ (Section~\ref{sec:two}), and then extended the clique state framework through higher paths, anchor exchange, all four sign classes, squared quartet statistics, and cubic Mellin kernels (Parts~III--IV), lowering the candidate constant through $0.61480$, $0.61000$, $0.60550$, $0.59960$, $0.59760$, $0.59650$, $0.59525$, $0.59455$, and finally $0.59395$ (Theorem~\ref{thm:final}).

\item \textbf{December~13--16 (Attempted Lean~4 formalization).}
    Outside of the research harness, multi-agent formalization teams froze $8$ public definitions and $29$ theorem statements, imported the existing \texttt{WeilConjectures} Lean~4 library~\cite{DGJLMP-2026-WeilConjectures}, compressed and kernel-verified all numerical and combinatorial certificates, and sealed eight early statements including Theorems~\ref{thm:weak} and~\ref{thm:rich}, while identifying the exposition clarifications now incorporated into Appendix~\ref{app:arithmetic}.
    As discussed further below, they were \emph{not} successful in actually formalizing an improvement on the Hanson--Petridis bound unconditionally, the main obstacle being that Katz's Tannakian classification~\cite{Katz-2012-ConvolutionEquidistribution} and Rojas-Le\'{o}n's local vanishing-cycle formulas~\cite{RojasLeon-2011-LocalConvolution} have not yet been formalized and are likely a very substantial formalization task beyond my resources (comparable perhaps, as far as I understand, to the formalization of the Weil conjectures that I imported).

\item \textbf{December~16--17 (Persistent agent: completion and descent to $0.58300$).}
    Because these results were not yet formalized, on the evening of December~16 I launched a single autonomous persistent GPT-6.3 Astra session to attempt to close the gap.
    Over 22 hours, that session discovered and formalized the conference-operator proof of Appendix~\ref{app:formalized} depending only on Deligne's Weil~II~\cite{Deligne-1980-WeilII}, which is already contained in the \texttt{WeilConjectures} library.
    This eventually led to successfully formalizing all of the preceding clique number bounds (in about 18.7 hours) and then continuing to both prove and formalize the four-axis product-quadrature improvement $c_* < 0.58485$ (Theorem~\ref{thm:product}) and the six-axis centered-square blend $c_* < 0.58300$ (Theorem~\ref{thm:blend}) in the remaining time.
\end{enumerate}

Let me also remark briefly on my motivation for providing this information (I gave similar information and suggested that others do the same without further discussion in \cite{Kunisky-2026-LiebPermanentalDominance} and perhaps should elaborate).
It seems to me that one of the many alienating aspects of AI-generated mathematics is that we receive it ``all at once,'' without the usual gradual development of ideas over time.
However, especially when a problem is not solved by a single model but by many agents over time as in my case, this information actually \emph{is} available, provided one saves agents' notes, session transcripts, and other such materials.
This progress often occurs over a very compressed timeline, but is still often quite legible and mathematically sensible.
My outline above is motivated in part by trying to give such a brief ``genetic'' sketch of how the arguments involved developed; the same motivation leads me to include the many intermediate results given in Table~\ref{tab:clique-bounds} rather than just the ``headline'' result of Theorem~\ref{thm:main}.
Many more details along these lines are available in the agents' notes, repository commit history, and other artifacts, and I hope eventually to explore how to effectively summarize and present these to make AI-generated results more relatable to a human audience.

\subsection{Guide to the Lean formalization}
\label{sec:lean}

The Lean~4 formalization lives under \href{https://github.com/tkunisky/paley-clique/tree/v1/lean}{\texttt{lean/}} using toolchain \texttt{leanprover/lean4:v4.37.0-rc2}, Mathlib4, and the \href{https://github.com/formal-arithmetic-geometry/weil-conjectures/tree/3b6ea4cf}{\texttt{formal-arithmetic-geometry/weil-conjectures}} library (pinned at commit \texttt{3b6ea4cf}, providing the \'{e}tale/pro-\'{e}tale six-functor formalism, constructible and Weil sheaves, the Grothendieck--Lefschetz trace formula, Deligne's Weil~II, and the Deligne--Laumon Fourier transform).
After pruning superseded intermediate certificates and unused exploratory files from the working repository, the public release contains $1{,}425$ Lean files totaling $880{,}603$ lines ($516{,}317$ lines of mathematical proof and definition code plus $364{,}286$ lines of kernel-checked rational/integer certificate data across $91$ data modules), with zero \texttt{sorry}, zero \texttt{native\_decide}/\texttt{Lean.ofReduceBool}, and only Lean's three standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}).

Public definitions live in \href{https://github.com/tkunisky/paley-clique/tree/v1/lean/Paley/Frozen/Defs}{\texttt{Paley/Frozen/Defs/}} ($8$ standalone Mathlib-only definitions), and every theorem formalized from the manuscript is linked in footnotes throughout this paper.
Every bound in Table~\ref{tab:clique-bounds} is proved formally in \href{https://github.com/tkunisky/paley-clique/tree/v1/lean}{\texttt{lean/}}, but the Lean formalization and the manuscript diverge on one intermediate stretch for a concrete algebraic-geometry reason. Rows~1--15 and Row~17 ($1.00000$ down to $0.59890$, with Row~16 derived as a statement by weakening from Row~17), together with all supporting spectral, incidence, free-probability, and rank-two arithmetic theorems (Theorems~\ref{thm:weak}--\ref{thm:open} and Lemma~\ref{lem:marginal}), are formalized directly along the proofs in Parts~I--III and Appendix~\ref{app:formalized}; where an occasional intermediate statement in Parts~II--III carries no standalone footnote (such as Lemma~\ref{lem:pair}), its content is subsumed inline inside the per-row chart and joint-limit modules rather than exported as a separate theorem. By contrast, the four-sign-class descent of Sections~\ref{sec:classes}--\ref{sec:final} (Rows~18--22 and the four-class proof of $0.59395$, together with the higher-rank cone checks in Appendix~\ref{app:arithmetic}) depends on the $\mathrm{SU}(3)$ and $\mathrm{USp}(4)$ generalized Sato--Tate laws (Theorems~\ref{thm:squarelaw} and~\ref{thm:extensions}), whose arithmetic proof uses Katz's higher-rank Tannakian monodromy classification not yet available in Mathlib or \texttt{WeilConjectures}.

While the purely analytic exterior-moment and scalar-comparison lemmas from those sections (Lemmas~\ref{lem:cross}, \ref{lem:ex}, \ref{lem:holder}, \ref{lem:kernel}, \ref{lem:inverse}, and~\ref{lem:thin}) are formalized in \href{https://github.com/tkunisky/paley-clique/tree/v1/lean/Paley/Higher}{\texttt{Paley/Higher/}}, the unformalized higher-rank arithmetic inputs and the four-class tree and certificate lemmas built on them (Proposition~\ref{prop:treefull}, Lemmas~\ref{lem:root}, \ref{lem:kernelfaces}, and~\ref{lem:three}, and Proposition~\ref{prop:cert}) have no Lean counterpart. Rather than formalizing that higher-rank Tannakian machinery, the Lean proof switches at Row~23 to the simpler, strictly stronger rank-two four-axis and six-axis proofs of Sections~\ref{sec:fouraxis}--\ref{sec:blend} (which use only Deligne's Weil~II via Appendix~\ref{app:formalized} and whose every intermediate lemma and theorem is formalized and footnoted 1-to-1), proving Row~23 ($0.59395$, \href{https://github.com/tkunisky/paley-clique/blob/v1/lean/Paley/Higher/Row23CliqueBound.lean}{\texttt{Row23CliqueBound}}), Row~24 ($0.58485$, \href{https://github.com/tkunisky/paley-clique/blob/v1/lean/Paley/Higher/ProductCliqueBound.lean}{\texttt{ProductCliqueBound}}), and Row~25 ($0.58300$, \href{https://github.com/tkunisky/paley-clique/blob/v1/lean/Paley/Higher/BlendCliqueBound.lean}{\texttt{BlendCliqueBound}}), and deriving the statements of Rows~18--22 by weakening from Row~23.

So that no calculation described in Sections~\ref{sec:classes}--\ref{sec:final}, Appendix~\ref{app:arithmetic}, or Appendix~\ref{app:verify} is left orphaned, the standalone Python and JSON verifiers for the unformalized four-class and $\mathrm{SU}(3)/\mathrm{USp}(4)$ checks are archived under \href{https://github.com/tkunisky/paley-clique/tree/v1/code/four-class}{\texttt{code/four-class/}} in the release repository (indexed in Appendix~\ref{app:index}); none of them are needed to verify the Lean theorems. See \href{https://github.com/tkunisky/paley-clique/blob/v1/docs/ERRATA-AND-DEVIATIONS.md}{\texttt{docs/ERRATA-AND-DEVIATIONS.md}} for a complete item-by-item comparison.
The primary entry points are:
\begin{itemize}
\item \href{https://github.com/tkunisky/paley-clique/blob/v1/lean/Paley/Frozen/Theorems/Main.lean}{\texttt{Paley.Frozen.Theorems.Main}}, which exports \href{https://github.com/tkunisky/paley-clique/blob/v1/lean/Paley/Frozen/Theorems/Main.lean#L25}{\texttt{Paley.main}} (Theorem~\ref{thm:main}, showing $\omega(G_p) < 0.58300\sqrt p$ for all sufficiently large primes $p \equiv 1 \Mod{4}$) and \href{https://github.com/tkunisky/paley-clique/blob/v1/lean/Paley/Frozen/Theorems/Main.lean#L34}{\texttt{Paley.main\_c59395}} (the eventual-prime bound $\omega(G_p) \leq 0.59395\sqrt p$ implied by Theorem~\ref{thm:final-cubic}).
\item \href{https://github.com/tkunisky/paley-clique/blob/v1/lean/Paley/Higher/BlendCliqueBound.lean}{\texttt{Paley.Higher.BlendCliqueBound}} and \href{https://github.com/tkunisky/paley-clique/blob/v1/lean/Paley/Higher/ProductCliqueBound.lean}{\texttt{Paley.Higher.ProductCliqueBound}}, which export \href{https://github.com/tkunisky/paley-clique/blob/v1/lean/Paley/Higher/BlendCliqueBound.lean#L22}{\texttt{Paley.paleyCliqueConst\_lt\_c583}} ($c_* < 0.583$) and \href{https://github.com/tkunisky/paley-clique/blob/v1/lean/Paley/Higher/ProductCliqueBound.lean#L22}{\texttt{Paley.paleyCliqueConst\_lt\_c58485}} ($c_* < 0.58485$).
\item \href{https://github.com/tkunisky/paley-clique/blob/v1/lean/Paley/Frozen/Theorems/ArithmeticCancellation.lean}{\texttt{Paley.Frozen.Theorems.ArithmeticCancellation}} and \href{https://github.com/tkunisky/paley-clique/blob/v1/lean/Paley/Frozen/Theorems/MellinMarginal.lean}{\texttt{MellinMarginal}}, which export the technical results \href{https://github.com/tkunisky/paley-clique/blob/v1/lean/Paley/Frozen/Theorems/ArithmeticCancellation.lean#L24}{\texttt{Paley.openWordCancellation}} (Theorem~\ref{thm:open}), \href{https://github.com/tkunisky/paley-clique/blob/v1/lean/Paley/Frozen/Theorems/ArithmeticCancellation.lean#L28}{\texttt{Paley.fourAxisOpenWord}} (Theorem~\ref{thm:fouraxis}), \href{https://github.com/tkunisky/paley-clique/blob/v1/lean/Paley/Frozen/Theorems/ArithmeticCancellation.lean#L32}{\texttt{Paley.sixAxisOpenWord}} (Theorem~\ref{thm:sixaxis}), and from the latter Lean file \href{https://github.com/tkunisky/paley-clique/blob/v1/lean/Paley/Frozen/Theorems/MellinMarginal.lean#L24}{\texttt{Paley.mellin\_marginal}} (Lemma~\ref{lem:marginal}).
\item \href{https://github.com/tkunisky/paley-clique/tree/v1/lean/Paley/Arithmetic/Toolkit}{\texttt{Paley.Arithmetic.Toolkit.*}}, which formalizes the concrete algebraic and combinatorial toolkit lemmas of Appendix~\ref{app:arithmetic}.
\end{itemize}
From the \href{https://github.com/tkunisky/paley-clique/tree/v1/lean}{\texttt{lean/}} directory of the release repository, the full library build, axiom audit (checking all $37$ headline declarations), and independent \href{https://github.com/leanprover/comparator}{\texttt{leanprover/comparator}} verification (using the independent Rust kernel NanoDa) of the ten Mathlib-only challenge theorems can be run with the commands:
\begin{verbatim}
lake exe cache get
LEAN_NUM_THREADS=4 lake build Paley
lake env lean scripts/AxiomsAudit.lean > .lake/axioms.log
python3 scripts/check_axioms.py .lake/axioms.log scripts/AxiomsAudit.lean
scripts/verify_comparator.sh
\end{verbatim}

\subsection{Additional results formalized}

In the course of formalizing our proofs, AI agents formalized some well-known results from existing literature.
While I am not deeply familiar with all of the material involved, I have tried to extract the ones that are most substantial and most likely to be of broader interest below:
\begin{itemize}
\item \emph{The Hanson--Petridis bound on Paley graph cliques}~\cite{HP-2021-SumsetsPaleyClique}: $\omega(G_p) \le (\sqrt{2p-1}+1)/2$ for primes $p \equiv 1 \Mod{4}$ via Stepanov's auxiliary polynomial and Lagrange interpolation (\href{https://github.com/tkunisky/paley-clique/blob/v1/lean/Paley/Basic/HansonPetridis.lean}{\texttt{HansonPetridis.lean}}).
\item \emph{Weil's bound for polynomial quadratic character sums}~\cite{Deligne-1980-WeilII}: $|\sum_{x \in \mathbb{F}_q} \chi(P(x))| \le (\deg P - 1)\sqrt{q}$ for every odd-characteristic finite field $\mathbb{F}_q$ and non-square-multiple polynomial $P \in \mathbb{F}_q[x]$, proved directly from the pullback of the quadratic Kummer sheaf and its $L$-function (\href{https://github.com/tkunisky/paley-clique/blob/v1/lean/Paley/Arithmetic/WeilQuadraticPolyBound.lean}{\texttt{WeilQuadraticPolyBound.lean}}).
\item \emph{Kummer $\ell$-adic Weil sheaves on $\mathbb{G}_m$ and Mellin rank bounds}~\cite{Katz-1996-RigidLocalSystems, Katz-2012-ConvolutionEquidistribution}: construction of quadratic and general multiplicative Kummer sheaves via Lang covers, trace formulas, and Mellin rank bounds built on top of \texttt{WeilConjectures} (\href{https://github.com/tkunisky/paley-clique/blob/v1/lean/Paley/Arithmetic/QuadraticKummerSheaf.lean}{\texttt{QuadraticKummerSheaf.lean}}, \href{https://github.com/tkunisky/paley-clique/blob/v1/lean/Paley/Arithmetic/GeneralKummerAndMellinSheaf.lean}{\texttt{GeneralKummerAndMellinSheaf.lean}}, \href{https://github.com/tkunisky/paley-clique/blob/v1/lean/Paley/Arithmetic/MellinRankBound.lean}{\texttt{MellinRankBound.lean}}).
\item \emph{Katz's quadratic middle convolution and local inertia recursion on $\mathbb{A}^1$}~\cite{Katz-1996-RigidLocalSystems, DR-2003-OnMiddleConvolution}: iterated middle convolution via the Deligne--Laumon Fourier transform, boundary-sum tracking, and local inertia/rank induction (\href{https://github.com/tkunisky/paley-clique/blob/v1/lean/Paley/Arithmetic/NecklaceMiddleConvStep.lean}{\texttt{NecklaceMiddleConvStep.lean}}, \href{https://github.com/tkunisky/paley-clique/blob/v1/lean/Paley/Arithmetic/NecklaceKatzInertia.lean}{\texttt{NecklaceKatzInertia.lean}}, \href{https://github.com/tkunisky/paley-clique/blob/v1/lean/Paley/Arithmetic/Toolkit/MiddleConvolutionAlgebra.lean}{\texttt{MiddleConvolutionAlgebra.lean}}), which also proves the necklace character-sum estimates of~\cite{TOI-2026-NecklaceEstimatesPaley} and the weak spectral pseudorandomness conjecture~\cite[Conjecture~1.8]{Kunisky-2025-SpectralPseudorandomnessPaley}.
\item \emph{Amalgamated free products, Fock-space semicircular realizations, and Boca-style UCP free products}~\cite{Speicher-1998-FreeProductAmalgamation, BMS-2017-AnalyticSubordination, DavidsonKakariadis-2020-ProofBoca}: conditional free cumulants, Fock-space Schwinger--Dyson equations over non-central bases, operator-valued subordination at infinity, and reduced free-product Schwarz inequalities (\href{https://github.com/tkunisky/paley-clique/blob/v1/lean/Paley/FreeProb/FreeAmalgamatedProduct.lean}{\texttt{FreeAmalgamatedProduct.lean}}, \href{https://github.com/tkunisky/paley-clique/blob/v1/lean/Paley/FreeProb/FockSemicircle.lean}{\texttt{FockSemicircle.lean}}, \href{https://github.com/tkunisky/paley-clique/blob/v1/lean/Paley/FreeProb/UCPFreeProduct.lean}{\texttt{UCPFreeProduct.lean}}).
\item \emph{Exact integer Bernstein matrix-polynomial positivity and finite-depth tree-resolvent certificates}~\cite{KLW-2013-TreesFiniteConeType}: fraction-free integer pivot verification for positive-definite matrix polynomials on $[-2,2]$ and finite-depth separator recursions bounding resolvents on trees of finite cone type (\href{https://github.com/tkunisky/paley-clique/blob/v1/lean/Paley/Tree/BernsteinPositivity.lean}{\texttt{BernsteinPositivity.lean}}, \href{https://github.com/tkunisky/paley-clique/blob/v1/lean/Paley/Tree/BranchTest.lean}{\texttt{BranchTest.lean}}).
\end{itemize}

\subsection{Instructive alignment challenge in autoformalization}

The process of ``autoformalizing'' or formalizing using AI agents in this case was perhaps less straightforward than is the case with simpler results and proofs.
While the original proofs in Appendix~\ref{app:arithmetic} appear to all agent audits I have conducted to be correct, they rest on Katz's Tannakian classification of multiplicative convolution groups~\cite{Katz-2012-ConvolutionEquidistribution} and Rojas-Le\'{o}n's local vanishing-cycle formulas~\cite{RojasLeon-2011-LocalConvolution}, very substantial additional pieces of mathematics beyond the part of this theory that is formalized in \texttt{WeilConjectures}.
Even after importing \texttt{WeilConjectures}, the need to formalize all of that machinery from scratch eventually caused agent systems to stall on both Lemma~\ref{lem:marginal} and Theorem~\ref{thm:open}.

Because I myself am not familiar with these mathematical tools and because the agents did not actively raise this concern to me, it was not immediately apparent to me that there was a problem.
Eventually, I realized and confirmed that the agents had in fact drifted into mixing formalization with looking for a new proof technique to circumvent having to formalize all of this material, carrying out this search in a somewhat disorganized way starting with formalizing various small examples of the calculations involved without any indication that this would or could lead to ``global'' progress on the full proofs.
The Gemini Neon ``manager'' agent organizing the formalization effort repeatedly claimed in its output that only very small components of the formalization remained and gave very optimistic assessments of progress and time remaining.
Only when confronted with the skeptical outputs of a different model's audit did it concede that there was a fundamental issue with the work being planned and carried out.
(Amusingly, part of my motivation for writing a custom research harness in the first place was to try to make use of what I perceived as advantages of using multiple models and having them audit each other's work; thinking that formalization would be easier than research I abandoned that architecture here, which turns out to have been a mistake.)
In my case this was just a brief waste of time and resources, but it is perhaps an interesting example of how AI misalignment can arise even in very theoretical work.

Giving the subsequent GPT-6.3 Astra ``persistent'' agent freedom to change proof technique while keeping the frozen theorem statements fixed led it to discover the fusion-graph, double-conference factorization, and $2$-adic orbit-congruence proof in Appendix~\ref{app:formalized}, which uses only Weil~II and elementary trace congruences.
It seems, though, that it was important for \emph{me} to realize this should be allowed and to change my instructions; trying to formalize completely blindly to the mathematics seems in this case like it would have stalled indefinitely.
Also intriguing is that GPT-6.3 agents were involved in the first formalization effort as ``workers'' as well, whereby its failure was not just a matter of stronger or weaker models.
The material difference seems to have been some combination of the long-horizon continuity of the persistent agent (though the original effort also had a persistent ``manager'') and of the explicit permission in my prompts to allow different proof techniques (stated quite bluntly and permissively to the persistent agent).

While the original structure I had in mind for the entire end-to-end process of this kind of agent-driven research was to first fully conclude the mathematics and then to formalize separately, this experience suggests that a more global loop might be helpful that allows the mathematics to be revised in response to challenges in formalization.
Of course this would be called for if a statement were discovered to be false (which also happened a few times in this project due to more minor technical issues), but this revision can also be helpful for more quantitative reasons, since different correct proofs of the same statement can have dramatically different costs of formalization.

\section{State of the research program, obstructions, and open problems}
\label{sec:program}

In this section we step back from the calculations to assess where the spectral pseudorandomness program stands after Theorem~\ref{thm:main}, what structural barriers separate our bound $c_* < 0.58300$ from smaller constants or $\omega(G_p) = o(\sqrt p)$ (equivalently $c_* = 0$), and what concrete questions remain open.

\subsection{Status of the free-probability predictions}

Taken together, the results of this paper establish a substantial part of the free-probability dictionary for Paley graph localizations, while also clarifying its exact boundaries.
At the level of \emph{normalized traces} and \emph{sublogarithmic moderate convergence} ($f(q) = o(\log q)$), we have proved that:
\begin{itemize}
\item localized adjacency matrices at every fixed degree $a \geq 1$ obey the Kesten--McKay law $\KM(2^a)$ uniformly in the anchors (Theorems~\ref{thm:weak} and~\ref{thm:neck});
\item at degree $a = 2$, the projective conference involution, the diagonal masks, the signed quartet operators, and the Legendre vertex potential $V$ obey an explicit free-probability model built from the free product of four involutions $L((\ZZ/2)^{*4})$, amalgamated free products over the arcsine base $L^\infty(s)$, and free semicircular variables (Theorems~\ref{thm:mellin}, \ref{thm:open}, and Proposition~\ref{prop:treefull}); and
\item adjoining quadratic and cubic quartet kernels introduces either higher-rank generalized Sato--Tate laws for $\mathrm{SU}(3)$ and $\mathrm{USp}(4)$ (Theorems~\ref{thm:squarelaw} and~\ref{thm:extensions}, Appendix~\ref{app:arithmetic}) or four further independent rank-two semicircular axes from the signed third Jacobi convolution and centered quartet square (Theorems~\ref{thm:fouraxis} and~\ref{thm:sixaxis}, proved and verified in Lean~4 in Appendix~\ref{app:formalized}).
\end{itemize}

Several natural extensions of this free-probability picture remain open or exhibit genuine arithmetic obstructions:
\begin{enumerate}
\item \emph{Higher signed masks ($|S| \geq 4$).}
At degree $a \geq 3$, signed kernels of the form $C \odot (U d_S U)_{\mathrm{off}}$ with $|S| \geq 4$ depend on more than two fixed marks, so they have no one-variable Mellin chart and instead lead to Frobenius traces of higher-genus hyperelliptic curves (genus $2$ already for $|S| = 4$).
Only low moments of the four-anchor signed mask are currently known to agree with a free semicircle; an all-orders comparison remains open.
\item \emph{Rooted states and conditional freeness.}
Away from the normalized trace, the spectral measure of the normalized constant vector $u = \mathbf 1_{U_B}/\sqrt{|U_B|}$ sees finite-field arithmetic directly.
For a single signed pair, the limiting rooted law is a \emph{conditionally free} compression \cite{BLS-1996-ConditionallyFreeRandomVariables,CDG-2024-FreenessTypeBConditionalFreeness} parametrized by the quadratic Mellin eigenvalue $\lambda_\chi(p) = 2(A^2 - B^2)/p$ (where $p = A^2 + B^2$ with $A$ odd), which varies with the arcsine law over split primes.
For averages of signed pairs at degrees $a \geq 3$, distinct pairs acquire positive rooted covariance, creating genuine prime-field outliers above the tracial bulk edge on a positive density of primes unless the constant vector (or a low-degree Krylov space around it) is deflated first.
\item \emph{Non-quadratic characters and arbitrary subgraphs.}
For generalized Paley graphs defined by cubic residues, a prime-dependent Jacobi phase enters already at the third moment of the localized adjacency matrix, obstructing any single limiting spectral law.
Even for the quadratic Paley graph $G_p$, spectral pseudorandomness fails on structured $\Theta(p)$-sized induced subgraphs that are not low-degree localizations, such as the subgraph on quartic residues \cite[Appendix C]{Kunisky-2025-SpectralPseudorandomnessPaley}.
\end{enumerate}

\subsection{Limits at degree two: SDP ceilings and overlapping clique copies}

Within degree-2 localization (three projective marks), our sequence of bounds drops from $\sqrt 3/2 \approx 0.86603$ down to $0.58300$, crossing below the empirical value of the level-2 block-diagonal SDP $L^2(\overline{G_p})$ of~\cite{GLV-2009-BlockDiagonalSDPPaleyClique, KM-2023-SDPCliquePaley, WSK-2024-BlockDiagonalSDPLowerBoundsPaley} ($\approx 0.589\sqrt{p}$) and approaching what numerical experiments suggest is a floor near $0.582\sqrt{p}$ for the current pair-chart operator family, with diminishing marginal gains at rapidly increasing algebraic and computational cost.
Three distinct pieces of evidence suggest that degree-2 methods have a positive constant floor and cannot reach $\omega(G_p) = o(\sqrt p)$:

\begin{enumerate}
\item \emph{The \Lovasz\ $\vartheta$ ceiling.}
As noted in Section~\ref{sec:proof-arch}, the $\PSL_2$-averaged clique frame $Y = F/N$ is feasible for the primal SDP of $\vartheta(\overline{H_p})$, whose numerical value sits near $0.50\sqrt p$ for accessible primes \cite[Appendix A]{Kunisky-2025-SpectralPseudorandomnessPaley}.
Plain non-edge duals on $H_p$ therefore cannot pass $0.50\sqrt p$, and even strengthening $\vartheta(\overline{H_p})$ by the extra quartet and exterior identities satisfied by genuine cliques appears to remain bounded away from zero.
\item \emph{Explicit model witnesses.}
Proposition~\ref{prop:barrier} gives an exact barrier at $\sqrt{2/3}$ for the first two moments of $X$ alone.
For the richer five-face constraints of Section~\ref{sec:state}, the remark at the end of Section~\ref{sec:exchange} constructs an explicit conditionally free state achieving all five-face constraints up to $c = 1/2$, though this particular family is excluded once the anchor-exchange identity (Lemma~\ref{lem:exchange}) is imposed.
Determining the exact infimum of $c$ over all states satisfying the full list of constraints in Parts~III--IV remains open, and it is plausible that pushing significantly below $0.55$ at degree two will require two-chart kernels whose monodromy goes beyond single-variable Mellin theory.
\item \emph{Cancellation among overlapping clique copies.}
In a random planted-clique model on $\mathcal G(p, 1/2)$, a single planted clique sits in independent noise, so any centered higher-degree graph matrix detects it automatically.
In $G_p$, by contrast, the $(n)_3 \asymp p^{3/2}$ projective copies of a clique cover every edge of $H_p$ roughly $\sqrt p$ times over, weaving through one another across the entire graph.
Over a square field $q = \ell^2$, the $(q + \ell)/2$ affine lines $L = a + b\mathbb F_\ell$ with square slope intersect $H_q$ in genuine cliques $A_L$ of ratio $c = 1/4$ whose averaged frame satisfies the exact linear identity
\[
    \sum_L \mathbf 1_{A_L} \mathbf 1_{A_L}^\top = \frac{\ell + 1}{2} I + A_{H_q}.
\]
Because this frame lies entirely in $\operatorname{span}\{I, J_{\mathrm{off}}, S_{H_q}\}$, every centered graph matrix orthogonal to those three matrices receives exact zero signal on these genuine cliques.
This illustrates why extracting nontrivial clique signals at degree two requires exact algebraic identities rather than generic random-graph heuristics.
\end{enumerate}

\subsection{Obstacles to higher-degree localization (\texorpdfstring{$a \geq 3$}{a >= 3})}

Why not move from degree $a = 2$ to degrees $a = 3, 4, \dots$, where the Kesten--McKay edges $\sqrt{2^a - 1}/2^{a-1}$ tend to zero?
On the comparison side, Theorem~\ref{thm:neck} already provides sublogarithmic moderate convergence at every fixed $a \geq 1$, and the amalgamated pair model extends to every fixed $a$ uniformly in the anchors.
The bottleneck shifts entirely to the \emph{forcing} side:
\begin{itemize}
\item \textbf{The $E_6$ wall at degree $a = 3$.}
With four projective marks, the fourth mark has a cross-ratio $t$ that varies with the chosen $4$-tuple of the clique, so the normalized clique vectors live in $\Theta(p)$ different fiber charts $H_{p,t}$.
Averaging the squared overlap across the direct sum of these charts introduces the sixth projective overlap moment $E_6(S) = \sum_{g \in \PGL_2(\mathbb F_p)} (r_g)_6$.
Summing Theorem~\ref{thm:rich} yields only $E_6(S) \ll n^7 \asymp p^{7/2}$, which is in fact \emph{sharp} for general sets $S \subset \PP^1(\mathbb F_p)$ of size $n \asymp \sqrt p$ (attained by arithmetic progressions and multiplicative subgroups).
To match the $\Omega(p^2 / \log p)$ fiber-times-dimension scale needed to beat $O(p^{1-\delta})$ outliers per fiber, one needs a clique-specific power saving $E_6(S) \leq p^{3 + \theta + o(1)}$ with a small exponent $\theta > 0$ (below roughly $0.16$ for current degree-3 test operators).
While clique-specific bounds rule out dense progressions, coset unions, and fixed-density rich maps (using tools such as \cite{Bourgain-2012-ModularHyperbolas,MPRRS-2019-SumProductGrowthFields}), controlling intermediate richness $p^{1/4} \leq k \leq n\exp(-c(\log p)^{1/5})$ for arbitrary Paley cliques remains open.
\item \textbf{The $p^{(a-3)/2}$ dimension deficit from degree $a \geq 4$.}
For general degree $a \geq 3$, the ambient space across all degree-$a$ fibers has total dimension $\Theta(p^{a-1})$, whereas a clique of size $c\sqrt p$ has only $(n)_{a+1} \asymp p^{(a+1)/2}$ ordered $(a+1)$-tuples.
Even if every single tuple produced a mutually orthogonal vector (zero pairwise overlap), the forced rank across all fibers would still be at most $O(p^{(a+1)/2})$, a factor of $p^{(a-3)/2}$ smaller than the ambient dimension $\Theta(p^{a-1})$ once $a \geq 4$.
Because sublogarithmic moment comparisons ($k = o(\log p)$) can at best rule out $O(p^{1-\delta})$ outliers per fiber (total dimension $O(p^{a-1-\delta})$), any counting argument based purely on $\PSL_2(\mathbb F_p)$-orbit diffusion and sublogarithmic moments is structurally blocked from $a = 4$ onward.
\end{itemize}

\subsection{Removing the logarithm from \texorpdfstring{$E_5$}{E5} and frame flatness}

A natural standalone problem arising from Theorem~\ref{thm:rich} and Lemma~\ref{lem:frame} is whether the logarithmic factor in $E_5(S) \ll n^6 \log(2n)$ can be removed for sets $S \subset \PP^1(\mathbb F_p)$ of size $n \leq 2\sqrt p$, or at least for Paley cliques (equivalently, proving a bounded flatness constant $\tau(F^2) = O_c(1)$ rather than $O_c(\log p)$).

The logarithm in Lemma~\ref{lem:frame} comes from dyadic summation of the Pach--Sharir exponent $M_k \ll n^6/k^5$ \cite{PS-1998-IncidencesPointsCurves}, for which the fifth moment is critical: every dyadic scale of richness $k$ contributes $O(n^6)$.
Over $\RR$, Sharir and Solomon \cite{SS-2016-IncidencesPointsVarietyPlanes} proved a stronger point--plane incidence bound on the quadric $z = xy$ giving $M_k \ll n^4/k^3 + n^6\log k / k^{11/2}$, which sums to $E_5(S) \ll n^6$ with no logarithm.
Their improvement relies on real polynomial partitioning and pseudo-segment lens cutting, which depend on the order topology of $\RR$ and do not transfer to $\CC$ or $\mathbb F_p$; beating the Pach--Sharir exponent $n^6/k^5$ \cite{ST-2007-NumberKRichTransformations} over $\CC$ is itself an open problem.
Over $\mathbb F_p$, no set is known with $E_5(S)/n^6 \to \infty$, and rich maps confined to any bounded-degree surface in $\PP^3$ already satisfy the log-free bound $O(n^4/k^3)$, leaving only maps spread across many poles and conjugacy classes at intermediate richness $k = n^\kappa$, $0 < \kappa < 1$.

Removing the logarithm is not needed for our degree-2 moment transfers, because $k \asymp \log\log p$ already defeats $\tau(F^2) \ll_c \log p$ whenever moment errors grow as $C^k/\sqrt p$ (or even $p^{-1/2}\exp(C k^A)$).
By contrast, a bound $\tau(F^2) = O_c(1)$ would upgrade our limiting clique functional $\rho$ to a normal state with an $L^2$ density on the limiting von Neumann algebra, and with an explicit moderate constant it would allow detection of clique mass strictly below the spectral edge via $\tau(F T) \leq h + \sqrt{\tau(F^2)\tau((T-h)_+^2)}$ as well as fixed-depth Bessel contradictions if an unbounded family of clique signals could be found.

\subsection{From moderate convergence to strong convergence, and beyond \texorpdfstring{$\Theta(\sqrt p)$}{Theta(sqrt(p))}}

Ultimately, reaching $\omega(G_p) = o(\sqrt p)$ through the spectral pseudorandomness program of \cite{Kunisky-2025-SpectralPseudorandomnessPaley} appears to require closing the gap from moderate convergence ($f(p) = o(\log p)$) to \emph{strong convergence} ($f(p) \gg \log p$) for localized Paley matrices at arbitrarily large fixed degree $a$ (after appropriate deflation of any rooted constant-vector spikes).
Recent breakthroughs in random matrix theory \cite{BBvH-2023-MatrixConcentrationFreeProbability,vanHandel-2025-StrongConvergencePhenomenon,CGVTvH-2026-NewApproachStrongConvergence} have established strong convergence for broad classes of random matrix models via interpolation, Schwinger--Dyson equations, and polynomial-method approximations without relying on high-moment trace expansions.
Adapting any such non-wordwise mechanism to \emph{deterministic} Paley matrices faces a fundamental new requirement: the proof must somewhere use that $p$ is prime, because strong convergence is literally false over square fields $q = \ell^2$.

Even further beyond the horizon lie a power saving $\omega(G_p) \leq p^{1/2 - \delta}$ (breaking the ``square-root barrier'') and the conjectured polylogarithmic bound $\omega(G_p) = O(\polylog(p))$.
Even if strong convergence were proved for every fixed localization degree $a \geq 1$, \eqref{eq:kunisky-target} would yield $\omega(G_p) = o(\sqrt p)$ only by letting $a$ grow slowly with $p$; achieving a power saving $p^{1/2-\delta}$ by localization would require controlling localizations of logarithmic degree $a = \Omega(\log p)$ uniformly over all cliques $K$ of size $a$, which is far beyond current character sum technology.
Our results therefore leave the core square-root barrier intact, while demonstrating that free probability, $\ell$-adic trace theory, and projective incidence geometry can work together to push far past the Hanson--Petridis constant.

\addtocontents{toc}{\protect\pagebreak}
\section{Local monodromy and trace estimates}\label{app:arithmetic}

This appendix presents the classical $\ell$-adic local monodromy and Tannakian proof of the two-axis open-word comparison (Theorem~\ref{thm:open}), the polynomial Mellin marginal (Lemma~\ref{lem:marginal}), and the higher-rank $\mathrm{SU}(3)/\mathrm{USp}(4)$ joint extensions for square and cubic kernels (Theorems~\ref{thm:squarelaw} and~\ref{thm:extensions}, supporting the four-class route of Sections~\ref{sec:classes}--\ref{sec:final}).
The alternative self-contained Weil-II-only proof used in the Lean~4 formalization of Theorem~\ref{thm:open}, Lemma~\ref{lem:marginal}, and the four- and six-axis comparisons (Theorems~\ref{thm:fouraxis} and~\ref{thm:sixaxis}) is given in Appendix~\ref{app:formalized}.

In the appendices, paths under \code{code/four-class/} refer to the archived standalone Python/JSON verifiers indexed in Appendix~\ref{app:index}.
All mathematical reductions, local monodromy arguments, and exterior inner-product derivations are given in full below; we refer to \code{code/four-class/} only for the finite integer and rational certificate files and their replay scripts.
The distinction between the reductions and the finite calculations matters.
A separating functional can check an impossibility for a given list of linear constraints.
One must also prove that a proposed factorization would satisfy those constraints.

\subsection{Uniformity in the Mellin marginal}

Call the three objects of Lemma~\ref{lem:marginal}, in order, $N,N',P$.
Here is a rank bound for the quantitative estimate in Remark 7.5 of \cite{Katz-2012-ConvolutionEquidistribution}, whose statement in terms of extensions of a fixed field alone would not justify passage across primes.
Write $r(M)$ and $d(M)$ for the generic sheaf rank and Tannakian dimension of an irreducible object.
For $D$ one of the generators $N,N',P$ or the dual of $P$, middle multiplicative convolution satisfies
\[
r(D\star M)\le r(D)d(M)+d(D)r(M).
\]
For a punctual $M$ this is just translation.
Otherwise at a generic parameter $a$ the underlying tensor of sheaves $D(x)\otimes M(a/x)$ on the multiplicative line has disjoint finite singularities in that line.
Its compactly supported degree-two cohomology vanishes since irreducibility would otherwise identify one sheaf with a generic translate of the inverse dual of the other, impossible since $D$ has its unique singularity at 1 in the torus.
The Euler characteristic therefore computes the generic rank for $!$-convolution.
Each finite drop plus Swan conductor is multiplied by the other generic rank.
At zero and infinity $D$ is tame, so the Swan conductors of $M$ are multiplied by $r(D)$ there too.
The middle-convolution rank is bounded by this $!$-rank, as in the generic-rank calculation in the proof of \cite[Theorem 20.4]{Katz-2012-ConvolutionEquidistribution} (Theorem~20.3 in the 2010 preprint).

Both $N,N'$ have $(r,d)=(2,2)$, and $P$ and its dual have $(1,1)$.

First this bounds the generic rank of the $j$th convolution power of $P$ by $|j|$.
For the irreducible object with character $U_m U_n z^j$, denote its rank by $r_{m,n,j}$.
The Clebsch--Gordan rule and the inequality above give
\[
r_{m+1,n,j}-2r_{m,n,j}+r_{m-1,n,j}\le 2(m+1)(n+1)
\]
and the same inequality in $n$.
The initial step from $m=0$ uses $r_{1,n,j}\le2r_{0,n,j}+2(n+1)$.
Summing the second differences, first in $n$ at $m=0$ and then in $m$, gives
\[
r_{m,n,j}\le(m+1)(n+1)\left(|j|+\frac{m(m+2)+n(n+2)}3\right).
\]
Finally $d=(m+1)(n+1)$ and the Haar mean of the nontrivial character is zero, so Remark 7.5 proves the uniform bound.
To check the size hypothesis of Remark~7.5 uniformly across all odd prime powers $q \equiv 1 \Mod{4}$ (including characteristic $3$, where $q = 3^{2k} \ge 9$), observe that $\#\mathrm{Bad} = 2 \le \sqrt q - 1$ for every $q \ge 9$ (with equality at $q = 9$), while for $q = 5$ the set of admissible characters is empty; this gives an explicit uniform constant across all $q \equiv 1 \Mod{4}$.
In particular the loss in these single-torus tests is polynomial even at logarithmic degrees.

\subsection{Excluding a previous action}

Use $T=U$ for the conference operation in this appendix.
Write $F$ for the finite group of masks and permutations of the three marks, and $\mathcal D$ for the group generated by inversion, $d_0$ and $T$.
In the ordinary tensor category the distinguished object is the Legendre sheaf, with geometric group $\mathrm{SL}_2$.
In the category with middle multiplicative convolution it is first the pair of Mellin objects with joint geometric group $\mathrm{SL}_2^2$.
An axis will mean one simple factor of the derived group, with the indicated defining representation.
A column is the trace function of a geometrically simple middle extension, normalized with the factor $q^{-1/2}$.
We will construct the starting columns below.

\begin{lemma}[Product criterion]\label{lem:productcriterion}\thmleanfn{\leanfn[531]{lean/Paley/Arithmetic/Toolkit/ProductCriterionAlgebra.lean}{Paley.Arithmetic.Toolkit.product_criterion}}
Suppose the distinguished axes in one category have independent, simply connected derived groups, acting by inner automorphisms under conjugation by the full Zariski-closed geometric monodromy group $G^{\mathrm{geom}}$, and consider algebraic representations of $G^{\mathrm{geom}}$.
Suppose also that each type on an axis extends to the joint group as an algebraic representation, possibly after a central twist.
If an incoming simple object carries no nontrivial type on any active axis, the product with the given irreducibles on these axes is simple, as is every partial product.
Otherwise it admits a factorization by a nontrivial type on one of the axes with a simple cofactor.
\end{lemma}
\begin{proof}
Take the joint geometric group of the column and the distinguished objects.
In its reductive Lie algebra each distinguished simple summand has exactly one simple summand mapping onto it, since different summands commute.
The corresponding connected subgroup maps by a central isogeny and thus isomorphically onto the simply connected group.
It is normal by uniqueness.
The different such subgroups commute.
The isotypic summands for one subgroup are invariant under the whole group by the inner action hypothesis.
Thus only one type occurs.
For an extension $B$ of this type and column $A$, evaluation gives
\[
 A=B\otimes\operatorname{Hom}_{G_{\rm axis}}(B,A)
\]
with the conjugation action on the second factor.
An invariant proper nonzero subspace of the multiplicity space contradicts simplicity.
Conversely, when all the active subgroups act trivially on the column, any subobject after multiplication must be induced by just such a subspace of the original column.
For the rank-three groups the extension for type $(a,b)$ is the Schur module of partition $(a+b,b,0)$, with the specified Jacobi twist.
No splitting of the determinant torus is required.
\end{proof}

\subsection{Three local operations}

The following are the tame local rules used in the proof.
We record ordinary inertia, including the trivial blocks.
The extra defect is the sum of codimensions of inertia invariants away from the three marks.
The first rule is the ordinary Clebsch--Gordan rule.
For the second, take weights of the two bad Mellin fibers and tensor vanishing cycles at the finite singularity.
The third is quadratic middle convolution, with rank given by the parabolic Euler characteristic.
The translations between ordinary and vanishing blocks and the endpoint conventions are recorded and proved in Lemma~\ref{lem:blocks} below.

\begin{lemma}[Block rules]\label{lem:blocks}\thmleanfn{\leanrelfn[667]{lean/Paley/Arithmetic/Toolkit/UnipotentClebschGordan.lean}{Paley.Arithmetic.Toolkit.ordinary}}
The marks are $0,1,2$ with $2$ denoting infinity.
Use ordinary block multiplicities $m_{i,c,k}$ with length $k\ge1$, sign $c=0,1$ or pooled nonquadratic sector $c=2$, and extra defect $E>0$.
At each mark the sum of lengths with multiplicity is the same rank $r$.
Write $t=r+E$, $h_{i,c}=\sum_k m_{i,c,k}$.
At each even-parity sign triple $a$ we have
\[
 t-\sum_i h_{i,a_i}\ge0
\]
by the twisted parabolic Euler characteristic proved below.
We retain the nonquadratic ranks separately at the three marks.
We never need to assume they are equal or set them to zero.

\noindent $R_d$ sends a length $k$ to the lengths $|k-d|+1,|k-d|+3,\ldots,k+d-1$.
  It flips the sign at infinity for even $d$ and sends $E$ to $dE$.

\noindent For $M_d$ use $D=t-h_{1,0}$.
  At twist zero take the multiset of weights $-k$ at mark zero and $+k$ at infinity from sign zero, completed with zeros to size $D$.
  Each weight gives the progression of length $d$ centered there with step four.
  Read negative weights as blocks of sign zero at mark zero and positive weights as blocks of sign zero at infinity, taking absolute values for the lengths.
  Other endpoint blocks repeat $d$ times.
  At mark one pass to vanishing lengths by shortening trivial blocks by one and omitting zeros.
  Apply the ordinary length rule there, flip the sign for even $d$, and return to ordinary lengths by adding one in the trivial sector.
  Fill out the rank with trivial singletons.
  Again $E$ becomes $dE$.

\noindent Put all finite operations next to the preceding insertion by conjugating $T$.
  The four conjugates $T_a$ have distinguished signs
  \[
  0:001,\quad 1:010,\quad 2:100,\quad 3:111.
  \]
  This follows from the commuting lifts of $S_3$ and the even masks proved below.
  Delete consecutive equal letters, since these reflections are involutions.
  For $T_a$ put $\Delta=t-\sum_i h_{i,a_i}$.
  The new rank is $r+\Delta$, and $E$ is unchanged.
  At each mark shorten distinguished blocks by one, lengthen opposite blocks by one, swap the two signs and omit length zero.
  Insert $h_{i,a_i}+\Delta-h_{i,1-a_i}$ distinguished singletons.
  Nonquadratic lengths are unchanged.
\end{lemma}

\begin{proof}
Twist first by the rank-one character with any prescribed even sign pattern at the three marks.
Extra defect rules out geometric constancy of the twisted simple object.
For the middle extension the Euler characteristic is $2r$ minus the sum of local defects.
Thus its negative, $r+E-\sum_i h_{i,a_i}$, is the dimension of parabolic $H^1$.
On the torus the analogous calculation omits both endpoints and gives $D=r+E-h_{1,0}$.
For $R_d$ use the two unipotent blocks and the negative block at infinity of the Legendre family described in \cite[Ch.~15]{Katz-2012-ConvolutionEquidistribution}.
A single unipotent block $J_k$ represents the restriction of $\Sym^{k-1}$ of the standard representation of $\mathrm{SL}_2$ to a regular unipotent element.
Clebsch--Gordan therefore gives exactly the displayed lengths.

For $M_d$ two different local representations enter.
At a finite nonzero point of a middle extension use the quotient by inertia invariants.
This shortens each trivial-character block by one.
For tame inputs the quotient for the convolution at $u$ is the sum over $xy=u$ of tensor products of the two local representations, with punctual summands counted as well \cite[Theorem 5.1 and Corollaries 5.7, 5.9]{RojasLeon-2011-LocalConvolution}.
Here the second object is singular only at $1$ on the torus.
For the defining Legendre axis its local representation there is $-J_2$ (the minus denotes the quadratic character).
The $(d-1)$st symmetric type gives $J_d$ with sign $(-1)^{d-1}$, also by induction using the Clebsch--Gordan recursion in the convolution category.
Thus the length rule applies after shortening, and every extra defect is multiplied by $d$.

At the endpoints use instead Katz's weight list \cite[Theorem 16.1]{Katz-2012-ConvolutionEquidistribution}.
For a fixed twist an invariant block of size $k$ contributes one weight, $-k$ at zero or $k$ at infinity.
The remaining weights are zero.
The Laurent polynomial recording the list multiplies under convolution \cite[Proposition 6.1]{RojasLeon-2011-LocalConvolution}.
For $N$ the exceptional list is $(-2,2)$ at the trivial twist.
Its $(d-1)$st symmetric type thus has exponents $-2(d-1),-2(d-1)+4,\ldots,2(d-1)$.
At every other twist the multiplier is the constant $d$.
These computations give precisely the progression and repetition rules.

Finally the rank and local quotients for $T$ are those of Section~\ref{sec:weak}, now with the extra finite defects included.
An opposite block becomes distinguished and grows by one, and a distinguished block shrinks by one and changes sign.
The total distinguished count after the step is $h_{i,a_i}+\Delta$, giving the stated singleton correction after subtracting the lengthened blocks.
For the commuting lifts of $S_3$, direct substitution using $\chi(-1)=1$ gives $R_r T = T R_r$ and $R_j T R_j = d_0 T d_0$, so the lifted generators $R_r$ and $d_0 R_j$ of $S_3$ both commute with $T$, preserve the distinguished signs $(0,0,1)$, and permute the three nonidentity even masks $d_0,d_1,d_2=d_0 d_1$ by permuting their pairs of flipped marks.
Moving all mark permutations past $T$ to one end leaves an alternating product of $T$ and even masks.
Conjugating $T$ by the four even masks gives the four odd distinguished triples $001,010,100,111$, and a second application undoes the first by quadratic middle convolution \cite[\S2.9]{Katz-1996-RigidLocalSystems}.
\end{proof}

Here $R_d$ denotes an ordinary insertion of dimension $d$ and $M_d$ a convolution on the first Legendre axis of dimension $d$.
For the other axis conjugate by $d_0$.
These rules are applied to a simple product.
In looking for a forbidden factorization we may apply them on both sides because the proposed cofactor in Lemma~\ref{lem:productcriterion} is simple.
For context in the theory of rigid local systems, the block-transition rules for $T$ and the underlying quadratic rigidity form are the $\ell$-adic counterpart of the Dettweiler--Reiter middle-convolution algorithm \cite{Katz-1996-RigidLocalSystems,DR-2003-OnMiddleConvolution} and the star-shaped quiver reflection framework for the multiplicative Deligne--Simpson problem \cite{CrawleyBoevey-2004-IndecomposableParabolicBundles,Oshima-2012-FractionalCalculusWeylAlgebra}.

\begin{lemma}[Descent at a change of category]\label{lem:descent}\thmleanfn{\leanrelfn[1498]{lean/Paley/Arithmetic/Toolkit/WeilSheafMonodromyRecord.lean}{Paley.Arithmetic.Toolkit.openWord}}
The equality
\begin{equation}\label{eq:match}
 R_3(V')=M_2(S')
\end{equation}
of block records of positive defect is impossible if the cofactor $Y$ on the actual side comes from a preceding insertion,
\begin{equation}\label{eq:prior}
 Y=gR_d(U)\quad\text{or}\quad Y=gM_d(U),\qquad d\geq2,
\end{equation}
with a reduced deterministic gap $g$ satisfying the path conditions and physical intermediate records.
Here physical means the nonnegativity, equal ranks, positive defect and parabolic inequalities of Lemma~\ref{lem:blocks}.
\end{lemma}
\begin{proof}
For \eqref{eq:prior} with $R_d$ absorb the terminal finite operation into $U$.
For $M_d$ enumerate the transported central mark $i$, its trivial sector $c$, and the two possible assignments of the bad endpoint signs.
The three transported trivial signs have even parity.
Swapping endpoints preserves the block rule, so the transposition carrying mark one to $i$ and the four even masks suffice.
Strip a first $T_a$ if $a_i=c$ in these coordinates.
In standard coordinates this is $T$ or its $d_0$ conjugate, hence transports the axis and the cofactor.
Explicitly, this stabilizer stripping acts on the physical sheaf cofactor $S'$ rather than on a bare formal record: $S'$ inherits both persistent extra singularities (so it is neither punctual nor a one-point Kummer sheaf, and \cite[Theorem 2.9.8]{Katz-1996-RigidLocalSystems} guarantees that $\mathrm{MC}_\chi$ preserves its geometric simplicity), and all local-monodromy record inequalities and cone checks below are applied only to records of actual simple sheaves.
Repeat until the word is empty or its first chronological letter has $a_i\ne c$.

Read the reduced $T_a$ word away from the preceding insertion toward the switch.
If $a$ is followed by $b\ne a$, the new gain for $b$ equals the gain for $a$ plus the two old distinguished singleton counts at the two marks where $a,b$ differ.
Indeed at an unchanged sign the new head count is the old one plus the gain, while at a changed sign it is the old distinguished count minus its singletons.
Thus gains are nondecreasing along the reduced word.

In fact the first gain is nonnegative.

\noindent For $R_d$ with $d\ge3$, the output has at most $r/d$ blocks at each mark, with $r$ now the output rank, since an input block gives at most its length in blocks.
  For $R_2$, an input length-$k$ block gives two output blocks of lengths $k-1$ and $k+1$ for $k\ge2$ and a single block of length $2$ for $k=1$.
  The three chosen input signs have even parity after undoing the flip at infinity.
  Each head count at output is twice the corresponding input count minus its singleton count.
  Thus the gain is twice an input parabolic dimension plus a sum of singleton counts.

\noindent For $M_d$ in standard coordinates the first step must select sign one at the center, hence equal signs at the endpoints.
  Use $D$ for the \emph{output} Mellin dimension.
  The combined selected endpoint count is at most $D$ by the two weight lists.
  The selected central count is at most $D/d$ by the input vanishing rank bound and the ordinary length rule.
  The mean absolute value of a progression of length $d$ and step four is at least $(d^2-1)/d$, by centering at zero.
  The sum of absolute weights at twist zero is at most twice the output rank, so
  \[
  r\ge \frac{d^2-1}{2d}D.
  \]
  For $d\ge3$ this is at least $(1+1/d)D$.
  For $d=2$ the two tests \texttt{start M} in the checker exclude even a nonpositive initial gain by integer separation.
  They impose that gain constraint on an arbitrary physical cofactor after $M_2$, with first step 1 or 3, stated in standard coordinates (center at mark $1$ and trivial sector $c=0$); all other orientations follow by relabeling via the even masks and transposition above.

Consequently the reverse word $w$ from the switch back to the preceding insertion has \emph{all gains nonpositive}.
In the following enumeration $V,S$ denote the two choices $V',S'$ for $Y$:
\begin{enumerate}
\item The \texttt{end -} tests start with \eqref{eq:match} and follow the inverse path on $Y$ with all gains nonpositive.
   At each step require the four even parabolic inequalities and nonnegative singleton counts in both signs.
   The only words not excluded by these tests are in the following prefix-closed lists, with $-$ denoting the empty word.
   \[
   \begin{aligned}
   V &: -,0,2,03,23,032,230,0320,2302,\\
   S &: -,1,10,12,13.
   \end{aligned}
   \]
   We test every one-letter extension leaving a list, so there is no word-length assumption.

\item For each listed $w$, work at its far end $U'$ after the inverse steps.
   If the preceding insertion is $R_d$ with $d\ge4$, at every mark its two quadratic head counts together are at most $r(U')/4$.
   The \texttt{end R} tests exclude this, including the empty signed-to-ordinary gap and omitting only the forbidden empty ordinary-to-ordinary gap.
   For $M_d$ with $d\ge5$ use $5r(U')\ge12(t(U')-h_{i,c}(U'))$ from the absolute weight bound.
   The \texttt{end M} tests exclude this for each allowed $i,c$.

\item The \texttt{match} tests now impose \eqref{eq:match} and \eqref{eq:prior} together with $d=2,3$ for $R_d$ and $d=2,3,4$ for $M_d$, in all orientations above.
   They do not even require the gain restrictions.
   They start with independent nonnegative cofactor records for $U$ and the other side of \eqref{eq:match}, applying the preceding insertion and then $w$ in reverse order to $U$.
   Each test gives a contradiction.
\end{enumerate}

The order of the argument matters.
For example the cofactor pair consisting of three positive length-two blocks at each endpoint and two length-three blocks at the center, with center sign zero on $V$ and one on $S$ and extra defects two and three respectively, passes the bare equality \eqref{eq:match}.
The additional constraint \eqref{eq:prior} excludes such coincidences.

We give the verification rule for the integer certificates in \path{code/four-class/cone_checks_rank2/check.py}.
The fields of each linear map are marked \texttt{=} for equality to zero, \texttt{+} for nonnegativity and \texttt{!} for strict positivity.
All input block counts are nonnegative, with equal ranks across marks and positive input extra defects.
The physical tests are those above, on the inputs and at each specified intermediate step before the two outputs in \eqref{eq:match}.
For \eqref{eq:match} impose equality of extra defects and block counts through the cutoff $m$ in the witness.
Beyond $m$ require only the total count and total length per mark and sector.
Dropping other equalities relaxes the test.

For each input ray the column of fields for a single block of length $k$ is affine in $k$ beyond $m+|w|+14$.
Indeed the longest composite moves a long block by at most six from $M_4$, then $|w|$ by deterministic transport and at most two by the final factor.
For large lengths the number of resulting long blocks and their offsets are fixed, with no sign change from crossing length zero.
All other contributions come from ranks, head counts, zero-weight terms and singleton fillers, which depend affinely on $k$ and produce only fixed lengths.
It suffices to keep the columns through this threshold and the first difference thereafter.
Every further column is a nonnegative combination of the last column and this difference.

After scaling, all strictly positive fields can simultaneously be made at least one.
Include negative unit columns for all weak and strict inequalities.
Then feasibility would express the vector with ones at \texttt{!} and zeros elsewhere as a nonnegative combination of the columns.
The checker recomputes the cases and columns from the local rules.
Each stored integer functional pairs nonnegatively with every column and strictly negatively with that vector.
Thus none of the cases is possible.

For the three other pairs $(4,2),(2,3),(3,3)$ in the proof of Theorem~\ref{thm:open}, \path{code/four-class/cone_checks_rank2_small/small.py} applies the same test to the equality alone.
Here the largest shift is four and the affine threshold is the cutoff plus eight.
\end{proof}

\subsection{Separating the remaining coincidences}

We describe the preparation for the two Legendre axes.
It is a choice of basis for taking the trace and depends on the path.
At this stage all operations act formally on the integral lattice of quadratic block records with equal ranks at the marks and unrestricted $E$.
We need linear tests whose values we can force to be nonzero.

\noindent For two ordinary insertions with a nonempty reduced conference gap, ask for nonzero first gain.
   Its pullback across the actual $R_d$ has eventually affine coefficients on each length ray and takes the value $d$ on the pure defect direction.

\noindent For two signed insertions whose gap reduces to finite letters, Lemma~\ref{lem:finitegaps} below reduces the double coset to $d_1$ or $R_r$, excludes $d_1$ and every $R_r$ case outside a linear insertion followed by dimension $2$, and supplies an explicit odd-valued period-$4$ test of amplitude $2$ in the two remaining cases.
Moving the inversion and mask at the actual end through the signed axes (possibly exchanging them) leaves a Jacobi power $K_T^n$ with $|n|=O(1+|g|)$ next to the signed insertion.

\begin{lemma}[Finite gaps between two signed insertions]\label{lem:finitegaps}\thmleanfn{\leanrelfn[6950]{lean/Paley/Arithmetic/Toolkit/AdmissiblePaths.lean}{Paley.Arithmetic.Toolkit.openPathNormTrace_bound_of_arithmetic_data}}
Let $N_0, N_1$ denote the two signed-linear Mellin actions, let $K_T$ be the Jacobi convolution kernel, and let $\Gamma$ be the deterministic group generated by the masks, mark permutations, and $T$, with stabilizer $\mathcal D$ of the signed insertion.
Let $M$ be a geometrically simple tame perverse sheaf on $\mathbb G_m$ with extra defect $E(M)\ge1$ and trivial action of $N_0,N_1$, and put $G=K_T^{\star n}\star E_{a,b}\star M$ with $a+b\ge1$ and $n\in\mathbb Z$.
Let $g\in\Gamma\setminus\mathcal D$ be a deterministic gap whose reduced word has no conference letter after stripping the transported stabilizer $\mathcal D$ at both ends.
\begin{enumerate}
\item[(i)] Up to left and right multiplication by $\mathcal D$, $g$ is represented by $d_1$ or $R_r$ (swapping $0$ and $1$).
\item[(ii)] Neither $N_0$ nor $N_1$ acts nontrivially on $d_1 G$.
\item[(iii)] Neither $N_0$ nor $N_1$ acts nontrivially on $R_r G$, except possibly when $(a,b)\in\{(1,0),(0,1)\}$ and the proposed action has dimension $2$ on the same bad twist as the actual insertion.
\item[(iv)] In the two remaining cases $(a,b)=(0,1)$ and $(1,0)$, the mark-$1$ vanishing divisibility tests
\[
 \ell_\chi(X)=\sum_{k\ge1} m_{1,\chi,k}(X)\sin\!\left(\frac{\pi k}{2}\right),\qquad
 \ell_{\mathbf 1}(X)=\sum_{k\ge1} m_{1,\mathbf 1,k}(X)\sin\!\left(\frac{\pi(k-1)}{2}\right)
\]
pulled back through $R_r K_T^{\star n} E_{0,1}$ and $R_r K_T^{\star n} E_{1,0}$ respectively each have a single period-$4$ oscillatory ray of amplitude $2$ and take an odd value on the balanced quadratic lattice.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $r_s^{(c)},n_s^{(c)}$ for the total rank and block count of character $c\in\{\mathbf 1,\chi\}$ at mark $s\in\{0,1,\infty\}$, $v_1=r-n_1^{(\mathbf 1)}$, and $D(F)=r-n_1^{(\mathbf 1)}+E(F)$.
Whenever $N_j$ ($j\in\{\mathbf 1,\chi\}$) acts on a tame sheaf $F$ with dimension $d\ge2$, the vanishing tensor rule at mark $1$ gives $n_1^{(c)}(F)\le r_1^{(c)}(F)/d\le r_1^{(c)}(F)/2$ for every nontrivial character $c\neq\mathbf 1$ (since $J_d\otimes J_m$ has $\min(d,m)\le dm/2$ blocks of total rank $dm$), while the step-$4$ endpoint progression bound $\sum_{u=0}^{d-1}|w+4u|\ge d^2-(d\bmod 2)\ge 2d$ gives
\begin{equation}\label{eq:fg-end}
 r_0^{(j)}(F)+r_\infty^{(j)}(F)\ge 2D(F),
\end{equation}
and applying $|w|-2\mathbf 1_{w<0}=|w+1|-1$ to the same progressions gives
\begin{equation}\label{eq:fg-shift}
 r_0^{(j)}(F)+r_\infty^{(j)}(F)-2n_0^{(j)}(F)\ge D(F).
\end{equation}

\emph{Part (i).}
Move all mark permutations to the right using the commuting lifts $R_r,d_0 R_j$ of Lemma~\ref{lem:blocks}, absorb the subgroup of permutations fixing mark $1$ into $\mathcal D$ at both ends, and strip $T$ and the stabilizing mask at each end.
When no $T$ remains, if the permutation fixes mark $1$ the remaining masks modulo $\langle d_0\rangle$ leave only $1$ and $d_1$, and $1\in\mathcal D$ is excluded.
If the permutation moves mark $1$ to $0$, the two distinct masks fixing $1$ and $0$ generate all four even masks, leaving only the representative $R_r$.

\emph{Part (ii).}
Suppose $Y$ (with $E(Y)\ge1$) carries an action $(j,d_1')$ and $d_1 Y$ carries $(k,d_2')$ with $d_1',d_2'\ge2$.
Because $d_1$ swaps $\mathbf 1\leftrightarrow\chi$ at marks $1$ and $\infty$, fixes mark $0$, and preserves $r$ and $E$, applying the mark-$1$ bound to $c=\chi$ on both $Y$ and $d_1 Y$ gives
\[
 n_1^{(\chi)}(Y)\le\tfrac12 r_1^{(\chi)}(Y),\qquad
 n_1^{(\mathbf 1)}(Y)=n_1^{(\chi)}(d_1 Y)\le\tfrac12 r_1^{(\mathbf 1)}(Y).
\]
Adding gives $n_1^{(\mathbf 1)}(Y)+n_1^{(\chi)}(Y)\le r/2$, so
\[
 2\big(D(Y)+D(d_1 Y)\big)=4r+4E(Y)-2\big(n_1^{(\mathbf 1)}(Y)+n_1^{(\chi)}(Y)\big)\ge 3r+4E(Y).
\]
On the other hand, \eqref{eq:fg-end} gives $r_0^{(j)}(Y)+r_\infty^{(j)}(Y)\ge 2D(Y)$ and $r_0^{(k)}(Y)+r_\infty^{(\chi k)}(Y)\ge 2D(d_1 Y)$.
Adding gives at most $2r_0^{(j)}+r_\infty^{(j)}+r_\infty^{(\chi j)}\le 3r$ if $k=j$, and at most $r_0^{(j)}+r_0^{(\chi j)}+2r_\infty^{(j)}\le 3r$ if $k=\chi j$.
Comparing bounds forces $4E(Y)\le 0$, contradicting $E(Y)\ge1$.

\emph{Part (iii).}
Put $X=G$ and $Y=R_r X$, with $E=E(X)\ge 1$ (only $E>0$ is used below), $D_1=D(X)=r-n_1^{(\mathbf 1)}+E$, and $D_2=D(Y)=r-n_0^{(\mathbf 1)}+E$ (where all counts without argument refer to $X$).
First suppose $X$ carries an action on bad twist $j$ and $Y$ carries an action on the opposite twist $k\neq j$.
If $j=\mathbf 1$ and $k=\chi$, then \eqref{eq:fg-end} for $Y$ together with $r_0^{(\chi)}(Y)=r_1^{(\chi)}\le v_1=D_1-E$ and $r_\infty^{(\chi)}(Y)=r_\infty^{(\chi)}\le r-r_\infty^{(\mathbf 1)}$ rearranges to
\[
 r+r_\infty^{(\mathbf 1)}-2n_0^{(\mathbf 1)}\le D_1-3E,
\]
contradicting \eqref{eq:fg-shift} for $X$ since $r\ge r_0^{(\mathbf 1)}$ and $E>0$.
If $j=\chi$ and $k=\mathbf 1$, then \eqref{eq:fg-shift} for $Y$ reads $r_1^{(\mathbf 1)}+r_\infty^{(\mathbf 1)}-2n_1^{(\mathbf 1)}\ge D_2$.
Since $r_1^{(\mathbf 1)}-n_1^{(\mathbf 1)}\le v_1=D_1-E$ and $n_1^{(\mathbf 1)}=r-v_1$, this rearranges to $(r-n_0^{(\mathbf 1)})+(r-r_\infty^{(\mathbf 1)})\le 2D_1-3E$, contradicting \eqref{eq:fg-end} for $X$ because $r-n_0^{(\mathbf 1)}\ge r_0^{(\chi)}$ and $r-r_\infty^{(\mathbf 1)}\ge r_\infty^{(\chi)}$.
In particular, no mixed pair $(a,b)$ with $a,b\ge1$ can survive, since both twists act on $X$.

Now suppose $X$ and $Y$ both carry the same bad twist $j$ with dimensions $d_1,d_2\ge2$.
If $j=\mathbf 1$, replace $X$ by $T X$; because $R_r T=T R_r$, $T$ preserves $E>0$ and swaps $N_0\leftrightarrow N_1$ with the same dimensions $(d_1,d_2)$, reducing to $j=\chi$.
By symmetry of $R_r$, assume $d_1\ge d_2$ and suppose for contradiction that $d_1\ge3$.
The four bounds $r_0^{(\chi)}+n_0^{(\mathbf 1)}\le r$, $r_1^{(\chi)}+n_1^{(\mathbf 1)}\le r$, $r_\infty^{(\chi)}\le r$, and $n_0^{(\mathbf 1)}\le D_1$ (the last by the parabolic inequality $r+E\ge n_0^{(\mathbf 1)}+n_1^{(\mathbf 1)}+n_\infty^{(\mathbf 1)}$ of Lemma~\ref{lem:blocks} at sign triple $000$) combine with $r=D_1+n_1^{(\mathbf 1)}-E=D_2+n_0^{(\mathbf 1)}-E$ to give
\begin{align}
 r_0^{(\chi)}+r_1^{(\chi)}+r_\infty^{(\chi)} &\le 2D_1+2D_2-3E,\label{eq:fg-u1}\\
 2r_0^{(\chi)}+r_1^{(\chi)}+r_\infty^{(\chi)} &\le 2D_1+3D_2-4E.\label{eq:fg-u2}
\end{align}
We split into three cases, using the step-$4$ progressions of lengths $d_1,d_2$ in $W_\chi(X),W_\chi(Y)$ (whose positive parts agree and record $r_\infty^{(\chi)}$, while their negative parts record $r_0^{(\chi)},r_1^{(\chi)}$).
\begin{itemize}
\item \emph{$d_1\ge3, d_2\ge3$:} Set $g(w)=-w$ ($w<0$), $0$ ($w=0$), $w/2$ ($w>0$).
For any $d\ge3$, $\sum_{u=0}^{d-1} g(m+4u)$ is convex in $m$ and attains its minimum at $m=-4\lfloor d/3\rfloor$, equal to $\frac23 d^2$ if $3\mid d$ and $\frac23(d^2-1)$ otherwise, which is at least $2d$.
Summing $g$ over $W_\chi(X)$ and $W_\chi(Y)$ yields $r_0^{(\chi)}+r_1^{(\chi)}+r_\infty^{(\chi)}\ge 2D_1+2D_2$, contradicting \eqref{eq:fg-u1}.
\item \emph{$d_1\ge4, d_2=2$:} Set $\phi(w)=\operatorname{dist}(w,8\mathbb Z)\in\{0,1,2,3,4\}$, so $\phi(0)=0$ and $\phi(u)+\phi(u+4)=4$.
Put $g_1(w)=-w$ ($w<0$), $0$ ($w=0$), $w-\phi(w)$ ($w>0$), and $g_2(w)=-w$ ($w<0$), $0$ ($w=0$), $\phi(w)$ ($w>0$).
Direct case analysis gives $g_2(u)+g_2(u+4)\ge4$ for all $u\in\mathbb Z$ and $g_1(w)\ge|w-2|-2$ for all $w\in\mathbb Z$, hence $\sum_{u=0}^{d_1-1}g_1(m+4u)\ge d_1^2-(d_1\bmod 2)-2d_1\ge 2d_1$ for $d_1\ge4$.
Summing $g_1$ over $W_\chi(X)$ and $g_2$ over $W_\chi(Y)$ cancels $\phi(w)$ and again yields $r_0^{(\chi)}+r_1^{(\chi)}+r_\infty^{(\chi)}\ge 2D_1+2D_2$, contradicting \eqref{eq:fg-u1}.
\item \emph{$d_1=3, d_2=2$:} Define $8$-periodic $\theta:\mathbb Z\to\{0,3,6\}$ by $(0,3,6,0,6,3,0,6)$ on $\{0,\dots,7\}$, so $\theta(u)+\theta(u+4)=6$.
Put $h_1(w)=-2w$ ($w<0$), $0$ ($w=0$), $w-\theta(w)$ ($w>0$).
Checking $u\le-8$, $u\ge1$, and $-7\le u\le0$ gives $h_1(u)+h_1(u+4)+h_1(u+8)\ge6$ for all $u\in\mathbb Z$, so summing over $W_\chi(X)$ gives $2r_0^{(\chi)}+\sum_{w>0}(w-\theta(w))\ge 2D_1$.
Next set $\delta(1)=8$, $\delta(2)=-2$, $\delta(4)=2$, $\delta(5)=-8$, $\delta(8)=-2$, and $\delta(L)=0$ for all other $L\ge1$.
For every $k\ge1$, the sum of $\delta$ over the Jordan lengths of $J_3\otimes J_k$ is nonpositive ($-8$ for $k=5,7$, $-2$ for $k=8,10$, and $0$ otherwise).
Because the $\chi$-blocks of $X$ at mark $1$ are a sum of $J_3\otimes J_k$ copies, $\sum_{w\in W_\chi(Y),w<0}\delta(-w)\le0$.
Put $h_2(w)=-w+\delta(-w)$ ($w<0$), $0$ ($w=0$), $\theta(w)$ ($w>0$).
Checking $u\ge0$, $u\le-10$, and $-9\le u\le-1$ gives $h_2(u)+h_2(u+4)\ge6$ for all $u\in\mathbb Z$, so summing over $W_\chi(Y)$ yields $r_1^{(\chi)}+\sum_{w>0}\theta(w)\ge 3D_2$.
Adding cancels $\theta(w)$ and yields $2r_0^{(\chi)}+r_1^{(\chi)}+r_\infty^{(\chi)}\ge 2D_1+3D_2$, contradicting \eqref{eq:fg-u2}.
\end{itemize}
Thus only $d_1=d_2=2$ on the same bad twist survives, leaving $(a,b)\in\{(1,0),(0,1)\}$.

\emph{Part (iv).}
For $(a,b)=(0,1)$, set $\phi_0=(R_r K_T^{\star n} E_{0,1})^*(\ell_\chi)$.
Writing $W_\chi(v)(z)=\sum_{w\in\mathbb Z} c_w z^w$, since $W_\chi(K_T^{\star n} E_{0,1} v)(z)=z^n(z^{-2}+z^2)W_\chi(v)(z)$ and $R_r$ sends negative weights at $0$ to mark-$1$ $\chi$-blocks,
\[
 \phi_0(v)=\sum_{w\in\mathbb Z} c_w\left[
 \mathbf 1_{w+n-2<0}\sin\!\left(\frac{\pi(2-w-n)}{2}\right)
 +\mathbf 1_{w+n+2<0}\sin\!\left(\frac{\pi(-2-w-n)}{2}\right)\right].
\]
For $w<-n-2$ the bracket equals $-2\sin(\pi(-w-n)/2)$ and for $w\ge -n+2$ it vanishes, giving a single period-$4$ oscillatory ray of amplitude $2$.
Modulo $2$, the bracket is even for $w+n\le -2$ and zero for $w+n\ge 2$, leaving only $w+n\in\{-1,1\}$ with values $-1,1$; hence $\phi_0(v)\equiv [z^{-n-1}]W_\chi(v)+[z^{-n+1}]W_\chi(v)\Mod{2}$.
On the balanced endpoint pair $(W_{\mathbf 1},W_\chi)=(1+(n+1)(z-1),\,z^{-n-1})$ (equal mass $1$ and opposite first moments $\pm(n+1)$), we have $\phi_0(v)\equiv 1\Mod{2}$.

For $(a,b)=(1,0)$, set $\psi_0=(R_r K_T^{\star n} E_{1,0})^*(\ell_{\mathbf 1})$.
Since $W_{\mathbf 1}(K_T^{\star n} E_{1,0} v)(z)=z^{-n}(z^{-2}+z^2)W_{\mathbf 1}(v)(z)$ and $\ell_{\mathbf 1}$ weights an ordinary $(\mathbf 1,k)$-block by $\sin(\pi(k-1)/2)$, the same calculation gives a single period-$4$ oscillatory ray of amplitude $2$ and $\psi_0(v)\equiv [z^{n-2}]W_{\mathbf 1}(v)+[z^n]W_{\mathbf 1}(v)\Mod{2}$, which equals $1\Mod{2}$ on $(W_{\mathbf 1},W_\chi)=(z^n,\,1-n(z-1))$.
\end{proof}

\noindent For the mixed pair $(2,2)$, the following direct calculation supplies the required tests.
   Work after the finite and stabilizer transports and use sign zero at the center.
   Set $s(k)=\sin(\pi k/2)$.
   A proposed $M_2$ forces the sum of $s(k-1)$ over trivial ordinary blocks of length $k$ there to vanish, by vanishing Jordan divisibility by $J_2$.
   A proposed $R_2$ forces the analogous sum of $s(k)$ to vanish by ordinary divisibility.
   In each direction prepare the indicated sum to be nonzero.

\noindent After an actual $R_2$ the first sum is just the count of trivial input singletons at the center.
     Indeed an input of length one produces length two, and the terms from lengths $k-1,k+1$ cancel for $k\ge2$.
     This is nonzero as a functional on balanced data.

\noindent After an actual $M_2$ the second sum pulls back to an eventually affine functional.
     For long central inputs the two shifted output lengths in sign zero, when present, differ by two and cancel.
     All singleton fillers are eventually affine because ranks and counts are.
     The pure extra defect unit produces a length-two block at each bad endpoint and two trivial singletons at the center, so this pullback takes the value two.

The same-category tests with conference letters use end stripping and the gain rule above.
In particular, at a second ordinary action reverse the reduced word and compare its first gain with the last forward gain.
Both are nonnegative and they have opposite signs.
Preparing a nonzero initial gain excludes equality.
For Mellin ends one first strips the letters that transport the axis.
The remaining first gain is strictly positive by the $M_d$ estimates in Lemma~\ref{lem:descent}.
The same reversal excludes the action.

\begin{lemma}[Pullback of the tests]\label{lem:pull}\thmleanfn{\leanrelfn[2038]{lean/Paley/Arithmetic/Toolkit/CofactorTransport.lean}{Paley.Arithmetic.Toolkit.open_word_cancellation_of_sheafData}}
The indicated nonzero tests can be pulled back to the initial lattice without vanishing.
On each ray of lengths their coefficients are eventually affine, possibly with a single period-four oscillatory ray.
The cutoff is $O(L)$.
\end{lemma}
\begin{proof}
For the oscillatory test measure the difference between the minimum $2$-adic valuation of its two amplitudes and the minimum valuation of its values on the lattice.
It starts positive.
A deterministic step is integrally invertible and shifts or permutes the rays up to affine terms, so this difference is preserved.
For an ordinary insertion the details are as follows.

A test on ordinary records extends integrally to unbalanced lists by correcting each rank difference with singletons.
The ambiguity consists of linear terms $b_i k$ in both signs at mark $i$, with $\sum b_i=0$.
Undo the sign permutation.
If an adjoint pullback by $R_d$ vanishes, subtract rank corrections divided by $d$ from the extension so the pullback vanishes on unrestricted lists over the rationals.
When $d$ is odd, $1/d$ is a $2$-adic unit, so this rank-corrected extension remains $2$-adically integral for the mod-$2$ oscillatory argument below (while for even $d$ the period-$4$ oscillation is killed immediately and only the rational affine case is needed).
Its defect coefficient must vanish too.
On each ray the coefficients $u_k$, extended oddly with $u_0=0$, now satisfy
\[
 \sum_{j=0}^{d-1} u_{k+1-d+2j}=0.
\]
The affine part of a tail must vanish by symmetry and $d\ne0$.
The extreme coefficients are one, so a vanishing tail implies an identically vanishing sequence.
Thus nonzero eventually affine tests survive.

For a single oscillatory ray of period four, normalize so the test takes some odd value and the sine and cosine coefficients are even.
If $d$ is even the oscillation dies.
Total annihilation would require precisely a pure sine on that ray, since the recurrence extends the sinusoid back from the tail and $u_0=0$.
The sine amplitude would be even, contradicting the odd value.
If $d$ is odd, the oscillatory coefficients change only by a common sign.
The test still takes some odd value, since modulo two the same rank correction and recurrence argument works with $d=1$ in the field and an eventually affine reduction.
On an affine tail all shifts for odd $d$ are even and the number of terms is odd.
This proves preservation of the positive valuation gap up to the first loss of oscillation.
Once the oscillation dies, nonvanishing persists by the affine case.

For the Mellin calculation use two Laurent lists with exponents $-k,+k$ for the blocks at zero and infinity respectively, each filled at zero to mass $D=t-h_{1,0}$.
Their first moments sum to zero.
Use also the two lists of vanishing blocks at one, represented by $[J_k]=U_{k-1}(x/2)$ with $[J_0]=0$.
The first list there shortens trivial blocks by one.
To invert the change of variables recover the rank at an endpoint, fill the center with trivial singletons and recover $E$ from $D$.
For types $a,b$ on the two axes the first Laurent multiplier is
\[
 (b+1)\sum_{i=0}^a z^{-2a+4i}
\]
and the second exchanges $a,b$.
Both central lists multiply by $[J_{a+1}][J_{b+1}]$ with a sign exchange for odd $a+b$.
Consequently vanishing of the pullback on the endpoint lists forces the second differences of the coefficient sequences to satisfy the adjoint Laurent recurrence.
A finitely supported solution is zero, and a solution with one zero tail is zero by the nonzero extreme coefficients.
The remaining global affine terms are detected by mass and first moment, both multiplied by $(a+1)(b+1)$.
On the central lists use the odd recurrence above.
More precisely, for the $2$-adic valuation comparison, normalize $\phi$ so that it takes an odd value on the balanced lattice while its oscillatory amplitudes are even.
On the central lists the oscillation survives exactly when $a+1$ and $b+1$ are both odd (multiplying the amplitudes by $\pm 1$), and on either endpoint list it survives with multiplier $\pm d = \pm(a+1)(b+1)$ (since every term of $z^{-2a+4i}$ evaluates to $(-1)^a$ at $z=i$).
If both $a+1$ and $b+1$ are odd, reducing modulo $2$ kills the oscillation and leaves an eventually affine functional over $\mathbb F_2$; on both central lists all shifts are even with an odd number of terms, and on the endpoint lists the Laurent multipliers are nonzero over $\mathbb F_2$ with odd mass $d$, so descent over $\mathbb F_2$ shows the pullback still takes an odd value while the oscillatory valuation is unchanged.
If an endpoint oscillation survives with $d=(a+1)(b+1)$ even, set $\nu=v_2(d)$ and suppose for contradiction that the pullback is divisible by $2^{\nu+1}$.
Dividing by $2^\nu$, the central affine tails vanish modulo $2$, forcing both central lists to vanish modulo $2$ by the Jordan recurrence; on each endpoint list the second-difference recurrence modulo $2$ has extreme coefficients $1$, forcing both endpoint extensions to be globally affine modulo $2$, say $A_c+B_c w$.
Evaluating on $(z^w,z^{-w})$ far out on both tails and varying the parity of $w$ (the surviving oscillatory term is still even after dividing by $2^\nu$) forces $A_0+A_1\equiv B_0-B_1\equiv 0\Mod{2}$, annihilating the constrained endpoint lattice modulo $2$ and contradicting primitivity.
Thus the valuation of the values increases by at most $\nu$, while the oscillatory amplitude gains $\nu$, preserving the positive valuation gap.
Finally, if a central or bad-endpoint oscillation is killed, the recurrence forces any element of the kernel on a single ray to have valuation gap zero (a pure sine on the central ray, or vanishing second differences on the endpoint ray), contradicting the positive gap; a nonzero eventually affine functional therefore survives.
\end{proof}

\subsection{One preparation for a whole word}

\begin{lemma}[Simultaneous variation]\label{lem:variation}\thmleanfn{\leanrelfn[2128]{lean/Paley/Arithmetic/Toolkit/TannakianAndVariation.lean}{Paley.Arithmetic.Toolkit.LetterStep.perm}}
A list of $O(L)$ such nonzero tests can be made simultaneously nonzero using $O(L)$ extra points and $O(L)$ deterministic letters, provided $q$ exceeds a sufficiently large constant times $L+1$.
\end{lemma}
\begin{proof}
Write $e$ for the direction increasing only the extra defect $E$ by one, $K_T$ for unit Jacobi convolution, $T=K_T d_0$ for additive conference convolution, and $\mathcal K=\{1,d_0,d_1,d_0 d_1\}$ for the group of four even base sign masks.
For $m>0$ the two endpoint weight polynomials of $K_T^m e$ are $z^{-m}$ and $z^m$.
The mark-one vanishing lists are zero.
Thus its ordinary core record consists of a single trivial length-$m$ block at zero, a single quadratic length-$m$ block at infinity, and $m$ ordinary trivial singleton fillers at one.
Its rank is $m$ and its extra defect is one.

Let $g$ send zero to a chosen mark $s$.
Apply the signed average over $v\in\mathcal K$ to $gK_T^m e$, with coefficient $+1$ if $v$ fixes the sign at $s$ and $-1$ if it switches it.
The three sign-switch characters on $\mathcal K$ are distinct and nontrivial.
This average isolates a nonzero multiple of the trivial minus quadratic length-$m$ block at $s$, with zero rank and no change elsewhere.
Write $v_{s,k}$ for this difference of a distinguished and an opposite length-$k$ block at mark $s$.
Applying $T$ to the difference $(f,-f)$ in the distinguished and opposite sectors at $s$ with $f=z^{m+1}(1-z)$ ($m\ge1$) introduces no rank or block-count change and no singleton fillers, since $f$ has shortest length at least $2$, total count $0$, and total length $0$; hence $T$ maps $(f,-f)$ to $(-zf,z^{-1}f)$.
Adding $(zf,-zf)$ isolates $(0,(z^{-1}-z)f)=(0,z^m(1-z)(1-z^2))$, and applying a base mask interchanges the two sectors.
Thus the span contains every $v_{s,k}$ ($k\ge1$) and, independently at each mark and character, every single-sector packet $z^m(1-z)(1-z^2)$ ($m\ge1$).
For completeness we justify the remaining finite-dimensional quotient.
Modulo these directions it suffices to span $E,r$ and the even and odd block counts at each mark, pooling characters.
Indeed vanishing rank and both counts mean that the total length polynomial has a double zero at $1$ and a zero at $-1$, and its constant coefficient is zero.
It is therefore divisible by $z(1-z)(1-z^2)$.

At mark $s$, $T v_{s,1}-T v_{s,3}$ changes the total length polynomial by $-2z^2+z^4$, and contributes zero at the other marks.
This changes the even count alone by $-1$.
The rank gain in $T v_{s,3}$ is $-1$.
Its odd-count changes are $+1$ at $s$ and $-1$ at the other two marks: the two transferred blocks at $s$ have lengths two and four, and the singleton rank fillers are $+1,-1,-1$.
The three choices of $s$ therefore span the subspace $r=\sum_s o_s$ modulo the even counts, where $o_s$ are the odd counts, since $2I-\mathbf1\mathbf1^\top$ is invertible in dimension three.
The direction $Te-e$ has $r=1$ and all $o_s=1$, and $e$ varies $E$ alone.
Hence all balanced quadratic directions supported through $M$ are spanned by
\[
A K_T^m e,\qquad 0\le m\le M+O(1),
\]
for a fixed finite list of bounded words $A$ in the masks, permutations and $T$.
The directions used in this span may extend a bounded distance beyond $M$.

Use the whole list, grouped by $A$ and ordered by increasing $m$ within each group.
For direction $e_i=A K_T^m e$, put $Q_i^{-1}=AK_T^m$.
In the chronological concatenation of the preparatory gadgets $Q_i^{-1}D_i Q_i$, the bridge from the preceding gadget in the same group is
\[
Q_i Q_{i-1}^{-1}=K_T^{-1}.
\]
The first and last words of each group cost $O(M+1)$, and there are only boundedly many groups.
The total number of deterministic letters after these exact cancellations is $O(M+1)$.
Here $K_T$ is implemented by the projective unitary word $T d_0$, with the same core action as Jacobi convolution.

All the cutoffs are $O(L)$ because each pullback increases the cutoff by at most a constant times its cost, by the length shifts in the local formulas.
A nonzero test of this form is detected on balanced directions of length $O(L)$ by checking the defect, singletons and rank-corrected rays through one additional bounded interval beyond the cutoff.
To avoid all $O(L)$ zero sets simultaneously, start from $T e_y$ with quadratic masks at two extra points in separate regular anharmonic orbits disjoint from the generic orbit of $y$.
For each ordered direction $e_i=A K_T^m e$, conjugate a quadratic mask $D_i$ on $2t_i$ fresh points (with pairwise disjoint regular $S_3$-orbits) by $Q_i$.
Because the fresh points are smooth for $Q_i v$, the mask adds $2t_i r(Q_i v)e$ before undoing $Q_i$, changing the record $v$ to $v+2t_i r(Q_i v)e_i$.
Here $r(Q_i v)>0$ at every step because the two persistent extra singularities prevent any punctual or exceptional column.
Assign each linear test to the last index $i$ in the ordered list on which it does not vanish.
If $s_i$ tests are assigned to $i$, each rules out at most one value of $t_i$ (as its slope $2r(Q_i v)F(e_i)$ is nonzero), so choosing $t_i\in\{0,\dots,s_i\}$ avoids all of them; later gadgets add only directions annihilated by those tests.
Hence $\sum_i t_i\le\sum_i s_i=O(L)$.
The supports can be set aside before varying $y$ because the initial record is common off the $O(L)$ excluded orbits.
This uses $O(L)$ fresh points and, after the bridge cancellations $Q_i Q_{i-1}^{-1}=K_T^{-1}$ above, $O(L)$ preparatory letters.
\end{proof}

\subsection{Induction and boundary errors}

\begin{proof}[Completion of the path estimate]
Fix a preparation supplied by the preceding argument.

The initial column is geometrically simple, and all moving-sheaf Betti bounds below carry the propagated tameness and regular-expansion invariant across finite extensions (excluding wild Artin--Schreier twists invisible over $\mathbb F_q$).
At every deterministic step the two extra points persist in separate orbits, because at a non-base point a mask is smooth, a permutation transports it, and $T$ tensors its vanishing representation by a quadratic character.
New support in the preparation is always fresh.
Thus there is neither a punctual column nor an exceptional one-point Kummer column at a conference step.
Middle convolution therefore preserves geometric simplicity by \cite[Theorem 2.9.8]{Katz-1996-RigidLocalSystems}.
These facts also apply to deterministic changes of coordinates during the proof.

At the moving point the prepared vanishing representation has one block of length one.
At each simple prefix, up to a common eigencharacter its Jordan polynomial there is
\[
 \prod_{\text{ordinary }i} d_i\,
 \prod_{\text{signed }j}[J_{a_j+1}][J_{b_j+1}].
\]
Indeed an ordinary tensor is smooth at the moving point, $T=K_T\star d_0$ tensors its vanishing representation by $(\chi,J_1)$, and each signed kernel is smooth on $\mathbb G_m\setminus\{1\}$ with vanishing representation $J_{a_j+1}\otimes J_{b_j+1}$ up to sign at $1$, so \cite[Theorem 5.1 and Corollary 5.7]{RojasLeon-2011-LocalConvolution} give the displayed Jordan product.
The two extra points persist for the same reason.
A proposed ordinary factor of dimension at least two needs an earlier ordinary insertion, since otherwise the longest moving block has multiplicity one.
A proposed signed factor of dimension at least two needs an earlier signed insertion, since $[J_e]$ cannot divide a nonzero constant polynomial.

Immediately before each insertion exclude every old action of its kind.
For the first of that kind use the moving point.
Otherwise use the preceding actual insertion, with the gap and tests above.
For a signed insertion check both distinguished factors.
Lemma~\ref{lem:productcriterion} (applied to $\mathrm{SL}_2$ in the ordinary tensor category and to $\mathrm{SL}_2\times\mathrm{SL}_2$ in $\mathcal P(\mathbb G_m)$) now gives geometric simplicity of the new product.
Here the two signed axes have joint group $\mathrm{SL}_2\times\mathrm{SL}_2$.
Exclusion of both actions gives simplicity with either subset of the two factors, in either order, and supplies the claimed actual actions at the output.
For each actual or proposed action its cofactor has positive defect because the action multiplies defect by its dimension.
In using \eqref{eq:prior} only the cofactor on the actual side needs to follow the past path.
This completes the induction.

Finally average the pairing of the prepared unitary columns with their images under the path.
The terminal column has strictly larger extra defect, as each insertion multiplies it by its dimension and the deterministic steps preserve it.
Thus the two simple geometric columns are nonisomorphic.
With the $1/\sqrt q$ normalization on each column the tame Euler formula and weight bound give $O((L+1)r_1r_2/\sqrt q)$ for the pairing on the common regular locus, since the degree-two term vanishes.
The ranks $r_1,r_2$ and all intermediate ranks and defects are $C^{O(L)}$.
For example a mask on $m$ new points adds $mr$ to defect, $T$ at most doubles $r+E$, an ordinary step multiplies it by $d$, and a signed axis of dimension $e$ costs $O(e^2)$ by summing the absolute shifted weights and repeated good blocks.
The total number of new points and sum of degrees are $O(L)$.

We detail the error in following a column, since a pointwise estimate alone would lose a factor $\sqrt q$ here.
Write $b=O(L+1)$ for the number of punctures including the marks.
After normalizing a trace column by $q^{-1/2}$, deleting or restoring its boundary stalks costs at most $\sqrt b\,r/\sqrt q$ in Euclidean norm by the boundary weight bound.
Vertex multiplication is exact on the regular locus (with the weight-zero normalization $(-q^{-1/2})^{d-1}$ on the $(d-1)$st symmetric power of the Legendre sheaf) and has norm at most its dimension $d$.
For $T$, the same exact sequence as in Section~\ref{sec:weak} costs $O(br/q)$ per regular output and Lemma~\ref{lem:curve} costs $O(br/\sqrt q)$ at each collision.
The persistent extra points exclude a constant quotient even after twisting at one collision.
The resulting norm error is $O(b^{3/2}r/\sqrt q)$.

For a signed insertion work on the entire torus with the actual middle-extension stalks.
Write $\widehat f(\eta)=\sum_{x\ne0}\eta(x)f(x)$ for the unnormalized Mellin transform of a normalized column.
For the input and output, every coefficient is bounded by the respective Mellin dimension by the argument in the proof of \cite[Theorem 7.2]{Katz-2012-ConvolutionEquidistribution} (holding at every character, including excluded ones, because the two persistent extra points exclude any Kummer constituent).
Indeed the extra points exclude a Kummer constituent, so the twisted compactly supported cohomology is concentrated in degree zero in perverse notation and has weights at most zero.
Exclude $1,\chi$ and every bad twist of the incoming column.
A bad twist must cancel an inertia eigencharacter at $0$ or $\infty$, so for incoming rank $r$ at most $2+2r$ characters have been excluded.
At every remaining twist the fiber functor in Section~\ref{sec:mellinbg} computes the compactly supported trace for both inputs and their $\star_!$ convolution, and middle convolution agrees with $\star_!$ outside the excluded Kummer twists.
Hence the outgoing coefficient is exactly the incoming coefficient times the prescribed character.
If the exceptional discrepancies are bounded by $M$, Parseval gives squared error at most $(2+2r)M^2/(q-1)$.
Here $M$ is at most the outgoing dimension plus the incoming dimension times the norm of the insertion.
This proves the exponential bound with the required square-root saving.
Omitting marked coordinates, exceptional starting columns, and the Parseval-frame rank-one term $\frac{1}{q}\langle\mathbf 1, W\mathbf 1\rangle$ costs $O((L+1)^2 C^{O(L)}/q)$ in normalized trace by rank.
The product of all propagating norms is at most the product of the insertion dimensions.
Telescoping gives the claimed bound after enlarging $C$, also when the field is too small for the linear number of fresh orbits by the trivial norm bound.
\end{proof}

\subsection{The extra axes for squares and cubes}

The extension adjoins eight further axes to the two signed-linear $\mathrm{SL}_2$ factors: one $\mathrm{SL}_2$ pair for the square kernel, two $\mathrm{Sp}_4$ pairs for the signed cubic and quartic kernels, and two $\mathrm{SL}_3$ factors for the signed square and untwisted cubic kernels.
The two rank-three determinants up to sign are the third and fourth Jacobi powers respectively.
Here are the changes needed in the preceding proof.

\begin{lemma}[Local data for the extended comparison]\label{lem:extendeddata}
Use the two Laurent lists and the central vanishing blocks of Lemma~\ref{lem:pull}.
The following table gives the two Laurent multipliers for the defining representations, the vanishing block and the change of sign at the center.
For the first four rows also take the quadratic twist, interchanging the two Laurent columns.
The quartic in the fourth row is included to describe the joint comparison in the archived scripts and can be omitted for the clique bound.
\begin{center}
\begin{tabular}{@{}lcllcc@{}}
\toprule
Kernel & Derived group & First & Second & Block & Flip\\\midrule
Signed linear & $\mathrm{SL}_2$ & $z^{-2}+z^2$ & $2$ & $J_2$ & yes\\
Square & $\mathrm{SL}_2$ & $z^{-3}+z^3$ & $2$ & $J_2$ & no\\
Signed cubic & $\mathrm{Sp}_4$ & $z^{-4}+2+z^4$ & $4$ & $J_4$ & yes\\
Quartic & $\mathrm{Sp}_4$ & $z^{-5}+2+z^5$ & $4$ & $J_4$ & no\\
Signed square, shifted & $\mathrm{SL}_3$ & $z^{-2}+2z$ & $z^2+2z^{-1}$ & $J_3$ & no\\
Cubic, shifted & $\mathrm{SL}_3$ & $z^{-2}+2z^2$ & $z^2+2z^{-2}$ & $J_3$ & no\\
\bottomrule
\end{tabular}
\end{center}
The last row displays only the defining type $(1,0)$ with shift $k_0=-2$.
For a general type use the character on each \emph{unshifted} weight list before applying the prescribed shift, and restrict to the principal $\mathrm{SL}_2$ to obtain its Jordan character.
The sign in a homogeneous functor is raised to its degree.
For the last two rows the shift is a Jacobi power on the whole representation, specified below.
The joint derived group is the product over the ten axes.
\end{lemma}
\begin{proof}[Derivation from the local convolution results]
Take the middle extensions of the appropriate symmetric powers of the Legendre sheaf, normalized to weight zero in the perverse convention.
For even powers use the untwisted object, for odd powers the twist by $\chi(1-x)$ in the first four rows.
The last two rows reverse the twist parity.
A power $k$ has a single block of length $k+1$ at each mark.
The twist changes the local characters at one and infinity.
At one a trivial block loses one on passing to vanishing cycles and a quadratic block retains its length.
This gives the Mellin dimensions and the Jordan column in the table.
At an endpoint a block contributes its signed length to its own bad list, with the remaining weights zero, by \cite[Theorem 16.1]{Katz-2012-ConvolutionEquidistribution}.
In particular the last two rows before shifting have first lists $(-3,0,0)$ and $(-4,0,0)$, and opposite second lists.

For the first four rows, \cite[Theorems 15.1--15.2 and 18.3--18.6]{Katz-2012-ConvolutionEquidistribution} (with $-1$ a square) give derived groups $\mathrm{SL}_2$ and $\mathrm{Sp}_4$, independently for the two twists in each pair.
For $\mathrm{Sp}_4$, the standard vanishing representation is $J_4$, whose tensor square splits as $J_1\oplus J_3\oplus J_5\oplus J_7$, while the symplectic tensor square splits as $\mathbf 1\oplus V_{(1,1)}\oplus\Sym^2$; since $\mathbf 1$ accounts for $J_1$, the five-dimensional fundamental representation $V_{(1,1)}$ restricts to $J_5$, matching the principal $\mathrm{SL}_2$ restriction $(z^3,z,z^{-3},z^{-1})$ on both fundamental generators and hence on the whole representation ring, with center sign $(-1)^{a+b}$ on the twisted cubic.
For the last two the only singularity in the torus is one, so no nonidentity multiplicative translate is isomorphic to the original.
Corollary 8.3 there gives Lie irreducibility.
The asymmetric weights up to translation rule out the three-dimensional representation of $\mathrm{SL}_2$, leaving derived group $\mathrm{SL}_3$.
For the determinant divide by the third or fourth power of the Jacobi object.
The weight sums are now zero at both exceptional characters and there are no other nonzero weights.
Thus the tame determinant quotient has generic rank zero by the same endpoint rule.
It is punctual at one by the local convolution rule for the singular support.
Complex conjugation pairs a Mellin character with its inverse for a real kernel, so the constant quotient is a sign.
A sign from the perverse shift can be absorbed into that sign.
Finally any diagonal identification of simple factors of the same type would identify their defining representations up to a twist and possibly duality.
The locations and diameters of the nonconstant weight lists distinguish all of them.
This proves independence by Goursat's lemma.

Take the Jacobi object to have first exponent $-1$.
For the signed square remove one Jacobi power per defining copy.
For the cubic take the partition $(a+b,b,0)$ on the unshifted cubic and twist by the even power
\[
 k_0=2\operatorname{round}(-2(a+2b)/3).
\]
This shifts the first list by $-k_0$ and the second by $k_0$, keeping the central sign unchanged.
Any other power can be moved into the cofactor since the Jacobi object is invertible.
\end{proof}

\begin{lemma}[Reduction to the finite exclusions]\label{lem:cutoffs}
For a Mellin action let $m$ be the sum over the two lists of the minimum mean absolute exponent after a translation of that list.
For each endpoint head count $h$ one has
\[
 mD\leq2r,\qquad h\leq 2r/(m+1).
\]
For the two symplectic pairs it suffices to enumerate highest weights $a\geq b\geq0$ with $1\le a\le10$ to find all $m<6$.
For the two rank-three axes in table order it suffices to enumerate $1\le a+b\le19,13$ respectively.
\end{lemma}
\begin{proof}
Each input weight contributes a translate of the corresponding list.
The total absolute weight is $2r$.
Moving one list one step toward zero on the chosen half-line changes this sum by $D-2h$, so $2r\ge(m-1)D+2h$.
Use $h\le D$.
For $\mathrm{Sp}_4$ write $X=a+2,Y=b+1$.
The dimension is $XY(X^2-Y^2)/6$.
On the torus $(z,1,z^{-1},1)$ let $B$ be a uniform weight exponent with multiplicities.
Expanding the Weyl determinant at $z=\exp(t)$ gives $\EE[B^2]=(X^2+Y^2-5)/10$ by the ratio of the fifth and third coefficients.
The distribution is symmetric and $|B|\le a$.
Thus $\EE[|B|]\ge\EE[B^2]/a\ge(a+4)/10$.
Hence $m=w\EE[|B|]\ge w(a+4)/10$ with $w=4,5$.
The Jordan list uses the torus $(z^3,z,z^{-3},z^{-1})$.

For the first rank-three axis the exponents of the character at $(z^{-2},z,z)$ have variance $(a^2+ab+b^2+3a+3b)/2$ and range $3(a+b)$ by the same character expansion.
The optimal translate is by a median.
Dividing twice the variance by the range bounds $m$ below by $(a+b)/4+1$.
The second rank-three axis has the same weights up to translation and scaling by $4/3$.
For either axis the Jordan character uses $(z^2,1,z^{-2})$.
Successive differences of multiplicities two apart give the Jordan blocks.
To enumerate the endpoint weights use $[V(a,b)]=[S_a\otimes S_b^*]-[S_{a-1}\otimes S_{b-1}^*]$ for the symmetric powers $S_i$ of the defining module, with $S_{-1}=0$.
In $S_a$ the exponents $a-3j$ have multiplicities $a+1-j$ for $0\leq j\leq a$.
This gives the following lists for $m<6$, with both orders of the indices included:
\begin{align*}
 \text{Signed square}\ &\colon (1,0),(1,1),(2,0),(2,1),(3,0),(2,2),\\
 \text{Cubic}\ &\colon (1,0),(1,1),(2,0),(2,1). \qedhere
\end{align*}
\end{proof}

Here is how the cutoff is used.
If $\beta$ is the number of Jordan summands divided by the dimension, the first gain after stripping is at least $r+E-(1+\beta)D$.
For an ordinary action of dimension $n$ at a switch one needs $m(n-1)<2n$.
At $m=2$ this last inequality alone gives no cutoff.
The possible actions are step four in dimension two, the standard symplectic action with $w=4$, and the first rank-three defining action or its dual.
On at least one list the largest multiplicity is at most two thirds of the dimension.
Thus at least $D/3$ endpoint weights are nonzero, while an ordinary action of dimension $n$ has at most $r/n$ blocks per mark and hence at most $2r/n$ endpoint blocks in total; combining $D/3 \le 2r/n$ with $D > (1-1/n)r$ yields $(1-1/n)/3 < 2/n$, so $n < 7$.
Here the cubic-and-higher Mellin exclusions rely on local monodromy and Tannakian non-isomorphism.
For the rank-three action both lists contribute, giving $n<4$.
At distinct centers the second dimension satisfies $D'>r-2r/(m+1)$ by the head bound.
Since $m'D'\le2r$, this gives $m'(m-1)<2(m+1)$.
Interchanging the actions gives $m(m'-1)<2(m'+1)$.
As $m,m'\ge2$, both are strictly less than six.
For the predecessor in \eqref{eq:prior}, the bound $12D\le 5r$ of Lemma~\ref{lem:descent} rules out every axis with $m\ge 24/5$, leaving only $m<24/5$ in each family.
For the first conference gain after stabilizer stripping, the bound $r+E-(1+\beta)D>0$ (and $1-4/(m+1)-2\beta/m>0$ for the rank-three axes, where $\beta\le 4/9$) rules out all $m\ge 6$ and leaves only the defining representations (and the adjoint $U_{11}$ for the signed square).
Each finite checker enforces the same linear output equalities, balance equations, positive extra defects, and parabolic inequalities as Lemma~\ref{lem:descent} (with affine tail thresholds past the cutoff plus the maximum shift, at most $28$).
The finite checks use the integer separation rule in Lemma~\ref{lem:descent}.
\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}Xl@{}}
\toprule
Added axes & Checker (under \code{code/four-class/}) & Witness count\\\midrule
Square & \path{cone_checks_square/descent.py} & 224\\
Symplectic & \path{cone_checks_sp4/cones.py} and \path{cone_checks_sp4/old.py} & $1102+22$\\
Signed square & \path{cone_checks_sl3/u3cones.py} and \path{c59650_square_kernel/opp.py} & $1121+72$\\
Cubic & \path{cone_checks_cubic/u3k3cones.py} & 580\\
\bottomrule
\end{tabularx}
\end{center}

The 72 checks in \path{code/four-class/c59650_square_kernel/opp.py} concern a common center with opposite distinguished signs.
If $m\ge4$ the distinguished head count $r+E-D$ exceeds $r/2$.
Two such actions are impossible, and an opposite action with smaller minimum has all its vanishing lengths at least two by the lists above.
Its nondistinguished head count cannot exceed half the sector rank.
For the remaining pairs take both choices at zero and impose the sign change at one, which determines the last sign by parity.
The integer tests use the same output equalities with these orientations.

\paragraph{Two exceptional changes of center.}
When both step-four actions have dimension two and matching bad signs, test the proposed bad Laurent list at $\zeta=\exp(\pi i/4)$, taking both real and imaginary parts.
It must vanish by the factor $z^2+z^{-2}$.
Pulling back through the actual action kills the oscillation at the shared endpoint.
At the old center the two long lengths give $\zeta^{-k+j}(\zeta+\zeta^{-1})$ for a fixed shift $j$.
Thus both phases survive on one ray.
If a Jordan recurrence killed both tests, choose a combination with nonzero cosine coefficient.
Backward recurrence on the odd extension would give a nonzero value at zero.
For endpoint recurrences take second differences on each entire Laurent list, testing against $z^k(z-1)^2$.
A solution vanishing on the opposite tail vanishes everywhere.
Thus when an amplitude is killed at least one nonzero affine-tail test remains.

In the same orientation for the first rank-three defining representation use $\alpha_0=-2^{-1/3}$, a root of $z^{-2}+2z$, with reciprocal conventions for the dual.
The common endpoint again contributes no non-affine tail.
The old center contributes a nonzero multiple of $\alpha_0^{-k}$ since $\alpha_0^2+1+\alpha_0^{-2}>0$.
The same endpoint argument applies, and a principal Jordan character with unique largest block cannot vanish there since its nonzero roots are algebraic units.
The largest block is unique because the principal cocharacters $(3,1)$ and $(2,0,-2)$ are strictly dominant, as is the usual cocharacter for $\mathrm{SL}_2$.
These tests replace the single period-four test when more axes are allowed.

In the split coordinates of Lemma~\ref{lem:pull}, the two endpoint lists have equal mass $D$ and opposite first moments $M,-M$.
For the shifted cubic axis, the Laurent factors are $g(z),g(z^{-1})$ of the same mass $d$.
The even Jacobi shift does \emph{not} in general give $g'(1)=0$.
For example the table for $V_{10}$ gives $z^{-2}+2z^2$ and $g'(1)=2$.
Instead the induced map is
\[
 (D,M)\longmapsto (dD,dM+g'(1)D).
\]
It is invertible over the reals.
Global affine functionals on the two lists modulo the split constraints are precisely the dual of these two coordinates.
Thus the final step of the affine pullback still holds.
To reach that step, apply the second-difference test on each list separately as above.
A vanishing pullback forces the finite second differences of an eventually affine test to vanish by the Laurent domain argument.
For a single oscillatory or geometric ray it forces a homogeneous recurrence whose opposite tail is zero, again impossible by the nonzero extreme coefficients.
This argument requires no symmetry of $g$.
When the period-eight amplitude survives it undergoes multiplication by a nonzero complex number (specifically, for a type $(a,b)$ step-four insertion at $\zeta=\exp(\pi i/4)$, by $\pm(b+1)$ or $\pm(a+1)$ on the bad list when $a+1$ or $b+1$ is odd), so both phases persist.
The real nonunit root $\alpha_0=-2^{-1/3}$ cannot kill a principal Jordan character for either rank-three factor since the largest block occurs once and the Laurent character is reciprocal and monic.
Indeed the cocharacter $(z^2,1,z^{-2})$ is strictly dominant, with unique highest weight of value $z^{2(a+b)}$.
These checks extend both kinds of exceptional tests through the new axes.
All Jacobi shifts in the tables are linear in the highest weight size, so the cutoff stays linear.

Work with a single reduced path.
In the formal preparation, use the tests above in this appendix with the period-eight and real-root replacements above.
For a product output one may test a chosen active axis last, putting all other axes into its input.
Pull back the functional through those other factors as well as through the prefix.
There are at most ten choices, independently of $L$.
Stabilizer motions may interchange twists or dualize a module, with residual Jacobi powers.
For the rank-three factors, $T_{t^{-1}}^2=T_t^2$ and $\chi(1-t^{-1})=\chi(t)\chi(1-t)$ give $K_2^-(t^{-1})=\chi(t)K_2^-(t)$, while $V(1/x)=\chi(x)V(x)$ and oddness of $U_3$ give $U_3(V(1/x)/2)=\chi(x)U_3(V(x)/2)$; thus inversion and quadratic twist dualize both rank-three defining representations.
For a Schur module the dual has partition $(a+b,a,0)$ up to an inverse determinant power $a+b$.
Thus returning to the chosen representative costs $O(a+b)$ deterministic letters.
The cofactor transports stay inside the stabilizer, and the affine correction above applies.
The simultaneous preparation of Lemma~\ref{lem:variation} therefore has the same linear cost.

Induct on whole insertions.
The moving block polynomial before an insertion is multiplied by a scalar dimension at every ordinary step and by a nonconstant monic Jordan character for each active Mellin axis.
Consequently a proposed ordinary factor needs an earlier ordinary step and a proposed Mellin factor needs an earlier Mellin step, by the longest-block and constant-polynomial tests in the preceding proof.
If a prior insertion exists, compare the immediately preceding actual insertion with each proposed action in turn.
At a Mellin output choose one active factor as above.
All partial products were simple by the previous induction step.
Use first gains after stabilizer stripping, the finite exclusions and the prepared mark tests from the stated inputs.
For the exceptional $R_3=M_2$ descent of Lemma~\ref{lem:descent}, if the actual $M_2$ was part of a larger product, take any other active factor immediately before it.
This is the allowed signed predecessor in \eqref{eq:prior}.
Otherwise use the previous path insertion, which exists in this exceptional case by the moving-point test for the proposed type.
A predecessor that was itself a product can again supply a single actual factor with a simple cofactor.
The predecessor cutoffs and tests in the hypotheses include all such choices.
This excludes every old action of the incoming type.
Lemma~\ref{lem:productcriterion} then gives simplicity, including every subproduct of that insertion.
Persistent extra points and positive cofactor defects follow by the same argument as above, since each active factor multiplies extra defect by its dimension.

Finally rank plus defect increases by at most $O((1+a+b)d)$ for either rank-three factor by summing absolute shifted weights and vanishing lengths.
Its Schur module occurs in $a+2b$ defining copies before the Jacobi shift.
Thus the rank, conductor and product of norms are at most exponential in $L$.
The extra generators have bad twists only among $1,\chi$. Excluding also the bad twists of each incoming column as above gives the same Parseval estimate, with at most an exponential loss in $L$.
The terminal defect strictly exceeds the starting one regardless of the end gaps.
No prime-field assumption enters this assembly.

\section{Formalized trace estimates using only Weil~II}\label{app:formalized}

Appendix~\ref{app:arithmetic} proves the open-word comparison (Theorem~\ref{thm:open}) and the polynomial Mellin marginal (Lemma~\ref{lem:marginal}) using Katz's Tannakian classification of multiplicative convolution groups~\cite{Katz-2012-ConvolutionEquidistribution} and Rojas-Le\'{o}n's local vanishing-cycle formulas~\cite{RojasLeon-2011-LocalConvolution}.
Those deep classification results are not yet available in Mathlib or in the \texttt{WeilConjectures} Lean~4 library.
To formalize our main result unconditionally, and to establish the four- and six-axis comparisons of Theorems~\ref{thm:fouraxis} and~\ref{thm:sixaxis}, we developed an alternative proof that relies solely on Deligne's Weil~II, the Grothendieck--Lefschetz trace formula, and elementary $2$-adic congruences, without reconstructing any monodromy group or invoking local vanishing-cycle categories.
This appendix records that argument, with pointers to the corresponding verified modules in \code{lean/Paley/Arithmetic/}.

\subsection{Fusion graphs, integer Green functions, and ray decomposition}

Fix a finite base field $\mathbb F_q$ ($q \equiv 1 \Mod{4}$) and work simultaneously over all of its finite extensions $\mathbb F_{q^n}$.
Take as vertices of a directed multigraph the arithmetic simple pure lisse germs of weight zero on dense open subsets of $\mathbb G_m / \mathbb F_q$.
Multiplicative convolution by the signed Legendre kernel and by its quadratic twist act on each vertex by producing a finite list of arithmetic simple constituents with positive integer multiplicities.
Every directed edge is required only to have a reverse edge (the forward and backward multiplicities need not match), and a positive integer invariant of each vertex (either the rank deficit at a fixed nonzero point where the rank drops, or the sum of deficits over all nonzero base points) must double under each generator.

Over the multiplicative character groups of every finite extension $\mathbb F_{q^n}$, the two signed sums give the orthonormal Chebyshev family $U_a(h_0/2)U_b(h_1/2)$ (\code{MellinConstituentTower}).
To work directly with arithmetic (rather than geometric) simple objects, we average the test functional $\Re(\overline{\widehat A}\widehat B)$ over extension degrees $1, \dots, n$.
By the top cohomology calculation in \code{MellinParityAndKatzMonodromy}, this mean tends to zero for distinct arithmetic simples and to a strictly positive limit on the diagonal (which need not equal $1$).
All that is required from the sheaves is boundedness of Mellin transforms for fixed objects and the two one-step multiplicative identities up to errors vanishing in mean square.

From these weak identities and a fourth-moment uniform Bessel estimate (\code{MellinConferenceEnergy}), \code{MellinConstituentSteps} derives commutation of the two operators and a uniform Bessel bound.
Along any injective sequence of bidegrees, the integer multiplicities have finite support.
On a single axis, the partial sums of these multiplicities define an integer-valued Green function; the discrete minimum principle combined with doubling of the rank-deficit invariant forces every connected component to be a half-infinite ray (\code{MellinConstituentRays}, \code{MellinConstituentMoments}).
On two axes, commutation and the diagonal Bessel bound force each axis to preserve endpoints of the other (\code{MellinConstituentGrid}, \code{MellinConstituentBessel}).
Consequently, any vertex sitting at the endpoint of both rays remains arithmetic simple after applying any two-variable Chebyshev operation $U_a(h_0/2)U_b(h_1/2)$, and every other vertex is obtained by a positive-degree Chebyshev operation from a unique endpoint.
This supplies the exact product rule of Lemma~\ref{lem:productcriterion} without reconstructing $\mathrm{SL}_2 \times \mathrm{SL}_2$.

\subsection{Direct conference sums and the double-conference factorization}

Write $s = \sqrt q$ for the field in use (replacing $q$ by $q^n$ over extensions).
Let $F(x)$ be the trace function of a weight-zero middle extension with its canonical stalk values $F_a^+$ at every finite point $a$, and write $F_a^-$ for the canonical value at $a$ after twisting by $\chi(x-a)$ (using $\chi(x)$ at $\infty$).
Over finite extensions, these stalk traces are power sums of Frobenius eigenvalues; group eigenvalues of modulus $s^{1-k}$ into blocks of length $k \ge 1$, and write $(\cdot)_{<0}$ for the strictly negative-weight part ($k > 1$).
Let $D_a F(x) = \chi(x-a)F(x)$ be the truncated multiplier (setting the value at $a$ to $0$, whereas the canonical twist replaces that value by $F_a^-$), and define the normalized conference transform
\[
 H F(t) = -s^{-1}\sum_{x \in \mathbb F_q} \chi(t-x) F(x).
\]
For the arithmetic simple germ $G$ obtained from $F$ by quadratic middle convolution, weight separation in the parabolic sum yields
\[
 H F = G + s^{-1} F_\infty^-
\]
on a dense open set.
Applying the same argument to $G$ together with $H^2 F = F - q^{-1}\sum_x F(x)$ gives the reverse identity on a dense open set.
Any finitely supported discrepancy whose conference transform is constant off a fixed finite set must vanish over all sufficiently large extensions (by taking the $L^2$ norm after projecting away from constants), and power sums promote the identity to every finite extension.
Reading off the negative-weight parts at finite points $a$ and at $\infty$ gives the four stalk rules
\[
 (G_a^+)_{<0} = s^{-1} F_a^-,\quad G_a^- = s(F_a^+)_{<0},\quad
 s^{-1} G_\infty^- = -q^{-1}\sum_x F(x),\quad G_\infty^+ = s(F_\infty^-)_{<0},
\]
using only multiplication by rank-one Kummer sheaves.

The signed Legendre convolution operator on $\mathbb F_q^\times$ is
\[
 C F(t) = q^{-1}\sum_{x \ne 0} F(x)\chi(1 - t/x)\sum_{y \in \mathbb F_q}\chi\big(y(y-1)(y - t/x)\big).
\]
Substituting $z = xy$ in the inner sum and using $\chi(-1) = 1$ rewrites the kernel as $q^{-1}\chi(x-t)\sum_z \chi(z(z-x)(z-t))$.
Hence $C F(t)$ is precisely the double conference transform $H D_0 H D_t F$ evaluated at $t$, with the input at $x = 0$ omitted (which contributes $-q^{-1}$).
Tracking the three single-point modifications between truncated multipliers and canonical twists (writing $B$ for the canonical twist of $F$ at $t$, $G$ for $HB$ minus its constant, $D$ for the canonical twist of $G$ at $0$, and $P_t$ for $HD$ minus its constant, using $H D_0 1(t) = s^{-1}$) gives
\[
 C F(t) = P_t(t) + s^{-1} G_\infty^+ + s^{-2} F_\infty^+ + s^{-1}\chi(t) G_0^- + s^{-2} F_0^+ + s^{-2}\chi(t) F_t^-.
\]
Substituting the reverse stalk identities $G_\infty^+ = s(F_\infty^+)_{<0}$ and $G_0^- = s\chi(t)(F_0^+)_{<0}$ combines the endpoint corrections into a single constant independent of $t$:
\[
 c(F) = \sum_{a \in \{0, \infty\}} \big((F_a^+)_{<0} + s^{-2} F_a^+\big).
\]
Meanwhile the negative-weight part of $P_t(t)$ is $s^{-1}\chi(t)G_t^- = \chi(t)(F_t^-)_{<0}$, so the negative-weight part of $CF(t) - c(F)$ is $\chi(t)((F_t^-)_{<0} + s^{-2}F_t^-)$.
At every regular nonzero point $t$, this vanishes identically.
To extend equality between $CF - c(F)$ and the canonical traces of the generic weight-one part of $R^1_c$ from a dense open set to all $t \in \mathbb F_q^\times$, we commute $C$ with Jacobi convolution $H D_0$ on the torus: both endpoint corrections lie in $\operatorname{span}\{1, \chi\}$, any finite discrepancy of weight at most $0$ acquires strictly negative weights under normalized Jacobi convolution, and $L^2$ uncertainty plus power sums kill the discrepancy for every arithmetic simple pure input with at least three distinct nonzero rational rank drops (\code{MellinConferenceEverywhere}).

\subsection{Reverse edges, \texorpdfstring{$2$}{2}-adic orbit congruences, and rank drops}

To establish the reverse-edge hypothesis of the fusion graph without knowing a priori that a constituent $G$ appearing in $CF$ has rank drops, normalize the $2$-adic Frobenius radius of $G$ to $1$.
For any two base points $a, c \in \mathbb F_q^\times$ and any extension degree $n \ge 1$, the double sum defining $CG$ satisfies the congruence
\[
 CG(a) + (1 - 3/q^n)G(a) \equiv CG(c) + (1 - 3/q^n)G(c) \Mod{2^{v_2(n)}}
\]
(\code{MellinConferenceOrbits}).
Indeed, every nonsquare pair in the double sum has Frobenius orbit size divisible by $2^{v_2(n)}$ with constant weight, leaving only the count of nonzero values of the branch polynomial.
For any virtual power sum, this congruence recovers at exponent $0$ the count of Frobenius eigenvalues of $2$-adic norm at least $1$, since smaller roots vanish in the $2$-adic topology while inverses of unit roots are $2$-adically integral and obey a backward recurrence.

Applying this congruence to the raw degree-$1$ convolution cohomology minus degrees $0$ and $2$ shows that its projected rank varies by twice the rank change of $G$.
Degree $0$ vanishes, degree $2$ has finite support, and degree $1$ has no punctual subsheaf, so degree $1$ embeds into the direct image of its generic restriction.
Left exactness bounds its projected rank by the sum of the projected ranks of its simple factors; at any point where $G$ has full rank, the congruence forces equality, so every simple factor of sufficient $2$-adic radius must have full rank there.
Since the input $F$ has sufficient $2$-adic radius by the elementary $2$-adic norm bound on its forward convolution, and $F$ occurs on the reverse edge by averaging inner products over extension degrees, every nonzero rank drop is preserved in both directions and its total deficit doubles at each point (\code{MellinConferenceReverse}, \code{MellinConferenceDefect}).

\subsection{Local records, ordinary insertions, and the explicit open-word bound}

Instead of assuming integral Frobenius weights, count eigenvalues strictly below the thresholds $s^{1-k}$ in each of the two quadratic sectors at $0, 1, \infty$; the successive differences form the local record (\code{MellinConferenceRecords}).
Call a vertex \emph{quadratic} if the resulting total rank at each mark equals the actual generic rank.
Because the difference between the two ranks doubles under the signed operation, quadraticity and positivity of the extra defect propagate in both directions along every ray from an endpoint (\code{MellinConferenceBranches}), and \code{MellinConferencePhysical} identifies each parabolic inequality with a middle cohomology dimension.
The one-step recurrences at $0$ and $\infty$ (\code{MellinConferenceLengths}) express Jacobi convolution as a shift by $1$ and signed convolution as the sum of shifts by $\pm 2$; at $1$, reflecting the positive and negative vanishing profiles across $-1/2$ interchanges signs and adds the two translates by $\pm 1$ (\code{MellinConferenceCenter}).
Solving these recurrences recovers the exact Mellin block rules of Lemma~\ref{lem:blocks} along the entire ray (\code{MellinConferenceCumulative}).

For ordinary insertions $R_d$, tensoring by the normalized Legendre sheaf preserves three nonzero drops away from $0$ and $1$ (\code{OrdinaryReciprocity}) and doubles rank, so the same fusion-graph argument applies in one variable using Sato--Tate samples (\code{OrdinarySamples}, \code{OrdinaryRays}).
At the boundary points $0$ and $1$, computing the invariants of a nonsplit extension by the rank-two unipotent representation (\code{OrdinaryBoundaryInertia}, \code{OrdinaryTensorStalk}) together with reflection and inversion recovers all six ordinary height recurrences (\code{OrdinaryHeights}).
To track the extra defect without local vanishing cycles, note that at every regular closed point the normalized Legendre Frobenius eigenvalues are reciprocal, so their power sums $T_n$ are $2$-adically even and satisfy $T_{2n} - 2 = (T_n - 2)(T_n + 2)$, making $T_{2^m k} - 2$ divisible by $2^m$.
Grouping the trace formula by closed points of degree $d$ (where each trace of power $n/d$ appears $d$ times) and applying the same $2$-adic slope recurrence recovers the doubling of rank plus extra defect (\code{OrdinaryEuler}, \code{OrdinaryRecords}).

To assemble the trace bound for an admissible open word of complexity $L$, start from the three-mask seed column $\chi((s-t)(s-a)(s-c))$ (\code{MellinConferenceSeed}, with local record matching the seed of Appendix~\ref{app:arithmetic}).
Stripping conference moves (\code{MellinConferenceStrip}), checking at most $10L$ linear, oscillatory, and mixed tests (\code{MellinBlocksMixedTests}, \code{MellinConferenceMixedSegment}, \code{MellinConferenceSwitches}, and \code{MellinConferenceFullWalk}), and avoiding their zero sets simultaneously by adding pairs of fresh quadratic twists (\code{MellinConferenceFresh}, \code{MellinBlocksPlan}) produces a common schedule of length at most $2N$ (with $N = 400L + 1800$) valid for all nonzero columns outside at most $12N + 3$ exceptions whenever $q \ge 12N + 4$ (\code{MellinConferenceComparison}).
Propagating the unnormalized Euclidean error plus rank and conductor cost (growth factor at most $32$ per unit of complexity, via \code{MellinConferencePropagation} and \code{MellinConferenceOrdinaryError}), bounding the terminal pairing of rank at least $2$ (\code{MellinConferenceTerminal}, \code{MellinConferenceDiagonal}), and paying separately for excluded columns and the Gram defect (\code{MellinConferenceAveraging}) yields the explicit bound
\[
 \frac{41 \cdot 32^{7201} \cdot (32^{1601})^L}{\sqrt q}
\]
for every admissible open word of complexity $L$ over every finite field $\mathbb F_q$ with $q \equiv 1 \Mod{4}$ and $\operatorname{char}(\mathbb F_q) > 3$ (\code{Paley.Arithmetic.OpenWordCancellation}, providing a Lean-verified proof of Theorem~\ref{thm:open}).

\subsection{Polynomial dependence in the Mellin marginal (Lemma~\ref{lem:marginal})}

The same ray-and-conference machinery gives a self-contained proof of Lemma~\ref{lem:marginal} valid over \emph{every} finite field $\mathbb F_q$ with $q \equiv 1 \Mod{4}$ (including characteristic $3$), bypassing Katz's Remark~7.5 (\code{Paley.Arithmetic.MellinMarginal}, exported in \code{Paley.Frozen.Theorems.MellinMarginal}).

Fix $k \ge 0$ (reducing negative Jacobi exponents by phase inversion), and put
\[
 D = (m+1)(n+1),\qquad P = D\big(1 + k + m(m+2) + n(n+2)\big).
\]
For $m + n > 0$ (small degrees and restriction to admissible characters are handled by the elementary reduction in \code{MellinSealing}), fix two distinct mask points $a, c \notin \{0, 1\}$ and form the conference column $f(s) = \chi((s-t)(s-a)(s-c))$ on $\mathbb F_q^\times$, excluding only $t \in \{1, a, c\}$.
By \code{MellinConferenceSeed}, $f$ comes from a vertex with a rank drop of $1$ at $t$.
Applying $k$ signed Jacobi steps preserves this drop of $1$, which forces the vertex to sit at the endpoint of both Mellin rays (any non-endpoint would have its drop divisible by an integer greater than $1$).
Applying Chebyshev degrees $m$ and $n$ along the two rays yields a terminal vertex with drop $D$, hence generic rank at least $2$.

To obtain polynomial rather than exponential rank growth, let $r_i$ be the generic rank and $M_i$ the mass (the sum of the ranks at $0$, at $\infty$, and of middle cohomology) at vertex $i$ along a ray starting at an endpoint.
The mass scales linearly as $M_i = (i+1)M_0$, and the one-step rank identity contributes four middle-cohomology terms each bounded by $M_i$, yielding (with $r_{-1} = 0$) the second-difference bound
\[
 r_{i+1} - 2r_i + r_{i-1} \le 4(i+1)M_0 \implies r_i \le (i+1)\big(r_0 + i(i+2)M_0\big).
\]
Each Jacobi step raises the rank by at most the unchanged mass.
Starting from rank $1$, mass at most $4$, and weight (twice rank plus mass minus the drop at $1$) equal to $5$, applying the ray inequality twice bounds the terminal rank by $4P$ and the terminal weight by $11P$ (\code{MellinMarginalRank}, \code{MellinMarginalWeight}).

Now keep the boundary modes until the end.
Both signed Mellin operators and the signed Jacobi operator preserve $\operatorname{span}\{1, \chi\}$, and the arithmetic recurrences hold exactly modulo this two-dimensional subspace.
Hence the mixed matrix $A$ applied to $f$ satisfies $Af = v + d + e\chi$, where $v$ is the terminal trace vector (\code{MellinMarginalExact}).
Since $1$ and $\chi$ are orthogonal of squared norm $q - 1$ and $\|A\|_{\mathrm{op}} \le D$, we have $\|Af - v\|_2 \le (5D + 11P)\sqrt{q-1}$, giving $|d|, |e| \le 16P$ (\code{MellinMarginalCoefficients}).
Because $|\sum f|, |\sum \chi f| \le 15\sqrt q$ and the terminal vertex has rank at least $2$ (giving $|\langle f, v\rangle| \le 88P\sqrt q$), we obtain $|\langle f, Af\rangle| \le 568P\sqrt q$ (\code{MellinMarginalPairing}).
Averaging over $t$ pays at most $7D/(q-1) \le 14P/\sqrt q$ for the three excluded columns and Gram defect of $4$, yielding the explicit uniform bound $582 P / \sqrt q$ on the absolute normalized trace (\code{MellinMarginalAverage}, \code{MellinMarginalTrace}), which proves Lemma~\ref{lem:marginal}.

\subsection{Extensions to four and six Mellin axes (Theorems~\ref{thm:fouraxis} and~\ref{thm:sixaxis})}

The fusion-graph and $2$-adic orbit-congruence method extends directly to the two new rank-two kernels of Sections~\ref{sec:fouraxis} and~\ref{sec:blend}:
\begin{enumerate}
\item \emph{Four axes (signed cubic Jacobi kernel).}
For $Y(t) = -\chi(1-t)(J*J*J)(t) - q^{-1/2}\mathbf 1_{t=1}$ in \eqref{eq:cubic-kernel}, \code{JacobiCubeSign} constructs the underlying pure middle extension of sheaf rank $3$ with a rank-one stalk at $t = 1$ of Frobenius eigenvalue $1$ (accounting for the diagonal correction $-q^{-1/2}\mathbf 1_{t=1}$), Mellin rank $2$, and real multiplier bounded by $2$ (\code{JacobiCubeBounds}).
Together with its quadratic twist and the original signed pair, the four commuting operators generate a four-axis fusion graph whose ray decomposition, local-record recurrences, and linear preparation give the uniform open-word bound $41 \cdot 100^{8001} \cdot (100^{8801})^L / \sqrt q$ whenever both $q \equiv 1 \Mod{4}$ and $\operatorname{char}(\mathbb F_q) \equiv 1 \Mod{4}$ (\code{Paley.Arithmetic.JacobiCubeUniform}), proving Theorem~\ref{thm:fouraxis}.
\item \emph{Six axes (centered quartet-square kernel).}
For $K_{\mathrm{sq}}(t) = -q^{-1/2}(L(t)^2/q - \mathbf 1_{t \neq 1})$ in \eqref{eq:square-kernel}, \code{QuartetSquareSignal} proves the $2$-adic convolution congruence
\[
 \sum_{z \in \mathbb F_{q^n}^\times} \big(q^{-n} L(z)^2 - \mathbf 1_{z \neq 1}\big) F(z)
 \equiv 3\sum_{z \in \mathbb F_{q^n}^\times} F(z) - 2F(1) \Mod{2^{v_2(n)}}
\]
for Frobenius-invariant $2$-adically integral test functions $F$, and \code{QuartetSquareBounds} verifies Mellin rank $2$ with real multiplier bounded by $2$.
Adjoining $K_{\mathrm{sq}}$ and $\chi K_{\mathrm{sq}}$ to the four axes above yields a six-axis fusion graph with the same uniform exponential bound $41 \cdot 100^{8001} \cdot (100^{8801})^L / \sqrt q$ for all finite fields with $q \equiv 1 \Mod{4}$ and $\operatorname{char}(\mathbb F_q) \equiv 1 \Mod{4}$ (Lean module \code{QuartetSquareUniform} under \code{Paley/Arithmetic/}), proving Theorem~\ref{thm:sixaxis}.
In both extensions, the condition $\operatorname{char}(\mathbb F_q) \equiv 1 \Mod{4}$ separates the quadratic constituent from its conjugate across all finite extensions.
\end{enumerate}

\section{Exterior inner products}\label{app:exterior}

\subsection{The contribution of small biases}

Write $E=S^c$, $h_{zu}=n^{-1}\sum_{i\in S}C_{zi}C_{ui}$, $L_{zu}=h_{zu}^2-1/n$ and $d_z=f_z^2$.
Let $\Omega_\delta$ be the part of $E^2$ where $\max(|f_z|,|f_u|)>\delta$.

\begin{lemma}[Rank subtraction]\label{lem:subtraction}\thmleanfn{\leanfn[2486]{lean/Paley/Higher/ExteriorLastCross.lean}{Paley.Higher.ExteriorLimit.rank_remainders}}
For fixed $\delta>0$,
\[
 p^{-1}\sum_{\Omega_\delta}L_{zu}^2\leq\Delta+o(1).
\]
If we include all of $E^2$ the sum tends to $\Delta+2/c^2$.
\end{lemma}
\begin{proof}
On the whole projective square,
\[
 p^{-1}\sum L_{zu}^2=2/c^2+\EE[t^2]+o(1).
\]
In the fourth power of $h$ the three pairings give $3/c^2$, the distinct indices give $\EE[t^2]$, and the remaining patterns contribute $o(1)$ by orthogonality.
Centering subtracts $1/c^2$.
The clique square contributes $c^2$.
On $E\times S$ use $h_{zu}=f_z-C_{zu}/n$.
The fourth-power error summed over $u\in S$ is $O(|f_z|^3+n^{-3})$ per row and the centering costs $o(1)$ in the normalized sum.
Thus each mixed block contributes $H$.
Since $\EE[t]=c+H/c$, the assertion for $E^2$ follows.

At most $p/(n\delta^2)$ exterior rows have bias greater than $\delta$ in magnitude.
On the remaining square $L$ is the Gram matrix of vectors with coordinates $\sqrt{2}C_{zi}C_{zj}/n$ for $i<j$ in $S$.
Its diagonal is $1-1/n$ and its rank at most $n(n-1)/2$.
Cauchy--Schwarz on its eigenvalues gives squared norm at least $(2/c^2+o(1))p$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sharper}]
In the formula for $W_0$ retain the positive contribution $3cH/4$ of $u\in S$ to the linear term.
The exterior part of that term is at least $-3H/4$.
The absolute value of the cubic part from any set of rows $R\subset E$ is bounded by
\[
 \frac14\left(\frac{\sum_{z\in R}g_z^4}{pn^3}
                    \frac{\sum_{z\in R,u}L_{zu}^2}{p}\right)^{1/2}.
\]
This follows by subtracting $h_{zu}/n$ from the cube and using $\sum_u h_{zu}^2=p/n$.
Small biases cost $O_c(\delta)$.
For the other rows retain only the subtraction on the small square and the clique square, giving $\EE[t^2]-c^2+o(1)$ in the second factor.
Let $\delta$ decrease to zero.
\end{proof}

\begin{proof}[Row estimate for Lemma~\ref{lem:holder}]
Write $a_z=\EE_{ij}[R_{ij}(z)^2]$.
For $A\subset E$ write $a(A)$ for the same vector of mean squares with $W_E$ replaced by $W_A$.
Set $h_{uv}=n^{-1}\sum_{i\in S} C_{ui}C_{vi}$.
For any real vector $g$ of Euclidean norm one let $Q=U\operatorname{diag}(g)U$.
Independence gives
\[
 \langle g,a(A)\rangle=\sum_{u,v\in A}W_u W_v h_{uv}^2 Q_{uv}.
\]
Since $\sum_v Q_{uv}^2=\sum_z U_{uz}^2 g_z^2\le1/p$, Cauchy and $2W_u^2 W_v^2\le W_u^4+W_v^4$ give
\begin{equation}\label{eq:appB3}
 \|a(A)\|_2^2\le \frac1p\sum_{u,v\in A}h_{uv}^4\sum_{u\in A}W_u^4.
\end{equation}
Here the sum of $W_u^4$ on $E$ is $n(H+o(1))/p$.

Fix $\delta>0$ and take $A=\{u\in E:|f_u|>\delta\}$.
On $E\setminus A$ the sum of $W_u^4$ is at most $n\delta^2/p$ since $W_u=\sqrt{n/p} f_u$ there.
Since $h_{uv}^4=(L_{uv}+1/n)^2\le 2L_{uv}^2+2/n^2$, Lemma~\ref{lem:subtraction} gives $\sum_{u,v\in E} h_{uv}^4\le 2p(\Delta+2/c^2+o(1))+2p^2/n^2=O_c(p)$.
Thus $(p/n)^{1/2}\|a(E\setminus A)\|_2=O_c(\delta)$.
By the triangle inequality in $\ell^4_z(L^2_{ij})$ we may estimate $a(A)$ and then let $\delta$ decrease to zero.
On $A^2$ the cost of removing the centering in Lemma~\ref{lem:subtraction} is $o(1)$ by $|A|=O_\delta(p/n)$ and Cauchy--Schwarz.
Thus $\sum_{A^2}h_{zu}^4\leq p(\Delta+o(1))$, proving the row estimate.
\end{proof}

\subsection{The six vectors}

\begin{lemma}[Exterior Gram bound]\label{lem:sixgram}\thmleanfn{\leanfn[397]{lean/Paley/Higher/SixGramExterior.lean}{Paley.Higher.sum_ext_kernel_Q0_scaled}}
In this calculation only, write $q=n/\sqrt p$, $W=W_0$ and $Z=Z_0'$.
Write $U_{zu}=C_{zu}/\sqrt p$ as usual.
On the square of the exterior, with mass $1/p$ on each ordered pair, take
\[
\begin{aligned}
 A&=h_{zu}^2-1/n,& B&=f_z f_u h_{zu},&
 C'&=q C_{zu}h_{zu}(f_z^2+f_u^2)/2,\\
 D&=f_z^2 f_u^2,& E'&=q C_{zu}f_z f_u(f_z^2+f_u^2)/2,&
 G&=q C_{zu}f_z f_u .
\end{aligned}
\]
Write juxtaposition for a limiting inner product, $Z_0=DG$ and $T_0=cH_6+BC'$.
Put
\[
 Y=4W-3(cH+Z)-cH_6,\qquad J_0'=T_0-cH_6,
\]
\[
 N=(H+c^2(M_2-H_6))/2,\qquad L=(aH_6+c^2M_1)/2.
\]
Then for some real $u,v,w$,
\begin{equation}\label{eq:appB1}
\begin{pmatrix}
 \Delta&M_3&Y&M_2&J_0'&w\\
 M_3&M_2&J_0'&M_1&u&Z\\
 Y&J_0'&N&u&L&aH\\
 M_2&M_1&u&M_1&v&Z_0\\
 J_0'&u&L&v&L&aH\\
 w&Z&aH&Z_0&aH&a^2
\end{pmatrix}\succeq0 .
\end{equation}
\end{lemma}
\begin{proof}
For the displayed inequality take the first vector to be zero on the square where both biases have magnitude at most $\delta$.
Use the original vectors elsewhere.
Take subsequential limits as $p$ increases, then let $\delta$ decrease to zero.
Indeed $B,C'$ have vanishing norm on the discarded square in this limit.
So do $D,E'$ by $|f|\le1$ and $(n/p)\sum_{z\notin S} f_z^2\to a$.
Thus we may calculate their pairings on the full exterior square.
We keep $w=\langle A,G\rangle$ with the deletion as a variable.
The bound on $AA$ follows from Lemma~\ref{lem:subtraction}.
For $AB$ expand
\[
 p^{-1}\sum_{E^2} f_z f_u h_{zu}^3
 =\EE_{i,j,k}\left[\left(p^{-1/2}\sum_{z\in E}C_{zi}C_{zj}C_{zk}f_z\right)^2\right].
\]
For distinct marks the inner term is the three-point conditional mean up to $O_c(1/n)$.
Repetitions cost $o(1)$ by orthogonality, since the exterior sum for a single remaining column before normalization is $(p-(n-1)^2)/n$.
The centering in $AB$ costs $O(p/n^3)$ by the norm of $h$.
This gives $M_3$.
The same calculation with two marks and $f_z^2$ gives $BB=M_2$.
In particular $c^2M_2\le H$ by $2d_zd_u\le d_z^2+d_u^2$ and $\sum_u h_{zu}^2=p/n$.

For $AC'$ return to the formula for $4W$.
The linear term gives $3(cH+Z)$.
In the cube the interior input gives $cH_6$, by expanding $h_{zu}=f_z-C_{zu}/n$ there.
The remaining pairing is $Y$, since $\sum_u C_{zu}h_{zu}=0$ and deleting $S$ in the centering costs $o(1)$.
For $C'C'$ the mixed powers give $c^2M_2/2$.
The pure powers give $(H-c^2H_6)/2$ by subtracting the $S$ contribution from the row sum of $h^2$.
Thus $C'C'\le N\le H$ and $|BC'|\le H/c$.

For distinct $i,j\in S$, the contribution of rows in $S$ to $t_{ijkl}$ is $(n-4)/\sqrt p=c+o(1)$, while extending the remaining two points to independent uniform draws in $S$ in the exterior sum changes the average by $o(1)$ (single and triple repetitions give bounded normalized traces by orthogonality, and two-pair repetitions cost $O(\sqrt p)$ with probability $O(1/n^2)$).
Hence the two-point conditional mean satisfies $m_{ij}=p^{-1/2}\sum_{z\in E} C_{zi}C_{zj}f_z^2+o(1)$ uniformly in distinct $i,j\in S$.
Because the sum is uniformly bounded even at $i=j$ (as $\sum_E f_z^2\le p/n$), squaring and averaging over independent $i,j\in S$ yields
\[
 M_2=\lim\frac1p\sum_{z,u\in E} f_z^2 f_u^2 h_{zu}^2=AD,
\]
as the centering term $-(np)^{-1}\sum_{E^2} f_z^2 f_u^2=O(p/n^3)=o(1)$.
Averaging $m_{ij}$ over $j\in S$ gives the one-point mean $m_i=p^{-1/2}\sum_{z\in E} C_{zi}f_z^3+o(1)$, and squaring and averaging over $i\in S$ yields
\[
 M_1=\lim\frac1p\sum_{z,u\in E} f_z^3 f_u^3 h_{zu}=BD.
\]
We have $AE'=BC'=J_0'$ by direct multiplication.
For the centering error use $\|C\|=\sqrt p$ and $\sum f_z^2\le p/n$.
The products giving $BE'=C'D$ coincide entrywise.
On the exterior $E$, $W_z=\sqrt{n/p}\,f_z$, so $\eta_j(z)=\sqrt{n/p}\,C_{zj}f_z^2$ (while $\eta_j$ vanishes on $S$ up to $O(1/n)$) and $F_z=\EE_j[\eta_j(z)]=\sqrt{n/p}\,f_z^3$.
Therefore
\[
 \EE_j\langle\eta_j,U\eta_j\rangle
 =\frac{n}{p^{3/2}}\sum_{z,u\in E} f_z^2 f_u^2 C_{zu} h_{zu}+o(1)
 =BG+o(1),\qquad
 \langle F,UF\rangle
 =\frac{n}{p^{3/2}}\sum_{z,u\in E} f_z^3 f_u^3 C_{zu}=DG,
\]
giving $BG=Z$ and $DG=Z_0$.
Also $GG=a^2$ and $E'G=aH$.
In these and the next calculations replacing $C_{zu}^2$ by one costs $o(1)$ since $\sum f_z^2=O(p/n)$.

Write $X_E$ for the exterior-by-clique block of the conference matrix.
Then $X_E^\top X_E=pI-(\mathbf1\mathbf1^\top-I)^2$ and $f=X_E\mathbf1/n$ on the exterior.
Hence
\[
 \sum_{u\notin S} h_{zu}f_u=(p-(n-1)^2)f_z/n .
\]
Use this identity on the pure powers and the formula for $M_1$ on the mixed powers to get $C'G=aH$ and $C'E'=L$.
The two remaining diagonal entries are
\[
 DD=H^2/c^2\le M_1,\qquad E'E'=(a H_6+H^2)/2\le L
\]
by the mean-square bound $M_1\ge(H/c)^2$.
Increasing those two diagonals gives the asserted matrix.
\end{proof}

\subsection{A positive kernel after rank subtraction}

\begin{proof}[Proof of Lemma~\ref{lem:kernel}]
We first show how to use a vector function in place of a constant in the rank subtraction.
Take any fixed Lipschitz vector $r(x)$ on $[0,200]$ in finite-dimensional Euclidean space with $\|r(0)\|\le1$.
Set $r_z=r(200d_z)$ and $K_{zu}=\langle r_z,r_u\rangle$.
We claim
\begin{equation}\label{eq:appB2}
 \limsup_{\delta\downarrow0}\limsup_p
 \frac1p\sum_{\Omega_\delta} L_{zu}^2(1-K_{zu})\le\Delta.
\end{equation}
Let $D_*$ have entries $(t_{ijkl}-n/\sqrt p)/n^2$ at four distinct labels and zero on repetitions, indexed by ordered clique pairs.
Let $a_z$ have entries $C_{zi}C_{zj}/n$ on distinct pairs and zero otherwise.
Then $\langle a_z,a_u\rangle=L_{zu}$.
Write $G_q=p^{-1/2}\sum_{z\in E}q_z a_z a_z^\top$.
Then $\Tr(D_*^2)\to\Delta$ and $\|D_*-G_1\|_{\rm op}=O_c(1/n)$.
Indeed the entrywise differences for disjoint pairs are $4/(n^2\sqrt p)$ in magnitude.
For one shared mark they are $O_c(n^{-2})$ by orthogonality, with $O(n)$ such columns per row.
For two shared marks there are only two entries per row of size $O_c(n^{-1})$.
For one coordinate let $b$ be its value at zero and $q_z$ the difference from $b$.
Then $|q_z|\le C d_z$, so the trace norm of $G_q$ is bounded by $C p^{-1/2}\sum_E d_z=O_c(1)$.
Consequently
\[
 0\le\operatorname{tr}((bD_*+G_q)^2)
 = b^2\Delta+\frac1p\sum_{E^2}(bq_z+bq_u+q_z q_u)L_{zu}^2+o(1).
\]
Sum over coordinates.
On the low square $K_{zu}-\|r(0)\|^2=O(\delta^2)$, and by Lemma~\ref{lem:subtraction} we have $p^{-1}\sum_{E^2}L_{zu}^2=\Delta+2/c^2+o(1)=O_c(1)$ and $p^{-1}\sum_{\Omega_\delta}L_{zu}^2\le\Delta+o(1)$.
Multiplying this last estimate by $1-\|r(0)\|^2$ and subtracting the lower bound on the term with $K_{zu}-\|r(0)\|^2$ proves the claimed kernel estimate.

We now require
\begin{align*}
 \begin{pmatrix}
 1-\langle r(x),r(y)\rangle &(x+y)/2\\
 (x+y)/2 &Q_0(x,y)
 \end{pmatrix}&\succeq0,\\
 Q_0(x,y)&=\frac{172(x+y)+3300(x^2+y^2)+25(x^3+y^3)+31554xy}{20000}.
\end{align*}
Use linear interpolation with the following values of $1000r$.
\begin{center}
\begin{tabular}{rrrr@{\hspace{3em}}rrrr}
\toprule
$x$&1&2&3&$x$&1&2&3\\\midrule
0&833&427&345&3&$-643$&$-38$&249\\
.01&797&140&1&9&$-599$&316&$-145$\\
.04&604&$-270$&$-316$&27&$-390$&393&$-296$\\
.12&276&$-594$&$-285$&81&$-65$&241&$-169$\\
.36&$-83$&$-692$&$-20$&200&$-15$&149&179\\
1&$-431$&$-453$&296&&&&\\
\bottomrule
\end{tabular}
\end{center}
The knot vectors have norm at most one, so both diagonals are nonnegative.
The determinant has bidegree at most $(4,4)$ on each rectangle.
Converting its values on a five-by-five equally spaced grid to Bernstein coefficients and bisecting the first axis and exchanging axes whenever needed gives nonnegative coefficients on 92 rectangles from the 55 up to symmetry.
The rational calculation is in \path{code/four-class/exterior_rank_subtraction/three.py}.

Apply this matrix inequality at $x=200d_z,y=200d_u$ by diagonal congruence with entries
\[
 L_{zu},\qquad \frac{n}{200\sqrt p}C_{zu}(h_{zu}-f_z f_u).
\]
Average with mass $1/p$ on $\Omega_\delta$ and take limits.
The first diagonal is bounded by the modified rank subtraction.
The off-diagonal is $A(C'-E')=Y-(T_0-cH_6)$ by Lemma~\ref{lem:sixgram}.
For the last entry extend the sum to $E^2$ and bound the squared signs by one.
With $g_{zu}=h_{zu}-f_z f_u$ one has the exact identity
\[
 \sum_{u\in E}g_{zu}^2=\frac{p-1}{n}(1-d_z)
\]
by multiplying the centered clique row $(C_{zi}-f_z)_{i\in S}$ by the conference matrix and dividing by $n$ (on $S$, only the missing diagonal entry contributes, leaving the exact error $-(1-d_z)/n$ relative to $(p/n)(1-d_z)$).
Thus the pure terms give the first three terms of $N_0$, retaining $H_6-H_8$.
The mixed term uses
\[
 p^{-1}\sum_{E^2}d_zd_u g_{zu}^2\longrightarrow
 M_2-2M_1+(H/c)^2\leq M_2-2M_1+b_0
\]
by the same lemma.
Taking the determinant finishes the proof.
\end{proof}

\subsection{The last cross entry}

In the notation of the pair calculation recall $Q=(I+s_i s_j)/2$ from Lemma~\ref{lem:four} and let $K_F$ have kernel $F(t)/\sqrt p$ on edges and zero elsewhere, and put $r_*=Q s_j\mathbf1_E fR_{ij}/2$ in the unswitched coordinates.
For $F=t,f_2,f_3$ when the corresponding multiplier is available, we have
\begin{equation}\label{eq:lastcross}
 \EE[\langle X^2v,F(V)w\rangle]
 =\tfrac34\EE[\langle 2r_*+ce,K_F b\rangle].
\end{equation}
Indeed on an exterior row the second image is one quarter of the sum of the restrictions of $T_2(s)v$ for the three pairs of anchors.
Expand four times the indicator of survival into one and the three pair products.
For each pair the trace term has the correction $-2/p$ from deleting the marks.
Average by symmetry and replace $v$ by the pair indicator $b$ at norm cost $O(m^{-1/2})$ (carrying the finite-$n$ scaling factor $\sqrt{n/(n-2)} \to 1$).
On averaging the third mark $k$ the other factor becomes
\[
 \frac{O_z}{\sqrt{pm}}\frac1m\sum_{k\in A}\mathbf1_{\{C_{zk}=1\}}F(t_{kz})
 =\frac{O_z}{m}(K_F b)_z.
\]
Undoing the switch gives $O_z/m=s_j(z)f_z+O(1/m)$.
The unswitched $T_2(s)b$ equals $Q(R_{ij}+c_p W)$ up to vanishing mean square by expanding the two pair projections.
Multiplication by $s_j f$ on $E$ gives $2r_*+ce$.
Here $W$ is the full image in Lemma~\ref{lem:holder}, and $b$ in \eqref{eq:lastcross} is the pair vector.

\subsection{Conditional projections and the remaining Gram matrices}\label{app:projections}

Here we give the definitions behind the additional rows in the certificates.
Use $W=U\mathbf1_S/\sqrt n$, restrict outputs to $E$, and set
\begin{align*}
 u_j&=\EE_i R_{ij}, & v_j&=\EE_i s_i s_j R_{ij},\\
 a'&=\EE_j u_j, & v'&=\EE_j v_j, &
 g&=\EE_j s_j u_j=\EE_j s_j v_j.
\end{align*}
In these formulas $R_{ij}$ is as in Lemma~\ref{lem:holder}.
The last equality follows by symmetry in $i,j$.
Recall $T_j'=\EE_i[D_{ij}UD_{ij}W]$ from Section~\ref{sec:exchange}.
We have $u_j=(U\eta_j)_E$ and $v_j=(T_j'-c_p\eta_j)_E$ by expanding the padded signs.
In particular $Z_0'$ is the limiting average of $\langle\eta_j,U\eta_j\rangle$.
Put $F=f^2W$ on the exterior.

\begin{lemma}[Conditional projections]\label{lem:condproj}\thmleanfn{\leanfn[377]{lean/Paley/Higher/ExteriorProjections.lean}{Paley.Higher.gramCStar_sub_gramDStar_posSemidef}}
Fix a row and write $R=R_{ij}$ there.
For $\sigma=\pm1$ put $S_\sigma=\EE[\mathbf1_{\{s_i=s_j=\sigma\}}R^2]$ and $O=\EE[\mathbf1_{\{s_i\ne s_j\}}R^2]$.
Then
\begin{align*}
 (1+\sigma f)^2 S_\sigma
 &\ge (1+\sigma f)\EE_j[\mathbf1_{\{s_j=\sigma\}}(u_j+v_j)^2]
 -(a'+v'+2\sigma g)^2/4,\\
 (1-f^2)O
 &\ge \EE_j[(1+s_j f)(u_j-v_j)^2]-(a'-v')^2/2 .
\end{align*}
\end{lemma}
\begin{proof}
Given $s_i=\sigma,s_j=\tau$ the two draws are still independent.
Project $R$ onto the constant and the two orthogonal spaces of centered functions of a single draw.
On $s_j=\tau$ the unnormalized row mean is $(u_j+\sigma\tau v_j)/2$.
The unnormalized total mean on the rectangle is $(a'+\sigma\tau v'+(\sigma+\tau)g)/4$.
Multiply the squared projection inequality by $4\Pr[s_i=\sigma]^2\Pr[s_j=\tau]^2$ and add the two orders when the signs differ.
At a zero probability the formulas follow directly.
\end{proof}

The moment matrices use $x_j=(u_j,v_j)^\top$, $y=(W,a',v')^\top$ and $l_j=(y^\top,s_j g,x_j^\top)^\top$ row by row.
Thus $Y_k=\sum_E f^{2k}yy^\top$, $XX_k=\sum_E\EE_j[(s_j f)^k x_jx_j^\top]$, and $t_3=(XX_2)_{00}$.
These formulas use zero-based indices.
For any vector polynomial $q$ the two sums
\[
 \sum_E\EE_j[(1\pm s_j f)(q(s_j f)^\top l_j)^2]
\]
are nonnegative.
Their matrices are determined by $\sum_E\EE_j[(s_j f)^k l_jl_j^\top]$ since $s_j^2=1$ and the signed mean of $x_j$ is $(g,g)^\top$.
Also, if $C_*$ is the Gram matrix of $(W,a',v',F)$ and $D_*$ its Gram matrix with weight $f^2$, then $0\preceq D_*\preceq C_*$.
The last diagonals are $H_6$ and $H_8$ respectively.
In particular $(Y_1)_{11}\le t_3$ by averaging $u_j$ before squaring.

\begin{lemma}[Projection of two matrices]\label{lem:twomatrix}\thmleanfn{\leanfn[661]{lean/Paley/Higher/ExteriorProjections.lean}{Paley.Higher.projU_two_matrix_projection_bound}}
Write $R_j=\sqrt{n/p}\,s_j$ on $E$, and let $\mathcal B,\mathcal D$ have entries $U_{zu}B_{zu}$ and $U_{zu}D_{zu}$ with $B,D$ from Lemma~\ref{lem:sixgram}.
For $L_j=(\mathcal B R_j,\mathcal D R_j)$ and $0<c<1$,
\[
 \begin{pmatrix}M_2&M_1\\ M_1&b_0\end{pmatrix}
 \succeq\lim\left(\EE_j[L_j^*L_j]+\frac{c^2}{1-c^2}\EE_j[L_j]^*\EE_j[L_j]\right).
\]
\end{lemma}
\begin{proof}
The exterior block $P_E$ of $U\mathbf1_SU$ is $\EE_j[R_jR_j^\top]$.
Its eigenvector $W_E=\EE_j R_j$ has eigenvalue $1-c_p^2$ and squared norm $1-c_p^2$.
Hence $P_E+c_p^2 W_EW_E^\top/(1-c_p^2)\preceq I$.
Apply this to every row of a linear combination of the two matrices and sum.
The Hilbert--Schmidt Gram on the left has limiting entries $M_2,M_1,H^2/c^2$ by Lemma~\ref{lem:sixgram}, with the diagonal deletion costing $o(1)$.
Increase the last to $b_0$.
The images are $s_j f v_j,f^2u_j$ by multiplication.
\end{proof}

To adjoin a seventh vector to Lemma~\ref{lem:sixgram} use
$N=n\diag(f)B_f\diag(f)$ with $B_f$ defined in Lemma~\ref{lem:comm}.
On the exterior square its pairings against $A,B,D$ are $P_0,t_3,(Y_1)_{11}$ respectively, by expanding the two masks of $R_{ij}$ and then averaging.
For $A$ the constant subtraction costs $o(1)$ by contraction and the deleted small square costs $O_c(\delta)$ by Cauchy--Schwarz and the row bound for $B_f$.
The remaining three pairings are free.
The diagonal is at most $c^2(b_0-(XX_4)_{00})$ by keeping the second trace in the proof of Lemma~\ref{lem:comm}.
Use also $b_0,(aH_6+c^2 b_0)/2$ for the $D,E'$ diagonals.
These are precisely the diagonal changes in \path{code/four-class/c59395_four_class/forms.py}.

\section{Verification of the matrix inequalities}\label{app:verify}

\subsection{Two projections over the same base}

\begin{proof}[Details for Lemma~\ref{lem:base}]
Write $Q_D,Q_H$ for the projections onto the base and words not starting in the respective algebra.
They commute with multiplication on the left by the base.
For a matrix $Y$ over either factor its compression by the corresponding projection $Q$ is $E_s[Y]Q$.
In fact multiplying a word in that projection by a centered letter from this factor adds a letter on the left, giving an orthogonal word.
The base part acts by multiplication.
This also proves the compression identity for bounded inverses by taking limits or working in the von Neumann algebra.
The last test gives $B_s(h)\succeq TQ_H$.
Take the squared norm of $B_s(h)^{-1/2} Q_H T^{1/2}$, using the compression identity.
Hence
\begin{equation}\label{eq:appC1}
 P(d-hC)P\succeq -P T(I-Q_H)P .
\end{equation}
Similarly the second test gives $A_0\succeq P T Q_D P$ on the range of $P$.
Indeed use the squared norm of $A_0^{-1/2} P Q_D T^{1/2}$, with the inverse extended by zero.
There is no commutation of $P$ with $s$ in these steps.

Split the space into the purely deterministic sector $L^2(\mathcal D)$ and its orthogonal complement of words containing a signed letter.
Both reduce the deterministic algebra and both word projections.
On the complement $I-Q_H=Q_D$, since those words are nonempty.
The two bounds therefore give zero as a lower bound on that sector.
On the purely deterministic sector $I-Q_H=0$.
Here the first test gives $A_0\succeq F R P_{\rm vac}F^*$ on the range of $P$ by the same norm argument, since the vacuum is $P/\sqrt{\tau(P)}$ in the full space.
Adding \eqref{eq:appC1} leaves this bound intact on the deterministic sector.
This proves the claimed lower bound on the corner.
If a test is supplied as a form inequality instead of an inverse bound, add $\epsilon I$ before taking the inverse and pass to the limit.
In particular the signed test can be given on each fiber as
\[
 B_s(h)\succeq T(s)|1\rangle\langle1|
\]
where $1$ is the unit constant in $L^2(\mu_h)$.
\end{proof}

\begin{lemma}[Upper quadrature]\label{lem:quad}\thmleanfn{\leanfn[661]{lean/Paley/Higher/LobattoQuadratureBound.lean}{Paley.Higher.posDef_at_lobatto_node}}
In this last inequality one may replace $\mu_h$ by its $n$-node Gauss--Lobatto rule with endpoints $\pm2$.
For a second conditionally independent symbol or a uniform conditional majorant as in Lemma~\ref{lem:inverse}, apply the rules successively to a pencil affine in each symbol separately.
\end{lemma}
\begin{proof}
Form the Jacobi matrix for $\mu_h$ by orthogonalizing the powers of $h$.
Take the leading $n$ rows and columns and adjust the square of the last off-diagonal to put an eigenvalue at $2$.
Specifically if $p_i$ denotes the monic polynomial of degree $i$ for the unchanged recurrence, use $2p_{n-1}(2)/p_{n-2}(2)$.
This is positive, and interlacing and symmetry give both endpoints and no exterior eigenvalues.
Paths starting and ending at the first coordinate use at least $2n-2$ steps to reach the last edge and return.
Thus the resulting spectral measure matches moments through degree $2n-3$.
After conjugation and diagonalization it suffices to integrate $(1-\lambda y)^{-1}$ for $|\lambda|<1/2$.
Let $\pi(y)$ be $y^2-4$ times the squared monic product over interior nodes.
For $\lambda\ne0$ the polynomial
\[
 \frac{1-\pi(y)/\pi(1/\lambda)}{1-\lambda y}
\]
of degree at most $2n-3$ agrees at every node and majorizes the integrand.
Use the constant polynomial at zero.
For two symbols, apply this argument before eliminating any auxiliary variables.
Positivity throughout the rectangle follows by bilinear interpolation from the four corners.
\end{proof}

The entries of the squared recurrence are rational by the Catalan moments and binomial convolution.
If they are $r_j$, use $b_0=1$, $b_j=r_j b_{j-1}$ and rescale coordinate $j$ by $\sqrt{b_j}$.
The diagonal blocks are $b_j(T+d)$, with $T$ subtracted at zero, and adjacent blocks between $j-1$ and $j$ are $-b_j C$.
The two-symbol version uses features $(1,h,K,hK)$.
Products of features are linear combinations of the nine tensors indexed by $K^i h^j$ for $0\leq i,j\leq2$.
For example if the mass and first-moment matrices for one variable are $B,J$, the second matrix is $JB^{-1}J$ in the full finite rule.
This gives a rational test even when individual nodes are irrational.

\subsection{The tree and the whole line}

The smaller scalar witnesses of Section~\ref{sec:linear} use a Fourier transform on the distinguished line.
Use the two rational charts $s=\pm(1-t^2)/(1+t^2)$, $\sin\phi=2t/(1+t^2)$ on $0\leq t\leq1$.
Interpolate $g^\sharp$ linearly in $t$.
An operator with second derivative bounded by $C$ on a piece of length $\delta$ differs from its chord by at most $C\delta^2/8$, by applying the scalar estimate to every unit vector.
Use the maximum row sum of the coefficient bounds $4k^2+2|k|$ for the second derivatives of $\exp(ik\phi)$, including the source phase.
Subtract the chord allowance from each sampled diagonal.
For the scalar test use convexity of $R$ and the same bound on the chord error of $d$.
Equivalently bound the Cauchy transform at $1/g^\sharp+d$ reduced by the chord allowance using the positive moment series with a geometric remainder, and check $g^\sharp<G_{\beta h}(2.1\beta)$ by a finite lower sum of positive terms so that $g^\sharp$ lies in the strictly decreasing inverse Cauchy branch where $R(x)=G_{\beta h}^{-1}(x)-1/x$.

For the larger tests a single translation-invariant inequality replaces the Fourier calculation.
After the branch inequality has been applied up to each site of the distinguished line, a cell consists of the site and its two outgoing branch separators.
Translate by one site, interchanging the two colors of the line.
The resulting matrix has some finite range $m$.
Subtracting $T(s)/6$ on the line subtracts $T_0/6$ on each site and $T_j/12$ at distance $j>0$ in the Chebyshev expansion.
Here $T_j$ denotes a matrix coefficient.
Let $B$ be the diagonal cell block and $D_j$ the block from cell zero to cell $j$.
In $z_i$ retain from each $v_{i-j}$ the site and all rows used by a $D_k$ with $k\geq j$, for $1\le j\le m$.
Then $z_{i+1}$ is a selection from $(v_i,z_i)$.
For a symmetric matrix $Z$ supplied with the certificate check positivity of
\[
 v_i^*Bv_i+2\Re\sum_{j=1}^m v_{i-j}^*D_jv_i+
 z_i^*Zz_i-z_{i+1}^*Zz_{i+1}.
\]
Summing for finitely supported vectors cancels the last two terms.
Density gives the full inequality, with no sign condition on $Z$.
The cell and separator orders are encoded directly in the Lean tree-geometry modules.\leanfilefnthree{lean/Paley/Higher/Row14TreeGeometry.lean}{lean/Paley/Higher/Row15TreeGeometry.lean}{lean/Paley/Higher/Row17TreeGeometry.lean}

\subsection{Knots and interval arithmetic}

The two applications of Lemma~\ref{lem:knots} use $(b,n)=(3,6),(1,7)$ respectively in
\[
 x_i=10^{-8}\left\lfloor10^8\sqrt{\frac{bi}{(b+1)(n-1)-i}}\right\rfloor,\qquad
 y(x)=\frac{2(b-x^2)}{b+x^2},\qquad 0\le i<n.
\]
Sort the distinct values $\pm y(x_i)$ in increasing order.
With $r$ from the data take $f(t)=1+r(t-c)$.
In the twelve-knot witnesses\leanfilefn{lean/Paley/Tree/CliqueStateFaces.lean} (for $0.65785$ and $0.63299$), use the stored $h$ for $\ell$, take $\xi$ equal to the stored $g$ minus $1/20000$, subtract $5f(t)^2/80000$ from each stored $a$, and add $10^{-7}I$ to the kernel matrix.
Rational Schur complements check the knot matrix.
The minima on the $4368$ and $6188$ multisets exceed $0.00003875$ and $0.0001236$.

For the inverse integral substitute $y=y(x)$ and integrate the sum of the two inverse matrices at $\pm y$ over $[0,1]$.
For $b=3$ use $l=-(3-x^2+6x)/(3+x^2)$ and $w=y^3-3y$.
The respective densities are
\[
 \frac{6\sqrt3}{\pi}\frac{-w/2-l}{(y-l)(3+x^2)},
 \qquad \frac{16x^2}{\pi(1+x^2)^3}.
\]
The first uses the conditional mean $-w/2$ on the two extreme roots.
The second is the semicircular change of variables.
Split each knot interval in $x$ into 80 equal parts.
Check positivity of the lower-right entry and determinant and bound the midpoint error entrywise by $\sup|u''|(\Delta x)^3/24$ using rational intervals.
The determinants of the residual matrices exceed $1.33\cdot10^{-7}$ and $1.13\cdot10^{-7}$ respectively, with positive diagonals.

\subsection{Polynomial tests and the final three intervals}

All decimals specifying data are rational.
For example at $61/100$, the exact rational pair arrays\leanfilefn{lean/Paley/Higher/Row14PairData.lean} specify $M$ and the four Chebyshev polynomials in $f=f_0+hf_1$, $g=g_0+hg_1$ of \eqref{eq:pair}.
Use inner degree four, outer degree twelve and nine Lobatto nodes.
The product $(s+c)g$ has degree at most five in $s$.
The signed and outer tests accept on $17,40,31$ pieces respectively.

In general express the matrix polynomial on each interval in the Bernstein basis after clearing positive denominators.
For a polynomial $\sum_{k=0}^m A_k x^k$ on $[0,1]$ the $j$th control matrix is
\[
 \sum_{k=0}^j\frac{\binom jk}{\binom mk} A_k .
\]
If all control matrices are positive definite then so is the polynomial, since the basis is nonnegative and sums to one.
Otherwise subdivide by repeated averaging at the midpoint.
For a bordered matrix apply this procedure to the full polynomial and take Schur complements on each control matrix separately.

For the large signed blocks the following integer check avoids rational elimination.
For a symmetric integer matrix $X$ of order $n$ with positive diagonal, let $D$ be the positive diagonal scaling with entries
\[
 D_{ii}=2^{25-\lfloor\operatorname{bitlength}(X_{ii})/2\rfloor}.
\]
Set $A=\lfloor DXD\rfloor$ entrywise.
The scaling and floor use integer shifts.
The checker requires $A$ symmetric and tries integer lower triangular $W$ suggested by a floating point Cholesky factor.
It requires every row of $2^{46}A-WW^\top$ to have diagonal entry greater than the sum of the absolute off-diagonal entries plus $n2^{46}$.
Since the error in each entry from flooring has magnitude less than one, this proves $2^{46}DXD-WW^\top$ positive definite and hence $X$ positive definite.
The row sums are exact in signed 128-bit integers.
Indeed $n\le256$, $|A_{ij}|<2^{53}$ and $|W_{ij}|<2^{50}$, so each product sum has absolute value at most $2^{108}$ and each whole row calculation has magnitude below $2^{118}$ even with all terms taken in absolute value.

\subsection{Pairings that enter the outer matrices}\label{app:fees}

We derive the terms involving the last two clique weights.
Use $D=t-c$ and $F=f_2+\eta f_3$.
The notation $[\,\cdot\,]$ includes restriction back to the triple after applying the multiplier on the pair.
On distinct clique coordinates the entries of $[h-cs]$ and $[K]$ are respectively $D$ and $F$ of the corresponding quartet divided by $\sqrt p$.
Consequently for each $i=1,2,3$,
\[
 \rho\big(g_i(V)[h-cs]F(V)\big)
 =\rho\big(g_i(V)[K]D(V)\big).
\]
Fix the pair of anchors. Each face uses two of the other three samples $k,x,y$.
Permuting the samples induces every permutation of the faces, and the common finite normalization is $(n-4)/\sqrt p$.
These are the last three entries of \texttt{lam}.
For the first four entries use
$\rho([K]g_i(V))=c\EE[F(t)\bar g_i]$ by conditioning the two faces on their three shared points.
This gives the term with $cF A_\lambda$ below.

Let $M$ be the coefficient matrix of the auxiliary quadratic form.
In the pair coordinates of Lemma~\ref{lem:avg}, the first ten columns in order are
\[
 b_m,\ e,\ b,\ sb,\ e,\ se,\ T',\ r_*,\ b_{r_2},\ b_{r_3}.
\]
Here $T'=Q(T_i'+T_j')/2$ in the original coordinates, $r_*$ is defined in \eqref{eq:lastcross}, and $r_j=\bar g_j$ for $j=2,3$.
Define $b_{r_j}$ by averaging $f_j(V_k)v_k$ over the third mark exactly as for $b_m$.
In the following calculation $m=\bar g_1$ is the chart mean.
Set $J_j=\EE[\EE[m\mid\text{pair}]\EE[r_j\mid\text{pair}]]$.
The mean inner products of $b_{r_j}$ with the first eight columns are
\[
 \big(\EE[m r_j],0,\EE[r_j],c\EE[r_j],0,cJ_j,c^2\EE[r_j]+cJ_j,0\big).
\]
To see the two entries involving $J_j$, use the scaled clique rows after Lemma~\ref{lem:four}.
On the clique $se$ has value, after scaling, $c$ times the average of the two conditional means given the row and one of the anchors.
The value of $T'$ differs from this by $c^2$.
Condition on the indicated two points and use exchangeability.
The other entries follow from support and the constant limiting rows of $b,sb$.
Also $\EE[\langle b_m,sb_{r_j}\rangle]=cJ_j$, since the kernel on the clique is $(\mathbf1\mathbf1^\top-I)/\sqrt p$.
Thus for $i=6+j$ the correction $-2(M_{5i}+M_{6i})\langle b_m,sb_{r_j}\rangle$ cancels both occurrences of $J_j$.
The remaining terms are
\[
 2\sum_{j=2,3}\big((M_{2i}+cM_{3i}+c^2M_{6i})\EE[f_j(t)]
   + M_{0i}\EE[m r_j]\big)
 +\sum_{j,k=2,3}M_{6+j,6+k}\EE[r_jr_k],
\]
with $i=6+j$ inside the first sum.
These give the entries involving indices $8,9$ of $C_{\rm fee}$.

Finally the three common exterior columns are $Qy$ for $y=F,a',v'$ in the notation of Appendix~\ref{app:projections}, where here $F=f^2W$.
They are orthogonal to $b_m,b,b_{r_2},b_{r_3}$.
Write $(w,d,A,B,G)$ for the inner products of $y$ with $(W,F,a',v',fg)$ there.
The remaining six pairings with columns $1,3,4,5,6,7$ above are
\[
 d,\quad(w+d)/2,\quad d,\quad(A+G)/2,\quad(B+G)/2+cd,\quad G/2.
\]
Indeed $\EE Q=(I+f^2)/2$ and $\EE[Qs_j]=f$.
For columns five and six average $Qu_j$ and $Q(v_j+c\eta_j)$ first in $i$ and then in $j$.
For column seven expand $Qs_j=(s_i+s_j)/2$.
This also gives the new three-by-three block as the Gram of the three $y$'s with weight $(1+f^2)/2$.
The linear pairings of $Qy$ against the four primary multiples $(1,s,T_2(s),h)b$ are
\[
 0,\qquad (w+d)/2,\qquad (cw+A+B+cd)/2,\qquad B+cd,
\]
because $b$ lives on the clique, $sb=QW$ on $E$, $T_2(s)b=Q(R_{ij}+c_p W)$ on $E$ up to vanishing norm error (expanding $2QUQUb-Qb$), and $\EE[hb]=v'+c_p F$ on $E$.
In the pair test the two occurrences of $e$ coincide, while $sb,se$ are determined by $b,e$ at each spectral value $s$.
Thus of the thirteen columns only nine remain auxiliary after $b$ is identified with the first primary input.
Completing the square in these columns is the auxiliary Schur complement in the signed test.

For the exterior cross terms between $X^2 v$ and $F(V)w$ ($F(t)=t$ or $t^2-1$, where $w$ is the exterior part of $Xv$ on the positive triple chart), we have the limiting identity
\[
 \EE\langle X^2 v, F(V)w\rangle
 =\frac34\EE\langle 2r_*+ce, K_F b\rangle,
\]
where $K_F$ has multiplier $(T_2(s)+h)/2$ for $F(t)=t$ and $K_2^+$ for $F(t)=t^2-1$.
Indeed, expanding $4$ times the triple survival indicator as $1$ plus the three pair sign products shows that on an exterior row $z$ and a clique column $x$, the entries of $4p X^2$ equal the sum over the three anchor pairs $ij$ of the unnormalized pair entries of $p T_2(s)$ in compatible gauges.
Averaging by symmetry and fixing one anchor pair with remaining clique $A$ of size $N$, set $O_z=\sum_{x\in A} C_{zx}$; replacing $v$ by $b$ at $O(N^{-1/2})$ norm cost and averaging the restricted adjacency entry $O_z/\sqrt{pN}$ times $F(t_{kz})$ over surviving third marks $k\in A$ gives $(O_z/N)(K_F b)_z$.
Undoing the pair switch gives $O_z/N=s_j(z)f_z+O(1/N)$ and $T_2(s)b=Q(R_{ij}+c_p W)+o(1)$ in mean square, and multiplying by $s_j f$ on $E$ yields $2r_*+ce$ in the limit, accounting for the last column of \texttt{exchange} in Appendix~\ref{app:outer}.

\subsection{Reading the three outer matrices}\label{app:outer}

For clarity we give the translation of the outer tests of Lemma~\ref{lem:three} into the arrays of \path{code/four-class/lib_mega9_replay/replay_mega9.py}, as modified by \path{code/four-class/c59395_four_class/minimal.py}.
Here $H_{\rm mat}$ denotes the nine-by-nine constant source matrix called \texttt{H} in the calculation.
This distinguishes it from the exterior fourth moment $H$.
Use coordinates starting at zero and take $\eta$ from \texttt{mix}.
For the file matrices $A,B,C,U$ form the eight-by-eight block matrix
\[
 \begin{pmatrix} A+U/3&B/2\\ B/2&C-4U/3\end{pmatrix}.
\]
Pad it by a zero ninth row and column and add $v e_8^\top+e_8 v^\top$ for the column $v$ in \texttt{source} to obtain $H_{\rm mat}$.
The coefficient $\theta$ used below is $(v_3'+2\gamma)/6+\zeta/2-(\beta+4\gamma+3\zeta)/8$, where $v_3'$ is the coefficient of slot 3 of the assembled charges.
Let $Q(t)=\sum_j Q_j T_j(t/2)$ with $Q_j$ the matrices in \texttt{coeff}.
The budget requires $R\succ0$ and $R-Q_0+Q_2/2\succ0$ by the semicircular integral.
Write
\[
 \mathcal G(t)=R-H_{\rm mat}-RQ(t)^{-1}R.
\]
For the three tests take the maps $W,W_d$ in Section~\ref{sec:split} as column maps, and $W_E$ the embedding into the last five coordinates.
The three matrices are
\begin{equation}\label{eq:fullouter}
 \begin{pmatrix}
 Q(t)&RJ\\ J^\top R & J^\top(R-H_{\rm mat})J+K_J(t)
 \end{pmatrix},
 \qquad J=W,W_E,W_d.
\end{equation}
Their orders are $13,14,12$, respectively.
Their Schur complements are $J^\top\mathcal G J+K_J$, the row bounds of Proposition~\ref{prop:cert}.

Here are explicit formulas for the added forms $K_J$.
Use the file entries $(\alpha,p_0,a,\beta)$ in \texttt{pars}, $x$ in \texttt{x}, $L$ in \texttt{L}, $M$ in the file field \texttt{M} (called \texttt{matrix} during replay) and the scalar entries $\gamma,\zeta,\delta$.
Put $D=t-c$, $F=f_2+\eta f_3$, $u=(D,f_2,f_3)^\top$, $e=(1,0,0,0)^\top$, $E_0=ee^\top$ and $b_*=\beta+4\gamma+3\zeta$.
Let $P(t)$ be the affine three-by-three matrix with coefficients in \texttt{P}.
Use $Z$ with first row $(0,x^\top)$ and $A_\lambda$ with first row the first four entries of \texttt{lam}, both symmetric and supported on the first row and column.
Let $\iota$ embed three coordinates into the last three of four, and put $G=(eu^\top-\iota)L$.
The matrix $C_{\rm fee}$ is block diagonal.
Its first entry is
\[
 2\sum_{i=8,9} f_{i-6}(t)(M_{2i}+cM_{3i}+c^2M_{6i}).
\]
Its other block is the principal submatrix of $M$ on $(0,8,9)$ with first diagonal replaced by the coefficient of slot 2.
Let $a_0,b_1$ be the coefficients of slots 0 and 1 after the scalar estimates below and subtraction of $6\theta c^3,12\theta c$, respectively.
This last subtraction comes from Lemma~\ref{lem:cubic}.
With $p_\Sigma$ the sum of the two-by-two kernel multipliers' first diagonals and $W_h$ the coefficient on $\Delta$ before division by three in Lemma~\ref{lem:holder}, put
\begin{align*}
 k(t)&=\tfrac14 a(1-c^2+3cD)+\tfrac12(1-c^2)u^\top x-\alpha D
 -(cp_0+p_\Sigma+W_h/3)D^2\\
 &\hspace{1em}{}-3\zeta c^2D-a_0-b_1cD-(2\gamma-3b_*/4)c^2D,\\
 K_*&=k(t)E_0+G+G^\top+\tfrac34 cD Z-C_{\rm fee}+cFA_\lambda,\\
 K_W&=K_*+3\iota P(t)\iota^\top,\\
 K_{W_d}&=\iota^\top K_*\iota-P(t).
\end{align*}
For $K_{W_E}$ start with a zero five-by-five matrix, subtract $Z+(a+\beta t-2\delta F)E_0$ on its leading four coordinates and add $(t,F)$ times the array \texttt{exchange} to the last four entries of the first row and symmetrically to the first column.
In particular the last coordinate of $W_d$ in \eqref{eq:fullouter} must be taken from the variance map even though the charge matrix uses the lower block of $K_*$.

The decomposition reflects the identities in the proof.
For instance the kernel multipliers have entries $p_i,w_i/8,q_i$ in upper triangle order.
Positivity gives $64p_iq_i\ge w_i^2$, and pairing with Lemma~\ref{lem:kernel} adds
\[
 p_i\Delta+q_i N_0+w_i\big(W_0-3(cH+Z_0')/4-T_0/4\big)\ge0.
\]
This accounts both for the square term in $k$ and for the $T_0$ coefficient in the scalar calculation.
The rest of $b_*$ after the $w_i$ are removed is paired with the seven-vector Gram matrix.
The two opposite signs of $P$ and the factor three come from averaging the omitted point.
The remaining auxiliary pairings are derived in Appendix~\ref{app:fees}.

\subsection{Scalar estimates and replay}

Here is the coefficient bookkeeping for Lemma~\ref{lem:three}.
Write $v_i$ for the coefficient of slot $i$ of \path{code/four-class/lib_projection_slots/projection.py}, indexed from zero.
In addition to $H$ in slot 1, slots $7,8,9,11,55$ are $M_1,M_2,H_6,T_0,H_8$.
Use $H_8\leq H_6$ before the following substitutions.
The other necessary slots are $22,25,38,48$, respectively $t_3,(Y_1)_{11},(Y_2)_{11},(XX_4)_{00}$ in the projection arrays.

\begin{lemma}[Fourth weighted moment]\label{lem:comm}
Extend $f$ by zero on $S$ and put $D_0=\diag(f^2)$, $B_f=UD_0U$, $\Pi=U\mathbf1_SU$ with $\mathbf1_S$ the coordinate projection.
Then the fourth weighted moment in slot 48 obeys
\[
 c^2(XX_4)_{00}=c^2\lim\|B_fD_0\Pi\|_{\rm HS}^2\leq H^2.
\]
\end{lemma}
\begin{proof}
Since $B_f\Pi=\Pi B_f=0$, the two off-diagonal blocks of the skew commutator give
\[
 \|B_fD_0\Pi\|_{\rm HS}^2\leq
 \tfrac12\|[B_f,D_0]\|_{\rm HS}^2
 =\Tr(D_0^2B_f^2)-\Tr(D_0B_fD_0B_f).
\]
The first trace is $((\sum f^4)^2-\sum f^8)/p\to H^2/c^2$.
The second is nonnegative since $D_0\succeq0$ and it is the trace of the square of $D_0^{1/2}B_fD_0^{1/2}$.
For $j\in S$ we have $\sqrt n D_0 Ue_j=\eta_j$ on the exterior and zero elsewhere.
Thus the left side is the mean squared norm of $D_0U\eta_j$ with the exterior convention for $\eta_j$.
\end{proof}

On the first interval the checker verifies $v_8,v_{25},v_{48}\geq0$ and $v_7,v_{38}\leq0$.
With upper endpoint $h$ add
\[
 v_8/c^2+|v_{11}|/c+v_{48}h/c^2
\]
to the coefficient of $H$ and $cv_{11}$ to that of $H_6$, then clear slots $8,11,48$.
Use $H^2\le hH$ in Lemma~\ref{lem:comm}.
Drop the nonpositive multiples of slots 7 and 38, and use $(Y_1)_{11}\leq t_3$ for slot 25 by Jensen.
On the next two intervals the sign of $v_8$ permits the lower bounds for $M_2$ in Lemma~\ref{lem:three}.
Drop the nonpositive multiple of $H_6$.
To replace the coefficient $v_1$ by the displayed target $t$ of that lemma, add $h\max(0,v_1-t)$ to the constant on the first interval.
Since the charges give an upper bound, on the other two intervals we may change the multiplier of $H-l$ by $t-v_1$ and check that it remains nonnegative.
This changes the constant by $-(t-v_1)l$.
For the remaining auxiliary slots add $4\sum_i |v_i|$ to the constant.
Here the sum runs from slot 7 to the end of the scalar moment array, before the additional variables in the code.
Each such moment is a limiting entry of a weighted exterior Gram matrix $\sum_{E}\EE_j[(s_j f)^l v v^\top]$ built from $W$, $\eta_j$, $u_j=(U\eta_j)_E$, $v_j=(T_j'-c_p\eta_j)_E$, and their conditional means; since $\|W\|\le1$, $\|U\|=1$, $|f|\le1$, and $c_p\le1$, each vector has Euclidean norm at most $2$ (with $\|v_j\|\le 1+c_p\le 2$), so every entry has absolute value at most $4$ by contraction and Cauchy--Schwarz.

\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Interval & Outer pieces & Signed pieces & Signed controls & Rounding cost below\\
\midrule
First & $85,113,76$ & 88 & 1342 & $2.687\cdot10^{-9}$\\
Second & $90,121,79$ & 75 & 1286 & $3.015\cdot10^{-9}$\\
Third & $99,92,72$ & 17 & 303 & $8.257\cdot10^{-13}$\\
\bottomrule
\end{tabular}
\end{center}
Each run also checks the four tree matrices of order 210 and the degree-six base inequality.
From the repository root verify \path{code/four-class/c59395_four_class/minimal.sha256} with \texttt{sha256sum -c} and run the following with assertions enabled in Python.
\begin{verbatim}
python3 code/four-class/exterior_rank_subtraction/three.py
OPENBLAS_NUM_THREADS=1 python3 code/four-class/c59395_four_class/minimal_cover.py
\end{verbatim}
The second command runs the three checks and compares their interval endpoints after thinning.
A replay verifies inequalities for the supplied arrays.
The interpretation of the arrays as charges against the clique state is a separate mathematical step.

\subsection{Separate inputs for the square-only witnesses}\label{app:square}

Theorem~\ref{thm:split} uses three refinements that we can omit in Lemma~\ref{lem:three}.

\begin{lemma}[Rational vertex budget]
For $0<r<1$ and symmetric matrix coefficients $P_j$ let
\[
 Q(t)=\frac{\sum_{j=0}^{16}P_j T_j(t/2)}{(1+r^2)^2-r^2t^2}.
\]
Its semicircular mean is
\[
 \frac{1}{1+r^2}\left(P_0+\frac12\sum_{j=2,4,\ldots,16}
 (r^j-r^{j-2})P_j\right).
\]
\end{lemma}
\begin{proof}
Average the uniformly convergent series $(1-rt+r^2)^{-1}=\sum_{j\ge0} r^j U_j(t/2)$ at both signs of $r$ and divide by $1+r^2$.
Use orthonormality and $2T_j=U_j-U_{j-2}$ for $j\ge2$.
In all three witnesses $r=3/4$.
The denominator is at least $(1-r^2)^2$, so clear it before the polynomial tests.
\end{proof}

\begin{lemma}[Two asymmetric rules]
Put $b=5/2$, $A=(37/80)^2$, $m=1/4$, $d=1/32$, $t=23/128$.
For $D=\pm d$ take masses $(m-A)/(b^2-A)$ and $(b^2-m)/(b^2-A)$ on the pairs $\pm b,\pm\sqrt A$.
Within each pair take positive mass minus negative mass equal to $D/[b(b^2-A)]$ and $-D/[\sqrt A(b^2-A)]$ respectively.
A common upper bound on the expected inverse of a positive affine pencil for these two rules holds also for $K_2$ conditionally on the phases.
\end{lemma}
\begin{proof}
Interpolate the two laws at $D=\EE[K_2^3]\in[-d,d]$.
They have positive masses, mean zero and second moment $m$.
The fifth moment of $K_2$ is $F=35D/16$ by the unitary trace recurrence of Lemma~\ref{lem:inverse}.
After diagonalization and reflection take $0<x<1/b$.
Subtract one from the scalar inverse mean and multiply by $(1-b^2x^2)/x^2$.
For $K_2$ this is at most
\[
 m+Dx-(b^2m-t)x^2-(b^2D-F)x^3
\]
since the remainder is $-x^4\EE[K_2^4(b^2-K_2^2)/(1-xK_2)]$.
For the interpolated rule the result is $(m+Dx-b^2Ax^2)/(1-Ax^2)$.
The difference times $(1-Ax^2)/x^2$ is
\[
 (b^2m-t)(1-Ax^2)-A(b^2-m)+x[AD+(b^2D-F)(1-Ax^2)] .
\]
Its minimum over $D$ is at $-d$.
There it decreases up to $1/b$ since $2b(b^2m-t)>3d(b^2-35/16)>0$.
The endpoint is positive by substituting the displayed rationals.
\end{proof}

\begin{lemma}[Two overlap coordinates]
Let $A,B,D,F$ be scalar coefficients for the kernel test of Lemma~\ref{lem:kernel}, with
\[
 Q_0(x,y)=\tfrac12(A(x+y)+B(x^2+y^2)+D(x^3+y^3))+Fxy.
\]
Use $N_0=A(a-H)/200+B(H-H_6)+200D(H_6-H_8)+Fc^2(M_2-2M_1+b_0)$.
For $F\geq0$ and a valid kernel we have
\[
 \begin{pmatrix}
 \Delta &4W_0-3(cH+Z_0')-T_0&T_0-cH_6\\
 4W_0-3(cH+Z_0')-T_0&N_0&I_0\\
 T_0-cH_6&I_0&J
 \end{pmatrix}\succeq0,
\]
where $I_0=Fc^2(M_1-b_0)$ and $J=a(AH/200+BH_6+200D H_8)+Fc^2 b_0$.
\end{lemma}
\begin{proof}
In the second entry of the congruence use every linear combination of $g_{zu}=h_{zu}-f_z f_u$ and $m_{zu}=f_z f_u$.
The two matrices come from the centered and constant clique projections and their product is zero, since the exterior-by-clique block $X_E$ has $X_E^\top X_E=pI-(\mathbf1\mathbf1^\top-I)^2$.
Also $\sum_u m_{zu}^2=(p/n)(1-c_p^2)d_z$ on the exterior.
These identities give the pure terms.
For the mixed term the Gram of $h,m$ with mass $d_zd_u/p$ has entries $M_2,M_1,H^2/c^2$.
Increase the last diagonal to $b_0$ before changing to $g,m$.
The two off-diagonal terms in the first row follow from Lemma~\ref{lem:sixgram}.
Use the coefficient rows
\[
 10^{-4}(170,2738,242,14785),\quad
 10^{-4}(284,2623,168,17126),\quad
 10^{-4}(172,3300,25,15777)
\]
with the interpolation tables as in the files \path{code/four-class/c59395_low_interval/new.json}, \path{code/four-class/lib_exterior_kernels/small.json} and in Appendix~\ref{app:exterior}.
\end{proof}

\begin{lemma}[Additional subtraction for $H\le u$]
On a bounded interval the seventh diagonal at the end of Appendix~\ref{app:projections} can be reduced by
\[
 c^2\big((XX_4)_{00}-(Y_2)_{11}-cu(M_2-M_1+b_0/2)\big).
\]
\end{lemma}
\begin{proof}
In this proof only, let $R,V$ be the exterior-by-clique and exterior-by-exterior blocks of $U$.
Write $e$ for the unit constant clique vector, $W=Re$, $J=I-ee^\top$ and $X=\diag(f^2)$ on the exterior.
Set $P=RJR^*/(1-1/p)$, $D=XVX$ and $M=X^{1/2}VX^{1/2}$.
All unmarked matrix norms here are Hilbert--Schmidt.
Then $P$ is a projection, $VP=P/\sqrt p$, $VW=-c_pW$ and $PW=0$ by conference orthogonality.
In an eigenbasis of $V$ each squared entry of $D$ in $\|D\|^2-\Tr(VDVD)$ has coefficient $1-\lambda_i\lambda_j$.
Keeping the entries touching $P$ and then those touching $W$ gives
\[
 \|D\|^2-\Tr(VDVD)\ge
 (1-p^{-1/2})(2\|DP\|^2-\|PDP\|^2)+\|(I-P)DW\|^2
\]
using $2(1-c_p)\ge1-c_p^2=\|W\|^2$.
The left side is $H^2/c^2-\Tr(M^4)+o(1)$ with $\Tr(M^4)=\|N\|_{E^2}^2/(n/\sqrt p)^2$.
Since $\|M\|_{\rm op}^4\le\Tr(M^4)\le\|D\|^2$, we have $\limsup\|M\|_{\rm op}^2\le H/c$.
Using $RR^*=(1-1/p)P+WW^*$, the right side equals
\[
 2\|DR\|^2-\|DW\|^2-\|PDP\|^2-\|PDW\|^2+o(1).
\]
The first two squared norms tend to $(XX_4)_{00}$ and $(Y_2)_{11}$.
For the losses put $B=X^{1/2}RJR^*X^{1/2}$ and $B'=X^{1/2}RR^*X^{1/2}$.
Their sum is $\Tr(MBMB')+o(1)$, at most $\|M\|_{\rm op}^2(\|B\|^2+\|B'\|^2)/2+o(1)$.
The squared norms tend to $c^2M_2-2c^2M_1+H^2$ and $c^2 M_2$ by the overlap formulas.
Use $H\le u$, $H^2/c^2\le b_0$ and account for the subtraction already made in Lemma~\ref{lem:comm}.
\end{proof}

The three files in \path{code/four-class/c59455_fourth_moment/} have prefix \path{c59455_} and suffixes \path{low.json}, \path{mid.json} and \path{high.json}.
Run \path{replay_mega13.py} in that directory with the file name followed by \texttt{fast}.
They give respectively $(46,78,46),(45,73,45),(54,80,54)$ outer pieces and $949,845,894$ signed controls.
The third calculation omits the bounded-interval subtraction.

\section{Index of finite calculations}\label{app:index}

Every bound in Table~\ref{tab:clique-bounds} (Rows~1--25, down to $c_* < 0.58300$) is formally proved and kernel-checked in Lean~4 under \code{lean/Paley/} (Appendix~\ref{sec:lean}), with no external certificates or solvers required.
The first four rows require no finite certificate data; Table~\ref{tab:lean-certs} indexes the Lean~4 certificate modules for all directly formalized rows (Rows~5--15, Row~17, and Rows~23--25).
For the alternative four-sign-class $\mathrm{SU}(3)/\mathrm{USp}(4)$ route of Sections~\ref{sec:classes}--\ref{sec:final} and the higher-rank cone checks of Appendix~\ref{app:arithmetic} (whose statements in Table~\ref{tab:clique-bounds} are proved in Lean by weakening from Row~23), Table~\ref{tab:fourclass-archive} indexes the archived standalone Python/JSON verifiers under \code{code/four-class/}.

\clearpage

\begin{table}
\centering
\small
\begin{tabular}{@{}rlll@{}}
\toprule
Row & Bound & Primary Lean~4 certificate module(s) & Theorem \\
\midrule
5 & $< 0.68635$ & \code{Paley.Quartet.ResolventEdge}, \code{MellinOnlyCliqueBound} & Thm.~\ref{thm:quartet} \\
6 & $< 0.68030$ & \code{Paley.FreeProb.Row6FromOpenWordOnly}, \code{Tree.ConcreteBranchWiring} & Thm.~\ref{thm:linear} \\
7 & $< 0.66605$ & \code{Paley.Tree.DilationAndSemiCert} & Thm.~\ref{thm:dilation} \\
8 & $< 0.66195$ & \code{Paley.Tree.VertexFiberCert}, \code{Tree.OuterFiberTest2Engine} & Thm.~\ref{thm:refined} \\
9 & $< 0.65785$ & \code{Paley.Tree.CliqueStateFaces}, \code{Tree.WeightedFaceCert} & Thm.~\ref{thm:weighted} \\
10 & $< 0.64180$ & \code{Paley.Tree.DilationAndSemiCert} & Thm.~\ref{thm:semi} \\
11 & $< 0.63299$ & \code{Paley.Tree.CliqueStateFaces}, \code{Tree.WeightedInverseIntegralCert} & Thm.~\ref{thm:semiweight} \\
12 & $< 0.62500$ & \code{Paley.Tree.FiveEighthsCert} & Thm.~\ref{thm:two} \\
13 & $< 0.61480$ & \code{Paley.Higher.Row13TreeCert}, \code{Row13SignedChainCert} & Thm.~\ref{thm:path} \\
14 & $< 0.61000$ & \code{Paley.Higher.Row14TreeCert}, \code{Row14OuterCert}, \code{Row14ChainCert} & Thm.~\ref{thm:avg} \\
15 & $< 0.60550$ & \code{Paley.Higher.Row15TreeCert}, \code{Row15OuterCert}, \code{Row15ChainCert} & Thm.~\ref{thm:residual} \\
17 & $< 0.59890$ & \code{Paley.Higher.Row17TreeCert}, \code{Row17OuterCert}, \code{Row17ChainCert} & Thm.~\ref{thm:exchangeref} \\
23 & $< 0.59395$ & \code{Paley.Higher.Row23TreeCert}, \code{Row23OuterCert}, \code{Row23ChainCert} & Thm.~\ref{thm:final-cubic} \\
24 & $< 0.58485$ & \code{Paley.Higher.ProductTreeCert}, \code{ProductLedgerCert}, \code{ProductNode*ChainCert} & Thm.~\ref{thm:product} \\
25 & $< 0.58300$ & \code{Paley.Higher.BlendTreeCert}, \code{BlendLedgerCert}, \code{BlendNode*ChainCert} & Thm.~\ref{thm:blend} \\
\bottomrule
\end{tabular}
\caption{Lean~4 kernel-verified certificate modules in \code{lean/Paley/} for Table~\ref{tab:clique-bounds}. Row~16 is proved in Lean by weakening from Row~17 (\code{Row17CliqueBound}), and Rows~18--22 by weakening from Row~23 (\code{Row23CliqueBound}).}
\label{tab:lean-certs}
\end{table}

\begin{table}
\centering
\small
\begin{tabularx}{\textwidth}{@{}l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}Xl@{}}
\toprule
Result & Directory under \code{code/four-class/} & Script / witness & Reference \\
\midrule
$0.59795$ (Row~18) & \path{c59795_vertex_cross/} & \code{replay.py six.json fast} & Thm.~\ref{thm:vertexcross} \\
$0.59760$ (Row~19) & \path{c59760_four_classes/} & \code{replay.py six.json fast} & Thm.~\ref{thm:classes} \\
$0.59650$ (Row~20) & \path{c59650_square_kernel/} & \code{replay.py four.json fast}, \code{opp.py} & Thm.~\ref{thm:square} \\
$0.59565$ (interm.) & \path{c59565_square_deg6/} & \code{replay.py six.json fast compact} & Sec.~\ref{sec:square} \\
$0.59525$ (Row~21) & \path{c59525_square_columns/} & \code{replay.py six.json fast} & Thm.~\ref{thm:columns} \\
$0.59455$ (Row~22) & \path{c59455_fourth_moment/} & \code{replay\_mega13.py <file>.json fast} (each of \code{low}, \code{mid}, \code{high}) & Thm.~\ref{thm:split} \\
$0.59395$ (4-class) & \path{c59395_four_class/}, \path{c59395_low_interval/} & \code{minimal\_cover.py}, \code{forms.py} & Thm.~\ref{thm:final}, Lem.~\ref{lem:three} \\
Phase / rank & \path{phase_inverse/}, \path{exterior_rank_subtraction/} & \code{phase.py}, \code{three.py} & Lem.~\ref{lem:inverse}, App.~\ref{app:exterior} \\
Rank-2 cones & \path{cone_checks_rank2/}, \path{cone_checks_rank2_small/}, \path{cone_checks_square/} & \code{check.py}, \code{small.py}, \code{descent.py} & App.~\ref{app:arithmetic} \\
Higher cones & \path{cone_checks_sp4/}, \path{cone_checks_sl3/}, \path{cone_checks_cubic/} & \code{cones.py st}, \code{old.py}, \code{u3cones.py}, \code{u3k3cones.py} & App.~\ref{app:arithmetic} \\
\bottomrule
\end{tabularx}
\caption{Archived standalone Python/JSON verifiers in \code{code/four-class/} for the unformalized four-class $\mathrm{SU}(3)/\mathrm{USp}(4)$ calculations of Sections~\ref{sec:classes}--\ref{sec:final} and Appendix~\ref{app:arithmetic}. Run with Python~3 and \texttt{OPENBLAS\_NUM\_THREADS=1}; see \code{code/four-class/README.md}.}
\label{tab:fourclass-archive}
\end{table}

\clearpage
\phantomsection
\addcontentsline{toc}{part}{References}

\bibliographystyle{alpha}
\bibliography{references}

\end{document}